\documentclass[11pt,a4paper,english,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable}
\usepackage[textwidth=142mm,textheight=219mm,centering]{geometry}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Splendid Rickard equivalences for the Held group},
 pdfauthor={Shengyong Pan},pdfsubject={Broue's abelian defect group conjecture}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prp}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{rmk}[thm]{Remark}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\numberwithin{equation}{section}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\soc}{soc}

\DeclareMathOperator{\im}{im}

\allowdisplaybreaks[2]
\title[Splendid Rickard equivalences for the Held group]{Splendid Rickard equivalences for the Held group}
\author{Shengyong Pan}
\address{School of Mathematics and Statistics, Beijing Jiaotong University, Beijing 100044, China}
\email{shypan@bjtu.edu.cn}
\date{}

\begin{document}
\raggedbottom

\begin{abstract}
We prove the splendid form of Brou\'e's abelian defect group
conjecture for the Held group over complete discrete valuation
rings of positive residue characteristic. In characteristic $5$
we lift the prescribed Rouquier stable functor to a perverse
equivalence over $\mathbf F_5$. We identify the Green correspondent
of the $104$-dimensional simple by two relation orbits in the
local skew group algebra. A two-vertex corner, second syzygies,
and intermediate extension then identify the two remaining
simple images. In characteristic $3$ we descend the known
splendid Morita equivalence for the nonprincipal block through
its canonical Green bimodule.
\end{abstract}
\maketitle

% BEGIN sections/introduction.tex
\section{Introduction}
\label{sec:introduction}

Brou\'e's abelian defect group conjecture predicts that a block of a
finite group with an abelian defect group is derived equivalent to its
Brauer correspondent \cite{Broue1990}. The splendid form asks for a
Rickard complex of permutation summands with diagonal vertices
\cite{Rickard1996}. Such a complex retains local information that an
arbitrary derived equivalence need not preserve. The coefficient ring
also matters: a construction over a splitting field does not, by itself,
give the corresponding equivalence over an arbitrary complete discrete
valuation ring.

In this paper we study these questions for the sporadic simple Held
group $G=\mathrm{He}$. There are two blocks with noncyclic abelian
defect groups: the principal block in characteristic $5$ and the
non-principal block of defect two in characteristic $3$.
The latter block has a splendid Morita equivalence over a splitting
field by \cite{KKW2004}, in the form recorded in
\cite[proof of Proposition~8.9]{Craven2013}.
For the principal $5$-block we start from Rouquier's stable
equivalence \cite[\S6.2]{Rouquier2001}. Craven and Rouquier's
perverse approach \cite[\S3]{CR2013} leads to the algorithms in
\cite{Sannella2020}, with an application to the principal $5$-block
of $\Omega_8^+(2)$. For $\mathrm{He}$, the Green layers, stable tails,
and partial perverse construction are given in
\cite[\S\S4.2.4--4.2.6]{Sannella2018}. The remaining simple
correspondences and perversities are asked for in
\cite[Question~4.2.1]{Sannella2018}.

The principal $2$-, $3$- and $7$-blocks have nonabelian defect,
as does the remaining positive-defect $2$-block. Qiyue Tang's preprint
\emph{Brou\'e's Abelian Defect Group Conjecture for 2-Blocks}
(\href{https://hexagonmath.org/2611.00288v3}{Hexagon 2611.00288v3})
addresses abelian-defect blocks in characteristic two
\cite[Theorem~1.1]{Tang2026TwoBlocks}. For $\mathrm{He}$, the
noncyclic abelian cases are the two odd-characteristic blocks above. The cyclic cases
follow from the equivalences of Rouquier and their descent
by Kessar and Linckelmann
\cite{Rouquier1998,KL2018}. The block classification and its behavior
under non-splitting coefficients are given in Section~\ref{sec:all-blocks}.

\begin{mainthm}
\label{main:uniform}
Let $\mathcal O$ be a complete discrete valuation ring with residue
characteristic $p>0$, and let $b$ be a block of $\mathcal O\mathrm{He}$
with an abelian defect group $P$. If $c$ is its Brauer correspondent in
$\mathcal O N_{\mathrm{He}}(P)$, then the block algebras
\[
 \mathcal O\mathrm{He}\,b
 \quad\text{and}\quad
 \mathcal O N_{\mathrm{He}}(P)c
\]
are splendidly Rickard equivalent.
\end{mainthm}

For the principal block in characteristic $5$ we retain the original
stable functor, including its action on morphisms. The rational labels
in the next statement are fixed in Table~\ref{tab:simple-labels}.
Write $A=B_0(\mathbf F_5G)$, $H=N_G(P)$ for
$P\in\operatorname{Syl}_5(G)$, and $B=B_0(\mathbf F_5H)$.
Let $\overline L$ be the specified Rouquier stable equivalence used
in \cite[\S4.2.6]{Sannella2018}.

\begin{mainthm}
\label{main:principal-five}
There is a splendid Rickard complex $X_0$ between $A$ and $B$ whose
induced stable functor is naturally isomorphic to $\overline L$.
Its derived equivalence is perverse with perversity
\[
 (0,7,0,11,12,5,3,12,11,4)
\]
on the labels $1,\ldots,10$, relative to the filtration with successive
nonempty strata
\[
 \{1,3\},\quad7,\quad10,\quad6,\quad2,\quad9,\quad8,\quad4,\quad5.
\]
The complex lifts to a splendid Rickard complex over $\mathbf Z_5$.
For every complete discrete valuation ring $\mathcal O$ of mixed
characteristic $(0,5)$, scalar extension gives a splendid Rickard
equivalence of the principal blocks over $\mathcal O$. Its reduction
induces the scalar extension of $\overline L$ to the residue field.
\end{mainthm}

For the nonprincipal $3$-block we prove the following descent
statement.

\begin{mainthm}
\label{main:three}
Let $b_3$ be the nonprincipal block of $\mathbf F_3G$ with defect
group $P_3\simeq C_3^2$, and let $c_3$ be its Brauer correspondent
in $\mathbf F_3N_G(P_3)$. The canonical Green bimodule with vertex
$\Delta P_3$ induces a splendid Morita equivalence between these
two blocks. It lifts to a splendid Morita equivalence over
$\mathbf Z_3$ and extends to every complete discrete valuation ring
of residue characteristic $3$.
\end{mainthm}

The principal $5$-block calculation identifies the actual terminal
map at label $8$ and the two prescribed simple images at labels
$4,5$. The simple dimensions at these three labels are
$104,1850,4116$, respectively. We use a common canonical heart
with increasing perversity $(0,7,0,13,14,5,3,12,11,4)$.
After the simple-image comparisons, a Morita correction compares
the induced stable functor with $\overline L$ on morphisms.
For the $3$-block the splitting-field equivalence is the known
one cited above. Theorem~\ref{main:three} gives the Green bimodule
over the prime field and its lift. The cyclic-defect cases of
Theorem~\ref{main:uniform} use \cite[Theorem~10.1]{Rouquier1998}
and \cite[Theorem~1.12]{KL2018}.

The paper is organized as follows. Section~\ref{sec:preliminaries}
collects the preliminaries. Sections~\ref{sec:local}--\ref{app:certificates}
describe the local algebra, construct the canonical heart and
identify the eight simple images outside $\{4,5\}$.
Sections~\ref{sec:corner}--\ref{sec:held-tail-recognition}
reduce the two remaining comparisons to a two-vertex corner.
Sections~\ref{sec:direct-identification}--\ref{sec:actual-fourth-image}
compute the stable Hom spaces for the prescribed tails. The
six-period relation used for the fourth image is proved in
Section~\ref{c426:corner-period-section}.
Section~\ref{sec:standard-lift} completes the perverse lift and
Section~\ref{sec:splendid} obtains the splendid complex over
$\mathbf Z_5$. Sections~\ref{sec:held-nonprincipal-three}
and~\ref{sec:all-blocks} prove Theorems~\ref{main:three}
and~\ref{main:uniform}, respectively.
Appendices~\ref{g150:polynomial-data}--\ref{c426:l4-coefficient-data}
give the polynomial presentations, comparison cochains and
coefficient checks used in the proof.

% BEGIN sections/preliminaries.tex
\section{Preliminaries}
\label{sec:preliminaries}

Let $k$ be a field. All algebras over $k$ are finite dimensional, and
all modules are finitely generated. We use left modules except where
right modules are explicitly specified. For an algebra $A$, let
$D^b(A)$ be the bounded derived category of its module category, and put
\[
 D_{\mathrm{sg}}(A)=D^b(A)/K^b(A\text{-}\mathrm{proj}).
\]
If $A$ is self-injective, the canonical functor identifies
$A\text{-}\underline{\mathrm{mod}}$ with $D_{\mathrm{sg}}(A)$.
The shift $[1]$ corresponds to $\Omega_A^{-1}$. A projective-free
module is a module with no nonzero projective direct summand.
Two projective-free modules over a self-injective algebra which are
stably isomorphic are isomorphic as modules.

We use cohomological complexes, with $d^n:X^n\to X^{n+1}$ and
$X[r]^n=X^{n+r}$. Thus
$[U\to V]$ in degrees $-1,0$ means
$\operatorname{Cone}(U[0]\to V[0])$. Its Euler class is $[V]-[U]$.
All shift comparisons include the sign
$d_{X[r]}^n=(-1)^r d_X^{n+r}$.

\subsection{Stable and derived equivalences}

A stable equivalence of Morita type between self-injective algebras
$A$ and $B$ is induced by bimodules ${}_BM_A$ and ${}_AN_B$, projective
on both sides, such that
\[
 M\otimes_A N\simeq B\oplus Q,\qquad
 N\otimes_B M\simeq A\oplus P
\]
for projective bimodules $P,Q$. A standard derived equivalence is one
induced by a two-sided tilting complex. For symmetric algebras,
the bounded complexes used below have terms projective on each side;
their passage to the singularity category is compatible with the
specified stable equivalence.

\begin{lem}\label{prelim:reduced-simple-images}
Let $A,B$ be finite-dimensional symmetric $k$-algebras with
separable semisimple quotients. Suppose that the $(B,A)$-bimodule
$M$ is projective on both sides and has no projective bimodule
summand. For each simple $A$-module $S$, the $B$-module
$M\otimes_A S$ has no projective summand.
\end{lem}

\begin{proof}
Put $R=B\otimes_k A^{\mathrm{op}}$. By separability,
$\rad R=\rad B\otimes_k A^{\mathrm{op}}+
 B\otimes_k\rad(A^{\mathrm{op}})$, so
$\soc R=(\soc B)\otimes_k(\soc A)^{\mathrm{op}}$.
If $(\soc R)M\ne0$, some map $Re\to M$, $v\mapsto vm$,
from an indecomposable projective is nonzero on its simple
essential socle. Such a map is injective and splits since
$R$ is symmetric. Thus $(\soc B)M(\soc A)=0$.
Every simple $S$ embeds in the socle of the left regular
module of $A$. Right projectivity of $M$ therefore embeds
$M\otimes_A S$ in $M(\soc A)$, which is annihilated by
$\soc B$. This excludes projective summands.
\end{proof}

In a stable equivalence of Morita type, delete the projective
bimodule summands from the two representatives. If the stable
images of all simples are simple classes, the lemma and
Krull--Schmidt identify the ordinary images with those simples.
Hu--Xi \cite[Proposition~3.3, (2)$\Rightarrow$(1)]{HuXi2018}
then gives a Morita equivalence inducing the specified stable
functor.

\begin{lem}\label{prelim:simple-stable-hom}
Let $A$ be a finite-dimensional self-injective algebra, let $Z$ be
a projective-free $A$-module, and let $S$ be simple. Then the
canonical maps
\[
 \operatorname{Hom}_A(Z,S)\longrightarrow
 \underline{\operatorname{Hom}}_A(Z,S),\qquad
 \operatorname{Hom}_A(S,Z)\longrightarrow
 \underline{\operatorname{Hom}}_A(S,Z)
\]
are isomorphisms.
\end{lem}
\begin{proof}
It suffices to show that every map in either direction which
factors through a projective module is zero. Decompose the
intermediate projective into indecomposable summands. If a
composite $Z\to P\to S$ through one such summand is nonzero,
the first map has image not contained in $\operatorname{rad}P$.
Nakayama's lemma makes it surjective, so it splits and gives a
projective summand of $Z$. In the opposite direction, a nonzero
composite $S\to P\to Z$ is nonzero on the simple essential socle
of the indecomposable injective-projective module $P$. Hence
$P\to Z$ is injective and splits, with the same contradiction.
\end{proof}

\subsection{Perverse equivalences}

Fix a filtration of the simple modules of $A$,
\[
 \varnothing=\mathcal S_{-1}\subset\mathcal S_0\subset\cdots
 \subset\mathcal S_r,
\]
and a corresponding filtration for $B$. We use the perversity
convention of \cite[\S3.1]{CR2013}: a simple in the $i$th stratum
has its distinguished simple factor in degree $-p(i)$, with all
other factors belonging to earlier strata. The filtration and the
function $p$ are separate data; the function need not increase.
For compatible filtrations, perversities add under composition.

The nonnegative increasing construction of
\cite[\S3.1.2]{CR2013} supplies a symmetric algebra and a standard
perverse equivalence. Its simple images and its projective images
are distinct objects. We denote them by $C_i$ and $\mathcal T_i$,
respectively. The former may have nonprojective terms; the latter
are the summands of the tilting complex. We use this construction
to produce one common heart before matching any remaining Held
simple images.

\subsection{Blocks and splendid complexes}

A $p$-modular system consists of a complete discrete valuation ring
$\mathcal O$ of mixed characteristic $(0,p)$, its fraction field,
and its residue field $k$. We impose a splitting hypothesis only
when it is stated. For finite groups $G,H$, a bimodule is viewed as a
module for $G\times H^{\mathrm{op}}$, and
\[
 \Delta Q=\{(u,u^{-1}):u\in Q\}
\]
for a common subgroup $Q$. A $p$-permutation lattice is a direct
summand of a permutation lattice.

Let $A=\mathcal OGb$ and $B=\mathcal OHc$ be symmetric block algebras.
A splendid Rickard complex is a bounded $(B,A)$-bimodule complex
$X$ whose terms are $p$-permutation lattices relatively projective
for the relevant diagonal defect subgroups, and for which
\[
 X\otimes_A X^\vee\simeq B,\qquad
 X^\vee\otimes_B X\simeq A
\]
in the homotopy categories of bimodules. Here
$X^\vee=\Hom_{\mathcal O}(X,\mathcal O)$.
The same definition applies over $k$.
A splendid Morita bimodule, also called a Puig bimodule, is the
single-term case. In the field arguments the finite dual is denoted
by the same superscript $\vee$.

For a finite-dimensional symmetric algebra $A$, the enveloping algebra
$A\otimes_k A^{\mathrm{op}}$ is symmetric. Consequently, a bounded
acyclic complex of projective bimodules is contractible. We use this
fact, together with separability of semisimple quotients, in the
completion argument of Section~\ref{sec:splendid}.

% BEGIN sections/local_models.tex
\section{The principal block and a canonical perverse heart}
\label{sec:local}

For the principal-block construction let
\[
 k=\mathbf F_5,\qquad G=\mathrm{He},\qquad
 P\in\operatorname{Syl}_5(G),\qquad H=N_G(P).
\]
We write $A=B_0(kG)$ and $B=B_0(kH)$. The local group is
$H=P\rtimes E$, where $P\simeq C_5^2$ and $E\simeq4.A_4$ has order
$48$. In the model used below, $kH$ has one block, so $B=kH$.
The ATLAS subgroup words fix the embedding of this model in $G$;
the same subgroup words and generator identifications are used for
every restriction calculation \cite{AtlasHe,AtlasH}.

\subsection{Rational simple modules and the local algebra}

We use the rational labels in Table~\ref{tab:simple-labels}. Put
$V=k^2$, with the following action of generators of $E$:
\[
 i=\begin{pmatrix}0&1\\4&0\end{pmatrix},\quad
 j=\begin{pmatrix}2&0\\0&3\end{pmatrix},\quad
 a=\begin{pmatrix}3&2\\1&1\end{pmatrix},\quad
 z=\begin{pmatrix}2&0\\0&2\end{pmatrix}.
\]
Let $\varepsilon=\det V$, and let $\omega$ be a nontrivial character
of the quotient of order $3$ after extension to $\mathbf F_{25}$.
Braces in the table denote the rational module associated with a
Frobenius orbit, rather than a direct sum of two modules defined over $k$.

\begin{table}[ht]
\centering
\caption{The fixed rational labels.}
\label{tab:simple-labels}
\begin{tabular}{c r l r r}
\toprule
$i$&$\dim_k S_i$&$T_i$ as an $E$-module&$\dim_k T_i$&$w_i$\\
\midrule
1&1&$1$&1&1\\
2&10860&$\varepsilon$&1&1\\
3&102&$\{\omega,\omega^2\}$&2&2\\
4&1850&$\{\varepsilon\omega,\varepsilon\omega^2\}$&2&2\\
5&4116&$V\otimes\varepsilon$&2&1\\
6&6528&$V$&2&1\\
7&4249&$\operatorname{Sym}^2V$&3&1\\
8&104&$\operatorname{Sym}^2V\otimes\varepsilon$&3&1\\
9&306&$\{V\omega,V\omega^2\}$&4&2\\
10&6394&$\{V\varepsilon\omega,V\varepsilon\omega^2\}$&4&2\\
\bottomrule
\end{tabular}
\end{table}

Here $w_i=\dim_k\End_A(S_i)=\dim_k\End_B(T_i)$. Thus the ten rational
simples become fourteen absolutely simple modules over $\mathbf F_{25}$.
In particular, the rational simple $S_4$ becomes the two conjugate
$925$-dimensional simples. The labels agree with the decomposition and
restriction data in \cite[\S4.2]{Sannella2018}.

Since $|E|$ is invertible in $k$, the map
$\rad(kP)\to\rad(kP)/\rad^2(kP)$ admits an $E$-equivariant section.
Choosing its image gives
\begin{equation}\label{local:skew-group}
 R=k[x,y]/(x^5,y^5)\simeq kP,\qquad
 B\simeq R\rtimes E,\qquad P_B(T_i)\simeq R\otimes_kT_i.
\end{equation}
The chosen $25$ monomials and the four complement generators fix this
identification. In particular, all projective modules used in the
calculations are constructed as actual modules over the same algebra.

\subsection{The prescribed stable equivalence}

Let $\mathcal R$ be the splendid strong stable bimodule complex obtained
from Rouquier's construction, with the local choices used in
\cite[\S4.2.6]{Sannella2018}. Denote its stable functor by
\[
 \overline L:A\text{-}\underline{\mathrm{mod}}
       \longrightarrow B\text{-}\underline{\mathrm{mod}}.
\]
We identify the stable category of a self-injective algebra with its
singularity category. Three of the prescribed images have two-term
representatives
\begin{equation}\label{local:three-tails}
\begin{split}
 \overline L(S_8)&\simeq[M_{90}^*\longrightarrow G_{29}],\\
 \overline L(S_4)&\simeq[M_{90}^{\oplus2}\longrightarrow G_{150}],\\
 \overline L(S_5)&\simeq[R_{30}\longrightarrow G_{66}],
\end{split}
\end{equation}
in degrees $-1,0$. The subscripts denote $k$-dimensions, and $G_d$
denotes the specified Green correspondent. The relative modules and
the stable classes of the differentials will be identified below.
The notation in \eqref{local:three-tails} fixes the objects and does not
assert that an arbitrary map between modules of these dimensions is
the prescribed differential.

\subsection{A single canonical construction}

Fix
\begin{equation}\label{local:positive-perversity}
 \pi^+=(0,7,0,13,14,5,3,12,11,4).
\end{equation}
We use the increasing filtration whose successive nonempty strata are
\begin{equation}\label{local:filtration}
 \{1,3\},\ 7,\ 10,\ 6,\ 2,\ 9,\ 8,\ 4,\ 5.
\end{equation}
The canonical construction in \cite[\S3.1.2]{CR2013} gives a symmetric
algebra $\Lambda$, a standard equivalence
\[
 F:D^b(\mathrm{mod}\text{-}\Lambda)\longrightarrow D^b(B\text{-}\mathrm{mod}),
\]
and simple modules $S_i^+$ with $F(S_i^+)=C_i$. We take $\Lambda$ basic
over $k$. If $P_i^+$ is the corresponding right projective, put
\[
 \mathcal T_i=F(P_i^+),\qquad
 \mathcal T=\bigoplus_{i=1}^{10}\mathcal T_i,\qquad
 \Lambda=\End_{K^b(B)}(\mathcal T).
\]
Thus the right action on $\Hom(\mathcal T,X)$ is by precomposition.
Equivalently, one may use left modules over
$\Gamma=\Lambda^{\mathrm{op}}$.

The canonical complexes include the auxiliary injective quotient in
degree zero. Their projective terms and subquotients are constructed
over \eqref{local:skew-group}. At each step, maximality of an allowed
submodule is certified by two conditions: its factors belong to the
allowed set, and the remaining quotient has no allowed simple in its
socle. These conditions certify maximality in the full module category.
They do not merely certify maximality among graded submodules.

\begin{prp}\label{local:eight-matches}
For $I=\{1,2,3,6,7,8,9,10\}$, the complexes $C_i$ satisfy
\[
 \overline{C_i}\simeq\overline L(S_i)\qquad(i\in I).
\]
They belong to the same canonical simple image collection. In particular,
\[
 \begin{gathered}
 \Hom(C_i,C_j[n])=0\quad(n<0),\qquad
 \Hom(C_i,C_j)=0\quad(i\ne j),\\
 \End(C_i)\simeq\End_A(S_i).
 \end{gathered}
\]
\end{prp}
\begin{proof}
The Hom assertions follow by applying the single equivalence $F$ to
simple modules. For the stable identifications, the objects at
$1,3,6,7,10$ agree with those in \cite[\S4.2]{Sannella2018}.
The comparisons at labels $8,9$ are proved in
Section~\ref{app:certificates}.

For label $2$, compare the old increasing construction of
\cite[\S4.2.5]{Sannella2018} with \eqref{local:positive-perversity}.
The threshold description of the allowed sets gives a single
change: $T_9$ is removed in degrees $-7,-6$. The cohomology table
for $X_2$ in \cite[\S4.2.5]{Sannella2018} has composition factors
$T_2,T_6$ in degree $-7$ and $T_1,T_6$ in degree $-6$.
Thus the old maximal extension, modulo the incoming submodule,
has no $T_9$ factor at either step. It is still allowed after the
removal. Every submodule allowed by the new set is allowed by
the old one, so the old maximal extension still contains it.
The canonical quotient and the next injective hull agree at each
of the two steps. All subsequent allowed sets agree, which gives
the same canonical terminal object and hence the same stable
image as in \cite[\S4.2.6]{Sannella2018}.

For label $8$, the recurrence and cyclic recognition in
Section~\ref{app:certificates} give the short exact sequence
$0\to K\to M_{90}^*\to G_{29}\to0$.
Here $G_{29}$ is the actual Green correspondent of $S_8$,
presented by the $E$-orbits of
\[
 r_1=x(4a_0+4a_1+2v)+y(u+2w),\qquad r_3=x^3(3a_0+v)
\]
in $(R/(x,y)^5)\otimes_k(T_4\oplus T_7)$, with the basis of
\eqref{ap:green29-formula}. The terminal map sends the cyclic
generator to $3a_0+v$ and spans the stable Hom line. Thus its
cone gives both images as $K[1]$ in the singularity category.

For label $9$, the first six steps return to the simple $T_9$
with an internal shift. The remaining allowed sets coincide
with those for the old construction with perversity five.
Functoriality of the largest allowed submodule and uniqueness
of the injective hull identify the two terminal kernels.
The earlier strictly negative projective prefix vanishes in
the singularity category, so the terminal isomorphism gives
the required simple-image comparison.
\end{proof}

Both the value $11$ at label $9$ and the use of a common canonical
construction matter here. Stable isomorphism of an old and a new
object alone would not preserve their derived Hom spaces with the
other chosen objects.

\subsection{The projective realization and its two-vertex corner}

Let $f=f_4+f_5$ and put $D=f\Lambda f$.
Proposition~\ref{corner:actual-local-source} identifies its
presentation by the graded character and trace calculation and
the last elementary perverse step.

For reference, the Cartan matrix of this common heart is
\begin{equation}\label{local:heart-cartan}
C_\Lambda=
\begin{pmatrix}
4&2&2&0&0&1&2&1&0&2\\
2&9&0&8&3&6&1&8&10&14\\
1&0&4&0&0&0&2&0&0&1\\
0&4&0&5&2&3&0&4&7&7\\
0&3&0&4&3&2&0&4&6&6\\
1&6&0&6&2&6&0&6&8&8\\
2&1&4&0&0&0&4&0&0&4\\
1&8&0&8&4&6&0&9&10&12\\
0&5&0&7&3&4&0&5&12&9\\
1&7&1&7&3&4&2&6&9&14
\end{pmatrix}.
\end{equation}
The convention is that column $j$ is the composition vector of
$P_j^+$. If $U^+$ is the matrix of canonical simple Euler classes and
$W=\operatorname{diag}(w_1,\ldots,w_{10})$, the formula used to check
\eqref{local:heart-cartan} is
\[
 Q_B=WC_B^{-1},\qquad
 Q_\Lambda=(U^+)^tQ_BU^+,\qquad
 C_\Lambda=Q_\Lambda^{-1}W.
\]
Here $C_B$ is obtained directly from the graded projectives:
\[
 (C_B)_{ij}=\frac{1}{w_i}\sum_{d=0}^8
       \dim_k\Hom_E(T_i,(R_P)_d\otimes T_j),
 \qquad R_P=k[x,y]/(x^5,y^5).
\]
Write $e_i$ for the simple classes in $K_0(B\text{-}\mathrm{mod})$.
In order, the columns of $U^+$ are
\[
\begin{array}{r@{\;}l}
1:&e_1\\
2:&-2e_1-e_2-e_7-e_{10}\\
3:&e_3\\
4:&-e_3-e_4-2e_7-2e_8+e_9-e_{10}\\
5:&-e_1+e_4+e_5+e_8+e_9\\
6:&-e_6\\
7:&-e_1-e_3-e_7\\
8:&e_1+e_2+e_6+e_7+e_8+e_{10}\\
9:&-e_9\\
10:&2e_1+e_3+2e_7+e_{10}.
\end{array}
\]
These columns are the alternating sums of the canonical
terms with the degree-zero auxiliary quotient included, or
equivalently of their cohomologies. The cohomologies in
\cite[\S4.2.5]{Sannella2018} give the columns at $2,6,7,10$.
At label $9$ its stable match from
Proposition~\ref{local:eight-matches} alone would determine only
a stable class; the column is the actual Euler class.
The four columns at $4,5,8,9$ are obtained by the recurrence
and the alternating sums in Section~\ref{app:certificates}.
The formula yields the integral Euler pairings used below.
The actual corner multiplication comes from
Proposition~\ref{corner:actual-local-source}.

% BEGIN sections/cyclic_inputs.tex
\section{Cyclic-line reciprocity and the relative Held inputs}
\label{sec:cyclic-inputs}

The relative terms in the Rouquier construction admit a description by
cyclic sources and characters of a line stabilizer.  This description
also reduces their stable Hom spaces to explicit weight subquotients.
We use left group modules in this section.  Put
$k=\mathbf F_5$, $K=\mathbf F_{25}$, and let $\kappa$ denote either
field, as appropriate.  Retain the fixed local group
\[
 P=\langle w_1,w_2\rangle\cong C_5^2,
 \qquad H=P\rtimes E,\qquad E\cong4.A_4.
\]
There is one $E$-orbit on the six lines of $P$
\cite[\S4.2.1]{Sannella2018}.  For $Q=\langle w_1\rangle$, write
\[
 E_Q=\langle z,h\rangle\cong C_4\times C_2,
 \qquad z=2I,\quad h=\operatorname{diag}(1,-1),
 \qquad C=Q\rtimes E_Q.
\]
Thus $N_H(Q)=P\rtimes E_Q$.  To avoid confusion with the corner
algebra, we use $E_Q$, rather than $D$, for this stabilizer.  Its
characters are
\[
 \chi_{u,v}(z)=2^u,\qquad \chi_{u,v}(h)=(-1)^v,\qquad
 \beta=\chi_{1,0},\quad\gamma=\chi_{1,1},
\]
with subscripts read modulo $4$ and $2$.  All these characters are
already defined over $k$.  The connection with the prescribed local
stable functor is the one in the Rouquier construction
\cite[\S3.3.1--3.3.2]{CR2013}.

\subsection{Equivariant parameters and actual cyclic sources}

\begin{lem}
\label{cyc:parameters}
There are $E$-equivariant parameters $x,y$ in
$\operatorname{rad}(\kappa P)$ such that
\[
 \kappa P\cong\kappa[x,y]/(x^5,y^5).
\]
Let $X=\log(w_1)$ and $Y=\log(w_2)$, with the logarithms truncated
after degree four.  The parameters can be chosen with
\[
 x=X(1+aX^2Y^2+bY^4),\qquad
 y=Y(1+cX^4+dX^2Y^2)
\]
for $a,b,c,d\in\kappa$.  The factors in parentheses are
$E_Q$-invariant units.  In particular,
$(x^s)=(X^s)$ and $(y^s)=(Y^s)$ for every $s\ge1$.
\end{lem}

\begin{proof}
Write $J=\operatorname{rad}(\kappa P)$.  Since $5\nmid|E|$, the
surjection $J\to J/J^2$ has an $E$-equivariant linear section.
Choose $x,y$ lifting the classes of $X,Y$ through this section.
The latter classes form the natural two-dimensional representation.

The elements $X,Y$ themselves have $E_Q$-weights $\beta,\gamma$.
For example, truncated logarithms give
$\log(w_1^2)=2\log(w_1)$ and $\log(w_2^{-1})=-\log(w_2)$.
In $\kappa[X,Y]/(X^5,Y^5)$, the only monomials of weight $\beta$
are $X,X^3Y^2,XY^4$, and those of weight $\gamma$ are
$Y,X^4Y,X^2Y^3$.  The linear terms of $x,y$ are $X,Y$, giving the
displayed formulas.  Each remaining factor has constant term one
and weight one, so is an invariant unit.

The classes of $x,y$ generate $J/J^2$, and hence generate the
algebra.  Every element of $J$ has fifth power zero.  The resulting
surjection from the truncated polynomial algebra is an isomorphism
by the common dimension $25$.  The identities of ideals follow from
the unit factors.
\end{proof}

Thus a quotient by $(x^s)$ retains the source on the actual subgroup
$Q$; this is not an inference from its dimension.  Although $x$ need
not belong to $\kappa Q$, multiplication by $x$ and by $X$ has the
same kernels and images, also after restriction to an $E_Q$-weight
space in any $H$-module.

\subsection{Cyclic strings and the relative indecomposables}

For $1\le s\le5$ and a character $\chi$ of $E_Q$, let
$J_{s,\chi}$ be the $\kappa C$-module with basis
$v_0,\ldots,v_{s-1}$, action
\[
 Xv_i=v_{i+1}\quad(0\le i<s-1),\qquad Xv_{s-1}=0,
 \qquad \operatorname{wt}(v_i)=\chi\beta^i.
\]

\begin{lem}
\label{cyc:string-classification}
The modules $J_{s,\chi}$ are precisely the indecomposable
$\kappa C$-modules.  They are pairwise nonisomorphic, and they are
projective exactly when $s=5$.  Consequently every restricted
$C$-module is determined by its multiset of lengths and top weights.
\end{lem}

\begin{proof}
The action of $E_Q$ splits into its eight weight spaces, and $X$
maps a space of weight $\chi$ to one of weight $\chi\beta$.
A Jordan basis for $X$ can be chosen homogeneous for this grading:
choose weight-space complements in its kernel filtration and lift
the chain generators homogeneously.  Each resulting Jordan chain
has the displayed form, with length at most five.  Its head is the
one-dimensional character $\chi$, so each chain is indecomposable
and its length and top weight are invariants.

The induced module $\operatorname{Ind}_{E_Q}^C\chi$ has basis
$1,X,\ldots,X^4$ times a vector of weight $\chi$ and is
$J_{5,\chi}$.  These are the indecomposable projectives.  A shorter
chain restricts to a nonfree $\kappa Q$-module and hence is not
projective.
\end{proof}

For $1\le s<5$, define
\[
 U_{s,\chi}=\operatorname{Ind}_C^H J_{s,\chi}.
\]

\begin{prp}
\label{cyc:relative-family}
The module $U_{s,\chi}$ is absolutely indecomposable, has vertex
$Q$ and source the length-$s$ indecomposable $\kappa Q$-module,
and has dimension $30s$.  For fixed $s$, the eight characters give
eight nonisomorphic modules.  Their composition classes satisfy
\begin{equation}
\label{cyc:composition-formula}
 [U_{s,\chi_{u,v}}]
 =\sum_{a=0}^{s-1}\sum_{b=0}^{4}
       [\operatorname{Ind}_{E_Q}^E\chi_{u+a+b,v+b}].
\end{equation}
\end{prp}

\begin{proof}
Put $N=N_H(Q)$.  Inducing first to $N$ gives
\[
 V_{s,\chi}=\kappa[x,y]/(x^s,y^5)\otimes\chi.
\]
Its endomorphism algebra as a $\kappa P$-module is the local ring
$\kappa[x,y]/(x^s,y^5)$.  The $N$-endomorphisms are its
$E_Q$-invariants.  This invariant subring is local with residue
field $\kappa$: an element with nonzero constant term has an inverse
in the same invariant subring, and elements with zero constant term
are nilpotent.  The argument persists after every scalar extension.
Thus $V_{s,\chi}$ is absolutely indecomposable.  It is relatively
$Q$-projective; its dimension $5s$ is not divisible by $25$, so its
vertex is exactly $Q$.

Green correspondence gives a unique vertex-$Q$ summand of
$\operatorname{Ind}_N^H V_{s,\chi}$; every other summand has vertex
contained in $Q\cap{}^gQ$ for some $g\notin N$, hence is projective.
On restriction to $P$, the induced module is a sum of the six
conjugate line quotients.  The socle element $x^4y^4$ of $\kappa P$
annihilates each quotient, and therefore the whole induced module.
It cannot annihilate a nonzero projective $H$-summand, whose
restriction to $P$ is free.  There are no such summands, so the whole
induced module is the Green correspondent.  This also proves its
absolute indecomposability.  Its dimension is $[H:C]s=30s$.
The different simple head characters of $V_{s,\chi}$, followed by
Green correspondence, distinguish the eight modules.

Finally, the monomial $x^ay^b\otimes1$ has $E_Q$-weight
$\chi_{u+a+b,v+b}$.  Filter by total monomial degree and induce
these factors from $E_Q$ to $E$.  Since the simple $H$-modules are
the inflated simple $E$-modules, this proves
\eqref{cyc:composition-formula}.
\end{proof}

For completeness, these eight modules exhaust the indecomposables
with this source.  Indeed, $J_s$ extends to $C$, and the tensor
identity gives
\[
 \operatorname{Ind}_Q^C J_s
   \cong\bigoplus_{\chi\in\widehat{E_Q}}J_{s,\chi}.
\]
Every indecomposable with vertex $Q$ and source $J_s$ is a summand
of $\operatorname{Ind}_Q^H J_s$; the preceding proposition identifies
all its summands.

Over $k$, use the fixed rational labels $T_1,\ldots,T_{10}$ of
\cite[\S4.2.3]{Sannella2018}.  The small induction table is
\begin{equation}
\label{cyc:induction-table}
\begin{array}{c|c@{\qquad}c|c}
\chi&\operatorname{Ind}_{E_Q}^E\chi&\chi&\operatorname{Ind}_{E_Q}^E\chi\\\hline
00&T_1\oplus T_3\oplus T_8&01&T_8^{\oplus2}\\
10&T_6\oplus T_9&11&T_6\oplus T_9\\
20&T_7^{\oplus2}&21&T_2\oplus T_4\oplus T_7\\
30&T_5\oplus T_{10}&31&T_5\oplus T_{10}
\end{array}
\end{equation}
This table has a direct character-theoretic derivation.  Write
$E=C_4*\operatorname{SL}_2(3)$ and choose the quaternion element
$j=zh$, so that $h=z^{-1}j$.  Over the splitting field, the three
linear representations of $\operatorname{SL}_2(3)$ take value one
on $j$; its three-dimensional representation has $j$-eigenvalues
$1,-1,-1$; and its three two-dimensional representations have
$j$-eigenvalues $2,-2$.  The linear representations come from
$C_3$, the three-dimensional representation from the orbit of the
three nontrivial linear characters of $Q_8$, and the two-dimensional
representations are the three $C_3$-twists of the natural one.

The central-product condition pairs even $z$-weights $2^r$ with
the first two types and odd weights with the two-dimensional type.
For $r=0$, weight $00$ occurs in each linear representation and
once in the three-dimensional one, whereas weight $01$ occurs
twice in the latter.  For $r=2$ the two $h$-weights interchange.
For $r=1,3$ every two-dimensional representation has one vector of
each $h$-weight.  Frobenius reciprocity and the pairing of conjugate
representations over $K/k$ now give \eqref{cyc:induction-table}.
For the nonabsolute simples $T_3,T_4,T_9,T_{10}$, the multiplicity
is the Hom dimension divided by the residue-field degree two.
After extending to $K$, each of these rational simples splits into
its conjugate pair.

Formula~\eqref{cyc:composition-formula} gives, in particular,
\[
 [U_{3,01}]=(1,3,1,3,3,4,5,7,4,3)^t,
 \qquad
 [U_{1,31}]=(1,0,1,0,2,1,2,1,1,2)^t.
\]
The eight vectors are pairwise distinct for each of $s=1,3$.
They identify $M_{90}=M_1=U_{3,01}$ and
$R_{30}=R_1^*=U_{1,31}$ within this explicit source family
\cite[\S4.2.5--4.2.6]{Sannella2018}.
The extension character is essential: the eight modules have the
same source as $Q$-modules but are not isomorphic as $H$-modules.

\subsection{An exact stable-Hom formula}

For a character $\chi$ of $E_Q$, write
$V_\chi=\{v:gv=\chi(g)v\text{ for all }g\in E_Q\}$.

\begin{prp}
\label{cyc:stable-hom}
For every $\kappa H$-module $V$ and $1\le s<5$, there is a natural
isomorphism
\begin{equation}
\label{cyc:stable-hom-formula}
 \underline{\operatorname{Hom}}_{\kappa H}(U_{s,\chi},V)
 \cong
 \frac{(\ker X^s|_V)_\chi}
      {X^{5-s}V_{\chi\beta^{s-5}}}.
\end{equation}
The same quotient results if $X$ is replaced throughout by the
equivariant parameter $x$ of Lemma~\ref{cyc:parameters}.
\end{prp}

\begin{proof}
Induction and restriction preserve projectives, so their ordinary
Frobenius adjunction descends to stable categories.  A $C$-map
$J_{s,\chi}\to V$ is determined by the image of $v_0$, which may
be any vector of $(\ker X^s)_\chi$.
There is an explicit monomorphism into a projective-injective:
\[
 J_{s,\chi}\longrightarrow J_{5,\chi\beta^{s-5}},
 \qquad v_0\longmapsto X^{5-s}e_0.
\]
Every map from $J_{s,\chi}$ through a projective factors through
this monomorphism, because the intermediate projective is
injective.  Restricting all maps from its target to $V$ gives
exactly $X^{5-s}V_{\chi\beta^{s-5}}$.  This proves
\eqref{cyc:stable-hom-formula}, including completeness of its
projective-factor denominator.

Finally, $x=Xv$ for a commuting $E_Q$-invariant unit $v$.
Its powers preserve every weight space and do not change the
relevant kernels or images.
\end{proof}

\begin{cor}
\label{cyc:position-rule}
A target string $J_{\ell,\psi}$ contributes to
\eqref{cyc:stable-hom-formula} the basis positions
\begin{equation}
\label{cyc:position-formula}
 X^jv_0,\qquad
 \max(0,\ell-s)\le j<\min(\ell,5-s),\qquad
 \psi\beta^j=\chi.
\end{equation}
In particular, strings of length five contribute nothing.
\end{cor}

\begin{proof}
The kernel of $X^s$ consists of positions $j\ge\max(0,\ell-s)$;
the image of $X^{5-s}$ consists of positions $j\ge5-s$.
Taking their quotient and then its $\chi$-weight gives the formula.
\end{proof}

The string multiplicities can themselves be recovered from weighted
ranks.  If $r_{t,\chi}=\operatorname{rank}(X^t|_{V_\chi})$, with
$r_{5,\chi}=r_{6,\chi}=0$, then
\[
 b_{\ell,\chi}=r_{\ell-1,\chi}-r_{\ell,\chi\beta^{-1}}
\]
counts strings of top weight $\chi$ and length at least $\ell$.
Their exact length-$\ell$ multiplicity is
$b_{\ell,\chi}-b_{\ell+1,\chi}$, where $b_{6,\chi}=0$.
Indeed, shifting a position by one cancels every contribution
except the initial position of such a string.  This gives a small
exact certificate for a cyclic restriction without constructing a
large module-isomorphism matrix.

\subsection{The relative terms in the prescribed tails}

The relative terms in the prescribed tails are
\[
 M_{90}=\operatorname{Ind}_{P\rtimes E_Q}^H
       \bigl(k[x,y]/(x^3,y^5)\otimes\chi_{0,1}\bigr),
 \qquad
 R_{30}=\operatorname{Ind}_{P\rtimes E_Q}^H
       \bigl(k[x,y]/(x,y^5)\otimes\chi_{3,1}\bigr).
\]
The fixed equivariant coordinates satisfy
$x=(w_1-1)u$ and $y=(w_2-1)v$ for units $u,v\in kP$.
Thus these modules have cyclic sources of lengths $3$ and $1$,
respectively, rather than merely the expected dimensions.

Proposition~\ref{cyc:relative-family} classifies the relative
modules with these cyclic sources. The displayed extension
characters and the distinct composition vectors in that family
identify $M_{90}=M_1$ and $R_{30}=R_1^*$ in
\cite[\S4.2.5]{Sannella2018}. This uses the fixed source family
and its character labels; composition factors alone do not
classify arbitrary $H$-modules.

\section{The canonical recurrence and the comparisons at labels 8 and 9}
\label{app:certificates}

All arithmetic in this section is in $k=\mathbf F_5$.
The calculations use the defining polynomial action of the
local algebra. At label eight, the published radical-layer input
and the prescribed cyclic source identify the actual Green
correspondent by a polynomial presentation.

\subsection{The graded injective recurrence}
\label{sec:graded-injective-recurrence}

Use the grading on $R=k[x,y]/(x^5,y^5)$ and the simple $E$-modules
of Table~\ref{tab:simple-labels}. For example one can take
$\omega$ on the order-three generator to be
$\left(\begin{smallmatrix}0&4\\1&4\end{smallmatrix}\right)$
on its rational two-dimensional form, and use the basis
$x^2,xy,y^2$ for $\operatorname{Sym}^2 V$. The matrices on
$R\otimes S$ for a graded $E$-space $S$ are specified by
\[
 \begin{split}
 x(x^a y^b\otimes s)&=x^{a+1}y^b\otimes s,\qquad
 y(x^a y^b\otimes s)=x^ay^{b+1}\otimes s,\\
 g(x^ay^b\otimes s)&=(g_{11}x+g_{21}y)^a
                    (g_{12}x+g_{22}y)^b\otimes g(s).
 \end{split}
\]
Terms with an exponent at least five are omitted.

For the isotypic projectors, set
\[
 c=\sum_{u=1,i,j,ij}uau^{-1},\qquad
 Z_\lambda=\tfrac14\sum_{r=0}^3\lambda^{-r}z^r.
\]
The other factors are
\[
 \begin{array}{ll}
 p_0=3(c^3+4c^2+c),&p_1=4c^3-p_0,\\
 p_2=3(c^2+3c+4),&p_3=1-p_2,\quad p_4=1-4c^3.
 \end{array}
\]
Here $a$ is the order-three generator in the local model.
In label order the projectors $e_i$ are
\[
 (Z_1p_0,Z_4p_0,Z_1p_1,Z_4p_1,Z_3p_2,
                Z_2p_2,Z_4p_4,Z_1p_4,Z_2p_3,Z_3p_3).
\]
To check them, on the trivial and the two order-three characters
the class sum acts by $4,4\omega,4\omega^2$.
On $V$ and its order-three twists it acts by $3,3\omega,3\omega^2$,
respectively. On the three-dimensional type it is zero.
The eigenvalues of $z$ in the simple labels then give the stated
projectors. In particular $[M:T_i]=\dim_k(e_iM)/\dim_k T_i$ for a
$B$-module $M$, since $kE$ is semisimple.

Here is the recurrence used to obtain the tables. If $M$ is the
incoming module, put $S=\ker x\cap\ker y$ in $M$. Choose a
homogeneous linear retraction onto $S$ and average it over $E$
to obtain an equivariant retraction $r$. Then
\begin{equation}\label{canonical:embedding}
 I(M)=R\otimes S\langle-8\rangle,\qquad
 \iota(m)=\sum_{0\le a,b\le4}x^ay^b\otimes
                          r(x^{4-a}y^{4-b}m).
 \end{equation}
Multiplication by $x,y$ commutes with $\iota$ by shifting the
summation indices. Equivariance follows from the invariant
multiplication pairing against $x^4y^4$ on $R$. On the socle
$\iota$ is $s\mapsto x^4y^4\otimes s$. This is the full socle of
the injective target, so the map is an injective envelope.

Set $W=I(M)/\iota(M)$. For the allowed set $A_j$ at degree $-j$,
construct $U\subset W$ in descending internal degree by
\begin{equation}\label{canonical:allowed}
 U_d=\left\{v\in W_d:
       \left(\sum_{i\notin A_j}e_i\right)v=0,\quad
                 xv,yv\in U_{d+1}\right\},
       \qquad U_d=0\quad(d>\max\deg W).
 \end{equation}
The recursion gives the largest allowed submodule in the ordinary
module category. Indeed, a submodule of allowed type lies in the
allowed isotypic space, as do its products by all monomials. Since
the operators and projectors are homogeneous, this holds for every
homogeneous component of each element of the submodule. Descending
induction gives containment in $U$. Conversely, \eqref{canonical:allowed} gives an
$E$-stable subspace closed under $x,y$. The outgoing module is $W/U$.
The cohomology factors are those of $U$, with the initial simple
included only at the first step.

For clarity, the tables can be obtained by the following row rules.
For a column space take the pivot columns of its matrix. For a
kernel use the free-coordinate vectors in increasing column order,
with pivot coordinates the negatives of the reduced entries. Work
degree by degree in ascending order, and order monomials
lexicographically in their exponent pairs. In a quotient complete the
subspace basis by the first successive independent coordinate vectors
and project along the subspace. In \eqref{canonical:embedding} the retraction before averaging
is obtained from the first independent rows of the inclusion of $S$,
extended by zero on the other coordinates. For \eqref{canonical:allowed}, take a row basis
$L_{d+1}$ of the annihilator of $U_{d+1}$ and reduce
\begin{equation}\label{canonical:row-rule}
 \begin{pmatrix}
   \sum_{i\notin A_j}e_i|_{W_d}\\
   L_{d+1}x|_{W_d}\\
   L_{d+1}y|_{W_d}
 \end{pmatrix}.
 \end{equation}
These formulas, including the degree boundaries, determine all rows
without choosing any candidate canonical differential.

\subsection{The Euler columns and the return at label nine}

The cohomology entries list multiplicities in label order.
Start with $T_i$ placed in degree eight. Use
$A_j=\{t:\pi_t^+<j\}$, with $\pi^+$ as in
\eqref{local:positive-perversity}. The entries are the dimensions
of the injective and outgoing terms, and the multiplicities obtained
by applying the isotypic projectors to \eqref{canonical:row-rule}. The terminal quotient
occurs as a surjective auxiliary differential, so it contributes
no degree-zero cohomology.
\par\begingroup\footnotesize
\medskip\noindent
\begin{minipage}[t]{.485\linewidth}\centering
\textup{Label 4}\par\smallskip
\setlength{\tabcolsep}{3pt}\begin{tabular}{c|rr|l}
$j$&$\dim I$&$\dim(W/U)$&cohomology\\\hline
13&50&34&$(0,0,0,1,0,0,0,2,1,1)$\\
12&150&104&$(0,0,2,0,0,0,0,0,2,0)$\\
11&300&176&$(2,2,1,0,0,4,2,0,0,0)$\\
10&550&314&$(8,2,0,0,0,10,6,0,0,3)$\\
9&600&224&$(6,2,2,0,0,8,6,0,0,4)$\\
8&450&180&$(0,2,3,0,0,2,6,0,0,4)$\\
7&250&42&$(0,0,2,0,0,0,4,0,0,3)$\\
6&150&104&$(0,0,2,0,0,0,0,0,0,0)$\\
5&300&188&$(0,0,1,0,0,0,2,0,0,0)$\\
4&550&362&$(0,0,0,0,0,0,0,0,0,0)$\\
3&700&332&$(2,0,2,0,0,0,0,0,0,0)$\\
2&800&466&$(2,0,0,0,0,0,0,0,0,0)$\\
1&950&484&$(0,0,0,0,0,0,0,0,0,0)$\\
\end{tabular}\end{minipage}
\hfill
\begin{minipage}[t]{.485\linewidth}\centering
\textup{Label 5}\par\smallskip
\setlength{\tabcolsep}{3pt}\begin{tabular}{c|rr|l}
$j$&$\dim I$&$\dim(W/U)$&cohomology\\\hline
14&50&14&$(1,1,1,1,1,2,2,2,1,2)$\\
13&50&11&$(1,1,1,0,0,2,2,1,0,2)$\\
12&50&38&$(0,1,0,0,0,0,0,0,0,0)$\\
11&75&36&$(1,0,0,0,0,0,0,0,0,0)$\\
10&100&45&$(2,1,0,0,0,3,2,0,0,1)$\\
9&150&93&$(1,2,0,0,0,3,1,0,0,0)$\\
8&125&20&$(1,0,1,0,0,1,1,0,0,1)$\\
7&50&11&$(1,0,1,0,0,1,2,0,0,2)$\\
6&50&39&$(0,0,0,0,0,0,0,0,0,0)$\\
5&100&61&$(0,0,0,0,0,0,0,0,0,0)$\\
4&150&89&$(0,0,0,0,0,0,0,0,0,0)$\\
3&200&110&$(1,0,0,0,0,0,0,0,0,0)$\\
2&275&165&$(0,0,0,0,0,0,0,0,0,0)$\\
1&325&160&$(0,0,0,0,0,0,0,0,0,0)$\\
\end{tabular}\end{minipage}\par
\medskip\noindent
\begin{minipage}[t]{.485\linewidth}\centering
\textup{Label 8}\par\smallskip
\setlength{\tabcolsep}{3pt}\begin{tabular}{c|rr|l}
$j$&$\dim I$&$\dim(W/U)$&cohomology\\\hline
12&75&62&$(1,0,0,0,0,1,1,1,0,1)$\\
11&100&28&$(1,0,0,0,0,1,1,0,0,1)$\\
10&100&72&$(0,0,0,0,0,0,0,0,0,0)$\\
9&100&25&$(1,0,0,0,0,1,0,0,0,0)$\\
8&100&69&$(1,1,0,0,0,2,0,0,0,0)$\\
7&75&6&$(0,0,0,0,0,0,0,0,0,0)$\\
6&25&12&$(0,0,0,0,0,0,1,0,0,1)$\\
5&50&38&$(0,0,0,0,0,0,0,0,0,0)$\\
4&75&36&$(1,0,0,0,0,0,0,0,0,0)$\\
3&100&64&$(0,0,0,0,0,0,0,0,0,0)$\\
2&125&61&$(0,0,0,0,0,0,0,0,0,0)$\\
1&150&89&$(0,0,0,0,0,0,0,0,0,0)$\\
\end{tabular}\end{minipage}
\hfill
\begin{minipage}[t]{.485\linewidth}\centering
\textup{Label 9}\par\smallskip
\setlength{\tabcolsep}{3pt}\begin{tabular}{c|rr|l}
$j$&$\dim I$&$\dim(W/U)$&cohomology\\\hline
11&100&94&$(0,0,1,0,0,0,0,0,1,0)$\\
10&150&54&$(0,0,1,0,0,0,0,0,0,0)$\\
9&200&130&$(2,0,0,0,0,2,2,0,0,1)$\\
8&200&54&$(2,0,0,0,0,2,2,0,0,1)$\\
7&150&84&$(0,0,1,0,0,0,2,0,0,1)$\\
6&100&4&$(0,0,1,0,0,0,2,0,0,1)$\\
\end{tabular}\end{minipage}\par
\endgroup

After the sixth quotient at label nine the degree multiplicities
are zero outside degree $-12$, where the sole factor is $T_9$.
It follows that this quotient is the shifted simple itself:
$x,y$ vanish for degree reasons and $E$ acts semisimply.
The remainder of the construction thus starts with the same
incoming simple as the construction with $\pi_9=5$, up to its
internal shift by $-20$. The allowed sets in degrees $-5$ through
$-1$ agree. Uniqueness of the injective and allowed steps gives
an isomorphism of the terminal kernels, with no comparison of
two $104$-dimensional matrices. The alternating contribution
from the first six steps is $-[T_9]$. The lower construction
has a leading $-[T_9]$ in degree $-5$ which is omitted when its
simple is the incoming image. Thus the Euler column is also
the old column $-[T_9]$ from \cite[\S4.2.5]{Sannella2018}.
The other three columns follow by summing the corresponding
tables with sign $(-1)^j$.

\subsection{A cyclic recognition formula at label eight}
\label{ap:eight-recognition}

Write $W=V$ for the fixed two-dimensional local module and put
$D_0=T_4\oplus T_7$. Use the ordered head basis
$(a_0,a_1;u,v,w)$, with $(u,v,w)$ the symmetric square basis
of $T_7$. For the degree-one vector
\[
             r=x(4a_0+4a_1+2v)+y(u+2w)
\]
write $Er$ for its $kE$-span. Define two graded modules
\begin{equation}\label{ap:green29-formula}
 Q=\frac{R\otimes D_0}{R(Er)+(x,y)^5(R\otimes D_0)},\qquad
 L_{29}=\frac{Q}{R\bigl(E\,x^3(3a_0+v)\bigr)}.
\end{equation}

\begin{lem}\label{ap:green29-recognition}
Suppose a $B$-module $L$ has the following radical layers, from the
head down, and its socle is its last radical layer:
\begin{equation}\label{ap:green29-layers}
\begin{array}{c|ccccc}
d&0&1&2&3&4\\\hline
\operatorname{rad}^d L/\operatorname{rad}^{d+1}L
  &T_4\oplus T_7&T_5\oplus T_{10}&T_1\oplus2T_8&T_6\oplus T_9&
       T_4\oplus T_7 .
\end{array}
\end{equation}
If $\underline{\operatorname{Hom}}_B(M_{90}^*,L)\ne0$, then
$L\cong L_{29}$. Moreover
$\underline{\operatorname{Hom}}_B(M_{90}^*,L_{29})$ is the line
represented by the homomorphism sending the distinguished cyclic
generator to $3a_0+v$.
\end{lem}

\begin{proof}
An $E$-section of the head gives a cover $R\otimes D_0\to L$.
Its kernel, modulo $(x,y)^5$, lies in degrees one through four.
The eigenvalues of $z$ there are $-2^d$ for $1\le d\le4$ and
are pairwise distinct. The kernel is therefore homogeneous.
The presentation induces a grading on $L$, and its homogeneous
components are its radical layers.

In degree one, $W\otimes T_4=T_{10}$ and
$W\otimes T_7=T_5\oplus T_{10}$. The copy of $T_{10}$ in the
kernel has nonzero projections to both copies. Indeed, if it is
$W\otimes T_4$, the head $T_4$ is in the socle. If it is
the $T_{10}$ of $W\otimes T_7$, its relations are
$xu$, $yu+2xv$, $xw+2yv$, $yw$, the polarization of
$\operatorname{Sym}^3 W$. In the resulting quotient the
$T_7$ part in degree two is spanned by $xyv$, and both $x$
and $y$ kill this vector. The $T_4$ part in degree two is
$R_2\otimes T_4=2T_8$, so the degree-two quotient already
has the required dimension seven and $xyv$ survives.
This contradicts the socle hypothesis. For the mixed case,
the endomorphism field $\operatorname{End}_E(T_4)=\mathbf F_{25}$
acts on $W\otimes T_4=T_{10}$ as its full endomorphism field.
A change of basis in the head therefore sends every mixed
copy to $Er$. For $r$ as displayed the two projections are
intertwiners from $T_{10}$: extend its first value by the orbit rule
of Appendix~\ref{g150:polynomial-data} and substitute $i,j,a,z$.

For the remaining calculation a normal basis in degree $d\le4$
of $Q$ is
\begin{equation}\label{ap:green29-normal}
        x^{d-j}y^j v\ (j=d,\ldots,1),\qquad
        x^d(a_0,a_1,u,v,w).
\end{equation}
In fact the four orbit relations reduce to
\[
\begin{array}{ll}
 ya_0=yv+3xw, & ya_1=2yv+x(3u+w),\\
 yu=3x(a_0+v), & yw=x(4a_0+3a_1).
\end{array}
\]
Over $k[x]$, take the five head
vectors and $y^jv$ for $j\ge1$ as a free basis, defining $y$
on the heads by these substitutions and on $y^jv$ by shift.
This proves the normal form before truncation, and hence
through degree four. Its homogeneous characters are as in
\eqref{ap:green29-layers}, except that degree three has
$2T_6\oplus T_9$ and degree four has $T_2\oplus T_4\oplus2T_7$.
These characters follow from
$[Q_d]=[\operatorname{Sym}^dW\otimes D_0]-
[\operatorname{Sym}^{d-1}W\otimes T_{10}]$ for $1\le d\le4$.
Thus $L$ is a quotient of $Q$ whose kernel in degree three is
one $T_6$.

We give the two coefficient tests that determine this copy.
The weight $21$ in the head is $(a_0,a_1,v)$.
Let $p_9$ be the isotypic projector onto $T_9$ in $Q_3$,
given by $1-p_2$ in Section~\ref{sec:graded-injective-recurrence} on this degree.
In $p_9 x^3(a_0,a_1,v)$, the rows for $xy^2v,x^3a_0$
in \eqref{ap:green29-normal} are
\[
                  \begin{pmatrix}0&2&0\\4&1&3\end{pmatrix}.
\]
This is obtained by substitution of the four linear orbit
relations and the class sum defining $p_2$. These rows are
independent, and the weight after multiplication by $x^3$
has dimension two in $T_9$. Thus the kernel of $p_9x^3$ in
weight $21$ of the head is the line $k(3a_0+v)$.
Its image under $x^3$ in $Q_3$ is nonzero by
\eqref{ap:green29-normal}.

In degree four the weight-$21$ space of $Q$ is spanned by
\[
               y^4v,\ x^2y^2v,\ x^4a_0,\ x^4a_1,\ x^4v.
\]
The last four span $x^2(Q_2)_{01}$. The vector
$t=y^4v+3x^4a_0+2x^4v$ spans the $T_2$ summand, as follows
by applying $i,j,a,z$ and using the same substitutions. Every
quotient $L$ with the given layers kills $t$, so its entire
degree-four weight-$21$ space is $x^2(L_2)_{01}$.

Stable cyclic adjunction and Proposition~\ref{cyc:stable-hom}
now compute the stable Hom in the statement as
$(\ker x^3)_{21}/x^2L_{01}$. Weight $21$ occurs only in degrees
zero and four, since those are its possible degrees for $z$.
The degree-four part contributes zero by the calculation of
$t$. Nonvanishing thus forces the degree-three kernel of
$Q\to L$ to contain $b=x^3(3a_0+v)$. This is precisely the
$T_6$ generated by $b$; its two basis vectors can be taken as
$b,ib$, with $ib=3y^3v+4x^3u$ in normal form. Their four
$x,y$-multiples are independent in $Q_4$: the rows for
$x^4a_0,xy^3v,x^3yv,y^4v$ in the columns $xb,xib,yb,yib$
give a triangular matrix with nonzero diagonal. Hence
$Q/R(Eb)$ already has dimension $5+6+7+6+5=29$.
This proves the identification and the formula for the stable line.
\end{proof}

\subsection{The terminal map at label eight}
\label{ap:actual-eight}

Let $K$ be the preimage of $U$ at the last step of the canonical
construction for $T_8$. The preceding recurrence gives $\dim K=61$,
with degrees $-30,\ldots,-24$. Let
$M=\operatorname{Ind}_{P\rtimes E_Q}^H
(R/(x^3)\otimes\chi_{2,1})$. The cyclic-source description in
Section~\ref{sec:cyclic-inputs} identifies $M$ with $M_{90}^*$.
Use the identity and the least remaining representatives of the left
cosets of $E_Q$ in $E$, ordered by the four matrix coordinates,
with $0<1<\cdots<4$. On the summand indexed by $t$, the
polynomial action is through $t^{-1}$ on $x,y$. If $gt=t'h$,
the map of the $t$-summand to the $t'$-summand is substitution
by $h$ times $\chi_{2,1}(h)$.

To compute the degree-$30$ maps $K\to M$, solve the equations
\begin{equation}\label{canonical:eight-intertwiners}
 (I\otimes g_M-g_K^t\otimes I)\operatorname{vec}F=0
                   \qquad(g=i,j,a,z)
 \end{equation}
in each common degree and isotypic block, with column
vectorization. On the resulting $78$-dimensional space the
two equations $xF-Fx=yF-Fy=0$ have rank $77$.
The nonzero solution restricts to rank six on $\ker x\cap\ker y$
of $K$, whose type is $2T_8$. Hence it is injective. Write $G$ for
the graded quotient. For clarity the following checks use the
graded characters of the image of $K$ and the ranks of
$v\mapsto(xv,yv)$ in $G$:
\[
\begin{array}{c|l|r}
d&\text{image of }K\text{ in }M_d&\text{rank in }G_d\\\hline
0&T_2&5\\
1&T_5\oplus T_{10}&6\\
2&T_3\oplus3T_8&7\\
3&2T_6\oplus2T_9&6\\
4&2T_2\oplus T_4\oplus3T_7&0\\
5&2T_5\oplus2T_{10}&0\\
6&2T_8&0 .
\end{array}
\]
The characters of the image are obtained by applying the
isotypic projectors to $K$ after shifting by $30$.
Subtracting these characters from those of the coset model gives
\eqref{ap:green29-layers}. The right column follows by applying
$x,y$ in the coset model modulo the solution of \eqref{canonical:eight-intertwiners}. Thus
$G$ is generated in degree zero with socle equal to its fourth
layer. The epimorphism $M\to G$ sends the distinguished cyclic
generator to a nonzero head vector. Its stable class is nonzero:
the possible projective-factor denominator $x^2G_{01}$ has
degree four since $G$ has support $[0,4]$ and the $z=1$
eigenspace is in degree two. Lemma~\ref{ap:green29-recognition}
therefore identifies $G\cong L_{29}$.

For the actual Green correspondent $G_{29}$, the first of the
three unlabelled diagrams in \cite[\S4.2.4, p.~81]{Sannella2018}
is assigned to the simple $104_1$. The simple is self-dual
because it is the unique rational simple of that dimension
in the principal block. Its indecomposable Green correspondent
is self-dual as well. Reading the published socle layers from
bottom to top and dualizing term by term as in
Lemma~\ref{green:actual-radical-layers} gives
\eqref{ap:green29-layers}. The socle has dimension five and
equals the last radical layer.

The prescribed stable tail has terms $M$ and $G_{29}$ by
\cite[\S4.2.6]{Sannella2018}. Its differential class is nonzero
because otherwise the image of the simple under the stable
equivalence would split as a sum of the two shifted nonzero
stable objects. (Neither dimension is divisible by $|P|=25$.) Lemma~\ref{ap:green29-recognition} now identifies
$G_{29}\cong L_{29}\cong G$ and shows that the differential spans
the same stable line as $M\to G$. In the model \eqref{ap:green29-formula}
a representative is, on a coset summand,
\begin{equation}\label{ap:eight-terminal-formula}
  t\otimes f(x,y)\longmapsto t\bigl(f(x,y)(3a_0+v)\bigr)
       \quad\left(f\in R/(x^3)\right).
\end{equation}
Its value on the cyclic generator has weight $21$ and is killed by
$x^3$. The cones are isomorphic
to $K[1]$, which identifies the canonical terminal segment
and completes the comparison in Proposition~\ref{local:eight-matches}.

% BEGIN sections/corner_syzygies.tex
\section{The corner algebra, syzygies and rigidity}
\label{sec:corner}

Let $k=\mathbf F_5$ and $K=k[\delta]/(\delta^2-3)$.
Write $\sigma(a+b\delta)=a-b\delta$ and
\[
 \ell(a+b\delta)=a=\tfrac12\operatorname{Tr}_{K/k}(a+b\delta).
\]
The pairing $(a,b)\mapsto\ell(ab)$ on $K$ is nondegenerate.
Writing $\theta=\delta+2$ gives the equivalent relations
$y\theta x=2yx$ and $y\delta x=0$.

Let $D$ be the algebra with orthogonal idempotents $e,f$, $e+f=1$,
coefficient algebra $Ke\oplus kf$, and generators
\[
 u=eue,\qquad x=exf,\qquad y=fye,
\]
subject to
\begin{equation}\label{corner:relations}
 u\delta=-\delta u,\qquad ux=yu=y\delta x=0,
 \qquad u^2=(xy)^2.
\end{equation}
Put
\[
 w=xy,\quad t=yx,\quad p=xyx,\quad q=yxy,
 \quad s=u^2=w^2,\quad r=t^2.
\]
In this section the local idempotents $e,f$ mean $f_4,f_5$,
respectively; the unit of $D$ is the sum $f_4+f_5$.
All modules in this section are right $D$-modules. Write
$R_e=eD$, $R_f=fD$, and let $S_e,S_f$ be their simple heads.
Thus $\dim_k S_e=2$ and $\dim_k S_f=1$. In the global labelling,
$U_4=S_e$ and $U_5=S_f$.

\subsection{An algebra model proving the normal form}

The presentation has the following vector-space decomposition:
\[
\begin{array}{ll}
eDe=K\oplus Ku\oplus(K\otimes_kK)w\oplus Ks,
& eDf=Kx\oplus Kp,\\
fDe=yK\oplus qK,
& fDf=kf\oplus kt\oplus kr.
\end{array}
\]
Here $a\otimes b$ in the third summand of $eDe$ denotes $awb$.
Besides the coefficient actions, the nonzero radical products are as follows:
\[
\begin{aligned}
 u^2&=s,& ua&=\sigma(a)u,\\
 (awb)(cwd)&=\ell(bc)ad\,s,\\
 (ax)(yb)&=awb,& (ax)(qb)&=ab\,s,&(ap)(yb)&=ab\,s,\\
 (ya)(bx)&=\ell(ab)t,&(ya)(bp)&=\ell(ab)r,
 &(qa)(bx)&=\ell(ab)r,\\
 (awb)(cx)&=\ell(bc)ap,&(ya)(bwc)&=\ell(ab)qc,\\
 (ax)t&=ap,&t(ya)&=qa,&t^2&=r.
\end{aligned}
\]
Products involving $s$ or $r$ and a radical element vanish; the other
unlisted radical products vanish as well. The formulas are balanced over
$K$ at the $e$-vertex. Associativity reduces to associativity in $K$,
$\ell(ab)=\ell(ba)$, and $\ell(\sigma(a))=\ell(a)$; triples of radical
elements involving $u$ have either zero product or a socle factor.
This constructs a $21$-dimensional associative algebra satisfying
\eqref{corner:relations}.

Conversely, the defining relations move field coefficients past $u$,
kill mixed words involving $u$ and $x,y$, and reduce alternating words
by $yax=\ell(a)t$. They leave exactly the displayed vector-space summands.
Thus the constructed algebra is the algebra given by the presentation;
the normal-form assertion requires no matrix-rank calculation.

The functional
\[
 \lambda(as)=\ell(a),\qquad \lambda(r)=1,
 \qquad \lambda=0\text{ on the other displayed summands}
\]
is symmetrizing. Indeed, its pairings between $K$ and $Ks$, between $kf$
and $kr$, between $Kx$ and $qK$, and between $Kp$ and $yK$ are the
nondegenerate trace pairings. Its restrictions to $Ku$, $(K\otimes K)w$
and $kt$ are respectively a twisted trace pairing, the tensor product
of two trace pairings, and the one-dimensional pairing with value $1$.
These descriptions also show symmetry directly. In particular,
\[
 \dim R_e=14,\qquad \dim R_f=7,\qquad
 \operatorname{soc}D=Ks\oplus kr=J^4,
\]
where $J=\operatorname{rad}D$ and $J^5=0$.

\begin{lem}\label{lem:structural-socle-annihilation}
If a finite-dimensional module over a self-injective algebra has no
projective direct summand, then it is annihilated by the socle of the
algebra, provided every indecomposable projective has simple essential
socle. In particular, this applies to $D$.
\end{lem}
\begin{proof}
A nonzero action of the socle yields a homomorphism from an indecomposable
projective which is nonzero on its simple socle. Its kernel is zero by
essentiality of that socle. The resulting embedding splits because the
projective is injective, giving a projective direct summand.
\end{proof}

\subsection{The two minimal projective presentations}

\begin{prp}\label{corner:syzygies}
Put $N_f=\Omega_D^2S_f$ and $N_e=\Omega_D^2S_e$.
The first two differentials in their minimal projective resolutions may
be chosen as follows:
\[
 R_e\oplus R_f\xrightarrow{\ (u,\delta x)\ } R_e
 \xrightarrow{\ y\ }R_f\longrightarrow S_f\longrightarrow0,
\]
and, for $S_e$,
\[
 R_f^{\oplus2}\oplus R_e^{\oplus2}
 \xrightarrow{\displaystyle
 \begin{pmatrix}
 x&\delta x&u&0\\
 0&0&-q&-q\delta\\
 0&0&0&q
 \end{pmatrix}}
 R_e\oplus R_f^{\oplus2}
 \xrightarrow{\ (u,x,\delta x)\ }R_e
 \longrightarrow S_e\longrightarrow0.
\]
Entries act by left multiplication on right projectives. Consequently,
\[
 \begin{gathered}
 \dim N_f=8,\qquad (\dim N_fe,\dim N_ff)=(6,2),\\
 \operatorname{top}N_f=S_e\oplus S_f,\qquad
 \operatorname{soc}N_f=S_e;
 \end{gathered}
\]
\[
 \begin{gathered}
 \dim N_e=16,\qquad (\dim N_ee,\dim N_ef)=(10,6),\\
 \operatorname{top}N_e=S_e^{\oplus2}\oplus S_f^{\oplus2},\qquad
 \operatorname{soc}N_e=S_e\oplus S_f^{\oplus2}.
 \end{gathered}
\]
\end{prp}
\begin{proof}
The map $R_e\to R_f$, defined by $e\mapsto y$, has image
$\operatorname{rad}R_f$. A basis of the image is
$y,y\delta,t,q,q\delta,r$, and the kernel is
\[
 uD+\delta xD,
\]
with basis
\[
 u,u\delta,\delta x,\delta w,\delta w\delta,\delta p,s,s\delta.
\]
This proves the first exactness assertion and identifies $N_f$.

For the second, $u,x,\delta x$ generate $\operatorname{rad}R_e$.
In $R_e\oplus R_f^{\oplus2}$ put
\[
 A=(x,0,0),\quad B=(\delta x,0,0),\quad
 G=(u,-q,0),\quad H=(0,-q\delta,q).
\]
These lie in the kernel of $(u,x,\delta x)$.
The annihilator of left multiplication by $u$ on $R_e$ is the
$10$-dimensional space $(xD+\delta xD,0,0)$.
The four vectors in $GK+HK$ and the two vectors $Gx,Hx$ are independent
modulo that space: inspect the $q,q\delta,r$ coordinates in the third
and then the second summand. Hence they give $16$ independent kernel
vectors. The source has dimension $28$ and the image dimension $12$,
so these vectors exhaust the kernel.

Equivalently, a normal basis is
\[
 G,G\delta,H,H\delta;
 \ A,B;
 \ Ay,Ay\delta,By,By\delta;
 \ At,Bt;
 \ Gu,Gu\delta;
 \ Gx,Hx.
\]
Direct multiplication gives radical dimensions $16,10,4,2,0$.
The kernel contains the entire socle of its ambient projective,
namely $Ks$ in the first coordinate and the two copies of $kr$.
This proves the asserted top and socle. The corresponding statement for
$N_f$ follows from its displayed basis. The generator sets have exactly
the multiplicities of the simple heads, so both covers are minimal.
\end{proof}

For later use, $N_f$ has the short presentation
\begin{equation}\label{eq:structural-Nf-presentation}
 N_f=\langle h=he,\ a=af\mid hx=h\delta x=0,
 \quad aq=hu\delta\rangle_D,
\end{equation}
where $h\mapsto u$ and $a\mapsto\delta x$.
A normal basis is $h,h\delta,a,ay,ay\delta,at,hu,hu\delta$.
In particular, $N_f\subset R_e$ is its injective-envelope embedding.

Similarly, $N_e$ has generators $A,B$ at $f$ and $G,H$ at $e$, with
\begin{equation}\label{eq:structural-Ne-presentation}
 Hu=0,\quad G\delta x=0,\quad H\delta x=3Gx,\quad
 Gxy=Hxy=0,\quad Aq=Gu,\quad Bq=Gu\delta.
\end{equation}
These relations reduce every word to the $16$ vectors in the preceding
proof, which are independent in the displayed kernel.

\subsection{Eight-dimensional rigidity}

\begin{thm}\label{thm:structural-eight-rigidity}
Let $V$ be a right $D$-module such that
\[
 (\dim Ve,\dim Vf)=(6,2),\qquad
 \operatorname{top}V=S_e\oplus S_f,\qquad
 \operatorname{soc}V=S_e.
\]
Then $V\cong N_f=\Omega_D^2S_f$.
\end{thm}
\begin{proof}
The simple socle makes $V$ indecomposable. Its dimension excludes either
indecomposable projective, so it has no projective summand.
Consequently $VJ^4=0$ by
Lemma~\ref{lem:structural-socle-annihilation}; in particular multiplication
by $u$ has square zero, and $(Ve)uK$ is annihilated by the radical.
Choose generators $h\in Ve$ and $a\in Vf$ lifting the two simple heads.
Let $T:Vf\to Vf$ be multiplication by $t=yx$.
If $T=0$, then $(Vf)yK$ is in the $e$-socle. Also multiplication by $u$
has square zero, since $u^2=(xy)^2$, and its image is killed by $x$.
Hence $(Ve)uK$ is in the $e$-socle as well. This would imply
\[
 (VJ)e=(Ve)uK+(Vf)yK\subseteq\operatorname{soc}(V)e,
\]
contradicting the dimensions $4>2$.
Thus $T$ has rank one. Its image is $\operatorname{rad}(V)f$; write
$b=at\ne0$. Since the $f$-socle is zero, $by\ne0$, and $byK$ is the
entire $e$-socle.

For $c\in K$ we have $hcx\in kb$. The nondegenerate trace pairing allows
one to choose $d\in K$ so that replacing $h$ by $h+ayd$ makes
$hKx=0$. Then $hu\ne0$: otherwise $hK$ would be a simple submodule
meeting the head, contrary to indecomposability. Hence $huK$ is also
the entire socle. Write $aq=hu c_0$ with $c_0\in K^\times$.
Replacing $h$ by $h b_0$, where
$\sigma(b_0)=c_0\delta^{-1}$, gives $aq=hu\delta$.
Thus the generators satisfy \eqref{eq:structural-Nf-presentation}.
They give a surjection $N_f\twoheadrightarrow V$; the equal dimensions
make it an isomorphism.
\end{proof}

\subsection{Recognition from stable Grothendieck classes}
\label{limits:congruence-rigidity}

The stable Grothendieck group provides the dimension congruences
for the two modules to be recognized.

The projective composition vectors of the corner algebra are
\[
 [R_e]=(5,4)^t,\qquad [R_f]=(2,3)^t.
\]
Consequently
\begin{equation}\label{limits:stable-k0-seven}
 K_0(\underline{\mathrm{mod}}\text{-}D)
 \cong
 \frac{\mathbf Z[S_e]\oplus\mathbf Z[S_f]}
 {\langle5[S_e]+4[S_f],\;2[S_e]+3[S_f]\rangle}
 \cong\mathbf Z/7\mathbf Z,
 \qquad [V]=\dim_k(V)[S_f].
\end{equation}
Indeed, the two relations are equivalent to
$[S_e]=2[S_f]$ and $7[S_f]=0$.

% BEGIN sections/corner_construction.tex
\section{The endomorphism corner of a two-term approximation}
\label{sec:corner-construction}

We first calculate the endomorphism algebra of a two-term
approximation over a thirteen-dimensional algebra. We then derive
the thirteen-dimensional algebra and the approximation directly
from the local group algebra and the labelled perverse data.

Work over $k=\mathbf F_5$, put $K=k[\delta]/(\delta^2-3)$, and write
$\ell(a+b\delta)=a$ and $\sigma(a+b\delta)=a-b\delta$.
Let $E_{13}$ be the algebra with the following presentation, with generators denoted
by $u_0,x_0,y_0,z$ to distinguish them from the new endomorphisms.
Thus the coefficient algebra is $Ke\oplus kf$, and
\[
 u_0=e u_0e,\quad x_0=e x_0f,\quad y_0=f y_0e,\quad z=fzf,
\]
\[
 \begin{gathered}
 u_0\delta=-\delta u_0,\qquad
 u_0x_0=y_0u_0=x_0z=zy_0=0,\\
 x_0y_0=u_0^2=s,\qquad y_0x_0=z^2=r,\qquad y_0\delta x_0=0.
 \end{gathered}
\]
In particular $y_0a x_0=\ell(a)r$ for $a\in K$, and
\[
 eE_{13}e=K\oplus Ku_0\oplus Ks,\quad eE_{13}f=Kx_0,\quad
 fE_{13}e=y_0K,\quad fE_{13}f=R=k[z]/(z^3).
\]
These spaces are the displayed normal-form spaces of the presentation.

The abstract normal form itself can also be proved directly. Take the four displayed spaces as a vector space, retain
the indicated coefficient actions, and define the nonzero products
of radical elements by
\[
 (au_0)(bu_0)=a\sigma(b)s,\quad
 (ax_0)(y_0b)=ab\,s,\quad
 (y_0a)(bx_0)=\ell(ab)r,\quad z^2=r.
\]
All other quadratic radical products and all triple radical products
are zero. These formulas are balanced over the intervening coefficient
algebras, so they define an associative algebra of dimension thirteen
satisfying the presentation. Conversely, the defining relations reduce
all words to those thirteen normal words; hence the model proves their
independence.

All projectives are right projectives. Put $P_e=eE_{13}$, $P_f=fE_{13}$ and
\[
 Q_e=\bigl[P_f^{\oplus2}\xrightarrow{\ d=(x_0,\delta x_0)\ }P_e\bigr],
 \qquad Q_f=P_f[1],
\]
where $Q_e$ occupies degrees $-1,0$, and $Q_f$ occupies degree $-1$.
Every entry of a map between right projectives acts by left
multiplication. Multiplication in the endomorphism algebra means
composition $ab=a\circ b$; hence its $e$-$f$ corner consists of maps
$Q_f\longrightarrow Q_e$.

\begin{prp}\label{corner:construction}
The algebra
\[
 \operatorname{End}_{K^b(\operatorname{proj}E_{13})}(Q_e\oplus Q_f)
\]
is the presented algebra $D$ of
Section~\ref{sec:corner}. In particular it has
dimension $21$, and its four corners have dimensions $10,4,4,3$.
The identification is obtained from explicit chain maps and homotopies.
\end{prp}

\begin{proof}
For $a=A+B\delta\in K$, define
\[
 \rho(a)=\begin{pmatrix}A&3B\\B&A\end{pmatrix}.
\]
The identity $a d=d\rho(a)$ explains both the field action and all
chain-map equations below.

\paragraph{The $e$-$e$ corner.}
A degree-zero endomorphism of $Q_e$ has components
$(M,b)\in M_2(R)\oplus eE_{13}e$ in degrees $-1,0$.
It is a chain map exactly when $b d=dM$.
Writing $b=\alpha+\beta u_0+\gamma s$ with
$\alpha,\beta,\gamma\in K$, and
$M=M_0+zM_1+rM_2$ with $M_i\in M_2(k)$, this equation is simply
\[
 M_0=\rho(\alpha).
\]
Thus the chain-map space has dimension $2+2+2+4+4=14$.

A homotopy is a column
$h=(y_0a,y_0b_1)^t:P_e\longrightarrow P_f^2$,
with $a,b_1\in K$. Its boundary has components
\[
 h d=
 r\begin{pmatrix}
 \ell(a)&\ell(a\delta)\\
 \ell(b_1)&\ell(b_1\delta)
 \end{pmatrix},
 \qquad
 d h=s(a+\delta b_1).
\]
The first component determines $a,b_1$, since the trace pairing on $K$
is nondegenerate. The boundary space therefore has dimension four;
it maps isomorphically to the possible $rM_2$ components.
Every homotopy class has a unique representative of the form
\[
 \bigl(\rho(\alpha)+zM_1,
              \alpha+\beta u_0+\gamma s\bigr).
\]
The $e$-$e$ corner consequently has dimension ten.

\paragraph{The other three corners.}
A chain map $Q_f\to Q_e$ is a column $v\in R^2$ satisfying $dv=0$.
Since $x_0,\delta x_0$ are $k$-independent and annihilate $z$,
this says exactly $v\in(zR)^2$. There are no homotopies of this type,
so this corner has dimension four.

A chain map $Q_e\to Q_f$ is any row $w\in R^2$.
Its homotopies are the rows
\[
 (y_0a)d=(\ell(a)r,\ell(a\delta)r),\qquad a\in K.
\]
They are exactly all $r$-rows. The quotient is therefore
$(R/(r))^2$, of dimension four.
Finally, $\operatorname{End}(Q_f)=R$ has dimension three and has no
nonzero homotopies. This proves the four dimension counts without
matrix elimination.

\paragraph{The generators and the only nonliteral relation.}
Let the idempotents be the identities of $Q_e,Q_f$.
Define the field generator and loop as endomorphisms of $Q_e$ by
\[
 \Delta=(\rho(\delta),\delta),\qquad U=(0,2u_0),
\]
and define the off-diagonal maps by
\[
 X=\begin{pmatrix}z\\0\end{pmatrix}:Q_f\longrightarrow Q_e,
 \qquad
 Y=\begin{pmatrix}1&0\end{pmatrix}:Q_e\longrightarrow Q_f.
\]
The chain-map equations have already been checked by the corner
descriptions. Direct multiplication gives
\[
 \Delta^2=3e,\quad U\Delta=-\Delta U,\quad
 UX=YU=Y\Delta X=0,\quad YX=z.
\]
The product $XY$ is $(zE_{11},0)$ on $Q_e$, so
$(XY)^2=(rE_{11},0)$.
The homotopy $h=(y_0,0)^t$ has boundary $(rE_{11},s)$.
Consequently
\[
 (XY)^2\equiv(0,-s)=(0,4s)=U^2
 \quad\text{modulo homotopies}.
\]
The factor $2$ in $U$ accounts for precisely this sign.
Thus sending $(\delta,u,x,y)$ to $(\Delta,U,X,Y)$ respects all
the defining relations of $D$.

\paragraph{Generation and independence of the normal words.}
The four matrices
\[
 E_{11},\quad\rho(\delta)E_{11},\quad
 E_{11}\rho(\delta),\quad
 \rho(\delta)E_{11}\rho(\delta)
\]
are respectively $E_{11},E_{21},3E_{12},3E_{22}$.
Therefore $K(XY)K$ gives the entire $zM_2(k)$ part of the
$e$-$e$ corner. The classes $KU$ and $KU^2$ give its remaining
$Ku_0$ and $Ks$ parts, while $K$ gives the coefficient part.
This produces ten independent classes there.

In the $e$-$f$ corner, $X,\Delta X,XYX,\Delta XYX$ are the two
$z$-columns and two $r$-columns. They form a basis.
In the $f$-$e$ corner, $Y,Y\Delta,YXY,YXY\Delta$ are the two
constant rows and two $z$-rows, up to the nonzero scalar $3$.
They form a basis modulo $r$-rows.
In the $f$-$f$ corner, $f,YX,(YX)^2$ are $1,z,r$.

Hence the homomorphism from $D$ is surjective and its $21$ normal
words have independent images in the four corners.
It is an isomorphism, by explicit normal forms and homotopies.
\end{proof}

\begin{prp}\label{corner:actual-local-source}
The graded algebra
\[
 \mathcal A=\End_B\bigl(P_B(T_4)\oplus P_B(T_5)\bigr)
\]
is the algebra $E_{13}$ above. Moreover the labelled pair
$(\mathcal T_4,\mathcal T_5)$ in the canonical construction is,
up to a common shift by $13$, the full minimal approximation
\[
 \bigl([P_B(T_5)^{\oplus2}\longrightarrow P_B(T_4)],\
 P_B(T_5)[1]\bigr).
\]
Consequently the actual corner $f\Lambda f$ has the presentation
of Section~\ref{sec:corner}.
\end{prp}

\begin{proof}
Use the grading of $R_P=k[x,y]/(x^5,y^5)$ from
\eqref{local:skew-group}. Write $e,f$ for the two projections
in $\mathcal A$. The degree-$d$ space of maps from $P_B(T_j)$
to $P_B(T_i)$ is $\Hom_E(T_j,(R_P)_d\otimes T_i)$, by induction
from $E$. The scalar generator of $E$ acts on $(R_P)_d$ as $2^d$,
and on $T_4,T_5$ as $4,3$, respectively. The top monomial
$h=x^4y^4$ is $E$-invariant: it spans the socle of the group
algebra $kP$, which is fixed by all automorphisms of $P$.
Multiplication paired against $h$ identifies $(R_P)_{8-d}$ with $(R_P)_d^*$.

Over $K$, write $T_4=(\varepsilon\omega)\oplus
(\varepsilon\omega^2)$. The following two character identities
on the binary tetrahedral subgroup of $E$ suffice:
\[
 \operatorname{Sym}^4 V=\omega+\omega^2+W,\qquad
 \operatorname{Sym}^3 V=V\omega+V\omega^2 ,
\]
where $W$ is the three-dimensional irreducible of $A_4$.
For the first identity, the characters on the identity, involution
and two classes of $3$-cycles of $A_4$ are $5,1,-1,-1$.
For the second, the traces are $4$ on the identity, $0$ on a
quaternion element of order $4$, and $1$ on elements of order $3$;
the central involution negates the character. These values follow
from the eigenvalues on $V$ and determine the characters on the
binary tetrahedral group. They are Brauer character identities,
as $5$ is prime to the group's order. The scalar action
then determines the extension to $E$.

For the diagonal degree $4$, the two maps in the $e$-corner
interchange the two conjugate character lines, while the
$f$-corner has one map, since $\End_k(V)$ on $A_4$ has character
$1+W$. For $e\mathcal A f$ the possible degrees are $1,5$.
Degree $1$ contributes zero, since $V\varepsilon\omega$ and
$V\varepsilon\omega^2$ are distinct from $T_5$; degree $5$
contributes one copy from each branch, by $(R_P)_5\simeq (R_P)_3^*$.
Duality gives the reverse maps in degree $3$. This yields the entire
table of dimensions over $k$:
\[
\begin{array}{c|rrrrrr}
 &0&3&4&5&8&\text{total}\\ \hline
 e\mathcal A e&2&0&2&0&2&6\\
 e\mathcal A f&0&0&0&2&0&2\\
 f\mathcal A e&0&2&0&0&0&2\\
 f\mathcal A f&1&0&1&0&1&3.
\end{array}
\]
In particular $e\mathcal A_4e$ has a generator $u_0$ over $K$
satisfying $u_0a=\sigma(a)u_0$, with
$\sigma$ the nontrivial automorphism of $K/k$.

Use the symmetric functional $\tau$ on $\mathcal A$ which takes
the coefficient of $h$ in the matrix trace on the two free
$R_P$-modules. Its degree-complementary pairings are perfect:
the monomial pairing on $R_P$ and the matrix trace pairing are
perfect before taking $E$-invariants, and averaging over $E$
preserves nondegeneracy on the invariants. Let $z$ generate
$f\mathcal A_4f$. Then $r=z^2$ is nonzero by this pairing.
Normalize $\tau$ by $\tau(r)=1$, and choose the generator
$s$ of $e\mathcal A_8e$ with
$\tau(as)=\ell(a)=\tfrac12\operatorname{Tr}_{K/k}(a)$.
For any nonzero $x_0\in e\mathcal A_5 f$, the map
$y_0\mapsto x_0y_0$ from $f\mathcal A_3e$ to $e\mathcal A_8e$
is a nonzero right $K$-linear map of one-dimensional spaces.
Choose $y_0$ so that $x_0y_0=s$. Symmetry now gives
$y_0a x_0=\ell(a)r$.
Since $u_0$ spans $e\mathcal A_4e$ over $K$, perfectness
also gives $u_0^2=c s$ with $c\ne0$. Symmetry implies
$\ell(ac)=\ell(\sigma(a)c)$ for every $a\in K$.
The field trace pairing gives $c\in k^\times$. The norm
$K^\times\to k^\times$ is onto, so scaling $u_0$ by an element
of norm $c^{-1}$ gives $u_0^2=s$. Every remaining zero product
in the presentation follows from the grading and the table.
This proves the local algebra assertion with the actual vertices.

For the projective realization, factor the increasing perversity
as the sum of the fourteen elementary functions
$\mathbf1_{\{\pi^+\geq r\}}$, $1\leq r\leq14$, applied in that
order. In the elementary construction
\cite[\S3.1.3]{CR2013}, a selected projective is shifted by $[1]$.
For a projective at an unselected vertex the new complex is the
minimal projective cover of the trace of the selected projectives,
mapped to that unselected projective in degree zero. Indeed,
the quotient by the trace is the largest quotient with no
selected composition factors. The composite has perversity
$\pi^+$ for the given filtration by
\cite[\S3.1.1]{CR2013}. It realizes the labelled canonical heart:
two equivalences with the same perverse data differ on the source
by a zero-perversity equivalence, which is exact. For this last
fact one can induct along the filtration, first on the Serre
subcategory generated by the preceding strata and then on every
simple of the next stratum. If a simple has a positive
cohomological degree in its image, its highest cohomology gives
a nonzero map to a shift of a lower-stratum module. Applying the
inverse, already exact on that stratum, gives a negative Ext from
a simple. A lowest negative degree is excluded by the dual
argument. The same reasoning applies to the inverse.

In each of the first thirteen steps both labels $4,5$ are
selected. Their images at that stage are therefore $P_B(T_i)[13]$.
At step fourteen only label $5$ is selected. The degree-$5$
map space in the table has dimension two over $k$, and the
radical of $\End_B(P_B(T_5))$ annihilates it by degree.
A minimal cover of the trace is a sum of $P_B(T_5)$, since the
trace is generated by their images. Every map from $P_B(T_5)$
to the trace lifts through this cover. The number of summands
in the cover is therefore the dimension of the head of the
map space over $\End_B(P_B(T_5))$. This head has dimension two.
A basis of the full space gives the
differential; we may use $(x_0,\delta x_0)$. The common odd
shift negates the differential, which is accounted for by
multiplying the degree-$-1$ source by $-1$. Applying
Proposition~\ref{corner:construction} proves the last assertion.
\end{proof}

% BEGIN sections/two_step_completion.tex
\section{Intermediate extension and two inverse perverse steps}
\label{sec:completion}

The intermediate extension for an idempotent gives a canonical
construction of the two remaining simple images. We first establish
this construction for symmetric algebras. Its compatibility with the
specified Held stable functor is proved in
Proposition~\ref{held-short:stable-hom}.

We use right modules.  Thus, in the notation of the previous sections, put
$\Lambda=\End_{K^b(B)}(\bigoplus_j\mathcal T_j)=\Gamma^{\mathrm{op}}$.
Right $\Lambda$-modules are the same objects as left $\Gamma$-modules.
Let $f$ be the sum of the idempotents at the two remaining labels and put
$D=f\Lambda f$.  Use the standard intermediate extension for this idempotent
recollement \cite[\S4.1]{PresslandSauter2022}. For a right $D$-module $V$,
it is given by
\[
 c_f(V)=\operatorname{im}\left(
 V\otimes_D f\Lambda\longrightarrow\Hom_D(\Lambda f,V)\right).
\]
The natural map sends $v\otimes b$ to the map $af\mapsto vbaf$.

\begin{lem}
\label{completion:intermediate}
Let $\Lambda$ be a finite-dimensional symmetric algebra and $D=f\Lambda f$.
Let $Q,I\in\operatorname{add}(D_D)$, let $a:Q\to I$ be a $D$-map, and put
$V=\operatorname{im}a$.  Replace every summand $f_jD$ by $f_j\Lambda$ and
lift $a$ through the canonical full faithfulness of
$\operatorname{add}(f\Lambda)\to\operatorname{add}(D)$; denote the result by
$\widehat a:\widehat Q\to\widehat I$.  Then
\[
 \operatorname{im}\widehat a\cong c_f(V).
\]
In particular, if $V$ has no projective direct summand, neither does
$c_f(V)$.
\end{lem}
\begin{proof}
Put $Y=\operatorname{im}\widehat a$.  As a quotient of $\widehat Q$, its
head is supported on $f$.  As a submodule of $\widehat I$, its socle is
supported on $f$: symmetry identifies the socles and heads of the relevant
indecomposable projective-injective modules.  Exact restriction gives
$Yf=\operatorname{im}a=V$.

For any $\Lambda$-module whose head is supported on $f$, the counit
$Yf\otimes_D f\Lambda\to Y$ is surjective.  If its socle is supported on
$f$, the unit $Y\to\Hom_D(\Lambda f,Yf)$ is injective, because its kernel
is killed by $f$.  Their composite is the natural map defining $c_f(Yf)$.
Its image is therefore exactly $Y$.

If $Y$ had a projective direct summand, its head support would force that
summand to lie in $\operatorname{add}(f\Lambda)$.  Restriction would give
a nonzero projective direct summand of $Yf=V$, a contradiction.
\end{proof}

\subsection{Stable Hom under intermediate extension}

\begin{lem}\label{completion:stable-intermediate-extension}
Let $\Lambda$ be a finite-dimensional symmetric algebra, let $f$ be an
idempotent, and put $D=f\Lambda f$.  For finite-dimensional right
$D$-modules $V,W$, intermediate extension induces natural isomorphisms
\[
 \underline{\operatorname{Hom}}_D(V,W)
 \xrightarrow{\ \sim\ }
 \underline{\operatorname{Hom}}_\Lambda(c_f(V),c_f(W)).
\]
Here the stable quotients are taken by the respective ideals of maps
which factor through projective modules.  No exactness or triangulated
functor assertion is included in this statement.
For a possibly nonbasic algebra, support on $f$ means that the relevant
simple modules $S$ satisfy $Sf\ne0$.
\end{lem}
\begin{proof}
The corner $D$ is symmetric.  Express $V$ as the image of a map between
finite projective $D$-modules, using a projective cover and an injective
envelope.  Lemma~\ref{completion:intermediate} shows that $c_f(V)$ has
both head and socle supported on $f$, and that $c_f$ takes a projective
$D$-module to a module in $\operatorname{add}(f\Lambda)$.
The same applies to $W$.

Restriction and intermediate extension identify ordinary Hom spaces.
Indeed, $c_f(g)$ lifts every $D$-map $g:V\to W$, while a map between
the intermediate extensions which vanishes on restriction is zero:
its source is generated by its $f$-part.  Thus it remains to compare
the two projective-factor ideals.

Set $X=c_f(V)$ and $Y=c_f(W)$.  Since the socle of $X$ is supported on
$f$ and $\Lambda$ is symmetric, there is an injective-envelope
embedding $i:X\hookrightarrow I$ with
$I\in\operatorname{add}(f\Lambda)$.  If a map $X\to Y$ factors as
$X\xrightarrow{a}P\xrightarrow{b}Y$ with $P$ projective, then $P$ is
injective.  Therefore $a$ extends to a map $a':I\to P$, and the
original map is $ba'i$.  On restriction it factors through the
projective $D$-module $If$.

Conversely, a factorization of a $D$-map $V\to W$ through a projective
$D$-module lifts under ordinary full faithfulness to a factorization
through its intermediate extension, which is $\Lambda$-projective.
The projective-factor ideals therefore agree under the ordinary
Hom isomorphism, proving the assertion.
\end{proof}

\subsection{The two inverse perverse steps}

\begin{prp}
\label{completion:trace}
Let $U_i$ be a simple right $D$-module and take the first three terms of
its minimal projective resolution,
\[
 Q_{2,i}\xrightarrow{d_{2,i}}Q_{1,i}
 \xrightarrow{d_{1,i}}Q_{0,i}\longrightarrow U_i\longrightarrow0.
\]
Set
\[
 K_i=\ker\widehat d_{1,i},\qquad
 Y_i=\operatorname{im}\widehat d_{2,i}.
\]
Then
\[
 \boxed{
 Y_i=\operatorname{tr}_{\operatorname{add}(f\Lambda)}K_i
     =c_f(\Omega_D^2U_i),\qquad Y_if=\Omega_D^2U_i.
 }
\]
The module $Y_i$ has head and socle supported on $f$, and it is
projective-free whenever $U_i$ is nonprojective.  Its definition is
independent, up to isomorphism, of the choices of minimal resolution and
projective coordinates.
\end{prp}
\begin{proof}
Restriction is exact and is fully faithful on the chosen projectives, so
$K_if=\ker d_{1,i}=\Omega_D^2U_i$.  The image of $d_{2,i}$ is all of
$K_if$.  The image of $\widehat d_{2,i}$ is generated by its $f$-part,
because its source lies in $\operatorname{add}(f\Lambda)$.  It follows
that this image is exactly $(K_if)\Lambda$, the displayed trace.
The one-image lemma identifies it with $c_f(\Omega_D^2U_i)$ and proves
the support and projective-freeness assertions.  Finally, projective
covers and syzygies are unique up to isomorphism, and $c_f$ is a functor.
\end{proof}

The full kernel $K_i$ need not be equal to $Y_i$. Its quotient by
the trace is killed by $f$ and can be nonzero. The trace is therefore
part of the construction, even when the corner restriction has already
been identified with a second syzygy.

\begin{prp}
\label{completion:two-step}
Let $\mathcal S_0$ be the simple $\Lambda$-modules killed by $f$.
For each remaining label $i$ put
\[
 C_i^-=
 [Y_i\lhook\joinrel\longrightarrow\widehat Q_{1,i}
       \xrightarrow{\widehat d_{1,i}}\widehat Q_{0,i}],
 \qquad\text{in degrees }0,1,2.
\]
Then $\mathcal S_0\cup\{C_i^-\}_i$ is the simple image collection of a
standard perverse equivalence
\[
 U:D^b(\Lambda^-)\xrightarrow{\sim}D^b(\Lambda),
\]
with perversity $0$ on the outside stratum and $-2$ on the remaining
stratum.  In the singularity category,
\[
 \overline{C_i^-}\cong\underline{Y_i},
\]
and exact corner restriction gives
\[
 C_i^-f\simeq U_i[-2].
\]
\end{prp}
\begin{proof}
Write $\mathbb D=\Hom_k(-,k)$.  Apply the increasing-perversity
construction to right $\Lambda^{\mathrm{op}}$-modules, with value $2$
on the duals of the $\Lambda$-simples whose corners are $U_i$, and
value $0$ on the dual outside simples.  It gives a symmetric algebra
$R$ and a standard equivalence
$F^+:D^b(R)\to D^b(\Lambda^{\mathrm{op}})$ by the existence assertion
in Craven--Rouquier \cite[\S3.1.2, p.~6]{CR2013}; this assertion in that
section is not given a theorem number.  Put
\[
 \Lambda^-=R^{\mathrm{op}},\qquad
 U=\mathbb D\circ F^+\circ\mathbb D:
 D^b(R^{\mathrm{op}})\longrightarrow D^b(\Lambda).
\]
The two dualities make $U$ covariant, and dualizing the two-sided
tilting realization preserves standardness.  Finite-dimensional duality
reverses cohomological degrees, so the perversity changes from $2$ to
$-2$, without reversing the two strata.  This is precisely
Chuang--Rouquier \cite[Lemma~4.20, p.~20]{ChuangRouquier2017}.

More explicitly, the dual construction starts from the projective cover
$\widehat Q_{0,i}$ in degree $2$.  The first submodule to be covered is
the smallest submodule of $\rad\widehat Q_{0,i}$ whose quotient has
only outside composition factors.  It is
$\operatorname{tr}_{f\Lambda}\rad\widehat Q_{0,i}$.
Its $f$-part is $\rad Q_{0,i}$, and its minimal projective cover is
precisely $\widehat Q_{1,i}$.  Indeed $\rad D=f(\rad\Lambda)f$;
for any module $M=(Mf)\Lambda$ the head is supported on $f$ and
\[
 (M/M\rad\Lambda)f\cong Mf/(Mf)\rad D.
\]
Thus lifting a minimal $D$-projective cover gives the required minimal
$\Lambda$-projective cover.  The last term in degree $0$ is the
smallest submodule of $K_i=\ker\widehat d_{1,i}$ whose quotient has
only outside composition factors.  By the preceding proposition this
is $Y_i=\operatorname{tr}_{f\Lambda}K_i$.
Thus the displayed complexes implement the dual canonical construction
exactly, and its existence theorem supplies the standard perverse
equivalence.  This is also the composition of two inverse elementary
perverse steps for this two-stratum filtration.

The last two terms of $C_i^-$ form a bounded projective subcomplex, so
the quotient map to $Y_i[0]$ is an isomorphism in the singularity category.
After restriction the three-term complex is
$[\Omega_D^2U_i\to Q_{1,i}\to Q_{0,i}]$, exact except for $U_i$ in
degree $2$.  This proves the last display.
\end{proof}

\subsection{A corner criterion for a prescribed stable functor}

The argument used for the Held block admits the following formulation.
The recognition of a simple-image collection and the subsequent Morita
correction are the mechanisms of Craven--Rouquier
\cite[\S3.2.1]{CR2013} and Hu--Xi \cite[Proposition~3.3]{HuXi2018}.
The assertion below identifies the additional corner-module input to
which these mechanisms may be applied.

\begin{prp}\label{general:corner-lift}
Let $k$ be a perfect field, and let $A,B,\Lambda$ be finite-dimensional
symmetric $k$-algebras without nonzero semisimple direct factors.
Let $C$ be a bounded $(B,A)$-bimodule complex, projective on both sides
in every degree, inducing a strong stable equivalence $\overline L$.
Fix a standard equivalence
\[
 F:D^b(\mathrm{mod}\text{-}\Lambda)\longrightarrow D^b(B\text{-}\mathrm{mod}).
\]
Index the simples of $A$ and $\Lambda$ compatibly as $S_i$ and $T_i$.
Let $f$ be the sum of the primitive idempotents corresponding to a
subset $I$ of the $T_i$, and put $D=f\Lambda f$ and $U_i=T_if$ for $i\in I$.
Assume
\[
 \overline L(S_a)\cong\overline F(T_a)\qquad(a\notin I).
\]
Let $Z_i$ be the projective-free module representing
$\overline F^{-1}\overline L(S_i)$ for $i\in I$.
Suppose that, for an integer $d\ge1$,
\[
 Z_if\cong\Omega_D^dU_i\qquad(i\in I).
\]
Then there is a standard derived equivalence $E:D^b(A)\to D^b(B)$
whose induced stable functor is naturally isomorphic to $\overline L$.
It is obtained by composing $F$ with $d$ inverse perverse steps at
$I$ and with an exact Morita equivalence.

If $A,B$ are group blocks with a specified common defect group $P$
and all terms of $C$ are relatively $\Delta P$-projective
$p$-permutation bimodules, the derived lift can be replaced by a
splendid Rickard complex $X$ satisfying
\[
 X\cong C\text{ in }\mathcal Q(B,A),\qquad
 \operatorname{Br}_{\Delta Q}(X)\cong
 \operatorname{Br}_{\Delta Q}(C)\quad(1\ne Q\le P).
\]
The replacement retains the derived image of every labelled simple
module under $E$.
\end{prp}

\begin{proof}
The two outside stable-Hom vanishings show that the head and socle
of each $Z_i$ are supported on $f$. Indeed, the stable equivalence
identifies these Hom spaces with Hom between distinct simples of $A$,
and Lemma~\ref{prelim:simple-stable-hom} identifies these spaces
with ordinary Hom. The intermediate-extension
characterization therefore gives
\[
 Z_i\cong c_f(Z_if)\cong c_f(\Omega_D^dU_i).
\]

Take a minimal $D$-projective resolution of $U_i$ and write its
initial part as
\[
 Q_{d,i}\xrightarrow{d_{d,i}}Q_{d-1,i}\longrightarrow\cdots
 \longrightarrow Q_{0,i}\longrightarrow U_i\longrightarrow0.
\]
Lift all projectives and all maps through the equivalence
$\operatorname{add}(f\Lambda)\simeq\operatorname{proj}D$.
Set $Y_i=\operatorname{im}\widehat d_{d,i}$.
The image lemma for intermediate extension gives
$Y_i=c_f(\Omega_D^dU_i)$. The complexes
\[
 C_i^{(-d)}=
 [Y_i\hookrightarrow\widehat Q_{d-1,i}\longrightarrow\cdots
       \longrightarrow\widehat Q_{0,i}]
 \quad\text{in degrees }0,\ldots,d
\]
together with the outside simples form the canonical image collection
for $d$ inverse perverse steps. This is the same dual canonical
construction as Proposition~\ref{completion:two-step}: at each stage
the required smallest submodule is the $f\Lambda$-trace of the kernel,
and its minimal cover is the lift of the corresponding $D$-cover.
Denote the resulting standard equivalence by
$U_d:D^b(\Lambda_d)\to D^b(\Lambda)$.
All terms of $C_i^{(-d)}$ except $Y_i$ are projective, so
$\overline{C_i^{(-d)}}\cong\underline{Y_i}$.

Consequently $FU_d$ and $\overline L$ give the same labelled stable
images of all simples. The residual standard stable equivalence
$\overline{FU_d}^{-1}\overline L$ is of Morita type by the bimodule
compression used in \cite[\S3.2.1]{CR2013}. The algebras involved
are symmetric over a perfect field, so their semisimple quotients
are separable. Applying \cite[Proposition~3.3]{HuXi2018} to reduced
bimodules gives a Morita equivalence $M$ whose stable functor is the
entire residual functor. Thus $E=FU_dD^b(M)$ has the asserted natural
comparison. Agreement on simple objects alone is not used to identify
the functors; that identification is supplied by $M$.

For the group-block conclusion, apply
Proposition~\ref{sr:completion} and
Corollary~\ref{sr:splendid-completion} to $C$ and a bimodule complex
representing $E$. They give $X$ by adding projective bimodule terms
to $C$ and changing the differential by the two cone constructions.
The cone comparison is natural in every input module. The added
terms have zero Brauer quotient at every nontrivial $\Delta Q$, and
the differential on the original $C$-summand is unchanged. This
proves the local comparison and the remaining assertions.
\end{proof}

\begin{rmk}
The assertion is a conditional lifting criterion. It does not infer
the corner identities from the presentation of $D$, nor does it
infer a coherent automorphism action from isomorphism classes of
simple images. Its conclusion about local Brauer complexes uses the
given strong splendid stable complex $C$; an arbitrary stable
equivalence of categories is not sufficient for that conclusion.
\end{rmk}

\section{Recognition of the prescribed stable tails}
\label{sec:held-tail-recognition}
\subsection{Actual heads and socles from stable Hom}

We express the heads and socles of the prescribed simple images
through actual stable Hom spaces.

\begin{prp}
\label{limits:simple-hom-interface}
Retain the fixed canonical equivalence
$F:D^b(\mathrm{mod}\text{-}\Lambda)\to D^b(B\text{-}\mathrm{mod})$,
the idempotent $f=f_4+f_5$, and $D=f\Lambda f$.
Let $Z_i$ be the actual projective-free right $\Lambda$-module image
of $S_i$ under a reduced Morita-type representative of
$\overline F^{-1}\overline L$, for $i=4,5$.
Suppose the eight outside simples have their prescribed simple matches.
Write
\[
 V_i=Z_if,\qquad U_j=S_j^+f,\qquad C_j=F(S_j^+),
 \qquad i,j\in\{4,5\},
\]
and let $L_i$ denote the actual Held tails representing
$\overline L(S_i)$.  There are natural isomorphisms
\[
 \begin{aligned}
 \operatorname{Hom}_D(V_i,U_j)
  &\cong\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(L_i,C_j),\\
 \operatorname{Hom}_D(U_j,V_i)
  &\cong\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(C_j,L_i).
 \end{aligned}
\]
In addition, $Z_i\cong c_f(V_i)$.
\end{prp}

\begin{proof}
By Lemma~\ref{prelim:simple-stable-hom}, ordinary and stable Hom
spaces between each projective-free $Z_i$ and a simple module
coincide in both directions.

The eight outside simple matches and stable full faithfulness give
\[
 \underline{\operatorname{Hom}}_\Lambda(Z_i,S_a^+)=0,
 \qquad
 \underline{\operatorname{Hom}}_\Lambda(S_a^+,Z_i)=0
 \quad(a\notin\{4,5\}).
\]
The same lemma turns these into ordinary Hom vanishings.
Thus both the head and the socle of the actual $Z_i$ are supported
on $f$, without using their dimensions or a normalization algorithm.

The intermediate-extension characterization therefore gives
$Z_i\cong c_f(V_i)$.  Similarly $S_j^+\cong c_f(U_j)$.
The functor $c_f$ is fully faithful on these objects: restriction
recovers each module, and the adjunction maps identify any module
whose head and socle are supported on $f$ with its intermediate
extension.  It follows that
\[
 \operatorname{Hom}_D(V_i,U_j)
    \cong\operatorname{Hom}_\Lambda(Z_i,S_j^+),
 \qquad
 \operatorname{Hom}_D(U_j,V_i)
    \cong\operatorname{Hom}_\Lambda(S_j^+,Z_i).
\]
Lemma~\ref{prelim:simple-stable-hom} again identifies the ordinary
Hom spaces on the right with their stable quotients. Applying the singularity
equivalence induced by $F$, together with the prescribed identity
$\overline F(\underline{Z_i})\cong L_i$, proves the two stated
isomorphisms.

\end{proof}

\subsection{The actual corner classes from exact adjunction}
\label{limits:actual-classes}

Exact adjunction and the eight outside simple matches determine
the two actual corner classes without normalizing either stable tail.
The argument uses ordinary Grothendieck groups and does not require
a restriction map on the global stable Grothendieck group.

We first record the general numerical argument.  For an algebra $R$,
write $\iota_R:K_0(\operatorname{proj}R)\to K_0(R\text{-}\operatorname{mod})$
for the homomorphism induced by inclusion; either fixed left- or
right-module convention may be used.

\begin{lem}\label{limits:virtual-projective-adjunction}
Let $E:A\text{-}\operatorname{mod}\to B\text{-}\operatorname{mod}$
and $G:B\text{-}\operatorname{mod}\to A\text{-}\operatorname{mod}$
be exact functors which preserve projectives, and suppose that $G$
is left adjoint to $E$.  Suppose that $\iota_A$ is injective.
Let $\xi_A\in K_0(\operatorname{proj}A)$ and
$\xi_B\in K_0(\operatorname{proj}B)$ satisfy
\[
 G_*\iota_B(\xi_B)=\iota_A(\xi_A).
\]
Then, for every $A$-module $X$,
\[
 \langle\xi_B,E(X)\rangle_B=\langle\xi_A,X\rangle_A,
 \qquad
 \langle[P],Y\rangle_R=\dim_k\operatorname{Hom}_R(P,Y).
\]
The pairings are extended additively to virtual projective classes.
\end{lem}
\begin{proof}
Exactness and preservation of projectives give a commutative square
between the two Grothendieck groups.  Hence
\[
 \iota_A\bigl(G_*\xi_B-\xi_A\bigr)=0.
\]
Injectivity yields $G_*\xi_B=\xi_A$ in
$K_0(\operatorname{proj}A)$.  The claimed equality now follows
from the adjunction
$\operatorname{Hom}_B(P,E(X))\cong\operatorname{Hom}_A(G(P),X)$
and additivity.  Negative coefficients in $\xi_A,\xi_B$ are
interpreted in these Grothendieck groups; no actual isomorphism
between formal differences of projectives is asserted.
\end{proof}

Let $A$ now be a basic algebra for the principal Held $5$-block,
with the source labels of Table~\ref{tab:simple-labels}, and retain
the canonical heart algebra $\Lambda$.  Write $P_i$ and $P_i^+$
for the corresponding projective covers.  The following columns
are sufficient for the argument.  Rows use the common order
$1,\ldots,10$, and every column gives composition multiplicities:
\[
\begin{array}{c|rrr|rrr}
 &P_4&P_5&P_8&P_4^+&P_5^+&P_8^+\\\hline
1 &0&0&1&0&0&1\\
2 &2&2&2&8&3&8\\
3 &0&0&0&0&0&0\\
4 &5&2&2&5&2&4\\
5 &4&3&1&4&3&4\\
6 &0&1&1&6&2&6\\
7 &0&0&0&0&0&0\\
8 &4&1&4&8&4&9\\
9 &2&1&0&7&3&5\\
10&2&1&1&7&3&6
\end{array}
\]
The source columns come from the published Held decomposition matrix
\cite{Aachen}, by forming its absolute Cartan matrix and folding the
Frobenius orbits in the stated source order.  The heart columns are
those of \eqref{local:heart-cartan}.  In particular the source data
do not use the proposed remaining simple images.  The source Cartan
matrix is nonsingular: its weighted form is the restriction of the
positive definite absolute Cartan form to the Frobenius-invariant
subspace. Thus $\iota_A$ is injective.

Choose reduced Morita-type representatives $E,G$ of the specified
residual stable equivalence and its inverse.  Hu--Xi \cite[Lemma~3.1(1)]{HuXi2018} gives both adjunctions.
Lemma~\ref{prelim:reduced-simple-images} makes the ordinary simple
images projective-free. Thus the eight stable matches give actual
matches in both directions. In particular,
\[
 G(S_j^+)\cong S_j
 \qquad(j\in\{1,2,3,6,7,8,9,10\}).
\]
For $i=4,5$, their actual images $E(S_i)$ are the projective-free
modules denoted by $Z_i$ in
Proposition~\ref{limits:simple-hom-interface}.  This use of reduced
representatives is essential; arbitrary projective additions would
invalidate the following identities for the chosen modules.

\begin{prp}\label{limits:actual-corner-classes}
For the actual modules $Z_i=E(S_i)$ and $V_i=Z_i(f_4+f_5)$,
\[
 [V_4]=[U_4],\qquad [V_5]=[U_5]
 \quad\text{in }K_0(\underline{\operatorname{mod}}\text{-}D).
\]
More precisely, if
$h_i=\dim_k\operatorname{Hom}_\Lambda(P_8^+,Z_i)$, then
\[
 \boxed{\quad
 7h_4-4\dim_kV_4=-8,
 \qquad
 7h_5-4\dim_kV_5=3.
 \quad}
\]
These identities use neither the fourteen normalization layers nor
the previously computed dimensions or corner actions of $Z_i$.
\end{prp}
\begin{proof}
Consider the virtual projective classes
\[
 \xi_\Lambda=-4[P_4^+]-4[P_5^+]+7[P_8^+],
 \qquad
 \xi_A=-4[P_4]+3[P_5]+7[P_8].
\]
Multiplying the six displayed columns by their coefficients gives,
on both sides, the composition vector
\[
 t=(7,12,0,0,0,10,0,15,-5,2)^t.
\]
Its entries at labels $4$ and $5$ are zero.  Therefore its entire
ordinary Grothendieck class is supported on the eight actually
matched simples, and exactness gives
\[
 G_*\iota_\Lambda(\xi_\Lambda)=\iota_A(\xi_A).
\]
Lemma~\ref{limits:virtual-projective-adjunction} applies.  Evaluating
at $S_4$ and $S_5$ yields
\[
 -4\dim_k\operatorname{Hom}_\Lambda(P_4^+,Z_i)
 -4\dim_k\operatorname{Hom}_\Lambda(P_5^+,Z_i)
 +7h_i
 =-8\delta_{i4}+3\delta_{i5}.
\]
Here the factor $2$ at label $4$ is
$\dim_k\operatorname{End}_A(S_4)=2$, whereas
$\dim_k\operatorname{End}_A(S_5)=1$.  In the basic heart algebra,
\[
 \dim_k\operatorname{Hom}_\Lambda(P_4^+,Z_i)
 +\dim_k\operatorname{Hom}_\Lambda(P_5^+,Z_i)
 =\dim_k Z_i(f_4+f_5)=\dim_kV_i.
\]
This proves the two integer identities.  Reducing them modulo $7$
gives $\dim_kV_4\equiv2$ and $\dim_kV_5\equiv1$.
Equation~\eqref{limits:stable-k0-seven} now identifies the classes
with $[U_4]$ and $[U_5]$, respectively.
\end{proof}

\begin{rmk}
The argument passes through ordinary Grothendieck groups of exact
functors and uses injectivity of the Cartan map on virtual projectives.
It does not restrict a global stable class.  The two corner classes
are therefore determined by the outside simple matches and the stated Cartan data, independently of the eight
stable-Hom values.
\end{rmk}

\subsection{Recognition from six Hom values}

\begin{prp}\label{held-short:stable-hom}
For the prescribed stable tails, the Hom dimensions in $D_{\mathrm{sg}}(B)$ are
\[
\begin{array}{c|c|c}
 &\text{space}&\dim_k\\\hline
 1&\Hom(L_4,C_5)&2\\
 2&\Hom(C_5,L_4)&2\\
 3&\Hom(L_5,C_5)&1\\
 4&\Hom(C_5,L_5)&0\\
 5&\Hom(C_4,L_4)&2\\
 6&\Hom(C_4,L_5)&2
\end{array}
\]
Consequently $V_i\cong\Omega_D^2U_i$ and
$Z_i\cong c_f(\Omega_D^2U_i)$ for $i=4,5$.
\end{prp}

\begin{proof}
Corollary~\ref{green:actual-identification} and
Lemma~\ref{opposite:actual-cyclic-line} identify the fifth tail.
Corollary~\ref{green:actual-vanishing} and
Theorem~\ref{opposite:actual-one} give its values with $C_5$.
Theorem~\ref{cyclic24:actual-recognition} identifies the fourth tail
with its polynomial model and gives both its values with $C_5$.
Theorems~\ref{c426:actual-reverse-fourth}
and~\ref{corner26:actual-fourth-fifth-hom} give the last two
values using the actual seventh quotient of $C_4$.

By Proposition~\ref{limits:simple-hom-interface}, the last value
and the fourth give $\soc V_5=U_4$, and the third gives multiplicity
one in its $U_5$-head. The modules $V_i$ are projective-free because
$c_f$ takes projectives to projectives and $Z_i=c_f(V_i)$ is
projective-free. The stable endomorphism fields of $V_4,V_5$
are $K,k$ by Lemma~\ref{completion:stable-intermediate-extension}
and the specified stable equivalence. The simple socle embeds $V_5$
in $eD$, and projective-freeness places it in $\rad(eD)$, of
dimension $12$. Proposition~\ref{limits:actual-corner-classes}
gives $\dim_k V_5\equiv1\pmod7$. Hence $\dim_kV_5=8$, and
Lemma~\ref{corner21:minimal-eight-recognition} gives
$V_5\cong\Omega_D^2U_5$.

The corner modules are stably orthogonal in both directions by
the same full faithfulness and the distinct simple sources.
The first two Hom values give the $U_5$-head and $U_5$-socle
multiplicities of $V_4$, and the fifth gives its $U_4$-socle
multiplicity. Theorem~\ref{corner26:one-socle-recognition} gives
$V_4\cong\Omega_D^2U_4$. Intermediate extension gives the
formula for $Z_i$.
\end{proof}

\section{Polynomial recognition of the stable tails}
\label{sec:direct-identification}
% BEGIN sections/corner_one_entry.tex
\subsection{A recognition criterion with one head multiplicity}

Retain the right-module algebra $D$, its generators $u,x,y$, and
$K=k[\delta]/(\delta^2-3)$ introduced above.
Put $w=xy$, $t=yx$, $p=xyx$, $q=yxy$, $s=u^2=w^2$, and $r=t^2$.
For a module $V$, write
\[
 E=Ve,\qquad F=Vf,\qquad
 X(v)=vx,\quad Y(a)=ay,\quad U(v)=vu.
\]
Here $E$ is a right $K$-space, $F$ is a $k$-space, and $U$ is
$\sigma$-semilinear. The radical at $f$ is generated by $y$.
Consequently $\operatorname{soc}(V)f=\ker Y$, whereas
$\operatorname{rad}(V)f=\operatorname{im}X$.

\begin{lem}\label{corner21:minimal-eight-recognition}
Let $V$ be a projective-free right $D$-module such that
\[
 \dim_kV=8,\qquad
 \dim_k\operatorname{Hom}_D(V,S_f)=1,\qquad
 \operatorname{Hom}_D(S_f,V)=0,\qquad
 \underline{\operatorname{End}}_D(V)\cong k.
\]
Then $V\cong N_f=\Omega_D^2S_f$.
In particular, neither of the $e$-head and $e$-socle multiplicities
needs to be assumed in this statement.
\end{lem}

\begin{proof}
The stable endomorphism field and projective-freeness imply that
$V$ is indecomposable. Lemma~\ref{lem:structural-socle-annihilation}
gives $VJ^4=0$, so $U^2=0$.
The map $Y$ is injective, and $\operatorname{rank}X=\dim_kF-1$.
Since $\dim_kE$ is even, the dimension eight and the injection $Y$
leave only $(\dim_kE,\dim_kF)=(6,2)$ or $(4,4)$.
In the latter case $Y$ is an isomorphism of $k$-spaces. The relation
$y\delta x=0$ would then give $X=0$, contradicting
$\operatorname{rank}X=3$. Thus the vertex dimensions are $(6,2)$,
and $\operatorname{rank}X=1$.

Write $T(a)=ayx$ on $F$. It has square zero. We first show that
$T\ne0$. Suppose $T=0$, and put
\[
 H=\{v\in E:vKx=0\},\qquad S=\operatorname{soc}(V)e.
\]
The nonzero map $X$ has one-dimensional image. The trace pairing
identifies it with a nonzero $K$-linear functional followed by
$\ell$, so $\dim_KH=2$. Equivalently, its two $k$-linear forms
$X(v)$ and $X(v\delta)$ are independent: a dependence would give
a square root of $3$ in $k$.
The relations $ux=yu=y\delta x=0$, together with $U^2=0$ and
$T=0$, give
\[
 U(E)\subseteq S,\qquad Y(F)K\subseteq S\subseteq H.
\]
Hence $\dim_KS$ is either one or two.

If $\dim_KS=1$, then $Y:F\to S$ is a $k$-linear isomorphism.
Choose $0\ne c\in\operatorname{im}X$, and write $s_0=Y(c)$.
There are $h_0\in H$ and $h_1\notin H$ such that
\[
 h_0u=s_0,\quad h_0Kx=0,\quad
 h_1a x=\ell(a)c\ (a\in K),\quad h_1u=0.
\]
Indeed, $H\cap\ker U=S$ forces $U|_H\ne0$; after choosing
$h_0$, subtracting a suitable multiple of it from $h_1$ makes
$h_1u=0$. Choose $a_0\in F$ with $Y(a_0)=s_0\delta$.
These formulas identify $V$ with the following submodule of $R_e$:
\[
 V'=uK+wK+sK+Kp\subset R_e,
 \qquad (h_0,h_1,s_0,c,a_0)\longmapsto(u,w,s,p,\delta p).
\]
The homomorphism sending $w$ to $s\delta$ and killing $u,s,Kp$
is a nonzero square-zero endomorphism. It does not factor through
a projective. To see this without a dimension calculation, every
such factorization extends across $V'\hookrightarrow R_e$.
A map $R_e\to V'$ is determined by
$u a+w b+s c$, and its restriction sends
\[
 u\longmapsto s\sigma(a),\qquad
 w\longmapsto s\ell(b),\qquad Kp\longmapsto0.
\]
It cannot send $w$ to $s\delta$. Thus the stable endomorphism
ring has a nonzero nilpotent, contradicting its being $k$.

Suppose instead that $\dim_KS=2$. The socle of an indecomposable
nonsimple module lies in its radical. Since $U(E)+Y(F)K\subseteq S$,
we get $(VJ)e=S$ and may choose an $e$-head generator $h$ such that
\[
 h a x=\ell(a)c\quad(a\in K).
\]
Put $s_1=hu$ and $s_2=cy$. These two vectors are $K$-independent.
Indeed, if $s_1\in Ks_2$, then either a complementary simple
summand of $S$ splits off, or a complement $a_0$ of $c$ in $F$
has $a_0y\notin Ks_2$ and the two submodules generated by $h$
and $a_0$ give a direct-sum decomposition. Both contradict
indecomposability.
Write $a_0y=\alpha s_1+\beta s_2$. The module embeds in
$R_e^{\oplus2}$ by
\[
 h\longmapsto(u,w),\quad
 s_1\longmapsto(s,0),\quad s_2\longmapsto(0,s),\quad
 c\longmapsto(0,p),\quad a_0\longmapsto(\alpha p,\beta p).
\]
The formulas on $K,u,x,y$ verify this embedding directly; injectivity
on $F$ follows from injectivity of $Y$.
Now the map sending $h$ to $s_2\delta$ and killing $F$ and $S$
is a square-zero endomorphism which does not factor through
a projective. A factorization extends across the displayed embedding,
and a map $R_e^{\oplus2}\to V$ is determined by two elements of
$Ve=hK+S$. Its value on $(u,w)$ belongs to
\[
 s_1K+s_2k,
\]
since $h a u=s_1\sigma(a)$ and $h b w=s_2\ell(b)$.
This excludes the value $s_2\delta$. Again the stable endomorphism
ring would have a nonzero nilpotent. This proves $T\ne0$.

Consequently $T$ has rank one. Choose a basis $a,c$ of $F$ with
$at=c$ and $ct=0$. Put $b=ay$ and $d=cy$.
The relations give
\[
 b\alpha x=\ell(\alpha)c,\qquad dKx=0,
 \qquad bK u=dK u=0.
\]
The two $K$-lines $bK,dK$ are independent: multiplying a putative
relation by all elements of $Kx$ and using the nondegenerate trace
pairing first eliminates its $b$-coefficient.
Choose a complementary $K$-generator $h$ of $E$ and change it
by an element of $bK$ so that $hKx=0$.
Then $hu\in hK+dK$. The identity $U^2=0$ forces its $h$-coefficient
to vanish, so $hu\in dK$. This value is nonzero, since otherwise
$hK$ would be a simple direct summand. It follows that
\[
 \operatorname{top}V=S_e\oplus S_f,
 \qquad \operatorname{soc}V=S_e.
\]
Theorem~\ref{thm:structural-eight-rigidity} now gives $V\cong N_f$.
\end{proof}

\begin{prp}\label{corner21:either-entry-recognition}
Let $V$ be a projective-free right $D$-module such that
\[
 \begin{gathered}
 [V]=[S_f]\text{ in }K_0(\underline{\operatorname{mod}}\text{-}D),
 \qquad \underline{\operatorname{End}}_D(V)\cong k,\\
 \dim_k\operatorname{Hom}_D(V,S_f)=1,
 \qquad \operatorname{Hom}_D(S_f,V)=0.
 \end{gathered}
\]
Then the following statements are equivalent:
\begin{enumerate}
\item $V\cong N_f$;
\item $\dim_k\operatorname{Hom}_D(V,S_e)=2$;
\item $\dim_k\operatorname{Hom}_D(S_e,V)=2$.
\end{enumerate}
Thus either of the two remaining $e$-entries determines the other.
\end{prp}

\begin{proof}
The first statement implies the other two by
Proposition~\ref{corner:syzygies}. The stable class is equivalent to
$\dim_kV\equiv1\pmod7$.

Suppose the second statement holds. Since
$\dim_k\operatorname{End}(S_e)=2$, the projective cover of $V$ is
$R_e\oplus R_f$. Projective-freeness gives $V\operatorname{soc}D=0$.
For every $v\in V$, the element $vp$ belongs to $Vf$ and
\[
 (vp)y=vs=0.
\]
The radical of $fD$ is generated by $y$, so $Vp\subseteq
\operatorname{soc}(V)f=0$. The cover therefore factors through
\[
 P_0=
 \bigl(R_e/(Kp\oplus Ks)\bigr)\oplus(R_f/kr),
 \qquad \dim_kP_0=16.
\]
Multiplication by $y$ is injective on $P_0f$. On its first summand
it sends $Kx$ injectively to $Kw$; on its second it sends the
independent vectors $f,t$ to $y,q$. Hence $P_0$ contains no
submodule isomorphic to $S_f$.
The head of $V$ has dimension three. Its dimension is therefore
either $8$ or $15$. Dimension $15$ would make the kernel of
$P_0\twoheadrightarrow V$ one-dimensional, necessarily $S_f$,
contrary to the preceding observation. Thus $\dim_kV=8$.
Lemma~\ref{corner21:minimal-eight-recognition} applies.

Suppose the third statement holds instead. Together with the known
$f$-socle vanishing, it gives $\operatorname{soc}V=S_e$.
The injective envelope is $R_e$. Indecomposability and
projective-freeness place $V$ inside $\operatorname{rad}R_e$;
thus $2\le\dim_kV\le12$. Its congruence forces dimension eight.
Apply Lemma~\ref{corner21:minimal-eight-recognition} again.
\end{proof}

The tests apply to the actual corner of
Proposition~\ref{corner:actual-local-source}; the following sections
supply the stable Hom values for the specified image modules.

% END sections/corner_one_entry.tex

\subsection{A direct calculation from the canonical terminal quotients}

Write $\mathcal S=D_{\mathrm{sg}}(B)$ and use $[1]=\Omega_B^{-1}$.
If $C$ is a bounded complex whose strictly negative terms are projective
and whose positive terms vanish, the inclusion of complexes
$C^0[0]\hookrightarrow C$ induces an isomorphism in $\mathcal S$.
Indeed, its quotient is the negative brutal truncation, a bounded
complex of projectives.  Thus, for the
canonical objects at labels $4,5$, put
\[
 Q_j=C_j^0;\qquad C_j\cong Q_j\quad\text{in }\mathcal S.
\]
Section~\ref{app:certificates} gives $\dim_kQ_4=484$ and
$\dim_kQ_5=160$ by the graded recurrence.

\begin{prp}\label{direct:cone-hom-one-syzygy}
Let $B$ be a finite-dimensional symmetric algebra over $k$.  Let
$L=[U\xrightarrow{d}G]$ be in degrees $-1,0$, and let $Q$ be a
finite-dimensional $B$-module.  Define maps in the stable module category
\[
 \begin{aligned}
 a&:\underline{\operatorname{Hom}}_B(G,Q)
        \longrightarrow\underline{\operatorname{Hom}}_B(U,Q),
        &&h\longmapsto hd,\\
 b&:\underline{\operatorname{Hom}}_B(Q,U)
        \longrightarrow\underline{\operatorname{Hom}}_B(Q,G),
        &&h\longmapsto dh,\\
 c&:\underline{\operatorname{Hom}}_B(\Omega_BQ,U)
        \longrightarrow\underline{\operatorname{Hom}}_B(\Omega_BQ,G),
        &&h\longmapsto dh.
 \end{aligned}
\]
There are natural short exact sequences
\[
 0\longrightarrow\mathbb D\ker b
 \longrightarrow\operatorname{Hom}_{\mathcal S}(L,Q)
 \longrightarrow\ker a\longrightarrow0
\]
and
\[
 0\longrightarrow\operatorname{coker}b
 \longrightarrow\operatorname{Hom}_{\mathcal S}(Q,L)
 \longrightarrow\ker c\longrightarrow0,
 \qquad \mathbb D=\operatorname{Hom}_k(-,k).
\]
In particular, both directions are determined by ordinary stable Hom
spaces and one syzygy of $Q$.
\end{prp}
\begin{proof}
Apply both Hom functors to the triangle
$U\xrightarrow dG\to L\to U[1]$. Contravariant Hom gives
\[
 0\to\operatorname{coker}a_1\to
 \operatorname{Hom}_{\mathcal S}(L,Q)\to\ker a\to0,
\]
where $a_1$ is precomposition with $d[1]$ on
$\operatorname{Hom}_{\mathcal S}(G[1],Q)$.
Tate duality for a symmetric algebra is natural and has Serre functor
$[-1]$; see \cite[\S2, (2.1)--(2.3)]{Linckelmann2013Tate}. Hence
\[
 \mathbb D\operatorname{Hom}_{\mathcal S}(G[1],Q)
    \cong\underline{\operatorname{Hom}}_B(Q,G),\qquad
 \mathbb D\operatorname{Hom}_{\mathcal S}(U[1],Q)
    \cong\underline{\operatorname{Hom}}_B(Q,U).
\]
Under these isomorphisms $\mathbb D a_1$ is $b$.
Thus $\operatorname{coker}a_1\cong\mathbb D\ker b$.
Covariant Hom gives the second exact sequence with last term the
kernel of
$\operatorname{Hom}(Q,U[1])\to\operatorname{Hom}(Q,G[1])$.
The usual syzygy isomorphism identifies this map with $c$.
\end{proof}

Consequently, to prove a pair of prescribed values $h^+,h^-$ it is
necessary and sufficient to show
\[
 \dim\ker a+\dim\ker b=h^+,
 \qquad
 \dim\operatorname{coker}b+\dim\ker c=h^-.
\]
The maps in this statement are induced by the actual differential $d$.
Knowing only the dimensions of its source and target Hom spaces does
not determine these ranks.

\begin{lem}\label{direct:relative-orthogonality}
Let $\mathcal T$ be the full subcategory of $B$-modules whose
composition factors belong to $\{T_1,T_3\}$. For every $W\in\mathcal T$,
$U\in\{M_{90},R_{30}\}$ and $n\in\mathbf Z$, one has
\[
 \operatorname{Hom}_{D_{\mathrm{sg}}(B)}(W,U[n])=0
 =\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(U,W[n]).
\]
\end{lem}
\begin{proof}
On restriction to $C=Q\rtimes E_Q$, both $T_1$ and $T_3$ have only
the character $\chi_{0,0}$: this follows from the induction table
\eqref{cyc:induction-table} and Frobenius reciprocity. In particular,
the involution $h$ acts trivially. The element $h$ is central in $C$.
Consequently $kC$ is the product of its $h$-eigenspace algebras, and
modules in its $+1$ and $-1$ factors have no stable Hom spaces in
any shift. Restriction of $W$ lies in the $+1$ factor. This also
follows directly from the exact idempotent projection $(1-h)/2$,
which kills all its composition factors.

The sources $J_{3,01}$ and $J_{1,31}$ of $M_{90}$ and $R_{30}$ lie
in the $-1$ factor, since $h$ has value $-1$ on their top character
and value $+1$ on $\beta$. Induction is both left and right adjoint
to restriction, and both functors preserve projectives. Their
adjunctions therefore descend to stable categories and commute with
syzygy. The two required vanishing statements now follow from the
two $h$-factors of $kC$.
\end{proof}

This gives a direct reduction of the relative entries occurring in
Proposition~\ref{direct:cone-hom-one-syzygy}. Write $N_{j,r}$ for the
outgoing quotient at step $r$ in the canonical construction of $C_j$,
so that $N_{j,1}=Q_j$. At each of steps $r=1,2,3$, the canonical
cohomology $H^{-r}(C_j)$ belongs to $\mathcal T$, because the allowed
labels are exactly $1,3$. The defining short exact sequences
\[
 0\to N_{j,r+1}\to K_{j,r}\to H^{-r}(C_j)\to0,
 \qquad
 0\to K_{j,r}\to P_{j,r}\to N_{j,r}\to0
\]
therefore imply, for every $n\in\mathbf Z$ and
$U\in\{M_{90},R_{30}\}$, natural isomorphisms
\[
 \begin{aligned}
 \operatorname{Hom}_{D_{\mathrm{sg}}(B)}(Q_j,U[n])
   &\cong
     \operatorname{Hom}_{D_{\mathrm{sg}}(B)}(N_{j,4}[3],U[n]),\\
 \operatorname{Hom}_{D_{\mathrm{sg}}(B)}(U,Q_j[n])
   &\cong
     \operatorname{Hom}_{D_{\mathrm{sg}}(B)}(U,N_{j,4}[n+3]).
 \end{aligned}
\]
The connecting maps give a composite
$\alpha:N_{j,4}[3]\to Q_j$ which induces these isomorphisms.
Thus the last three canonical steps can be removed from every
relative endpoint space by a character argument alone. This does
not assert that $\alpha$ is an isomorphism in the whole singularity
category. The Green-module endpoints of $a,b,c$ remain unchanged;
the surviving cyclic restrictions and the actual differential maps
are calculated below for $Q_5$. For $Q_4$, the small canonical
quotients and their connecting maps give the values in
Theorems~\ref{c426:actual-reverse-fourth} and
\ref{corner26:actual-fourth-fifth-hom}, followed by the corner
recognition criteria.

\begin{cor}\label{direct:zero-corner-entry}
Suppose
\[
 \underline{\operatorname{Hom}}_B(Q,U)=0,
 \qquad
 \operatorname{Ext}_B^1(Q,U)=0.
\]
Then the natural map $G\to L$ induces an isomorphism
\[
 \underline{\operatorname{Hom}}_B(Q,G)
   \xrightarrow{\ \sim\ }
 \operatorname{Hom}_{\mathcal S}(Q,L).
\]
\end{cor}
\begin{proof}
Both adjacent terms in the covariant long exact sequence vanish.
\end{proof}

For $Q=Q_5$ and $U=R_{30}$, the two hypotheses of
Corollary~\ref{direct:zero-corner-entry} follow from the actual cyclic
restriction proved in Corollary~\ref{poly:actual-five-strings}.
The remaining Green-module vanishing is then established in
Corollary~\ref{green:actual-vanishing}. For the other pairs,
Proposition~\ref{direct:cone-hom-one-syzygy} retains the same three
composition maps $a,b,c$, with
$(U,G)=(M_{90}^{\oplus2},G_{150})$ or $(R_{30},G_{66})$ and
$Q=Q_4,Q_5$.

\subsection{Polynomial models for the fifth object}\label{poly:section}

Put $R=k[x,y]/(x^5,y^5)$, $k=\mathbf F_5$, and let $W=T_6$ be
 the natural two-dimensional $E$-module. Write $\varepsilon=\det W=T_2$.
The projective cover of $T_5=W\otimes\varepsilon=W^*$ is
$P_5=R\otimes T_5$. Give $x,y$ degree one and its
standard top generators $u,v$ degree zero. The relation
$r=xv-yu$ spans a copy of $T_1$ in degree one.

Define the following graded $B$-modules:
\[
 \begin{aligned}
 N&=P_5/R\langle r,\ x^3u-y^3v,\ x^2yu,\ xy^2v\rangle,\\
 M&=P_5/R\langle r,\ x^3u+y^3v,\ xy^2u\rangle.
 \end{aligned}
\]
The notation denotes the submodule generated by the displayed
relations. These submodules are $E$-stable, as the proof below also shows.

\begin{prp}\label{poly:small-models}
The modules $N,M$ have the following graded layers and socles:
\[
 \begin{array}{c|ccccc|c}
 &0&1&2&3&4&\operatorname{soc}\\\hline
 N&T_5&T_8&T_9&T_4&0&T_4\\
 M&T_5&T_8&T_9&T_7&T_5&T_5
 \end{array}
\]
In particular, $\dim N=11$, $\dim M=14$, and $\mathfrak m^4N=0$,
where $\mathfrak m=(x,y)$.
\end{prp}
\begin{proof}
Modulo $r$, identify the homogeneous components through degree
three with binary forms of degrees one through four, tensored with
$\varepsilon$, by $u\mapsto X$, $v\mapsto Y$. The degree-four binary
forms split as
\[
 \langle X^4+Y^4,X^2Y^2\rangle\otimes\varepsilon\cong T_4,
 \qquad
 \langle X^4-Y^4,X^3Y,XY^3\rangle\otimes\varepsilon\cong T_7.
\]
For example, the first summand is the $Q_8$-fixed part, and the
second is the sum of its three nontrivial character spaces. The
order-three element permutes the latter spaces. On the first
summand its characteristic polynomial is $t^2+t+1$, so this is
the rational two-dimensional simple, with the stated central weight.
This proves stability of the relation submodules.

For $N$, the quartic relations give $X^4=Y^4$, $X^3Y=XY^3=0$.
Multiplication by $x,y$ kills all degree-five forms, including
$X^5,Y^5$; hence no higher degree remains. Its eleven basis elements
may be arranged as
\[
 (u,xu,x^2u,x^3u),\quad
 (yv,xyv,x^2yv),\quad
 (v,xv,x^2v),\quad (y^2v).
\]
At the quartic level, $X^4=Y^4$ and $X^2Y^2$ form a basis.
For a cubic $aX^3+bX^2Y+cXY^2+dY^3$, its products by $x,y$ are
$aX^4+cX^2Y^2$ and $bX^2Y^2+dY^4$. Thus no nonzero cubic lies
in the socle. In lower degrees the same assertion follows from the
ordinary polynomial multiplication maps. The socle is precisely $T_4$.

For $M$, the surviving quartics have basis $X^4,X^3Y,XY^3$,
with $Y^4=-X^4$ and $X^2Y^2=0$. Their products have basis $X^5,Y^5$,
with $XY^4=-X^5$, $X^4Y=-Y^5$, and the two mixed middle monomials
zero. The truncation relations in $R$ annihilate this final pair.
The product equations show that a linear combination of the three
quartic basis elements killed by both $x,y$ is zero, and the same
check at the cubic level is immediate. Hence the socle is exactly
the degree-four pair. Frobenius acts trivially on the entries of
$W$, so this pair is $W^{(5)}\otimes\varepsilon=T_5$.
The remaining layer identifications are the elementary binary-form
characters $W\otimes\varepsilon=T_5$, $\operatorname{Sym}^2W\otimes\varepsilon=T_8$
and $\operatorname{Sym}^3W\otimes\varepsilon=T_9$.
\end{proof}

\begin{prp}\label{poly:first-two-actual-steps}
For the canonical construction of $C_5$ with
\[
 \pi^+=(0,7,0,13,14,5,3,12,11,4),
\]
its actual outgoing quotients
at steps $14$ and $13$ are respectively $M$ and $N$, up to the
internal grading shifts of their injective hulls.
\end{prp}
\begin{proof}
The graded character of $P_5$ is
\[
\begin{array}{c|l@{\qquad}c|l}
d&(P_5)_d&d&(P_5)_d\\\hline
0&T_5&5&T_3+2T_8\\
1&T_1+T_8&6&T_6+T_9\\
2&T_6+T_9&7&T_2+T_7\\
3&T_4+2T_7&8&T_5\\
4&T_5+2T_{10}&&
\end{array}
\]
This follows by multiplying the monomial character of $R_d$ by
$T_5$; the pairing $R_d\otimes R_{8-d}\to R_8\cong k$ gives the
upper-degree entries. Consequently
\[
 [P_5]=(1,1,1,1,3,2,3,3,2,2)^t.
\]
At step $14$, the incoming submodule is $\operatorname{soc}P_5=T_5$,
and the allowed labels are all labels except $5$. Set
$K=\ker(P_5\to M)$. It contains the socle, and
$[K/\operatorname{soc}P_5]$ contains no $T_5$, since $M$ contains
exactly two copies of $T_5$. On the other hand, $M$ has socle $T_5$,
so it contains no nonzero submodule all of whose factors are allowed.
It follows that $K/\operatorname{soc}P_5$ is precisely the maximal
allowed submodule in the canonical construction. The first quotient
is therefore $M$.

The graded injective hull of $M$ is $P_5$ with its top in degree
$-4$, because the socle of $M$ is a single $T_5$ in degree $4$.
Relative to the grading of this projective, the incoming copy of $M$
is concentrated in degrees $4,\ldots,8$. It is therefore contained
in $\ker(P_5\to N)$, since $N$ vanishes in these degrees. The
composition vector of the intervening quotient is
\[
 [P_5]-[N]-[M]=(1,1,1,0,0,2,2,1,0,2)^t.
\]
It is supported on the labels allowed at step $13$, namely all
labels except $4,5$. The quotient $N$ has socle $T_4$, hence no
nonzero allowed submodule. Maximality again proves the asserted
actual quotient, without specifying an embedding matrix.
\end{proof}

\subsection{An equivariant complete-intersection calculation}

For an $E$-equivariant $R$-module $V$ annihilated by $\mathfrak m^4$,
let $H^b_K(V)$ denote the cohomology of the cochain Koszul complex
\[
 V\longrightarrow V\otimes W^*\longrightarrow V\otimes\det(W)^*.
\]

\begin{lem}\label{poly:equivariant-tate}
As classes of $E$-modules, for every $n\ge0$ one has
\[
 [\operatorname{Ext}_R^n(k,V)]
 =\sum_{2a+b=n}[H_K^b(V)\otimes\operatorname{Sym}^a(W^*)].
\]
The equality does not assert that a chosen unfiltered cochain model
has a diagonal $E$-action on these summands.
\end{lem}
\begin{proof}
Tensor the two one-variable periodic free resolutions. In divided-power
notation this resolution is
\[
 T=R\otimes\Lambda(e_x,e_y)\otimes\Gamma(t_x,t_y),\quad
 de_x=x,\quad de_y=y,\quad dt_x=x^4e_x,\quad dt_y=y^4e_y.
\]
The homological degrees of $e,t$ are $1,2$, and their internal degrees
are $1,5$. Exactness follows from the one-variable resolutions and
tensoring over the field.

Here the action of $E$ needs some care. For $v=ax+by$, lift the
corresponding even generator by
\[
 t_v=a^5t_x+b^5t_y+q_v e_xe_y,
\]
where the cubic polynomial $q_v$ is determined by
\[
 v^4(ae_x+be_y)-a^5x^4e_x-b^5y^4e_y
       =q_v(xe_y-ye_x).
\]
The left-hand side is a Koszul cycle over $k[x,y]$, because
$v^5=a^5x^5+b^5y^5$. Existence and uniqueness of $q_v$ follow from
the polynomial Koszul relation. These formulas commute with the
differential and, by that uniqueness, with composition of linear
substitutions. They extend to the divided-power algebra; products
of two correction terms vanish, since $(e_xe_y)^2=0$.

Filter by the number of even divided-power generators. The action
is filtered and its associated graded has even generators $W^{(5)}$.
Over the chosen field this is $W$. On applying $\operatorname{Hom}_R(-,V)$,
the terms $x^4,y^4$ in the differential vanish. The underlying
cochain complex is consequently a direct sum of shifted Koszul
complexes, one for each divided-power monomial. Its filtration
has no differential between different such levels. The associated
graded cohomology therefore has terms
$H_K^b(V)\otimes(\Gamma^aW^{(5)})^*
=H_K^b(V)\otimes\operatorname{Sym}^a(W^*)$.
Additivity gives the equality of $E$-classes. Since $|E|$ is prime
to $5$, all $E$-modules are semisimple, so these classes determine
their multiplicities.
\end{proof}

For $N$ one has
\[
 H_K^0(N)=T_4,\qquad H_K^1(N)=T_2\oplus T_8,\qquad H_K^2(N)=T_6.
\]
The first and third identities are the socle and
$(N/\mathfrak mN)\otimes\varepsilon$. The second follows by the Euler
identity for the three-term Koszul complex. For example the needed
tensor identities are
\[
 T_4T_5=T_9,\quad T_5^2=T_2+T_7,\quad
 T_8T_5=T_5+T_{10},\quad T_9T_5=T_3+2T_8.
\]
They follow from the rational characters of $E=C_4*\mathrm{SL}_2(3)$.
Using additionally $\operatorname{Sym}^2T_5=T_7$ and
$\operatorname{Sym}^3T_5=T_9$, the first six Ext characters are
\[
\begin{array}{c|l}
n&\operatorname{Ext}_R^n(k,N)\\\hline
1&T_2+T_8\\
2&T_6+T_9\\
3&T_5+T_6+T_{10}\\
4&T_1+3T_8\\
5&T_2+T_4+2T_7+T_8\\
6&3T_5+2T_{10}.
\end{array}
\]

\subsection{The actual quotients at steps twelve and eleven}

We first identify the two canonical quotients through the Koszul
action, then give their equivariant polynomial presentations.
The required ranks follow from explicit connecting maps, rather
than from the character formula in Lemma~\ref{poly:equivariant-tate}.

\begin{prp}\label{poly:actual-twelve-eleven}
Write $V=\Omega_B^{-1}N$ with the internal grading fixed by the
canonical injective hull. Its socle is $T_2\oplus T_8$. Let
$N'=V/T_2$, where the copy of $T_2$ is its unique socle summand of
that type. Then the actual canonical quotients satisfy
\[
 N_{5,12}=N',\qquad
 N_{5,11}=(\Omega_B^{-1}N')/T_1.
\]
Here $\operatorname{soc}N'=T_8$ and
$\operatorname{soc}(\Omega_B^{-1}N')=T_1\oplus T_9$.
In particular their dimensions are $38$ and $36$, and the actual
canonical cohomology in degrees $-12,-11$ is $T_2,T_1$, respectively.
\end{prp}
\begin{proof}
The class of the inclusion $T_2\to\Omega_B^{-1}N$ is the copy of
$T_2$ in $\operatorname{Ext}_R^1(k,N)$. It has the explicit Koszul
representative $\kappa=(u,v)$: the cocycle equation is exactly
$xv-yu=0$. Let $\iota_x,\iota_y$ be the exterior contractions,
and let $\partial_{t_x},\partial_{t_y}$ lower the corresponding
divided-power exponent. The degree-minus-one operators
\[
 s_x=\iota_x-x^3e_x\partial_{t_x},\qquad
 s_y=\iota_y-y^3e_y\partial_{t_y}
\]
anticommute with the Tate differential and represent the two
exterior degree-one Ext classes. For example, the anticommutator
of $\iota_x$ with the differential is $x^4\partial_{t_x}$, which
is cancelled by the second term of $s_x$.
The cocycles $\kappa s_x,\kappa s_y$ have Koszul degree-two
components $v,-u$, respectively. They may also have even-generator
components; the argument uses their images under the filtration
quotient
\[
 \operatorname{Ext}_R^2(k,N)\longrightarrow
 H_K^2(N)=(N/\mathfrak mN)\otimes\varepsilon=T_6.
\]
Those two images form a basis. Thus the Yoneda connecting map
\[
 \operatorname{Ext}_R^1(k,T_2)=T_6
       \longrightarrow\operatorname{Ext}_R^2(k,N)=T_6\oplus T_9
\]
is injective. Since it is $E$-equivariant, it is an isomorphism
onto the unique $T_6$ summand.

Apply $\operatorname{Hom}_R(k,-)$ to $0\to T_2\to V\to N'\to0$.
The preceding map implies $\operatorname{soc}N'=T_8$. At canonical
step $12$ the only forbidden labels are $4,5,8$. Thus $N'$ has no
nonzero allowed submodule, and $T_2$ is exactly the maximal allowed
submodule of $V$. This identifies the actual quotient at step $12$.

For the next socle, the same long exact sequence gives
\[
 0\to T_9\to\operatorname{Ext}_R^1(k,N')
 \to\ker\bigl(\operatorname{Ext}_R^2(k,T_2)
        \longrightarrow\operatorname{Ext}_R^3(k,N)\bigr)\to0.
\]
The domain of the displayed map is $T_6\oplus T_1$. The $T_6$
summand consists of the even degree-two polynomial operators on
$T_2$. Their action on $\kappa$ is injective. Indeed lowering a
single divided-power exponent gives chain maps
$\partial_{t_x},\partial_{t_y}:T_{m+2}\to T_m$; these commute with the
differential and represent those polynomial operators. On
$\operatorname{Hom}_R(T,N)$ they place the nonzero class $\kappa$
in the two independent even-generator coordinates. Their span is
$T_2\otimes W^*=T_6$. This proves the required injectivity without
an inference from endpoint dimensions. The $T_1$ summand maps to
zero since $\operatorname{Ext}_R^3(k,N)=T_5\oplus T_6\oplus T_{10}$
has no $T_1$ constituent. Semisimplicity over $E$ now gives
\[
 \operatorname{Ext}_R^1(k,N')=T_9\oplus T_1.
\]

Set $U=\Omega_B^{-1}N'$. After quotienting its copy of $T_1$, any
new socle constituent is a constituent of
$\operatorname{Ext}_R^1(k,T_1)=T_5$, while the remaining old socle
is $T_9$. Both labels $5,9$ are forbidden at canonical step $11$.
Thus $T_1$ is precisely the maximal allowed submodule of $U$.
This proves the second actual identification.
Finally $\dim V=50-11=39$, $\dim N'=38$, its injective hull is
$P_8$ of dimension $75$, and $\dim(U/T_1)=75-38-1=36$.
\end{proof}

\paragraph{Equivariant polynomial presentations.}
The preceding identifications have the following explicit
presentations, which retain the relevant extension data.

\begin{prp}\label{poly:explicit-twelve-eleven}
Let $a=x^3u=y^3v$ and $b=x^2yv$ be the socle basis of $N$.
Use the same letters for the top basis of its injective hull
$P_4=R\otimes T_4$, after adjusting the internal grading. Put
\[
 z=(x^4+y^4)a+x^2y^2b.
\]
Then the actual step-$12$ quotient is $N'=P_4/Rz$.

Let $S$ be the space of homogeneous quadratic $R$-linear maps
$P_4\to R$ annihilating $z$. It has basis
\[
 s_1=(x^2,-y^2),\qquad s_2=(y^2,-x^2),\qquad s_3=(xy,0),
\]
and $S\cong T_8$. Identify $P_8$ with $R\otimes S^*$, using the
dual of this basis. Then
\[
 \Phi=\begin{pmatrix}x^2&-y^2\\y^2&-x^2\\xy&0\end{pmatrix}
 :P_4\longrightarrow P_8
\]
is equivariant, has kernel $Rz$, and identifies $N'$ with its
injective hull submodule. Set
\[
 w=\begin{pmatrix}2xy^3\\3x^3y\\x^4-y^4\end{pmatrix}.
\]
This vector spans a copy of $T_1$ in $(P_8)_4$, and its nonzero
class in $\operatorname{coker}\Phi$ is the $T_1$ socle summand.
Consequently the actual step-$11$ quotient has the equivariant
presentation
\begin{equation}\label{poly:step-eleven-presentation}
 N_{5,11}=\operatorname{coker}\Psi,\qquad
 \Psi=\begin{pmatrix}
 x^2&-y^2&2xy^3\\
 y^2&-x^2&3x^3y\\
 xy&0&x^4-y^4
 \end{pmatrix},
\end{equation}
where the first pair of generators forms $T_4$ in internal degree
$2$, and the third has type $T_1$ and internal degree $4$.
\end{prp}
\begin{proof}
The injective-hull embedding $N\to P_4$ is
\[
 u\longmapsto xy^4a+x^3y^2b=xz,
 \qquad
 v\longmapsto x^4ya+x^2y^3b=yz.
\]
It is the graded Frobenius embedding, using the coefficient of
$x^4y^4$ as the invariant form of $R$ and projection onto the
socle of $N$. Alternatively its equivariance follows directly
from the defining polynomial relations. It maps the socle basis
to $x^4y^4a,x^4y^4b$, so is injective. The vector $z$ has type
$T_2$ and is not in the image, by its degree. Thus $Rz$ is the
extension of this image by the unique socle $T_2$ in its quotient,
which proves the presentation of $N'$.

Solving the quadratic identity $p(x^4+y^4)+qx^2y^2=0$ in $R$
gives exactly the three displayed rows: if
$p=\alpha x^2+\beta xy+\gamma y^2$ and
$q=\delta x^2+\mu xy+\nu y^2$, the equations are
$\gamma+\delta=0$, $\mu=0$, $\alpha+\nu=0$.
This solution space is intrinsically
$E$-stable. Its quaternion weights are the three nontrivial
characters, and its central weight is $1$, so it is $T_8$.
Evaluation into $R\otimes S^*$ is therefore the equivariant map
$\Phi$. It annihilates $z$.

The class of $x^3y^3a$ is a nonzero socle element of $N'$:
its products by $x,y$ are in $Rz$, while in degree six the
coefficient of $x^3y^3a$ does not occur in $Rz$.
Its image under $\Phi$ is $(0,0,x^4y^4)^t$, which is nonzero.
Since the socle of $N'$ is the simple $T_8$, the induced map
$N'\to P_8$ is injective. Its image is essential, so this is its
injective hull and $\ker\Phi=Rz$.

For completeness, the invariance of $w$ may be checked on the
standard generators of $E$ acting on $W$ as
\[
 i=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 j=\begin{pmatrix}2&0\\0&3\end{pmatrix},\quad
 c=\begin{pmatrix}3&2\\1&1\end{pmatrix},\quad z_E=2I.
\]
On the socle basis $a,b$, the generator $c$ acts as
$\left(\begin{smallmatrix}2&2\\4&2\end{smallmatrix}\right)$;
on $S$ it acts as
$\left(\begin{smallmatrix}4&4&2\\1&1&2\\3&2&0\end{smallmatrix}\right)$.
The action on $S^*$ is the inverse transpose. Substitution into
$w$ proves invariance under $c$; invariance under $i,j,z_E$ is
immediate from the quaternion weights and the degree. Moreover
\[
 xw=\Phi\binom{-y^3}{2x^2y},\qquad
 yw=\Phi\binom{x^3}{3xy^2}.
\]
The class of $w$ is nonzero because its last component
$x^4-y^4$ is not divisible by $xy$, whereas the last component
of every element in the image of $\Phi$ is. It is therefore the
unique socle $T_1$ in that cokernel. Quotienting by it is exactly
the canonical step $11$, as already proved in
Proposition~\ref{poly:actual-twelve-eleven}.
\end{proof}

\begin{cor}\label{poly:actual-step-ten-hull}
The actual quotient $N_{5,11}$ has socle $T_9$. Consequently its
injective hull at canonical step $10$ is $P_9$.
\end{cor}
\begin{proof}
Put $N'=N_{5,12}$ and $U=\Omega_B^{-1}N'$. The preceding propositions
give $\operatorname{soc}U=T_1\oplus T_9$ and
$N_{5,11}=U/T_1$. The inclusion $T_1\to U$ has a Tate one-cocycle
representative
\[
 \eta=(\eta_x,\eta_y)
       =(-y^3a+2x^2yb,\ x^3a+3xy^2b),
\]
as follows from the identities for $xw,yw$.
The exterior degree-one class in the $x$ direction is represented
on the Tate resolution by
$s_x=\iota_x-x^3e_x\partial_{t_x}$. The cochain $\eta s_x$ has
components
\[
 (\eta_y,-x^3\eta_x,0)=(\eta_y,x^3y^3a,0)
\]
on $e_xe_y,t_x,t_y$, respectively. It is not a coboundary:
a coboundary has its $t_x$ coordinate in $x^4N'$, whereas
$x^3y^3a\notin x^4N'$. Indeed, in degree six the relation space
$Rz$ has basis
\[
 x^2y^4a+x^4y^2b,\quad x^3y^3b,\quad
 x^4y^2a+x^2y^4b.
\]
Its sum with $x^4(P_4)_2$ still does not contain $x^3y^3a$.

Thus the connecting map
$\operatorname{Ext}_R^1(k,T_1)=T_5\to
\operatorname{Ext}_R^2(k,N')$ is nonzero. It is injective since
$T_5$ is a simple $E$-module. The long exact sequence for
$0\to T_1\to U\to N_{5,11}\to0$ consequently identifies its socle
with $(\operatorname{soc}U)/T_1=T_9$. This gives the asserted hull.
\end{proof}

\subsection{The injective-hull embedding at step ten}

Retain $R=k[x,y]/(x^5,y^5)$ over $k=\mathbf F_5$, and put
$\omega=x^4y^4$. Write $B_{11}=N_{5,11}=\operatorname{coker}\Psi$
for the actual quotient in \eqref{poly:step-eleven-presentation}.
The target of $\Psi$ is $P_8=R\otimes T_8$; write its standard
top basis as $e_1,e_2,e_3$. The first two source generators have
degree two and type $T_4$, and the last has degree four and type
$T_1$. We use the previously proved identity
$\operatorname{soc}B_{11}\cong T_9$.

\begin{prp}\label{step10:explicit-embedding}
Let $S_{11}$ be the space of homogeneous cubic $R$-linear maps
$P_8\to R$ which annihilate $\operatorname{im}\Psi$. A basis is
\[
\begin{aligned}
 \theta_1&=(x^3,-xy^2,y^3),&
 \theta_2&=(-y^3,0,xy^2),\\
 \theta_3&=(0,-x^3,x^2y),&
 \theta_4&=(-x^2y,y^3,x^3).
\end{aligned}
\]
Give $S_{11}$ its natural action on polynomial-valued maps, and
give $R\otimes S_{11}^*$ the dual top action. Then $S_{11}^*\cong T_9$,
and the evaluation map
\[
 \Theta=\begin{pmatrix}
 x^3&-xy^2&y^3\\
 -y^3&0&xy^2\\
 0&-x^3&x^2y\\
 -x^2y&y^3&x^3
 \end{pmatrix}:P_8\longrightarrow P_9=R\otimes S_{11}^*
\]
is equivariant and satisfies
\[
 \ker\Theta=\operatorname{im}\Psi.
\]
Thus it induces the actual injective-hull embedding
$B_{11}\hookrightarrow P_9$, with internal degree shift three.
Writing $t_1,\ldots,t_4$ for the dual top basis of $P_9$, a socle
basis of $B_{11}$ is
\[
 s_1=x^4y e_3,\quad s_2=x^3y^2e_3,\quad
 s_3=x^2y^3e_3,\quad s_4=xy^4e_3,
 \qquad \Theta(s_i)=\omega t_i.
\]
In particular the actual raw quotient at step ten is the
equivariantly presented module
\[
 V_{10}=\Omega_B^{-1}B_{11}=\operatorname{coker}\Theta.
\]
\end{prp}

\begin{proof}
Write an arbitrary cubic row as $(p,q,r)$. Comparing coefficients
in its products with the first two columns of $\Psi$ gives exactly
\[
\begin{aligned}
 p&=\alpha x^3+\beta x^2y+\delta y^3,\\
 q&=\epsilon x^3-\alpha xy^2-\beta y^3,\\
 r&=-\beta x^3-\epsilon x^2y-\delta xy^2+\alpha y^3.
\end{aligned}
\]
Indeed, if all four cubic coefficients of $p$ and $q$ are first
left independent, the equation $y^2p+x^2q=0$ removes their
$xy^2$ and $x^2y$ coefficients, respectively, and identifies the
remaining overlapping coefficients. The equation
$x^2p+y^2q+xyr=0$ then determines all coefficients of $r$.
For the displayed solution, multiplication by the third column
gives zero: the only possible terms are $x^4y^3,x^3y^4$, and
their coefficients are $(2-3+1)\alpha$ and $(2-3+1)\beta$.
This proves the basis assertion and the identity $\Theta\Psi=0$
by polynomial coefficient comparison.

The action on a polynomial-valued row $s$ is
\[
 (g\cdot s)(v)=g_R\bigl(s(g^{-1}v)\bigr),
 \qquad g\in E.
\]
The presentation $\Psi$ is equivariant, so this action preserves
$S_{11}$. Evaluation into $R\otimes S_{11}^*$ is consequently
equivariant; this gives $\Theta$ without any choice of an
intertwining matrix.

The class $s_1=x^4y e_3$ is in the socle of $B_{11}$. Its product
by $x$ is zero, and its product by $y$ belongs to the relation
submodule because
\[
 x^4y^2e_3=x^3y(\Psi e_1)+xy^3(\Psi e_2).
\]
Here $\Psi e_1,\Psi e_2$ denote its first two columns, with the
source basis understood. Direct multiplication gives
$\Theta(s_1)=\omega t_1\ne0$, so $s_1$ is nonzero in $B_{11}$.
The induced map from $B_{11}$ therefore has nonzero restriction
to its already identified simple socle $T_9$. That restriction
is injective. Every nonzero submodule of a finite-length module
meets its socle, hence the whole induced map is injective. This
proves $\ker\Theta=\operatorname{im}\Psi$.

The four displayed elements $s_i$ map to the four independent
elements $\omega t_i$. Their images are killed by $x,y$, so
injectivity shows that the $s_i$ belong to the socle. They form
its basis, because $\dim T_9=4$. The equivariant socle map
identifies $T_9$ with $\omega\otimes S_{11}^*$; the action on
$R_8=k\omega$ is trivial, giving $S_{11}^*\cong T_9$.
Since $R\otimes T_9$ is the indecomposable injective module
$P_9$ and the embedding contains its entire socle, this is the
injective hull. The cokernel is therefore the claimed actual
cosyzygy.
\end{proof}

\paragraph{Explicit action convention.}
Matrices act on column coordinates. On the span of $x,y$ use
\[
 G_W(i)=\begin{pmatrix}0&1\\4&0\end{pmatrix},\quad
 G_W(j)=\begin{pmatrix}2&0\\0&3\end{pmatrix},\quad
 G_W(c)=\begin{pmatrix}3&2\\1&1\end{pmatrix},\quad G_W(z_E)=2I.
\]
Thus $c(x)=3x+y$ and $c(y)=2x+y$. On the basis $e_1,e_2,e_3$
of $T_8$ used above, the top actions are
\[
 G_8(i)=\begin{pmatrix}0&1&0\\1&0&0\\0&0&4\end{pmatrix},\quad
 G_8(j)=\operatorname{diag}(4,4,1),\quad
 G_8(c)=\begin{pmatrix}1&1&4\\4&4&4\\1&4&0\end{pmatrix},\quad
 G_8(z_E)=I.
\]
In the dual evaluation basis $t_1,\ldots,t_4$, the top actions are
\[
\begin{aligned}
G_9(i)&=\begin{pmatrix}0&0&0&1\\0&0&4&0\\0&1&0&0\\4&0&0&0\end{pmatrix},
&G_9(j)&=\operatorname{diag}(3,2,3,2),\\
G_9(c)&=\begin{pmatrix}2&3&2&3\\2&1&1&2\\4&3&2&1\\1&1&1&1\end{pmatrix},
&G_9(z_E)&=2I.
\end{aligned}
\]
These matrices follow by expressing
$g_R(\theta_a)G_8(g)^{-1}$ in the basis $\theta_1,\ldots,\theta_4$
and taking the inverse transpose. Equivalently, they satisfy the
polynomial identities
\[
 \Theta G_8(g)=G_9(g)g_R(\Theta)
 \qquad(g=i,j,c,z_E),
\]
which also permit an entrywise verification of equivariance.

\paragraph{Grading of the raw quotient.}
The presentation gives
\[
 H_{B_{11}}(t)=3+6t+7t^2+8t^3+8t^4+4t^5.
\]
For clarity, this is obtained without a matrix rank calculation.
The already proved exact sequences give
$H_{Rz}(t)=t^4+t^5H_N(t)$, where
$H_N(t)=2+3t+4t^2+2t^3$, and
\[
 H_{B_{11}}(t)=3H_R(t)-t^2\bigl(2H_R(t)-H_{Rz}(t)\bigr)-t^4.
\]
The injective-hull embedding has degree three, so
\[
 H_{V_{10}}(t)=4H_R(t)-t^3H_{B_{11}}(t)
 =4+8t+12t^2+13t^3+14t^4+9t^5+4t^6.
\]
In particular $\dim V_{10}=64$.

\subsection{The actual maximal allowed submodule at step ten}

Retain the explicit presentations of $N$, $A=N_{5,12}$ and
$L=N_{5,11}$, and the cubic evaluation embedding
$L\hookrightarrow P_9$ with matrix $\Theta$.  Put
$V=P_9/L$.  The top of $P_9$ has internal degree zero, so the
embedding of $L$ has degree shift three.  The allowed labels at
step ten are
\[
 \mathcal A_{10}=\{1,2,3,6,7,10\}.
\]
All modules and all coefficient calculations below are over
$\mathbf F_5$.  An isotypic component always means the entire
isotypic component for the semisimple algebra $kE$.

\begin{lem}\label{step10:raw-socle}
The actual raw cosyzygy has
\[
 \operatorname{soc}V=T_2\oplus T_{10}.
\]
Its graded $E$-character, together with that of the embedded copy
of $L$, is given by
\[
\begin{array}{c|c|c}
 d&L_{d-3}&V_d\\\hline
 0&0&T_9\\
 1&0&T_4\oplus2T_7\\
 2&0&2T_5\oplus2T_{10}\\
 3&T_8&2T_1\oplus T_3\oplus3T_8\\
 4&T_6\oplus T_9&3T_6\oplus2T_9\\
 5&T_2\oplus2T_7&T_2\oplus T_4\oplus2T_7\\
 6&2T_5\oplus T_{10}&T_{10}\\
 7&T_3\oplus2T_8&0\\
 8&T_9&0.
\end{array}
\]
In particular the two socle summands occur in degrees five and
six, respectively.
\end{lem}
\begin{proof}
We first determine the socle by the actual connecting maps; a
character subtraction alone would not determine it.  Write
$\kappa\in\operatorname{Ext}_R^1(k,N)$ for the class represented
by $(u,v)$.  In the sequence
$0\to T_2\to\Omega_B^{-1}N\to A\to0$, the connecting maps are
Yoneda multiplication by $\kappa$.

The degree-three map
\[
 T_1\oplus T_8=\operatorname{Ext}_R^3(k,T_2)
 \longrightarrow\operatorname{Ext}_R^4(k,N)
                 =T_1\oplus3T_8
\]
is injective.  Indeed its projection onto
$H_K^2(N)\otimes W^*$ is the previously proved isomorphism on
the two exterior degree-one operators, followed by a single
even divided-power operator.  This projection is an isomorphism
from the four-dimensional domain onto $H_K^2(N)\otimes W^*$.
In degree four,
\[
 \operatorname{Ext}_R^4(k,T_2)=T_8\oplus T_5.
\]
The polynomial $T_8$ maps injectively: the three quadratic
even-operator monomials put the nonzero class $\kappa$ in
independent divided-power coordinates.  The $T_5$ summand is
an even-operator multiple of the exterior degree-two class,
whose product with $\kappa$ was already proved to vanish.
Together with the preceding degree-two calculation, the long
exact sequence therefore gives
\[
 \operatorname{Ext}_R^2(k,A)=T_5\oplus T_{10},\qquad
 \operatorname{Ext}_R^3(k,A)=2T_8\oplus T_5.
\]

Let $\eta\in\operatorname{Ext}_R^1(k,A)$ represent the actual
inclusion $T_1\to\Omega_B^{-1}A$.  The previously displayed
cochain $\eta s_x$ proves that
\[
 \operatorname{Ext}_R^1(k,T_1)=T_5
       \longrightarrow\operatorname{Ext}_R^2(k,A)
\]
is injective.  In the next degree the domain is
$\operatorname{Ext}_R^2(k,T_1)=T_2\oplus T_5$.  The $T_2$
maps to zero by the target character.  The polynomial $T_5$
maps injectively for the following reason.  In the earlier
sequence for $A$, the boundary of $\eta$ is the nonzero
exterior degree-two class in $\operatorname{Ext}_R^2(k,T_2)$.
Its two even-operator multiples are linearly independent in
$\operatorname{Ext}_R^4(k,T_2)$.  Naturality of Yoneda
multiplication proves injectivity before applying that
boundary.  The sequence for
$0\to T_1\to\Omega_B^{-1}A\to L\to0$ consequently yields
\[
 \operatorname{Ext}_R^1(k,L)=T_{10}\oplus T_2.
\]
Since the injective hull of $L$ is the actual $P_9$, this is
$\operatorname{soc}V$.

The graded character of the truncated polynomial
ring $R$ is
\[
 (T_1,T_6,T_7,T_{10},T_3\oplus T_8,T_9,T_7,T_5,T_1).
\]
The presentation $L=\operatorname{coker}[\Phi\mid w]$, together
with the already proved injection $A\hookrightarrow P_8$,
gives its entries in the middle column by subtraction in each
degree.  Subtracting these from $R_d\otimes T_9$ gives the last
column.  Finally $V_6=T_{10}$ is in the socle because $V_7=0$;
the only copy of $T_2$ in the table is in degree five.  These
account for the entire socle just proved.
\end{proof}

\begin{prp}\label{step10:actual-maximal-submodule}
Define a graded subspace $K\subseteq V$ by
\[
 K_d=\begin{cases}
       (V_3)_{T_1},&d=3,\\
       (V_4)_{T_6},&d=4,\\
       (V_5)_{T_2}\oplus(V_5)_{T_7},&d=5,\\
       V_6,&d=6,\\
       0,&\text{otherwise}.
     \end{cases}
\]
Then $K$ is precisely the maximal submodule of $V$ all of whose
composition factors have labels in $\mathcal A_{10}$.  Thus the
actual canonical cohomology at step ten has graded character
\[
 (K_3,K_4,K_5,K_6)
    =(2T_1,\ 3T_6,\ T_2\oplus2T_7,\ T_{10}),
 \qquad \dim K=19.
\]
The actual outgoing quotient is
\[
 N_{5,10}=V/K,\qquad \dim N_{5,10}=45,
\]
with graded character
\[
 (T_9,\ T_4\oplus2T_7,\ 2T_5\oplus2T_{10},\
   T_3\oplus3T_8,\ 2T_9,\ T_4).
\]
\end{prp}
\begin{proof}
Multiplication by $R_1=W=T_6$ and the tensor identities
\[
 W\otimes T_1=T_6,\quad
 W\otimes T_6=T_2\oplus T_7,\quad
 W\otimes T_2=T_5,\quad
 W\otimes T_7=T_5\oplus T_{10}
\]
show that $WK_d\subseteq K_{d+1}$.  Thus $K$ is a $B$-submodule;
its homogeneous factors all have allowed labels.

We prove maximality by excluding an allowed simple from the
socle of $V/K$.  Its socle is graded.  The only degrees in
which an allowed constituent remains are one, two and three,
where the possible labels are respectively $7,10,3$.
Suppose first that a copy of $T_3$ in degree three belongs to
this socle.  Its unique $E$-linear lift to the $T_3$-isotypic
component of $V_3$ has products in $K_4=3T_6$.  But
$W\otimes T_3=T_9$, so these products must be zero.  This
would place a $T_3$ in $\operatorname{soc}V$, contrary to
Lemma~\ref{step10:raw-socle}.

Similarly, a degree-two socle copy of $T_{10}$ would lift to
$V_2$, with products in $K_3=2T_1$.  The identity
\[
 W\otimes T_{10}=T_3\oplus2T_8
\]
forces all these products to vanish.  This would give a
degree-two copy of $T_{10}$ in $\operatorname{soc}V$, whereas
its entire $T_{10}$ socle is already in degree six.  In degree
one the same argument is immediate from $K_2=0$: a socle
$T_7$ in the quotient would already be in $\operatorname{soc}V$.
Thus $V/K$ has no allowed simple submodule.  Every nonzero
finite-length module has a simple submodule, so no larger
allowed submodule than $K$ can exist.  The dimensions and the
quotient character follow from the displayed graded table.
\end{proof}

\begin{prp}\label{step10:four-generators}
In the coordinates of the cubic evaluation matrix $\Theta$,
the maximal allowed submodule $K$ is generated over $R$ by
the following four classes:
\[
 g_1=\begin{pmatrix}3y^3\\2xy^2\\x^2y\\0\end{pmatrix},\quad
 g_2=\begin{pmatrix}3x^2y\\3x^3\\2y^3\\2xy^2\end{pmatrix},\quad
 u=\begin{pmatrix}3x^3y\\x^4+3y^4\\0\\0\end{pmatrix},\quad
 v=\begin{pmatrix}2x^2y^2\\0\\4x^4+4y^4\\0\end{pmatrix}.
\]
Here $g_1,g_2$ span $2T_1$ in degree three, and $u,v$ span
$T_6$ in degree four.  In particular the actual outgoing
quotient has the explicit equivariant presentation
\[
 N_{5,10}=\operatorname{coker}[\Theta\mid g_1\mid g_2\mid u\mid v].
\]
\end{prp}
\begin{proof}
The assertions about the $E$-action follow by substitution.
Here are identities that also fix the action conventions and
make this verification reproducible.  For the standard
generators $i,j,c,z_E$ of $E$, the classes of $g_1,g_2$ are
fixed; the only nonzero discrepancies between the displayed
polynomial representatives are
\[
 ig_1-g_1=\Theta(0,0,2)^t,\qquad
 cg_1-g_1=\Theta(1,1,1)^t.
\]
On $u,v$, the desired action is the natural one on $W$.
The identities for $i,c$ modulo the image of $\Theta$ are
\[
\begin{aligned}
 iu+v&=\Theta(0,3x,0)^t,&
 iv-u&=\Theta(2y,0,0)^t,\\
 cu-3u-v&=\Theta(x+4y,4x+2y,x+3y)^t,&
 cv-2u-v&=\Theta(4y,0,0)^t.
\end{aligned}
\]
The identities $ju=2u$, $jv=3v$, $z_Eu=2u$ and $z_Ev=2v$
hold already for the polynomial representatives.

The classes of $g_1,g_2$ are independent.  Indeed the fourth
component of a constant linear combination of the columns of
$\Theta$ has no $xy^2$ term.  A relation involving $g_2$
therefore has zero coefficient on $g_2$; its remaining fourth
component forces every coefficient on the three columns of
$\Theta$ to be zero, and then the coefficient on $g_1$ is zero.
These classes consequently span $K_3$.

Their four first multiples span $2T_6$ in degree four.  To see
that they are independent, a kernel would be a copy of $W$
and hence would say that a nonzero scalar combination of
$g_1,g_2$ is killed by both $x,y$.  This contradicts the
absence of $T_1$ from $\operatorname{soc}V$.
The coefficient functional on $(P_9)_4$
\[
 \lambda_4(f_1,f_2,f_3,f_4)
     =[x^3y]f_1+[x^2y^2]f_4
\]
vanishes on $(\Theta P_8)_4$ and on those four first multiples,
whereas $\lambda_4(u)=3$.  Thus the additional copy spanned by
$u,v$ is independent and gives all of $K_4=3T_6$.

The quadratic multiples of $g_1,g_2$ span $2T_7$ in degree
five.  For if the map
$\operatorname{Sym}^2(W)\otimes\langle g_1,g_2\rangle\to V_5$
had a nonzero kernel, absolute simplicity of $T_7$ would give
a nonzero scalar combination $g$ of $g_1,g_2$ with
$R_2g=0$.  Then $Wg$ would lie in $\operatorname{soc}V$ and
have type $T_6$, so $Wg=0$; this would in turn put $g$ in the
socle, a contradiction.  The remaining $T_2$ is generated by
\[
 xv-yu=4(x^3y^2,x^4y,xy^4,0)^t.
\]
Its class is nonzero, since the coefficient of $xy^4$ in the
third component is zero on $(\Theta P_8)_5$ and equals four
on this vector.  It has determinant character, so is
independent of the $2T_7$ just obtained.  This gives all of
$K_5$.

Finally $K_6=T_{10}$ is simple.  The cubic multiple $x^3g_1$
is nonzero in $V_6$: the functional
\[
 \lambda_6(f_1,f_2,f_3,f_4)
    =[x^3y^3]f_1+4[x^4y^2]f_2+[x^2y^4]f_4
\]
vanishes on $(\Theta P_8)_6$ and takes the value one on
$x^3g_1$.  The $E$-stable generated submodule therefore
contains all of $K_6$.  These checks prove the asserted
generation in every degree.
\end{proof}

\begin{lem}\label{step10:outgoing-socle}
For the actual quotient $C=N_{5,10}$ of
Proposition~\ref{step10:four-generators}, one has
\[
 \operatorname{soc}C=(T_9)_4\oplus(T_4)_5.
\]
Consequently its next injective hull is $P_9\oplus P_4$,
with the relative internal shifts determined by the displayed
socle degrees.
\end{lem}
\begin{proof}
Write $t_1,t_2,t_3,t_4$ for the four standard top vectors in
the presentation of $C$.  The five cubic defining relations give
\[
\begin{aligned}
 x^2yt_3&=2y^3t_1+3xy^2t_2,\\
 y^3t_4&=xy^2t_1+x^3t_3,\\
 xy^2t_4&=x^2yt_1+x^3t_2+4y^3t_3,\\
 x^2yt_4&=x^3t_1-y^3t_2,\\
 x^3t_4&=2y^3t_1+xy^2t_2.
\end{aligned}
\]
The quartic relations add
\[
 x^4t_2=2x^3yt_1+2y^4t_2,\qquad
 x^4t_3=2x^2y^2t_1+4y^4t_3.
\]
Multiplying the cubic identities in the two orders and using
these two quartic identities yields the following ordered
spanning lists.  Set $\mathcal M_d=(y^d,xy^{d-1},\ldots,x^d)$.
\[
\begin{aligned}
 \mathcal B_3={}&
 \mathcal M_3t_1,\ \mathcal M_3t_2,\
 (y^3,xy^2,x^3)t_3,\\
 \mathcal B_4={}&
 \mathcal M_4t_1,\
 (y^4,x^2y^2)t_2,\ y^4t_3,\\
 \mathcal B_5={}&(xy^4,x^3y^2)t_1.
\end{aligned}
\]
Here commas between grouped lists mean concatenation.  For
example the degree-four reductions include
\[
\begin{aligned}
 xy^3t_2&=(4y^4+3x^4)t_1,&
 x^3yt_2&=2x^2y^2t_1,\\
 xy^3t_3&=2x^3yt_1+3y^4t_2,&
 x^2y^2t_3&=4(y^4+x^4)t_1,\\
 x^3yt_3&=2xy^3t_1+3x^2y^2t_2.
\end{aligned}
\]
Their degree-five multiples, using $x^5=y^5=0$, give
$x^4yt_1=x^2y^3t_1=0$ and reduce every degree-five monomial
to the two displayed vectors.  The already proved graded
dimensions of $C$ in these degrees are $11,8,2$; hence the
spanning lists are bases.

There is no socle in degrees zero and one, because the first
relations have degree three.  In degree two, use the usual
monomial basis $(y^2,xy,x^2)t_j$, $1\leq j\leq4$.
Substitution into the five cubic reductions gives
\[
 \ker(x:C_2\to C_3)
   =k(2y^2t_2+4xyt_3+x^2t_4).
\]
The product by $y$ of the displayed generator is
$x^3t_1+y^3t_2+4xy^2t_3$, which is nonzero in
$\mathcal B_3$.  Thus the common kernel of $x,y$ is zero.

In degree three, the same reductions give
\[
\begin{aligned}
 \ker(x:C_3\to C_4)=\langle
 &3xy^2t_1+x^2yt_2,\
 &x^2yt_1+x^3t_2+y^3t_3,\
 &4x^3t_1+4y^3t_2+xy^2t_3\rangle.
\end{aligned}
\]
Their respective products by $y$ are
\[
 3xy^3t_1+x^2y^2t_2,\qquad
 3x^2y^2t_1+y^4t_3,\qquad
 x^3yt_1+2y^4t_2.
\]
These are independent in $\mathcal B_4$, so again there is no
socle.  Both kernel descriptions can be checked by comparing
coefficients in the displayed bases: no choice of a matrix
rank is involved.

For degree four, write an element as
$\sum_{r=1}^8\alpha_rb_r$, where $\mathcal B_4=(b_1,\ldots,b_8)$,
and put $a=xy^4t_1$, $b=x^3y^2t_1$.  The reductions give
\[
 x\Bigl(\sum\alpha_rb_r\Bigr)
       =\alpha_1a+(\alpha_3+2\alpha_8)b,\qquad
 y\Bigl(\sum\alpha_rb_r\Bigr)
       =(\alpha_2+4\alpha_7)a+\alpha_4b.
\]
Thus the common kernel has the explicit basis
\[
 x^4t_1,\quad y^4t_2,\quad
 xy^3t_1+x^2y^2t_2,\quad
 3x^2y^2t_1+y^4t_3.
\]
It has type $T_9$, since $C_4=2T_9$ and $\dim T_9=4$.
Finally $C_5=T_4$ is entirely in the socle, and $C_d=0$ for
$d\geq6$.  This proves the assertion in every degree.
\end{proof}

\subsection{Recognition of the step-seven quotient}

\begin{lem}\label{poly:step-seven-recognition}
Suppose the actual incoming quotient $N_{5,8}$ at step $7$ has
injective hull $P_5$, its image is concentrated in degrees at least
$4$ relative to the top of $P_5$, and
\[
 [N_{5,8}]=(0,1,0,0,2,1,1,2,1,0)^t.
\]
Then $N_{5,7}\cong N$.
\end{lem}
\begin{proof}
Set $K=\ker(P_5\to N)$. The degree condition gives
$N_{5,8}\subseteq K$, independently of its actual embedding map.
The class
\[
 [K/N_{5,8}]=(1,0,1,0,0,1,2,0,0,2)^t
\]
is supported on the allowed labels $\{1,3,6,7,10\}$ at step $7$.
The quotient $N$ has socle $T_4$, which is forbidden. The quotient
$K/N_{5,8}$ is therefore the maximal allowed submodule, proving
the assertion by the definition of the canonical construction.
\end{proof}

The submodule required in this lemma has the following concrete description:
inside the graded projective $P_5$, take the unique subspace with
components $T_5$ in degree $4$, the full $T_8$-isotypic component
$T_8^{\oplus2}$ in degree $5$, and all of $(P_5)_d$ for $d=6,7,8$.
It is a submodule. Indeed $W\otimes T_5=T_1\oplus T_8$, whereas
$(P_5)_5=T_3\oplus T_8^{\oplus2}$, so multiplication from degree
$4$ cannot reach $T_3$; the later degrees are entirely included.
Its socle is $T_5$ and its class is the vector in the lemma.

\subsection{The actual canonical bridge through steps nine and eight}

Put $R=k[x,y]/(x^5,y^5)$ and $\omega=x^4y^4$, with
$k=\mathbf F_5$. Retain the actual quotient $N_{5,10}$ and the
equivariant polynomial presentation of
Proposition~\ref{step10:four-generators}.
Write its four top generators as $t_1,t_2,t_3,t_4$. Its graded
character is
\[
\begin{array}{c|cccccc}
d&0&1&2&3&4&5\\\hline
(N_{5,10})_d&T_9&T_4+2T_7&2T_5+2T_{10}&T_3+3T_8&2T_9&T_4.
\end{array}
\]
By Lemma~\ref{step10:outgoing-socle}, the socle is $T_9$ in
degree four and $T_4$ in degree five. We use the following explicit bases for these
two homogeneous socle components:
\[
\begin{aligned}
 q_1&=x^4t_1,&q_2&=y^4t_2,&
 q_3&=xy^3t_1+x^2y^2t_2,&
 q_4&=3x^2y^2t_1+y^4t_3,\\
 p_1&=xy^4t_1,&p_2&=x^3y^2t_1.
\end{aligned}
\]

\begin{lem}\label{bridge:step-nine-hull}
Give $J_9=P_4\oplus P_9$ top degrees one and zero, respectively.
The following homogeneous matrix, of total degree four, induces
the actual injective-hull embedding $N_{5,10}\hookrightarrow J_9$:
\[
\Xi=\begin{pmatrix}
x^3&-x^2y&-xy^2&y^3\\
xy^2&2y^3&2x^3&x^2y\\
-x^4-y^4&3x^3y&2x^2y^2&xy^3\\
-xy^3&3x^4-y^4&2x^3y&x^2y^2\\
-x^2y^2&3xy^3&x^4+2y^4&x^3y\\
-x^3y&3x^2y^2&2xy^3&x^4+y^4
\end{pmatrix}.
\]
Thus the actual raw quotient at canonical step nine is
$V_9=\operatorname{coker}\Xi$.
\end{lem}
\begin{proof}
The first two rows span an invariant space of homogeneous cubic
maps from the fixed $P_9$ to $R$ annihilating the presentation
of $N_{5,10}$. The last four rows span an invariant space of
homogeneous quartic maps with the same property. Give the target
the dual evaluation actions; the explicit convention below
identifies these top modules as $T_4,T_9$. Polynomial
multiplication shows that $\Xi$ kills the earlier presentation
relations, including the four generators of the maximal allowed
submodule at step ten.

Let $a,b$ be the first two target generators and $f_1,\ldots,f_4$
the last four. Multiplication on the displayed socle basis gives
\[
\begin{aligned}
 \Xi(p_1)&=\omega a,&\Xi(p_2)&=\omega b,\\
 \Xi(q_1)&=-\omega f_1,&\Xi(q_2)&=3\omega f_2,&
 \Xi(q_3)&=2\omega f_4,&\Xi(q_4)&=3\omega f_3.
\end{aligned}
\]
The map is therefore injective on the entire socle and hence on
$N_{5,10}$. Its image contains the whole socle of $J_9$, so it
is the injective-hull embedding.
\end{proof}

Define $J_8=P_5\oplus P_8$ with top degrees zero and one.
Use a top basis $u,v$ for its first summand and $a,b,c$ for the
second. The following matrix has total degree two from $J_9$ to
$J_8$:
\[
\mathcal H=\begin{pmatrix}
3x^3&xy^2&2x^2&3xy&y^2&0\\
y^3&2x^2y&0&3x^2&4xy&y^2\\
0&0&-x&y&0&0\\
0&0&0&0&-x&y\\
0&0&-y&0&0&x
\end{pmatrix}.
\]
The chosen bases need not agree with a previous basis of the same
simple module; their actions are fixed below. Direct multiplication
gives $\mathcal H\Xi=0$. Put
\[
 V^\circ=\operatorname{coker}\mathcal H,\qquad
 r=3yu+4xv\in V^\circ,\qquad F^\circ=V^\circ/Rr.
\]
These are explicit equivariant modules. Their identification with
the actual canonical quotients will follow from maximality.

\begin{lem}\label{bridge:small-normal-forms}
The Hilbert series of these modules are
\[
\begin{aligned}
 H_{V^\circ}(t)&=2+7t+8t^2+7t^3+6t^4+2t^5,\\
 H_{F^\circ}(t)&=2+6t+6t^2+4t^3+2t^4.
\end{aligned}
\]
Moreover $\operatorname{soc}F^\circ$ has basis
$y^4u,x^3yu$. The cyclic submodule generated by $r$ is
\[
 Rr\cong R/(x^4-y^4,x^3y,xy^3)
\]
with its generator in degree one and of type $T_1$.
\end{lem}
\begin{proof}
Here is a polynomial normal-form proof, including the overlaps
needed for independence. Order module positions by
$c>b>a>v>u$, and use $x>y$ lexicographically within each
position. A reduced module Gr\"obner basis for the relations of
$V^\circ$ is the following list, whose leading coefficient is
one in every case:
\[
\begin{array}{r|l@{\qquad}r|l}
1&y^5u&2&xy^4u\\
3&x^3y^2u&4&x^5u\\
5&y^3v+3x^3u&6&x^2yv+3xy^2u\\
7&x^5v&8&ya+3x^2v+3xyu\\
9&x^3a+3x^4u+4y^4u&10&y^2b+4x^2a+4x^3u\\
11&xb+xyv+4y^2u&12&yc+xa+3x^2u\\
13&xc+yb+y^2v&&
\end{array}
\]
Call these elements $g_1,\ldots,g_{13}$. The six columns of
$\mathcal H$ are, in order,
\[
 g_5,\quad 2g_6,\quad 4g_{12},\quad g_8,\quad
 4g_{11},\quad g_{13}.
\]
The other displayed relations follow from these columns and the
ring truncations. For example,
\[
 g_{10}=-xg_{12}+yg_{13}-g_5,
 \qquad g_9=-xg_{10}+y^2g_{11}-xg_5;
\]
$g_3$ follows from $y^2g_5$ and $y^5v$, and $g_2$ from
$x^2g_5-y^2g_6$, using $x^5u$. Conversely all ring
truncations reduce to zero under the displayed rules.
The pairs with a common module position and a nonzero
$S$-polynomial have the identities
\[
\begin{aligned}
x^2g_5-y^2g_6&=3g_4-3g_2,&
x^5g_5-y^3g_7&=3x^3g_4,\\
x^3g_6-yg_7&=3xg_3,&
x^3g_8-yg_9&=3g_7-4g_1,\\
xg_{10}-y^2g_{11}&=-g_9-xg_5,&
xg_{12}-yg_{13}&=-g_{10}-g_5.
\end{aligned}
\]
All remaining common-position pairs are between monomial
relations and have zero $S$-polynomial. This proves confluence.
The standard monomials, grouped by total degree, are
\[
\begin{array}{c|l}
0&u,v\\
1&yu,xu,yv,xv,a,b,c\\
2&y^2u,xyu,x^2u,y^2v,xyv,x^2v,xa,yb\\
3&y^3u,xy^2u,x^2yu,x^3u,xy^2v,x^3v,x^2a\\
4&y^4u,xy^3u,x^2y^2u,x^3yu,x^4u,x^4v\\
5&x^2y^3u,x^4yu.
\end{array}
\]
Their degrees use $\deg u=\deg v=0$ and
$\deg a=\deg b=\deg c=1$.

For $F^\circ$, adjoining $r=4(xv+2yu)$ gives the reduced rules
\[
\begin{array}{r|l@{\qquad}r|l}
1&y^5u&2&xy^2u\\
3&x^4u+y^4u&4&y^3v+3x^3u\\
5&xv+2yu&6&ya+2xyu\\
7&x^3a+y^4u&8&y^2b+4x^2a+4x^3u\\
9&xb+2y^2u&10&yc+xa+3x^2u\\
11&xc+yb+y^2v&&
\end{array}
\]
Write $h_1,\ldots,h_{11}$ for this list. Substitution of
$h_5$ in the preceding rules obtains these relations; for example
$g_6$ gives $h_2$ and $xg_5$ gives $3h_3$.
The nonzero common-position overlap identities are
\[
\begin{aligned}
x^4h_1-y^5h_3&=-y^4h_1,&
x^3h_2-y^2h_3&=-yh_1,\\
xh_4-y^3h_5&=3h_3,&
x^3h_6-yh_7&=2yh_3+2h_1,\\
xh_8-y^2h_9&=4h_7+4h_3,&
xh_{10}-yh_{11}&=-h_8-h_4.
\end{aligned}
\]
The remaining pair is $xh_1-y^3h_2=0$. The standard monomials
are consequently
\[
\begin{array}{c|l}
0&u,v\\
1&yu,xu,yv,a,b,c\\
2&y^2u,xyu,x^2u,y^2v,xa,yb\\
3&y^3u,x^2yu,x^3u,x^2a\\
4&y^4u,x^3yu.
\end{array}
\]
This proves both Hilbert series.

The socle of $F^\circ$ can now be read from multiplication.
The kernel of multiplication by $x$ in degrees one, two and
three has, respectively, the bases
\[
 (yv-b),\qquad (y^2u,\ y^2v-yb),\qquad
 (y^3u,\ x^3u-x^2a).
\]
Their products by $y$ are respectively
\[
 (y^2v-yb),\qquad (y^3u,\ x^3u-x^2a),\qquad
 (y^4u,\ 3x^3yu),
\]
which are independent in each indicated degree. Multiplication
by $x$ is injective in degree zero. The whole degree-four
component is killed by $x,y$. This proves the socle assertion.

The vector $r$ is $E$-fixed. The three polynomials
$x^4-y^4,x^3y,xy^3$ annihilate it by the six original
relations. For instance $(x^4-y^4)r=xyg_5$; multiplying
$g_5$ and $g_6$ by $x^2,y^2$ verifies the other two.
The quotient of $R$ by this ideal has basis of dimensions
$1,2,3,4,2$ in degrees zero through four and no later terms.
Since $\dim Rr=\dim V^\circ-\dim F^\circ=12$, the resulting
surjection onto $Rr$ is an isomorphism.
\end{proof}

\begin{lem}\label{bridge:twenty-dimensional-image}
There is an equivariant injective map $F^\circ\to P_5$, of
degree four, given in the standard top basis of $P_5$ by
\[
\mathcal Z=\begin{pmatrix}
-x^4+y^4&2x^3y&xy^4&2x^3y^2&x^2y^3\\
-xy^3&3x^4+2y^4&2x^2y^3&x^4y&x^3y^2
\end{pmatrix}.
\]
Its image is the graded submodule consisting of the unique $T_5$
in degree four, the full $T_8$-isotypic component $2T_8$ in
degree five, and all of $(P_5)_d$ in degrees six, seven and eight.
\end{lem}
\begin{proof}
Polynomial multiplication gives $\mathcal Z\mathcal H=0$ and
$\mathcal Zr=0$. The equivariance identities are recorded below.
On the socle basis proved in the preceding lemma the images are
$-\omega u_5,-\omega v_5$, where $u_5,v_5$ denote the standard
top basis of the target $P_5$. Thus the map is injective on the
socle and hence injective. Its degree-four image is a nonzero
$T_5$, and this type occurs with multiplicity one in $(P_5)_4$.
In degree five its source consists of $2T_8$: the degree-one
part of $J_8$ is $T_1+2T_8$, and the additional relation $r$
removes its $T_1$. The image is therefore the full isotypic
component. Its dimensions in the remaining three degrees are
$6,4,2$, equal to the dimensions of the corresponding entire
components of $P_5$. This proves the assertion.
\end{proof}

\begin{prp}\label{bridge:actual-nine-eight}
At canonical step nine, the maximal allowed submodule of $V_9$
is the kernel of its induced map to $J_8$ under $\mathcal H$.
Its nonzero graded components have types
\[
 (K_9)_3=T_1,\qquad (K_9)_4=3T_6,\qquad
 (K_9)_5=2T_2+T_7.
\]
Consequently $N_{5,9}\cong\operatorname{im}\mathcal H$ and its
injective hull is $J_8$. At canonical step eight, the maximal
allowed submodule of $V^\circ$ is $Rr$. Therefore
$N_{5,8}\cong F^\circ$, and under $\mathcal Z$ this is the
specified twenty-dimensional submodule of $P_5$.
\end{prp}
\begin{proof}
We first identify the kernel at step nine by exact graded
characters. The degree-four embedding $\Xi$ gives
$[V_9](t)=[J_9](t)-t^4[N_{5,10}](t)$. Multiplication of the
monomial character of $R$ by the top characters gives
\[
\begin{array}{c|l@{\qquad}c|l}
d&(V_9)_d&d&(V_9)_d\\\hline
0&T_9&4&6T_6+3T_9\\
1&2T_4+2T_7&5&4T_2+T_4+4T_7\\
2&2T_5+3T_{10}&6&2T_5+T_{10}\\
3&2T_1+T_3+6T_8&7&T_8.
\end{array}
\]
All other components vanish. The two preceding lemmas give the
graded characters of $F^\circ$ and $Rr$, hence of $V^\circ$:
\[
\begin{array}{c|cccccc}
d&0&1&2&3&4&5\\\hline
(V^\circ)_d&T_5&T_1+2T_8&2T_6+T_9&T_2+2T_7&T_5+T_{10}&T_3.
\end{array}
\]
Here the character of $Rr$ is
$tT_1+t^2T_6+t^3T_7+t^4T_{10}+t^5T_3$; its final
two-dimensional term is the quaternion-fixed quartic quotient.

Since $\mathcal H\Xi=0$, the map descends to $V_9$.
Its cokernel is $V^\circ$. With $K_9$ denoting its kernel,
the degree-two shift gives the exact character identity
\[
 t^2[K_9](t)=t^2[V_9](t)-[J_8](t)+[V^\circ](t).
\]
For an explicit check in the representation ring, put
$W=T_6$, $\varepsilon=T_2$ and $O=T_3$. Then
$T_4=\varepsilon O$, $T_5=\varepsilon W$,
$T_8=\varepsilon T_7$, $T_9=WO$ and
$T_{10}=\varepsilon WO$. The required products follow from
\[
 \varepsilon^2=T_1,\quad O^2=2T_1+O,\quad
 OT_7=2T_7,\quad W^2=\varepsilon+T_7,
\]
\[
 WT_7=T_5+T_{10},\qquad T_7^2=T_1+O+2T_8,
\]
and the successive homogeneous characters of $R$ are
\[
 T_1,T_6,T_7,T_{10},T_3+T_8,T_9,T_7,T_5,T_1.
\]
These are the binary-form characters for the fixed $E$-action;
the upper half also follows from the invariant pairing on $R$.
Substitution gives exactly the three displayed nonzero
components of $K_9$. All their labels belong to the step-nine
allowed set $\{1,2,3,6,7,10\}$. The quotient
$V_9/K_9=\operatorname{im}\mathcal H$ is a submodule of
$J_8=P_5\oplus P_8$, whose socle contains only the forbidden
labels $5,8$. It therefore has no nonzero allowed submodule.
These two facts prove maximality and identify the actual
canonical quotient at step nine. The cokernel $V^\circ$ is
zero in degrees at least six, whereas the two socle components
of $J_8$ lie in degrees eight and nine. Hence the image contains
the entire socle of $J_8$, making this its actual injective hull.

At step eight the allowed set is unchanged. All composition
factors of $Rr$, just listed, are allowed. The quotient
$F^\circ$ has socle $T_5$, either from its explicit injection
into $P_5$ or from the normal-form calculation. It has no
nonzero allowed submodule. Thus $Rr$ is maximal allowed, and
$N_{5,8}\cong F^\circ$. The final identification is precisely
Lemma~\ref{bridge:twenty-dimensional-image}.
\end{proof}

\begin{cor}\label{bridge:actual-step-seven}
The actual canonical quotient $N_{5,7}$ is isomorphic to the
eleven-dimensional polynomial module $N$ of
Proposition~\ref{poly:small-models}.
\end{cor}
\begin{proof}
The proved module $N_{5,8}$ has injective hull $P_5$, is
concentrated in degrees at least four relative to its top, and
has composition vector $(0,1,0,0,2,1,1,2,1,0)^t$.
Lemma~\ref{poly:step-seven-recognition} therefore gives the
asserted isomorphism.
\end{proof}

\paragraph{Equivariant basis conventions.}
For reproducibility the top actions in the displayed matrices
are specified here. The actions on $x,y$ are the fixed natural
ones, and matrices act on column coordinates. Write
$G_{J_9}(g)=\operatorname{diag}(A_g,B_g)$ and
$G_{J_8}(g)=\operatorname{diag}(C_g,D_g)$. The noncentral
generator matrices are
\[
\begin{aligned}
A_i&=A_j=I_2,&
A_c&=\begin{pmatrix}2&4\\2&2\end{pmatrix},\\
B_i&=\begin{pmatrix}0&0&0&4\\0&0&1&0\\0&4&0&0\\1&0&0&0\end{pmatrix},&
B_j&=\operatorname{diag}(3,2,3,2),\\
B_c&=\begin{pmatrix}2&3&3&2\\2&1&4&3\\1&2&2&1\\4&4&1&1\end{pmatrix}.&&
\end{aligned}
\]
For the second target they are
\[
\begin{aligned}
C_i&=\begin{pmatrix}0&3\\3&0\end{pmatrix},&
C_j&=\operatorname{diag}(2,3),&
C_c&=\begin{pmatrix}3&1\\2&1\end{pmatrix},\\
D_i&=\begin{pmatrix}0&1&0\\1&0&0\\0&0&4\end{pmatrix},&
D_j&=\operatorname{diag}(4,4,1),&
D_c&=\begin{pmatrix}1&1&2\\4&4&2\\2&3&0\end{pmatrix}.
\end{aligned}
\]
Finally $A_{z_E}=4I_2$, $B_{z_E}=2I_4$,
$C_{z_E}=3I_2$ and $D_{z_E}=I_3$. These identify the
successive tops as $(T_4,T_9)$ and $(T_5,T_8)$.
If $G_9(g)$ denotes the previously fixed action on the source
$P_9$ of $\Xi$, and $G_5(g)$ the standard action on the final
target of $\mathcal Z$, the precise equivariance identities are
\[
\begin{aligned}
 \Xi G_9(g)&=G_{J_9}(g)g_R(\Xi),\\
 \mathcal H G_{J_9}(g)&=G_{J_8}(g)g_R(\mathcal H),\\
 \mathcal ZG_{J_8}(g)&=G_5(g)g_R(\mathcal Z),
 \qquad g\in\{i,j,c,z_E\}.
\end{aligned}
\]
They are polynomial identities obtained by direct substitution.
The top changes $\operatorname{diag}(1,3)$ and
$\operatorname{diag}(1,1,3)$ identify $C_g,D_g$ with the
standard $T_5,T_8$ conventions, respectively. In particular the
fixed vector $r$ has type $T_1$, as used above.

\subsection{The lower six canonical steps}

\begin{prp}\label{poly:lower-six}
The actual canonical cohomology in degrees
$-6,-5,-4,-2,-1$ vanishes, the cohomology in degree $-3$ is $T_1$,
and the actual terminal quotient fits into a triangle
\[
 N[6]\longrightarrow Q_5\longrightarrow T_1[3]
        \longrightarrow N[7]
\]
in $D_{\mathrm{sg}}(B)$.
\end{prp}
\begin{proof}
Corollary~\ref{bridge:actual-step-seven} identifies the actual
step-seven quotient with $N$. The multiplicities in the socle of the $n$th minimal cosyzygy of
$N$ are given by the displayed Ext character. Indeed
\[
 \operatorname{Ext}_B^n(T_i,N)
 =\operatorname{Hom}_E(T_i,\operatorname{Ext}_R^n(k,N)),
\]
by exactness of $E$-invariants, and minimality identifies these
multiplicities with the injective terms.

At steps $6,5,4$, the allowed sets are respectively
$\{1,3,6,7,10\}$, $\{1,3,7,10\}$ and $\{1,3,7\}$.
They are disjoint from the socle supports of the first three
cosyzygies, as read from rows $1,2,3$ of the table. A module has
no nonzero submodule in a Serre class if its socle has no simple
factor in that class. Thus these three canonical steps are exact,
and their outgoing quotients are the corresponding cosyzygies of $N$.

At step $3$, the raw quotient is $V=\Omega_B^{-4}N$, whose socle
is $T_1\oplus T_8^{\oplus3}$. The allowed class on $T_1,T_3$ is
semisimple: its simple objects have central $z$-weight $1$, whereas
the first Ext space is twisted by $W^*$ of central weight $3$.
There are consequently no extensions between two of these simple
objects. The maximal allowed submodule of $V$ is exactly its copy
of $T_1$. Put $N_3=V/T_1$.

For $T=T_1$ or $T_3$, the long exact sequence associated to
$0\to T_1\to V\to N_3\to0$ gives
\[
 \operatorname{Ext}_B^1(T,N_3)=0,
 \qquad \operatorname{Ext}_B^2(T,N_3)=0.
\]
For the first equality the adjacent groups are
$\operatorname{Ext}_B^5(T,N)$ and $\operatorname{Ext}_B^2(T,T_1)$;
for the second they are $\operatorname{Ext}_B^6(T,N)$ and
$\operatorname{Ext}_B^3(T,T_1)$. The Ext table kills the first and
third, while
\[
 \operatorname{Ext}_R^2(k,k)=T_5\oplus T_2,
 \qquad \operatorname{Ext}_R^3(k,k)=T_2\oplus T_7
\]
kills the other two. Thus the last two steps are exact and
$Q_5\cong\Omega_B^{-2}N_3$ in the stable category. Shifting and
rotating the triangle of the defining sequence for $N_3$ gives
precisely the displayed triangle.
\end{proof}

\begin{cor}\label{poly:actual-five-strings}
For the actual terminal quotient of the fixed canonical construction, one has
\begin{equation}\label{direct:Q5-cyclic-input}
 \operatorname{Res}_C^H Q_5\equiv
 J_{1,20}\oplus J_{3,00}\oplus J_{3,11}
 \oplus J_{4,01}\oplus J_{4,30}\pmod{\mathrm{proj}}.
\end{equation}
Consequently
\[
 \underline{\operatorname{Hom}}_H(Q_5,R_{30})=0,
 \qquad \operatorname{Ext}_H^1(Q_5,R_{30})=0,
\]
and the actual bottom-right socle target reduces to the separate
Green-module vanishing $\underline{\operatorname{Hom}}_H(Q_5,G_{66})=0$.
\end{cor}
\begin{proof}
The four chains displayed in Proposition~\ref{poly:small-models}
have top characters $31,01,30,10$ and lengths $4,3,3,1$.
Therefore
\[
 \operatorname{Res}_C^H N
 =J_{4,31}\oplus J_{3,01}\oplus J_{3,30}\oplus J_{1,10}.
\]
The kernel of the projective cover
$J_{5,\chi}\twoheadrightarrow J_{s,\chi}$ is generated by
$X^sv_0$, so
\[
 \Omega_CJ_{s,\chi}\cong J_{5-s,\chi\beta^s}.
\]
Thus $[2]$ twists each cyclic string by $\beta^{-1}$, and $[6]$
twists by $\beta$. Moreover $T_1[3]=J_{4,30}$ stably on $C$.
The connecting class of the restricted triangle lies in
\[
 \operatorname{Ext}_C^1(J_{4,30},\operatorname{Res}_C^HN[6]).
\]
Now $\Omega_CJ_{4,30}=J_{1,30}$. Neither of the two $h=+1$ strings
$J_{3,00},J_{1,20}$ in $N[6]$ has weight $30$; the other two strings
have $h=-1$. Even the ordinary Hom from $J_{1,30}$ to this direct
sum is zero. Thus the connecting group is zero and the triangle
splits after restriction. This proves the five-string formula.

None of these five strings has top $31$, and their syzygy tops are
$30,30,01,01,30$. Frobenius adjunction with $J_{1,31}$ proves the
two vanishings. The exact sequence of the actual tail
$[R_{30}\to G_{66}]$ then gives the last assertion.
\end{proof}

\subsection{The Green-module vanishing and the actual connecting class}

The vanishing against the relative term does not by itself imply the
vanishing against the Green correspondent. We now isolate the exact
additional condition, including the map that has to be nonzero.
Write $k=T_1$, and retain the explicit eleven-dimensional module $N$.

\begin{lem}\label{green:connecting-class}
The one-dimensional space $\operatorname{Ext}_B^4(k,N)$ has a
nonzero representative $\alpha$ on the tensor Tate resolution given by
\[
 \alpha(e_xe_y t_x)=u,\qquad
 \alpha(e_xe_y t_y)=v,\qquad
 \alpha(t_x^{[2]})=\alpha(t_xt_y)=\alpha(t_y^{[2]})=0.
\]
Here the statement concerns the $E$-invariant cohomology class;
the representative may be averaged if an equivariant cochain is
required. For the actual terminal quotient $Q_5$, the connecting
morphism in Proposition~\ref{poly:lower-six} is a nonzero scalar
multiple of $\alpha[3]$.
\end{lem}
\begin{proof}
All fourth powers of $x,y$ annihilate $N$, so the displayed cochain
is a cocycle. It is not a coboundary: the differential in the minimal
Tate resolution has all entries in $(x,y)$, whereas its displayed
values $u,v$ have nonzero images in $N/(x,y)N$.

To identify the invariant line, write $\kappa=(u,v)$ for the
degree-one class of determinant type, and use the already defined
operators $s_x,s_y,\partial_{t_x},\partial_{t_y}$. The displayed
cochain is
\[
 \alpha=\kappa\bigl(s_x\partial_{t_y}
                        -s_y\partial_{t_x}\bigr).
\]
The only extra potential coordinate is
$-x^3u+y^3v$ on $t_xt_y$, which vanishes by the defining relation
of $N$. On cohomology the alternating product in parentheses has
determinant type, so its product with $\kappa$ is invariant.
The previously proved character
$\operatorname{Ext}_R^4(k,N)=T_1\oplus3T_8$ shows that the
invariant space is exactly one-dimensional. Exactness of
$E$-invariants identifies it with $\operatorname{Ext}_B^4(k,N)$.

At the third canonical step the removed submodule is the unique
$T_1$ in the socle of the minimal fourth cosyzygy of $N$.
Its inclusion gives the nonzero class in this invariant line.
Rotating the corresponding triangle gives the asserted connecting
map, up to a nonzero scalar and the harmless rotation sign.
\end{proof}

\begin{prp}\label{green:yoneda-criterion}
Let $G$ be a finite-dimensional $B$-module, and let $Q$ fit into
a triangle
\[
 N[6]\longrightarrow Q\longrightarrow k[3]
                  \xrightarrow{\alpha[3]}N[7]
\]
in $D_{\mathrm{sg}}(B)$. For $r=1,2$, write
\[
 \alpha_*:\operatorname{Ext}_B^r(G,k)
               \longrightarrow\operatorname{Ext}_B^{r+4}(G,N)
\]
for Yoneda multiplication by $\alpha$. There is a short exact
sequence of finite-dimensional $k$-spaces
\[
\begin{aligned}
0\longrightarrow
D\ker\bigl(\operatorname{Ext}_B^2(G,k)
                 \xrightarrow{\alpha_*}\operatorname{Ext}_B^6(G,N)\bigr)
\longrightarrow\underline{\operatorname{Hom}}_B(Q,G)\\
\longrightarrow
D\operatorname{coker}\bigl(\operatorname{Ext}_B^1(G,k)
                 \xrightarrow{\alpha_*}\operatorname{Ext}_B^5(G,N)\bigr)
\longrightarrow0.
\end{aligned}
\]
Consequently the stable Hom space vanishes if and only if the
degree-two Yoneda map is injective and the degree-one Yoneda map
is surjective. In particular, if
\[
 \operatorname{Ext}_B^1(G,k)=0,\qquad
 \dim_k\operatorname{Ext}_B^2(G,k)=1,
\]
the required vanishing is equivalent to
\[
 \operatorname{Ext}_B^5(G,N)=0
 \quad\hbox{and}\quad
 \alpha\beta\ne0\ \hbox{in }\operatorname{Ext}_B^6(G,N),
\]
where $\beta$ is any nonzero element of
$\operatorname{Ext}_B^2(G,k)$.
\end{prp}
\begin{proof}
Apply $\underline{\operatorname{Hom}}_B(-,G)$ to the triangle.
The relevant part of the long exact sequence is
\[
\begin{aligned}
 \underline{\operatorname{Hom}}_B(N[7],G)
 &\longrightarrow\underline{\operatorname{Hom}}_B(k[3],G)
 \longrightarrow\underline{\operatorname{Hom}}_B(Q,G)\\
 &\longrightarrow\underline{\operatorname{Hom}}_B(N[6],G)
 \longrightarrow\underline{\operatorname{Hom}}_B(k[2],G).
\end{aligned}
\]
Since $B=kH$ is symmetric, stable Serre duality has Serre functor
$[-1]$; see \cite[\S2]{Linckelmann2013Tate}. Thus, for $r>0$,
\[
 \underline{\operatorname{Hom}}_B(M[r],G)
       \cong D\operatorname{Ext}_B^{r-1}(G,M).
\]
Naturality identifies the first and last maps in the displayed
sequence with the duals of the two Yoneda maps in the statement.
Taking the cokernel of the first map and the kernel of the last
gives the claimed short exact sequence. The two equivalences
follow immediately. In particular no vanishing of
$\operatorname{Ext}_B^2(G,k)$ is needed or asserted.
\end{proof}

\subsection{A six-generator polynomial model for the Green calculation}

The following module is defined by its displayed relations. We first
prove its extension structure and the required cohomological
vanishing. Its identification with the specified Green correspondent
is established in Corollary~\ref{green:actual-identification} by
determining the actual cubic relations from the published layer data.

Write $P_9=R\otimes T_9$ in the evaluation basis of
Proposition~\ref{step10:explicit-embedding}, and write
$P_5=Ru\oplus Rv$ with the usual $T_5=W\otimes\varepsilon$ top
action. Give these two additional generators degree two. Define
\[
 \Delta=\begin{pmatrix}3y&0&x\\3x&y&0\end{pmatrix},\qquad
 B_\sharp=\begin{pmatrix}
 0&xy^2&3x^3\\
 -x^3&x^2y&3y^3\\
 -y^3&3x^3&xy^2\\
 0&3y^3&x^2y
 \end{pmatrix},
\]
and
\[
 G^\sharp=\operatorname{coker}
 \begin{pmatrix}\Theta&B_\sharp\\0&\Delta\end{pmatrix}.
\]
The first relation triple has the $T_8$ action used for $\Theta$.
For the second triple the matrices on $i,j,c,z_E$ are
\[
 \begin{pmatrix}4&0&0\\0&0&1\\0&1&0\end{pmatrix},\quad
 \operatorname{diag}(1,4,4),\quad
 \begin{pmatrix}0&4&1\\1&1&1\\1&4&4\end{pmatrix},\quad I_3,
\]
respectively. Substitution in the four generators verifies the
polynomial intertwining identities for both blocks. Thus the
presentation is a graded $B$-presentation; both relation triples
have total degree three and type $T_8$.

\begin{prp}\label{green:small-presentation}
Set $V=\operatorname{coker}\Theta$, and let
\[
 s=(x^3y^2,x^4y,xy^4,0)^t\in V.
\]
Then $ks$ is its socle summand $T_2$. Put
$A_3=\operatorname{coker}\Delta$. There is a short exact sequence
\[
 0\longrightarrow V/ks\longrightarrow G^\sharp
                    \longrightarrow A_3\longrightarrow0,
 \qquad A_3\cong D(R/(x,y)^2)
 \quad\text{as ungraded $B$-modules}.
\]
In particular $\dim_kG^\sharp=66$.
Moreover
\[
 \operatorname{Ext}_B^1(G^\sharp,k)=0,\qquad
 \dim_k\operatorname{Ext}_B^2(G^\sharp,k)=1.
\]
These assertions follow from polynomial identities, without a
numerical rank calculation.
\end{prp}
\begin{proof}
The relations in $A_3$ are $xu=yv=0$ and $yu+xv=0$.
They give the basis $u,v,xv$, with top $T_5$ and socle $T_1$;
this is the indicated dual of the first radical truncation of $R$.

The kernel of $\Delta:R^3\to R^2$ is generated by
\[
\begin{aligned}
 \ell&=(xy,2x^2,2y^2)^t, &
 a&=(x^4,0,2x^3y)^t, & b&=(y^4,2xy^3,0)^t,\\
 c_0&=(0,y^4,0)^t, &d_0&=(0,0,x^4)^t.
\end{aligned}
\]
Indeed the first coordinate $p$ of a kernel vector satisfies
$p=xyh+\lambda x^4+\mu y^4$: its other pure powers are excluded
by the two equations $3yp+xr=3xp+yq=0$. The other coordinates
are then
\[
 q=2x^2h+2\mu xy^3+y^4q_0,\qquad
 r=2y^2h+2\lambda x^3y+x^4r_0.
\]
This proves the asserted generation.

Direct multiplication gives
\[
\begin{aligned}
 B_\sharp\ell&=s+\Theta(2y^2,0,0)^t,\\
 B_\sharp a=B_\sharp b&=\Theta(0,0,x^2y^2)^t,\\
 B_\sharp c_0&=\Theta(0,2y^4,0)^t,\qquad
 B_\sharp d_0=\Theta(2x^4,0,0)^t,\\
 xs&=\Theta(xy^2,0,y^3)^t,\qquad
 ys=\Theta(0,0,x^3)^t.
\end{aligned}
\]
The class of $s$ is nonzero: the coefficient of $xy^4$ in its
third component is one, whereas that coefficient is zero on
$(\Theta P_8)_5$. It spans the previously identified $T_2$
socle. The kernel of $V\to G^\sharp$ is precisely the image
of $B_\sharp\ker\Delta$ in $V$, which the identities show is
$ks$. Projection onto the $P_5$ summand gives the stated exact
sequence. Hence $\dim G^\sharp=(64-1)+3=66$.

Both triples of degree-three relations are independent in that
degree: their lower components separate the second triple,
and the three columns of $\Theta$ are independent. They are
therefore minimal and give
$\operatorname{head}\Omega_BG^\sharp=2T_8$, proving the first
Ext vanishing.

For completeness, the next syzygy can also be described without
an elimination algorithm. Its first two generators are
$(\Psi_1,0)$ and $(\Psi_2,0)$, where $\Psi_1,\Psi_2$ are the
quadratic columns of $\Psi$. Two more generators are
\[
\begin{aligned}
 \sigma_x&=(-3xy^2,0,-y^3;\ x^2y,2x^3,2xy^2)^t,\\
 \sigma_y&=(-2y^3,0,-x^3;\ xy^2,2x^2y,2y^3)^t.
\end{aligned}
\]
The remaining four are
\[
\begin{aligned}
 \sigma_a&=(0,0,-x^2y^2;\ a)^t,&
 \sigma_b&=(0,0,-x^2y^2;\ b)^t,\\
 \sigma_c&=(0,-2y^4,0;\ c_0)^t,&
 \sigma_d&=(-2x^4,0,0;\ d_0)^t.
\end{aligned}
\]
To see generation, project a syzygy onto its last three
coordinates. The preceding kernel description writes this as
$h\ell+Ra+Rb+Rc_0+Rd_0$. Its image under $B_\sharp$ is zero
in $V$ exactly when $h$ has zero constant term, since $s$ is a
nonzero socle element. The terms $x\ell,y\ell$ and the other
four generators have exactly the lifts displayed above. The
remaining first three coordinates lie in
$\ker\Theta=\operatorname{im}\Psi$. The fourth-degree column
$w=\Psi_3$ is redundant, because
\[
 x\sigma_y-y\sigma_x=(4w+2xy\Psi_2;0)^t.
\]
This proves generation by the eight displayed elements.

They are minimal. The first two have the smallest degree. The
last coordinates of $\sigma_x,\sigma_y$ are $x\ell,y\ell$,
independent in the next degree. In the last four generators the
pure powers $x^4,y^4$ in the first of the last three coordinates,
and then $y^4,x^4$ in its second and third coordinates, cannot
come from a multiple of $\ell$. Thus they are independent
modulo the radical multiples of the preceding generators.
The head types and total degrees are
\[
 T_4\text{ in degree }5,\quad
 T_5\text{ in degree }6,\quad
 T_1\oplus T_8\text{ in degree }7.
\]
For the last assertion, lift the four vectors to $k[x,y]^3$.
Their images under $\Delta$ are respectively
$(0,3x^5)$, $(3y^5,0)$, $(0,y^5)$ and $(x^5,0)$.
Consequently their head is
$W^{(5)}\otimes T_5\cong T_1\oplus T_8$.
This gives exactly one copy of $T_1$ in
$\operatorname{head}\Omega_B^2G^\sharp$, proving the second
Ext assertion. A nonzero representative $\beta$ is normalized
by
\[
 \beta(\sigma_a)=1,\quad\beta(\sigma_b)=-1,
 \quad\beta(\sigma_c)=\beta(\sigma_d)=0,
\]
 and zero on the four lower-degree generators. On
 $W^{(5)}\otimes T_5$, the invariant functional used here takes
 $x\otimes v$ to $2$, $y\otimes u$ to $-2$, and the other two
 standard tensors to zero. This also verifies the normalization
 and equivariance of $\beta$ directly.
\end{proof}

\subsection{A unique extension class}

Retain the polynomial model of
Proposition~\ref{green:small-presentation}. Put
$V=\operatorname{coker}\Theta$, let $ks$ be its degree-five
socle summand $T_2$, and write $U=V/ks$.

\begin{prp}\label{green:unique-extension}
For $A_3=\operatorname{coker}\Delta\cong D(R/(x,y)^2)$, one has
\[
 \operatorname{Hom}_B(A_3,U)=0,
 \qquad \dim_k\operatorname{Ext}_B^1(A_3,U)=1.
\]
The sequence
\[
 0\longrightarrow U\longrightarrow G^\sharp
      \longrightarrow A_3\longrightarrow0
\]
is nonsplit. Consequently every nonsplit extension of $A_3$ by
$U$ has middle term isomorphic to $G^\sharp$.
\end{prp}

\begin{proof}
We compute in the full ungraded $B$-module category. The grading
of $U$ supplies useful character constraints; it is not an
additional hypothesis on the extension. The degree-$d$ part of
$U$ has central $z_E$-weight $2^{d+1}$. Its nonzero graded
components have the following types:
\[
\begin{array}{c|l@{\qquad}c|l}
d&U_d&d&U_d\\\hline
0&T_9&4&3T_6+2T_9\\
1&T_4+2T_7&5&T_4+2T_7\\
2&2T_5+2T_{10}&6&T_{10}\\
3&2T_1+T_3+3T_8&&
\end{array}
\]

The projective cover of $A_3$ is $P_5$. The module
$\Omega_BA_3$ is generated by the three columns of $\Delta$,
with top $T_8$. A map from this top to $U$ must land in $U_3$:
the central weight of $T_8$ is one, and among the available
degrees only degree three has that weight. Hence its possible
generator maps form
$\operatorname{Hom}_E(T_8,U_3)\cong k^3$.
Every such map extends to $\Omega_BA_3$. Indeed, the proved
kernel description of $\Delta$ has the quadratic generator
$\ell$ and the four quartic generators $a,b,c_0,d_0$.
The line $k\ell$ has type $T_2$, as direct substitution in
$i,j,c,z_E$ shows. Its image would lie in $U_5$, which has
no $T_2$. The four remaining generators would map to $U_7=0$.
Thus all relations are automatically killed, and
\[
 \dim_k\operatorname{Hom}_B(\Omega_BA_3,U)=3.
\]

Likewise the central weight of $T_5$ restricts a generator map
$P_5\to U$ to degrees two or six. Degree six has type $T_{10}$,
so every such map lands in the two $T_5$ summands of $U_2$.
It follows that $\dim_k\operatorname{Hom}_B(P_5,U)=2$.

There are no maps $A_3\to U$. To see this without a rank
calculation, its top must again map to $U_2$. Its radical is
the simple socle $T_1$, whose image would be a degree-three
socle element of $U$. The already proved socle of $V$ lies
only in degrees five and six; quotienting by its degree-five
line does not change the multiplication maps out of degrees
two or three. Thus $U$ has no socle in either degree.
The radical must therefore map to zero, after which the map
factors through the semisimple top and has socle image in
$U_2$, also zero. Applying $\operatorname{Hom}_B(-,U)$ to
$0\to\Omega_BA_3\to P_5\to A_3\to0$ now gives
\[
 \operatorname{Ext}_B^1(A_3,U)
 \cong\operatorname{Hom}_B(\Omega_BA_3,U)
       /\operatorname{im}\operatorname{Hom}_B(P_5,U)
 \cong k.
\]

Finally the displayed extension is nonzero in this quotient.
If its class were a boundary, the preceding degree argument
would give a quadratic polynomial matrix $A:P_5\to P_9$
such that $B_\sharp-A\Delta$ takes values in
$\operatorname{im}\Theta$ in degree three. The removal of
$ks$ in degree five does not affect this assertion. Multiplying
by $\ell\in\ker\Delta$ would imply that
$B_\sharp\ell$ lies in $\operatorname{im}\Theta$. But the
proved identity
\[
 B_\sharp\ell=s+\Theta(2y^2,0,0)^t
\]
contradicts the nonzero class of $s$ in $V$. This proves
nonsplitting. Nonzero scalars on one end of an extension act
transitively on the nonzero elements of the one-dimensional
Ext space, and their pushouts or pullbacks do not change the
isomorphism class of the middle term. This proves uniqueness.
\end{proof}

\subsection{The published layers of the actual Green correspondent}
\label{sec:actual-green-published-layers}

The input in the following lemma concerns the actual Green correspondent,
and is independent of the polynomial presentation used later.  Throughout,
$D=\operatorname{Hom}_k(-,k)$ denotes contragredient duality and
$\operatorname{soc}^0(M)=0$.

\begin{lem}\label{green:actual-radical-layers}
Let $k=\mathbf F_5$, $G=\mathrm{He}$, $P\in\operatorname{Syl}_5(G)$,
and $H=N_G(P)$.  Let $S$ be the simple principal-block $kG$-module
of dimension $4116$, and let $G_{66}$ be its Green correspondent over
$H$.  Use the rational labels of Table~\ref{tab:simple-labels}.
Then $G_{66}$ is indecomposable and self-dual, with Loewy length $7$.
Its socle and radical factors are as follows:
\begin{equation}\label{green:actual-layer-table}
\begin{array}{c|l|l}
 i&\frac{\operatorname{soc}^{i+1}(G_{66})}{\operatorname{soc}^{i}(G_{66})}
 &\frac{\operatorname{rad}^{i}(G_{66})}{\operatorname{rad}^{i+1}(G_{66})}\\
 \hline
 0&T_6\oplus T_{10}&T_5\oplus T_9\\
 1&T_1\oplus T_4\oplus T_7^{\oplus2}
  &T_1\oplus T_4\oplus T_7^{\oplus2}\\
 2&T_6^{\oplus2}\oplus T_9^{\oplus2}
  &T_5^{\oplus2}\oplus T_{10}^{\oplus2}\\
 3&T_1^{\oplus2}\oplus T_3\oplus T_8^{\oplus3}
  &T_1^{\oplus2}\oplus T_3\oplus T_8^{\oplus3}\\
 4&T_5^{\oplus3}\oplus T_{10}^{\oplus2}
  &T_6^{\oplus3}\oplus T_9^{\oplus2}\\
 5&T_4\oplus T_7^{\oplus2}&T_4\oplus T_7^{\oplus2}\\
 6&T_9&T_{10}.
\end{array}
\end{equation}
In particular,
\[
 \operatorname{soc}(G_{66})=T_6\oplus T_{10},\qquad
 \operatorname{Hom}_{kH}(T_2,G_{66})=0.
\]
\end{lem}

\begin{proof}
The complete list of simple principal-block modules in
\cite[\S\S4.2.2--4.2.3, pp.~78--80]{Sannella2018} contains exactly
one simple of dimension $4116$.  Contragredient duality preserves
both simplicity and the principal block.  Consequently $DS\simeq S$.
Green correspondence commutes with duality: dualising the restriction
of $S$ gives the restriction of $DS$, and duality preserves vertices
and indecomposability, so the distinguished indecomposable summands
correspond.  It follows that $DG_{66}\simeq G_{66}$.
Indecomposability is part of Green correspondence, not an inference
from the displayed composition factors.

In \cite[\S4.2.4, p.~81]{Sannella2018}, the three unlabelled diagrams
are explicitly assigned, in order, to the Green correspondents of
$104_1$, $1850_1$, and $4116_1$, with dimensions $29$, $150$, and $66$.
Thus the third diagram is the diagram of the present $G_{66}$.
The author calls these diagrams socle structures on p.~34 and again
for Green correspondents in \S3.3.2, p.~58, and calls the displayed
Held projective factors socle factors in \S4.2.3, p.~79.
Reading the third diagram from its bottom socle upwards gives
exactly the middle column of
\eqref{green:actual-layer-table}.  A digit $i$ in that diagram denotes
the rational simple $T_i$, and each repeated digit denotes another
copy.  These are the same rational labels as in the present paper;
no extension to a splitting field or fusion of additional labels is
being made here.

For completeness, the duality permutation on these labels is
\[
 DT_5\simeq T_6,\quad DT_6\simeq T_5,\quad
 DT_9\simeq T_{10},\quad DT_{10}\simeq T_9,
\]
and $DT_i\simeq T_i$ for $i\in\{1,2,3,4,7,8\}$.
Indeed, $V^*\simeq V\otimes\varepsilon$, where
$\varepsilon=\det V$ and $\varepsilon^2=1$; inversion permutes the
two characters in $\{\omega,\omega^2\}$.  The claim now follows
directly from Table~\ref{tab:simple-labels}.
For any finite-dimensional module $M$ one has
\[
 D\bigl(\operatorname{soc}^{i+1}(M)/\operatorname{soc}^{i}(M)\bigr)
 \simeq
 \operatorname{rad}^{i}(DM)/\operatorname{rad}^{i+1}(DM).
\]
Apply this identity to $M=G_{66}$ and use its self-duality.  This gives
the right-hand column of \eqref{green:actual-layer-table}; in
particular, the bottom-to-top socle list is dualised term by term,
not reversed a second time.  The displayed socle has no constituent
$T_2$, which proves the final vanishing.
\end{proof}

\subsection{Recognition of the actual Green correspondent from its radical layers}

Retain the notation $B=R\rtimes E$, where
$R=k[x,y]/(x^5,y^5)$ and $k=\mathbf F_5$, and let
$J=\operatorname{rad}B=(x,y)B$.  Write $R_d$ for the homogeneous
degree-$d$ part of $R$, and put $P_{9,d}=R_d\otimes T_9$.
The presentation $V=\operatorname{coker}\Theta$, the nonzero
socle vector $s\in V_5$, and $U=V/ks$ are those of
Proposition~\ref{green:small-presentation}.  In particular,
\[
 \dim_kV=64,\qquad
 \operatorname{soc}V=T_2\oplus T_{10},\qquad ks\cong T_2.
\]
The argument below recognizes a module from its radical
layers by determining its actual cubic relations.  Thus the
use of the layer diagram does not presume that equal layer
diagrams determine isomorphic modules.

\paragraph{The tensor identities used below.}
These identities follow from the fixed simple-module labels,
rather than from a decomposition or rank calculation for $G$.
Write $\varepsilon=\det W$, and let
$T_3=\{\omega,\omega^2\}$ denote the rational two-dimensional
module obtained from the nontrivial characters of $E/Q_8$ of
order three.  In this notation
\[
 \begin{aligned}
 T_2&=\varepsilon,& T_4&=\varepsilon T_3,&
 T_5&=\varepsilon W,& T_6&=W,\\
 T_7&=\operatorname{Sym}^2W,& T_8&=\varepsilon T_7,&
 T_9&=WT_3,& T_{10}&=\varepsilon WT_3.
 \end{aligned}
\]
Products of modules in these formulas mean tensor products.
The elementary tensor rules needed here are
\begin{gather*}
 T_3T_3=2T_1\oplus T_3,\qquad T_7T_3=2T_7,\qquad
 T_7T_7=T_1\oplus T_3\oplus2T_8,\\
 WW=T_2\oplus T_7,\qquad WT_7=T_5\oplus T_{10}.
\end{gather*}
For the first rule, expand $(\omega+\omega^2)^2$.
For the next two, restrict $T_7$ to the normal quaternion
subgroup $Q_8$: it is the sum of its three nontrivial
one-dimensional characters, permuted cyclically by $E$.
Twisting by $\omega$ or $\omega^2$ therefore preserves
$T_7$.  In $T_7T_7$, the three diagonal character products
form the permutation module $T_1\oplus T_3$; the six
off-diagonal products give two copies of $T_8$, the
central element $z_E$ acting on them as $+1$.
The fourth rule is the symmetric--alternating decomposition
of $W\otimes W$.  For the last, multiplication gives
\[
 0\longrightarrow W\otimes\bigwedge^2W
 \longrightarrow W\otimes\operatorname{Sym}^2W
 \longrightarrow\operatorname{Sym}^3W\longrightarrow0,
\]
which splits as an $E$-sequence.  Here
$\operatorname{Sym}^3W=T_{10}$.  One can see this directly
from the fixed two-dimensional matrices: its central
$z_E$-weight is $3$ and its trace at the order-three
generator $c$ is $1$, whereas $2T_5$ has trace $3$.
These distinguish the possible rational constituents with
that central weight.

It follows that $R_1=W$, $R_2=T_7$, and $R_3=T_{10}$.
Multiplication $R_3\otimes R_5\to R_8$ is a perfect pairing,
as is seen by pairing each monomial with its complementary
monomial to $x^4y^4$.  The action on $R_8$ is
$(\det W)^4=1$, so $R_5\cong D(R_3)=T_9$.
The tensor decompositions in the proof are now obtained by
substitution in the preceding five rules.  In particular,
\[
 P_{9,2}=2T_5\oplus2T_{10},\quad
 P_{9,3}=2T_1\oplus T_3\oplus4T_8,\quad
 P_{9,5}=2T_2\oplus T_4\oplus4T_7.
\]
Finally, the characters $\omega,\omega^2$ are interchanged
by the Frobenius automorphism of $\mathbf F_{25}/\mathbf F_5$.
They give $\operatorname{End}_E(T_4)=\mathbf F_{25}$;
the nonisomorphic conjugate pair $W\omega,W\omega^2$ gives
$\operatorname{End}_E(T_9)=\mathbf F_{25}$ in the same way.
The quaternion-character orbit description makes $T_8$
absolutely simple, so $\operatorname{End}_E(T_8)=k$.

\begin{prp}\label{green:radical-recognition}
Let $G$ be an indecomposable $B$-module whose radical factors
are those in the right-hand column of
\eqref{green:actual-layer-table}, with $J^7G=0$.
If $S_9\cong T_9$ is any $E$-stable lift of the indicated
summand of $G/JG$, then its $B$-span $U'=BS_9$ satisfies
\[
 U'\cong U,
 \qquad G/U'\cong A_3=D\bigl(R/(x,y)^2\bigr).
\]
Moreover $U'=Be_9G$, where $e_9$ is the primitive central
idempotent of $kE$ belonging to $T_9$; thus this submodule
is independent of the choice of the lift $S_9$.
Consequently $G\cong G^\sharp$.
\end{prp}

\begin{proof}
Since $5\nmid |E|$, the required lift exists.  Choose also an
$E$-stable lift $S_5\cong T_5$ of the other head summand.
Nakayama's lemma gives $G=B(S_9\oplus S_5)$.

\paragraph{The submodule generated by $T_9$.}
The tensor identities
\[
 W\otimes T_9\cong T_4\oplus2T_7,
 \qquad W\otimes T_5\cong T_1\oplus T_8,
 \qquad R_2\otimes T_5\cong T_6\oplus T_9
\]
hold for $W=R_1=T_6$.  The last tensor product has no
constituent in $J^2G/J^3G$.  Hence the products of degree two
with $S_5$ lie in $J^3G$, and
\[
 J^2G=J^2U'+J^3G.
\]
The quotient $J^2G/J^2U'$ therefore equals its own radical.
Nakayama's lemma implies
\begin{equation}\label{green:equal-second-radicals}
 J^2G=J^2U'.
\end{equation}
In particular $J^dG=J^dU'$ for every $d\geq2$.

As $U'$ is generated by $S_9$, one has $U'=S_9+JU'$.
The chosen lift is disjoint from $JG$, so
$U'\cap JG=JU'$.  The first two tensor identities, together
with the surjection
\[
 W\otimes(T_9\oplus T_5)\longrightarrow JG/J^2G,
\]
show that the image of $JU'$ in $JG/J^2G$ is precisely
$T_4\oplus2T_7$.  The other summand $T_1$ must come from
$W\otimes S_5$.  Therefore $G/U'$ has head $T_5$, radical
$T_1$, and radical square zero.  Since
\[
 \operatorname{Hom}_E(W\otimes T_5,T_1)\cong k,
\]
there is, up to isomorphism, a unique such module with nonzero
radical: its multiplication is the nonzero invariant pairing
$W\otimes W^*\to k$.  This identifies
\begin{equation}\label{green:head-generated-quotient}
 G/U'\cong A_3=D\bigl(R/(x,y)^2\bigr).
\end{equation}
In particular $\dim_kU'=63$.  Its radical layers are those
displayed for $G$, with the summand $T_5$ removed in degree
zero and the summand $T_1$ removed in degree one.
This submodule is intrinsic.  All constituents $T_9$ of
$JG$ occur in degree four, so
$e_9G\subseteq S_9+J^4G$.  By
\eqref{green:equal-second-radicals}, the latter space is
contained in $U'$.  Conversely $S_9\subseteq e_9G$, and
therefore $U'=Be_9G$.

\paragraph{The cubic relation is an actual relation.}
The chosen lift defines a projective cover
$f:P_9=R\otimes T_9\twoheadrightarrow U'$.
This epimorphism is strict for the radical filtrations:
$f(J^dP_9)=J^dU'$ for every $d$.  In degrees zero, one and
two its associated graded map is an isomorphism.  In degree
three, the tensor identity
\[
 P_{9,3}\cong2T_1\oplus T_3\oplus4T_8
\]
shows that the kernel of
$P_{9,3}\to J^3U'/J^4U'$ is a single simple submodule
$S\cong T_8$.  Its image under $f$ lies in $J^4U'=J^4G$.
The latter module has no composition factor $T_8$.
Restriction to $E$ is semisimple, so the $E$-map
$f|_S$ is zero.  Thus $S$ is a homogeneous subspace of
the actual kernel of $f$, not merely of its associated
graded kernel.

\paragraph{Quadratic multiplication determines the cubic relation.}
The relevant tensor decompositions and endomorphism fields are
\begin{gather*}
 R_2\otimes T_8\cong T_2\oplus T_4\oplus2T_7,
 \qquad P_{9,5}\cong2T_2\oplus T_4\oplus4T_7,\\
 \operatorname{End}_E(T_8)=k,
 \qquad \operatorname{End}_E(T_4)\cong\mathbf F_{25},
 \qquad \mathbb K:=\operatorname{End}_E(T_9)\cong\mathbf F_{25}.
\end{gather*}
Fix the inclusion of the unique $T_4$ summand in
$R_2\otimes T_8$ represented by the quadratic matrix
\[
 \iota=\Psi_q=
 \begin{pmatrix}x^2&-y^2\\y^2&-x^2\\xy&0\end{pmatrix}.
\]
Let $\mu:R_2\otimes P_{9,3}\to P_{9,5}$ be multiplication,
and define
\begin{align*}
 \mathcal L:\operatorname{Hom}_E(T_8,P_{9,3})
 &\longrightarrow\operatorname{Hom}_E(T_4,P_{9,5}),\\
 q&\longmapsto\mu(1\otimes q)\iota.
\end{align*}
The field $\mathbb K$ acts on each Hom space by its action
on the $T_9$ factor of $P_9$.  Multiplication commutes with
this action, so $\mathcal L$ is $\mathbb K$-linear.  Its
source has dimension four over $k$, hence two over
$\mathbb K$; its target has dimension two over $k$, hence
one over $\mathbb K$.

The map $\mathcal L$ is nonzero for a structural reason.
Every degree-five monomial in $R$ is a product of a
degree-two and a degree-three monomial, so $\mu$ is
surjective.  Moreover
\[
 R_2\otimes(2T_1\oplus T_3)\cong4T_7.
\]
Thus the unique $T_4$ summand of $P_{9,5}$ must be supplied
by multiplication from the four $T_8$ summands of
$P_{9,3}$.  If $\mathcal L$ were zero, multiplication
would kill the $T_4$ summand in $R_2\otimes T_8$ for every
map $T_8\to P_{9,3}$, contradicting this surjectivity.
It follows that $\ker\mathcal L$ is one-dimensional
over $\mathbb K$.

The already established polynomial identity
$\Theta\Psi_q=0$ shows that the nonzero cubic map
$\Theta:T_8\to P_{9,3}$ lies in this kernel.  Hence
\begin{equation}\label{green:cubic-kernel-line}
 \ker\mathcal L=\mathbb K\Theta.
\end{equation}
Now the degree-five kernel of the associated graded map of
$f$ has type
\[
 \ker\bigl(P_{9,5}\to J^5U'/J^6U'\bigr)
       \cong2T_2\oplus2T_7.
\]
For any isomorphism $q:T_8\xrightarrow{\sim}S$, quadratic
products of $q(T_8)$ lie in this kernel, which contains no
$T_4$.  Therefore $\mathcal L(q)=0$.
Equation~\eqref{green:cubic-kernel-line} gives
$q=\lambda\Theta$ for some $0\ne\lambda\in\mathbb K$.
The scalar $\lambda$ is an $E$-automorphism of $T_9$ and
extends to a $B$-automorphism of $P_9$.  The actual
epimorphism $\widetilde f=f\circ(1_R\otimes\lambda)$
therefore annihilates $\operatorname{im}\Theta$.

\paragraph{Identification of the submodule and the extension.}
We obtain an epimorphism $V\twoheadrightarrow U'$.
Since $\dim_kV=64$ and $\dim_kU'=63$, its kernel is
one-dimensional and lies in $\operatorname{soc}V$.
The proved socle description
$\operatorname{soc}V=T_2\oplus T_{10}$ has a unique
one-dimensional submodule, namely $ks$.  Consequently
$U'\cong V/ks=U$.

Together with~\eqref{green:head-generated-quotient}, this
constructs an actual short exact sequence
\[
 0\longrightarrow U\longrightarrow G
       \longrightarrow A_3\longrightarrow0.
\]
It is nonsplit because $G$ is indecomposable and both end
terms are nonzero.  The uniqueness of the nonzero extension
class in Proposition~\ref{green:unique-extension} therefore
gives $G\cong G^\sharp$.
\end{proof}

\paragraph{A direct polynomial check of the nonzero multiplication map.}
The nonvanishing argument above uses only semisimple tensor
decompositions and multiplication of monomials.  It also has
the following short check in the fixed evaluation bases.
The cubic $E$-map
\[
 q_0=\begin{pmatrix}
 3xy^2&3x^3&x^2y\\
 x^2y&y^3&0\\
 x^3&xy^2&0\\
 3y^3&3x^2y&xy^2
 \end{pmatrix}:T_8\longrightarrow P_{9,3}
\]
satisfies
\[
 q_0\Psi_q=
 \begin{pmatrix}
 2x^3y^2&2xy^4\\
 x^4y&3x^2y^3\\
 xy^4&3x^3y^2\\
 2x^2y^3&2x^4y
 \end{pmatrix}\ne0
 \quad\text{in }R.
\]
Its equivariance is the polynomial intertwining identity on
the four fixed generators $i,j,c,z_E$ of $E$.

\begin{cor}\label{green:actual-identification}
The specified Green correspondent $G_{66}$ of the Held
simple $S_{4116}$ is isomorphic to $G^\sharp$.
In particular it admits the actual nonsplit sequence
\[
 0\longrightarrow V/ks\longrightarrow G_{66}
       \longrightarrow D\bigl(R/(x,y)^2\bigr)
       \longrightarrow0.
\]
\end{cor}
\begin{proof}
The actual radical layers supplied by
Lemma~\ref{green:actual-radical-layers} are exactly those in
Proposition~\ref{green:radical-recognition}.  A Green
correspondent is indecomposable, so that proposition applies.
\end{proof}

\paragraph{The base field.}
The recognition argument is proved first over the specified
rational field $\mathbf F_5$. In particular,
$\ker\mathcal L$ is one-dimensional over the field
$\mathbb K=\operatorname{End}_E(T_9)\cong\mathbf F_{25}$.
For every field extension $k'/\mathbf F_5$, scalar extension
is exact and preserves the constructed isomorphism and
short exact sequence.  Thus
\[
 k'\otimes_{\mathbf F_5}G_{66}
   \cong k'\otimes_{\mathbf F_5}G^\sharp
\]
with the corresponding scalar-extended end terms.  This
conclusion does not assert that the kernel argument is still
a field-line argument after scalar extension: the algebra
$k'\otimes_{\mathbf F_5}\mathbf F_{25}$ can split.  The
isomorphism is obtained over $\mathbf F_5$ before extending
the field.

% Polynomial vanishing for the model identified with the actual Green
% correspondent in Corollary green:actual-identification. The application
% also uses the independently proved canonical bridge for Q_5.
\subsection{A polynomial stable-Hom vanishing theorem}
\label{green:polynomial-Hom}

Retain the explicit polynomial module $G^\sharp$ of
Proposition~\ref{green:small-presentation} and the connecting class
$\alpha$ of Lemma~\ref{green:connecting-class}. Write
\[
 \Phi_\sharp=\begin{pmatrix}\Theta&B_\sharp\\0&\Delta\end{pmatrix},
 \qquad \mathcal P_0=R\otimes(T_9\oplus T_5),
\]
with top degrees zero and two as before. The matrices of $E$ on
these generators are those already fixed above; in the coefficient
tables we write $a=c$ and $z=z_E$ for the third and central
generators. Put
$Q^\alpha=\operatorname{Cone}(\alpha)[2]$ in the stable category.
The actual canonical bridge and Lemma~\ref{green:connecting-class}
give $Q_5\cong Q^\alpha$.

\begin{thm}\label{green:polynomial-vanishing}
For this explicitly presented module $G^\sharp$ one has
\[
 \dim_kG^\sharp=66,\qquad
 \operatorname{Ext}^1_B(G^\sharp,k)=0,\qquad
 \operatorname{Ext}^2_B(G^\sharp,k)=k\beta,
\]
where $\beta\ne0$.  Moreover,
\[
 \operatorname{Ext}^5_B(G^\sharp,N)=0,
 \qquad \alpha\beta\ne0\quad\text{in }\operatorname{Ext}^6_B(G^\sharp,N).
\]
Consequently,
\[
 \underline{\operatorname{Hom}}_B(Q_5,G^\sharp)
 =\underline{\operatorname{Hom}}_B(Q^\alpha,G^\sharp)=0.
\]
The proof uses polynomial identities and a homogeneous recurrence
for the image of each differential.
\end{thm}

We first describe the finite part of a projective resolution used
in the proof.  To avoid confusing it with the comparison maps below,
write $\mathcal P_n=R\otimes U_n$.  The dimensions, internal degrees and
$E$-characters of the spaces of free generators are
\begin{equation}
\begin{array}{c|c|l}
n&\dim U_n&\text{degree and character}\\\hline
0&6&0:T_9;\quad 2:T_5\\
1&6&3:2T_8\\
2&8&5:T_4;\quad6:T_5;\quad7:T_1+T_8\\
3&8&8:2T_6+T_9\\
4&10&11:T_1+T_8;\quad12:T_6+T_9\\
5&12&13:2T_2+T_4+2T_7;\quad15:T_3.
\end{array}
\label{green:free-generator-table}
\end{equation}
Within each row the basis is ordered by increasing degree.  Number
its vectors from zero.  The polynomial matrices $D_1,\ldots,D_5$
are displayed below.  Their columns are $k$-linearly independent.
Inductively, identify $U_n$ with the $k$-span of the columns of
$D_n$ inside $\mathcal P_{n-1}$.  Substitution of the four generator matrices
shows that these spans are $E$-stable and gives the characters in
\eqref{green:free-generator-table}.  This defines the $E$-action on
$\mathcal P_n$ and makes every $D_n$ a $B$-homomorphism.  For example, on the
degree-$13$ part of $U_5$ the central element $z$ is $-1$, the
$Q_8$-fixed space has dimension four, and $a$ has characteristic
polynomial $(X-1)^2(X^2+X+1)$ on that fixed space.  The other six
dimensions form two copies of the orbit of the three nontrivial
$Q_8$-characters.  This gives $2T_2+T_4+2T_7$.  On the degree-$15$
part $Q_8$ acts trivially, $z$ acts as $1$, and $a$ has characteristic
polynomial $X^2+X+1$, giving $T_3$.

\begin{lem}[Homogeneous image recurrence]\label{poly:image-recurrence}
Let $D:R\otimes U\to R\otimes V$ have degree zero for integer
degrees on the chosen homogeneous bases, where
$R=k[x,y]/(x^5,y^5)$. Write $C_j$ for the $j$th column, of degree
$d_j$. Define $I_d=(\operatorname{im}D)_d$. Starting with $I_d=0$
below the first column degree,
\begin{equation}\label{poly:degree-image-formula}
 I_d=\langle C_j:d_j=d\rangle_k+x I_{d-1}+y I_{d-1}.
\end{equation}
In degree $d$, read the columns in source order, followed by $x$
and then $y$ times the previous basis, in each case in its order
of insertion. Order the coordinates $x^ay^be_j$ lexicographically
by $(a,b,j)$. For a new vector $V$ whose least nonzero coordinate
is $p$, insert $V/V_p$ if $p$ has no stored vector. Otherwise
replace $V$ by
\begin{equation}\label{poly:pivot-formula}
                         V-V_pU_p ,
\end{equation}
where the stored vector $U_p$ has least coordinate $p$ and
$(U_p)_p=1$. Repeat until insertion or zero. The inserted vectors
form a basis of $I_d$. Their least positions are precisely the
possible least positions of nonzero elements of $I_d$.
The same insertion rule gives the rank of any ordered list of
vectors in fixed coordinates.
\end{lem}

\begin{proof}
A homogeneous monomial multiple of a column is either the
column itself or $x$ or $y$ times a multiple of degree one lower.
This proves \eqref{poly:degree-image-formula}, including after
truncation. Each subtraction in \eqref{poly:pivot-formula}
moves the least nonzero coordinate to a strictly later position.
At each insertion the new vector belongs to the span of the old
vectors and the vector being processed, and the reverse inclusion
follows by reversing the subtractions. The distinct least
positions give independence. In a linear combination the first
least position with nonzero coefficient survives. Induction on
the degree now gives the assertion.
\end{proof}

\begin{lem}\label{green:finite-resolution}
The displayed matrices give an exact sequence
\[
 \mathcal P_5\xrightarrow{D_5}\mathcal P_4\xrightarrow{D_4}\mathcal P_3
 \xrightarrow{D_3}\mathcal P_2\xrightarrow{D_2}\mathcal P_1
 \xrightarrow{D_1}\mathcal P_0\longrightarrow G^\sharp\longrightarrow0.
\]
Its terms through $\mathcal P_4$ are minimal.
\end{lem}
\begin{proof}
First, $D_1=\Phi_\sharp L$, where
\[
 L=\begin{pmatrix}
 0&3&4&0&0&0\\3&0&0&0&4&0\\0&0&0&0&0&1\\
 0&0&0&4&0&0\\1&0&0&0&0&0\\0&4&4&0&0&0
 \end{pmatrix},\qquad \det L=4\ne0.
\]
Thus its cokernel is exactly $G^\sharp$.  Multiplication of the
polynomial matrices gives $D_nD_{n+1}=0$ for $1\le n\le4$.
All these identities are in $R$; terms divisible by $x^5$ or $y^5$
are zero.

Apply Lemma~\ref{poly:image-recurrence} to the displayed
differentials with the generator degrees in
\eqref{green:free-generator-table}. The numbers of insertions from
the first column degree $d_0$ onward are
\[
\begin{array}{c|r|l|r}
n&d_0&\dim_k(\operatorname{im}D_n)_{d_0},\,
           \dim_k(\operatorname{im}D_n)_{d_0+1},\,\ldots&\text{sum}\\\hline
1&3 &6,12,16,18,16,10,4,2&84\\
2&5 &2,6,14,14,14,10,6&66\\
3&8 &8,16,24,28,26,18,10,4&134\\
4&11&4,14,14,14,12,8&66\\
5&13&10,20,32,38,36,26,16,6&184.
\end{array}
\]
For instance, the six degree-three columns of $D_1$ have six
distinct insertion positions after normalization and subtraction.
Their $x$- and $y$-multiples give twelve insertions in degree
four, since there is no new column of degree four. In every
degree the coordinates outside $0\leq a,b\leq4$ are discarded.
All omitted degrees give zero.

The consecutive image dimensions add to
\[
 \begin{aligned}
 84+66&=150=\dim \mathcal P_1,&
 66+134&=200=\dim \mathcal P_2,\\
 134+66&=200=\dim \mathcal P_3,&
 66+184&=250=\dim \mathcal P_4.
 \end{aligned}
\]
Since consecutive images lie in the corresponding kernels, the sequence is exact at
$\mathcal P_1,\mathcal P_2,\mathcal P_3,\mathcal P_4$.  In particular, the first image has dimension
$84$, so its cokernel has dimension $150-84=66$.
The matrices $D_1,\ldots,D_5$ have entries in $(x,y)$.  Consequently
the surjections onto the successive syzygies through degree four
are projective covers.  No minimality assertion for $\mathcal P_5$ is
needed in what follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{green:polynomial-vanishing}]
Write $G=G^\sharp$.  Applying $\operatorname{Hom}_B(-,k)$ to the
finite minimal resolution, the differentials vanish because
$(x,y)k=0$.  The table therefore gives
$\operatorname{Ext}^1_B(G,k)=0$ and
$\operatorname{Ext}^2_B(G,k)=k$.  For the following coordinates we rescale the nonzero generator
$\beta$; only its invariant line matters in the criterion. Its
cochain is
\[
 \beta(e_5)=2,\qquad\beta(e_7)=1,
 \qquad\beta(e_j)=0\quad(j\ne5,7)
 \quad\text{on }\mathcal P_2.
\]
For completeness, on the degree-seven basis $e_4,e_5,e_6,e_7$ the
induced matrices are
\[
 I_2=\begin{pmatrix}0&0&4&0\\0&3&0&2\\4&0&0&0\\0&1&0&2\end{pmatrix},
 \quad J_2=\operatorname{diag}(4,1,4,1),
 \quad A_2=\begin{pmatrix}1&3&4&3\\2&2&2&1\\1&2&4&2\\1&3&1&4\end{pmatrix},
 \quad Z_2=I_4.
\]
The row $(0,2,0,1)$ is fixed by all four matrices.  This proves the
required invariance directly, without selecting an arbitrary
nonzero class after restriction to $R$.

We next prove $\operatorname{Ext}^5_B(G,N)=0$.  The only common
simple constituent of $U_5$ and $N$ is $T_4$, which occurs once in
each and is the socle of $N$.  Its endomorphism field is
$\mathbf F_{25}$.  It follows that
\[
 \dim_k\operatorname{Hom}_B(\mathcal P_5,N)=2,
\]
and all these homomorphisms take their values in $\operatorname{soc}N$.
The following two lists define $B$-homomorphisms $f,g:\mathcal P_4\to N$:
\[
\begin{array}{c|rrrrrrrrrr}
 j&0&1&2&3&4&5&6&7&8&9\\\hline
 f(e_j)&4yu&4yu&yv&xu&0&0&0&0&0&0\\
 g(e_j)&0&0&0&0&3y^2u&2xyu&4y^2v&3xyu&2x^2u&y^2u.
\end{array}
\]
Their equivariance follows by the same substitutions defining the
$E$-action on $U_4$.  Using the column of $D_5$ indexed by $4$, the relation $xv=yu$ and
$x^3u=y^3v$, one obtains
\[
 fD_5(e_4)=3xy^2u,\qquad gD_5(e_4)=4x^3u.
\]
The two elements $xy^2u,x^3u$ form a basis of $\operatorname{soc}N$.
Hence $fD_5$ and $gD_5$ are independent.  Since their target Hom
space has dimension two, the map
\[
 \operatorname{Hom}_B(\mathcal P_4,N)\longrightarrow
 \operatorname{Hom}_B(\mathcal P_5,N)
\]
is surjective.  This proves the required fifth Ext vanishing.

It remains to prove $\alpha\beta\ne0$.  It is enough to do so after
restriction to $R$, since restriction takes the Yoneda product
over $B$ to the product over $R$.  Use the tensor Tate resolution
of $k$ and order its degree-$n$ free generators by
$(i,n-i)$, $i=0,\ldots,n$, where $i$ is the homological degree
in the $x$-factor.  Its differential from the $i$th generator has
an $x$-component $x$ if $i$ is odd and $x^4$ if $i$ is even, and
a $y$-component $(-1)^i y$ or $(-1)^i y^4$ according as $n-i$
is odd or even.  For $t=x$ or $y$, put $\lambda_r=1$ for $r$ odd and $4$ for
$r$ even, and on the one-variable resolution define the
$k$-linear map
\[
 h_t(t^a e_r)=
 \begin{cases}
 t^{a-\lambda_{r+1}}e_{r+1},&a\ge\lambda_{r+1},\\
 0,&a<\lambda_{r+1}.
 \end{cases}
\]
In positive degree, $dh_t+h_td=1$ follows from
$\lambda_r+\lambda_{r+1}=5$. In degree zero it equals
$1-\pi_t$, where $\pi_t$ projects onto the constant term in
degree zero and is zero elsewhere. On the tensor resolution use
$h=h_x\otimes1+\pi_x\otimes h_y$. The signs in the tensor
differential give $d_Th+hd_T=1-\pi_x\otimes\pi_y$.

Lift $\beta$ to the same constant row $F_0$ in Tate degree zero.
For $1\le r\le3$ define $F_r$ on each free generator $e$ by
\begin{equation}\label{green:tate-lift-recurrence}
                    F_r(e)=h\bigl(F_{r-1}D_{r+2}(e)\bigr)
\end{equation}
and extend $R$-linearly. For $r=1$ the input has augmentation zero
because $\beta$ is a cocycle. For $r>1$ it is a cycle by the
previous chain identity and $D_{r+1}D_{r+2}=0$. Thus
$d_TF_r=F_{r-1}D_{r+2}$ at every step.

Consider the following two elements of $\mathcal P_5$:
\[
\begin{aligned}
 v_0={}&(0,3xy^2,x^3,x^2y,3y^3,3y^3,0,0,2y^3,4x^2y,0,4x)^{\mathsf t},\\
 v_1={}&(xy^2,4y^3,4x^2y,0,4x^3,x^3,y^3,4x^2y,0,xy^2,0,3y)^{\mathsf t}.
\end{aligned}
\]
Direct multiplication gives $D_5v_0=D_5v_1=0$.
Using \eqref{green:tate-lift-recurrence} and the displayed
$D_3,D_4,D_5$ gives the following rows in Tate degree three:
\[
\begin{array}{c|rrrr}
 & (0,3)&(1,2)&(2,1)&(3,0)\\\hline
 F_3v_0 & 3x^3&-3x^2y&0&0\\
 F_3v_1 & x^2y&-xy^2&xy^2&-y^3.
\end{array}
\]
Applying $h$ once more gives $w_0=3x^2e_{1,3}$ and
$w_1=xy e_{1,3}+y^2 e_{3,1}$ with $d_Tw_i=F_3v_i$.
The product $\alpha\beta$, regarded as a map
$\Omega_R^6G\to N$ modulo maps extending to $\mathcal P_5$,
has values
\[
 (\alpha\beta)(v_0)=3x^2v=3xyu,\qquad
 (\alpha\beta)(v_1)=xyv+y^2u=2y^2u.
\]
These values are independent of the choices of Tate lifts because
$\alpha$ annihilates the boundaries in Tate degree four.

Here is a two-coefficient obstruction to being a boundary.  In
degree two of $N$ use the basis
$y^2v,y^2u,x^2u,xyu$.  For a homomorphism
$\varphi:\Omega_R^6G\to N$ set
\[
 \mathcal L(\varphi)=
 3[xyu]\varphi(v_0)+[y^2u]\varphi(v_1),
\]
where the brackets mean the indicated degree-two coefficients.
If $\varphi=h|_{\Omega_R^6G}$ for a map $h:\mathcal P_5\to N$, then all
cubic entries of $v_0,v_1$ contribute only in degrees at least three.
The remaining entries are $4x$ and $3y$ in their common coordinate
$11$.  Write the degree-one part of $h(e_{11})$ as
$A\,yv+B\,xu+C\,yu$.  Then
\[
 \mathcal L(\varphi)=3(4C)+3C=0.
\]
On the displayed product, however,
\[
 \mathcal L(\alpha\beta)=3\cdot3+2=1\quad\text{in }\mathbf F_5.
\]
Thus the product cannot extend to $\mathcal P_5$, and its class is nonzero
in $\operatorname{Ext}^6_R(G,N)$, hence also in
$\operatorname{Ext}^6_B(G,N)$.  The stable-Hom conclusion now follows
from Proposition~\ref{green:yoneda-criterion}.
\end{proof}

\begin{rmk}\label{green:scope-of-polynomial-theorem}
The theorem concerns the displayed polynomial module $G^\sharp$ and
the cone $Q^\alpha$. The canonical bridge identifies the actual
$Q_5$ with this cone. Corollary~\ref{green:actual-identification}
identifies the specified $G_{66}$ with $G^\sharp$ by the actual
submodule $Be_9G_{66}$ and its forced cubic relations. Thus the
polynomial theorem applies to both prescribed objects. The
published layer data and their conversion by self-duality
supply the input for the recognition argument.
\end{rmk}

% Explicit polynomial tables forming part of the mathematical proof.
% All entries are in F_5[x,y]/(x^5,y^5).
\subsubsection*{Polynomial differentials}
Write $c_{n,j}=D_ne_j$ and number all columns and coordinates from zero.
\begingroup\scriptsize\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.15}
\[
D_{1}^{\mathsf t}=\begin{pmatrix}
-2xy^{2} & x^{2}y & 0 & y^{3} & 0 & y\\
0 & -y^{3} & -xy^{2} & x^{2}y & -x & 0\\
x^{3} & -2y^{3} & -xy^{2} & 0 & -x & 0\\
0 & x^{3} & y^{3} & 0 & 2y & 2x\\
xy^{2} & 0 & x^{3} & -y^{3} & 0 & 0\\
y^{3} & xy^{2} & x^{2}y & x^{3} & 0 & 0
\end{pmatrix}
\]
\endgroup
\begingroup\scriptsize\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.15}
\[
D_{2}^{\mathsf t}=\begin{pmatrix}
0 & -x^{2} & x^{2} & 0 & -y^{2} & xy\\
0 & y^{2} & -y^{2} & 0 & x^{2} & 0\\
x^{3} & -xy^{2} & 0 & 2x^{2}y & 2x^{3} & 2y^{3}\\
-2x^{2}y & 0 & 2y^{3} & xy^{2} & -2x^{2}y & x^{3}\\
y^{4}-2x^{4} & 2x^{2}y^{2} & 0 & x^{3}y & -2y^{4}-2x^{4} & -2xy^{3}\\
2xy^{3} & -2x^{3}y & 2x^{3}y & -y^{4} & -xy^{3} & x^{2}y^{2}\\
2x^{2}y^{2} & -2y^{4}-x^{4} & 2x^{4} & -xy^{3} & 2x^{2}y^{2} & 2x^{3}y\\
-xy^{3} & x^{3}y & x^{3}y & -2y^{4}+x^{4} & 0 & x^{2}y^{2}
\end{pmatrix}
\]
\endgroup
\begingroup\scriptsize\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.15}
\[
D_{3}^{\mathsf t}=\begin{pmatrix}
0 & y^{3} & 0 & -y^{2} & 0 & -x & -2y & x\\
0 & xy^{2} & -y^{2} & -2xy & 0 & 0 & x & 0\\
-2xy^{2} & 0 & x^{2} & 0 & -2x & y & 0 & 0\\
-2y^{3} & 0 & 0 & x^{2} & -y & 0 & 0 & 0\\
x^{2}y & 2y^{3} & 0 & 2y^{2} & 0 & 2x & 0 & 0\\
y^{3} & x^{2}y & -xy & 0 & 2y & 0 & 0 & 0\\
x^{3} & 0 & y^{2} & 0 & 0 & 0 & 2x & 0\\
-xy^{2} & x^{3} & 0 & 0 & x & -y & 0 & -y
\end{pmatrix}
\]
\endgroup
\begingroup\scriptsize\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.15}
\[
D_{4}^{\mathsf t}=\begin{pmatrix}
xy^{2} & -2y^{3} & 0 & x^{3} & xy^{2} & 0 & 2y^{3} & x^{2}y\\
0 & 2y^{3} & x^{2}y & 0 & 2xy^{2} & x^{3} & -y^{3} & 0\\
0 & -2x^{3} & -xy^{2} & x^{2}y & -2y^{3} & 2x^{2}y & x^{3} & 0\\
x^{2}y & 2xy^{2} & -2x^{3} & y^{3} & 2x^{2}y & -2y^{3} & 0 & x^{3}\\
x^{3}y & 0 & -y^{4}-2x^{4} & 2xy^{3} & 2x^{3}y & 0 & x^{2}y^{2} & x^{4}\\
-y^{4}+x^{4} & 2x^{3}y & 0 & 0 & -y^{4} & -2x^{2}y^{2} & 0 & -xy^{3}\\
-x^{2}y^{2} & xy^{3} & -x^{3}y & 2y^{4}+2x^{4} & 2x^{2}y^{2} & -y^{4}-2x^{4} & xy^{3} & -x^{3}y\\
-2y^{4} & -x^{3}y & 2xy^{3} & x^{2}y^{2} & 2y^{4}+x^{4} & x^{2}y^{2} & -2x^{3}y & -2xy^{3}\\
-xy^{3} & -y^{4}+2x^{4} & 0 & 0 & -xy^{3} & -2x^{3}y & 2y^{4} & -x^{2}y^{2}\\
-2x^{3}y & x^{2}y^{2} & x^{4} & 0 & 0 & -xy^{3} & 0 & 2y^{4}-2x^{4}
\end{pmatrix}
\]
\endgroup
\begingroup\scriptsize\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.15}
\[
D_{5}^{\mathsf t}=\begin{pmatrix}
0 & 0 & 0 & 0 & x & -y & 0 & -2y & 0 & 0\\
0 & 0 & 0 & 0 & 0 & x & 0 & 0 & -y & 0\\
0 & 0 & 0 & 0 & -y & 0 & x & 0 & 0 & -y\\
0 & 0 & 0 & 0 & 0 & 2y & 0 & 0 & 0 & x\\
xy & 0 & 0 & -y^{2} & 0 & 0 & 2y & 0 & -2x & 0\\
0 & xy & 0 & -2y^{2} & 0 & 0 & 0 & 0 & -2x & 0\\
y^{2} & 0 & xy & 0 & 0 & 0 & 0 & -2x & 0 & 0\\
x^{2} & x^{2} & 0 & 2xy & -y & 0 & 0 & 0 & 0 & y\\
0 & 0 & x^{2} & y^{2} & 0 & 0 & 2y & 0 & -x & 0\\
0 & 0 & y^{2} & x^{2} & 0 & -y & 0 & -2y & 0 & 0\\
-2x^{2}y^{2} & 2x^{2}y^{2} & -x^{3}y & xy^{3} & 0 & -x^{3} & xy^{2} & 2x^{3} & -2x^{2}y & y^{3}\\
-2y^{4}-x^{4} & -2y^{4} & xy^{3} & -x^{3}y & -x^{2}y & xy^{2} & x^{3} & 2xy^{2} & -2y^{3} & 0
\end{pmatrix}
\]
\endgroup
\begin{cor}\label{green:actual-vanishing}
For the actual canonical terminal quotient $Q_5$ and the specified
Held Green correspondent $G_{66}$, one has
\[
 \underline{\operatorname{Hom}}_H(Q_5,G_{66})=0.
\]
Consequently, for the prescribed tail
$L_5=[R_{30}\xrightarrow{d_5}G_{66}]$,
\[
 \operatorname{Hom}_{D_{\mathrm{sg}}(B)}(C_5,L_5)=0.
\]
This proves the zero entry in the socle Hom matrix of
Proposition~\ref{limits:simple-hom-interface} by structural arguments.
The opposite entry is established in Theorem~\ref{opposite:actual-one}.
\end{cor}
\begin{proof}
Corollary~\ref{green:actual-identification} gives
$G_{66}\cong G^\sharp$. Apply
Theorem~\ref{green:polynomial-vanishing} and the actual canonical
identification $Q_5\cong Q^\alpha$ to obtain the first vanishing.
Corollary~\ref{poly:actual-five-strings} gives both
$\underline{\operatorname{Hom}}_H(Q_5,R_{30})=0$ and
$\operatorname{Ext}^1_H(Q_5,R_{30})=0$.
The exact sequence in Corollary~\ref{direct:zero-corner-entry}
therefore identifies
$\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(Q_5,L_5)$ with the first
vanishing space. Finally $C_5\cong Q_5$ in the singularity
category. This argument applies to the specified differential
$d_5$ and does not require changing it.
\end{proof}

% END sections/structural_limits.tex

% BEGIN sections/structural_opposite_hom.tex
\subsection{The opposite Hom value for the fifth simple}
\label{q5:opposite-notes}

Put $G=G^\sharp\cong G_{66}$, and retain the graded module $N$,
the projectives $\mathcal P_0,\ldots,\mathcal P_5$, and the
polynomial differentials $D_1,\ldots,D_5$ of
Lemma~\ref{green:finite-resolution}. All module actions and polynomial
identities in this calculation are over $R=k[x,y]/(x^5,y^5)$ with
$k=\mathbf F_5$ and $B=R\rtimes E$. Let $\mathcal K=\ker D_5$.
The established exactness gives
\[
 \dim_k \mathcal K=300-184=116.
\]
This dimension follows from the exactness calculation in
Lemma~\ref{green:finite-resolution}.

\subsubsection*{The sixth differential}
Number coordinates and columns from zero. Define a $12$-by-$14$
polynomial matrix $D_6$ by
\[
 D_6=\begin{pmatrix}A_6\\ B_6\end{pmatrix},
\]
where $A_6$ uses target coordinates $0,\ldots,5$ and $B_6$ uses
$6,\ldots,11$. The source generators have internal degrees
$16$ (the first six) and $17$ (the last eight).
\begingroup\small\setlength{\arraycolsep}{2.2pt}
\[
A_6^{\mathsf t}=\begin{pmatrix}
0 & -2xy^{2} & x^{3} & x^{2}y & -2y^{3} & -2y^{3}\\
xy^{2} & -y^{3} & -x^{2}y & 0 & -x^{3} & x^{3}\\
-y^{3} & x^{3} & 0 & 0 & 2x^{2}y & -x^{2}y\\
x^{2}y & xy^{2} & 0 & -x^{2}y & -y^{3} & 0\\
-xy^{2} & y^{3} & 2x^{2}y & 2xy^{2} & 2x^{3} & 0\\
0 & 0 & 2y^{3} & 0 & 2xy^{2} & -xy^{2}\\
-y^{4}+x^{4} & x^{3}y & -2xy^{3} & 2y^{4} & 0 & -x^{2}y^{2}\\
0 & -y^{4} & -2x^{2}y^{2} & 2xy^{3} & 0 & -2x^{3}y\\
-x^{3}y & 0 & 2y^{4}-2x^{4} & -x^{3}y & xy^{3} & xy^{3}\\
y^{4} & -2x^{3}y & -xy^{3} & 2y^{4}+x^{4} & -2x^{2}y^{2} & -2x^{2}y^{2}\\
-2x^{2}y^{2} & -xy^{3} & -2x^{3}y & -x^{2}y^{2} & x^{4} & -y^{4}-x^{4}\\
0 & -2y^{4}-x^{4} & -x^{2}y^{2} & 2xy^{3} & -2x^{3}y & -x^{3}y\\
2x^{3}y & x^{2}y^{2} & 2y^{4} & 2x^{3}y & -xy^{3} & 0\\
x^{2}y^{2} & -xy^{3} & -2x^{3}y & -x^{2}y^{2} & -y^{4}+x^{4} & y^{4}-2x^{4}
\end{pmatrix}.
\]
\endgroup
\begingroup\small\setlength{\arraycolsep}{2.2pt}
\[
B_6^{\mathsf t}=\begin{pmatrix}
0 & 0 & 2y^{3} & -x^{2}y & 0 & -x\\
y^{3} & -x^{2}y & 0 & xy^{2} & 0 & -2y\\
x^{3} & -xy^{2} & 0 & y^{3} & x & 0\\
xy^{2} & x^{3} & y^{3} & -2x^{2}y & 0 & 0\\
0 & 0 & x^{3} & -2xy^{2} & 0 & 2y\\
-2x^{2}y & -2y^{3} & 0 & x^{3} & -y & 0\\
-x^{3}y & xy^{3} & x^{2}y^{2} & 0 & 0 & 0\\
2y^{4}-x^{4} & 0 & 2x^{3}y & 0 & x^{2} & 2y^{2}\\
-x^{2}y^{2} & y^{4}-x^{4} & 0 & 0 & y^{2} & 2x^{2}\\
0 & 2xy^{3} & 0 & 0 & 0 & 0\\
-2xy^{3} & -x^{3}y & y^{4}+2x^{4} & 0 & 0 & xy\\
-2y^{4} & -2x^{2}y^{2} & -x^{3}y & 0 & -x^{2} & -2y^{2}\\
-x^{2}y^{2} & -y^{4}-2x^{4} & -xy^{3} & 0 & 2y^{2} & -x^{2}\\
-2xy^{3} & -x^{3}y & -2y^{4}-2x^{4} & 0 & 0 & -xy
\end{pmatrix}.
\]
\endgroup

Direct multiplication gives $D_5D_6=0$.
With target degrees from \eqref{green:free-generator-table},
the insertions in Lemma~\ref{poly:image-recurrence} by degree
are
\[
\begin{array}{c|rrrrrrrr}
d&16&17&18&19&20&21&22&23\\\hline
\dim_k(\operatorname{im}D_6)_d&6&20&22&24&22&16&4&2 .
\end{array}
\]
Their sum is $116=\dim_k\mathcal K$. Thus
\begin{equation}\label{q5:sixth-image}
                   \operatorname{im}D_6=\mathcal K.
\end{equation}
The free source has dimensions $6$ and $2\cdot6+8=20$ in
degrees $16$ and $17$. The first two entries of the table
therefore show that all relations are in degrees at least $18$.

\subsubsection*{The sixth Ext group}

\begin{lem}\label{q5:sixth-head}
The graded head of $\mathcal K$ has character
\[
 (\mathcal K/\mathfrak m\mathcal K)_{16}\cong T_6\oplus T_9,
 \qquad
 (\mathcal K/\mathfrak m\mathcal K)_{17}\cong T_4\oplus2T_7,
\]
and no other nonzero component.
\end{lem}
\begin{proof}
The preceding generation and independence statements give
$\dim \mathcal K_{16}=6$, $\dim \mathcal K_{17}=20$, and identify multiplication as
an injection $W\otimes \mathcal K_{16}\hookrightarrow \mathcal K_{17}$.
The $E$-characters can be obtained from exactness of the already
established resolution, degree by degree; no choice of an
unequivariant kernel basis is needed.

Indeed, the homogeneous pieces of $R$ are
\[
\begin{array}{c|ccccccccc}
d&0&1&2&3&4&5&6&7&8\\\hline
R_d&T_1&T_6&T_7&T_{10}&T_3+T_8&T_9&T_7&T_5&T_1.
\end{array}
\]
For $d\le4$ this is the decomposition of binary forms; for $d>4$
it follows from the perfect pairing $R_d\otimes R_{8-d}\to R_8=k$.
Multiplying these characters by the displayed top characters of
$\mathcal P_3,\mathcal P_4,\mathcal P_5$ gives
\[
\begin{array}{c|cc}
 &d=16&d=17\\\hline
\mathcal P_5&6T_6+8T_9&4T_2+5T_4+14T_7\\
\mathcal P_4&7T_6+8T_9&3T_2+3T_4+9T_7\\
\mathcal P_3&2T_6+T_9&0.
\end{array}
\]
All earlier terms, and $G$, vanish in these degrees. The alternating
sum is consequently
\[
 [\mathcal K_{16}]=[T_6]+[T_9],\qquad
 [\mathcal K_{17}]=[T_2]+2[T_4]+5[T_7].
\]
Finally
\[
 W\otimes(T_6\oplus T_9)\cong T_2\oplus T_4\oplus3T_7.
\]
Subtracting this injected radical component gives the asserted
head in degree $17$. Semisimplicity of $kE$ turns these character
identities into module isomorphisms. The generating table excludes
any higher head component.
\end{proof}

\begin{prp}\label{q5:ext-six-four}
For the actual Green correspondent, identified with the explicit
polynomial module, one has
\[
 \dim_k\operatorname{Ext}^6_B(G_{66},N)=4.
\]
More precisely, precomposition with a graded projective cover
$\mathcal P_6\twoheadrightarrow \mathcal K$ gives the first identification in
\[
 \operatorname{Hom}_B(\mathcal P_6,N)
 \cong\operatorname{Hom}_B(\mathcal K,N)
 \cong\operatorname{Ext}^6_B(G_{66},N),
\]
and every homomorphism in these spaces is homogeneous of degree $-14$.
\end{prp}
\begin{proof}
Choose an $E$-equivariant graded section of the head of $\mathcal K$; this
exists because $5\nmid|E|$. It gives the graded projective cover
\[
 \mathcal P_6=
 (R\otimes(T_6\oplus T_9))\langle16\rangle
 \oplus(R\otimes(T_4\oplus2T_7))\langle17\rangle,
\]
where the angle brackets specify top degrees. The presentation
above proves that its kernel is concentrated in degrees at least
$18$. This assertion is independent of the chosen graded section:
there are six generators in degree $16$, eight new generators in
degree $17$, and the corresponding degree-$17$ multiplication map
is injective.

The only common constituents of the top of $\mathcal P_6$ and $N$
are $T_9$ and $T_4$, each occurring once in each module. Their
endomorphism fields are both $\mathbf F_{25}$. Hence
\[
 \operatorname{Hom}_B(\mathcal P_6,N)
 \cong\operatorname{End}_E(T_9)\oplus\operatorname{End}_E(T_4)
\]
as $k$-spaces, of total dimension four. The target copies lie in
$N_2$ and $N_3$, whereas the source copies lie in degrees $16$ and
$17$. Every such map therefore has degree $-14$. Since $N_d=0$
for $d\ge4$, it kills every relation of total degree at least $18$.
Thus all four maps descend to $\mathcal K$.

To quotient by maps extending to $\mathcal P_5$, recall that the
only common constituent of its top and $N$ is $T_4$, which is
$\operatorname{soc}N$. Every map $\mathcal P_5\to N$ therefore
annihilates $\mathfrak m\mathcal P_5$. The displayed generators of
$\mathcal K$ all lie in $\mathfrak m\mathcal P_5$, so the restriction to $\mathcal K$
of every map $\mathcal P_5\to N$ is zero. Dimension shifting gives the
last isomorphism and the claimed dimension. The established
identification $G_{66}\cong G^\sharp$ transfers the result to the
specified actual Green module.
\end{proof}

\subsubsection*{Representatives of the four classes}

The particular columns above form an equivariant choice of the
sixth projective cover. Equivalently, their degree-$16$ and
chosen degree-$17$ spans are invariant under the four specified
$E$-generators. This is checked by substituting those generators
in the displayed polynomial columns. Explicitly, the top matrices
$G_n(g)$ are determined recursively by
\[
 D_nG_n(g)=G_{n-1}(g)\,g_R(D_n),
 \qquad g\in\{i,j,a,z\},\quad1\le n\le6,
\]
starting with the displayed evaluation-basis action on
$T_9\oplus T_5$. These identities also specify the action used
in the following Hom table without an external matrix file. Put
\[
 s=x^2yv=xy^2u,\qquad t=x^3u=y^3v.
\]
The following table gives four $B$-maps $\mathcal K\to N$, evaluated on
$c_0,\ldots,c_{13}$. All omitted values are zero.
\[
\begin{array}{c|ccccccccc}
 &c_0&c_1&c_2&c_4&c_5&c_6&c_9&c_{10}&c_{13}\\\hline
 h_0&y^2v&3x^2u&x^2v&2x^2u&xyv&0&0&0&0\\
 h_1&2x^2v&xyv&y^2v&4xyv&x^2u&0&0&0&0\\
 h_2&0&0&0&0&0&3t&2t&s&s\\
 h_3&0&0&0&0&0&s&4s&t&t.
\end{array}
\]
Their equivariance follows by substitution in $i,j,a,z$; the
relation argument in Proposition~\ref{q5:ext-six-four} proves
that they descend from the projective cover. They are independent:
$h_0,h_1$ have independent values at $c_0$, as do $h_2,h_3$ at
$c_{10}$, and the two pairs occur in different top degrees.
They therefore form a basis of the four-dimensional Ext group.

For the last pair there is an especially short equivariance check.
On the degree-$17$ head, let $\lambda$ and $\mu$ be the coefficient
functionals
\[
 \lambda(\textstyle\sum a_jc_j)=a_6-a_9,
 \qquad
 \mu(\textstyle\sum a_jc_j)=a_{10}+a_{13}.
\]
The quotient map $h_3$ is $\lambda s+\mu t$. On $(s,t)$ the
matrices of $i,j,z,a$ are respectively
\[
 I_2,\quad I_2,\quad4I_2,\quad
 \begin{pmatrix}2&4\\2&2\end{pmatrix}.
\]
Substitution in the columns gives exactly these transformations
for the quotient coordinates $(\lambda,\mu)$. Moreover
\[
 J=\begin{pmatrix}0&1\\3&0\end{pmatrix}
\]
commutes with all four matrices, and $h_2=Jh_3$.

\subsubsection*{The prescribed cyclic source and its actual pullback}

We now identify the map needed for the opposite Hom value. Retain
$C=Q\rtimes E_Q$, $R_{30}=\operatorname{Ind}_C^H J_{1,31}$ and
$G=G_{66}\cong G^\sharp$. Write $e_0,\ldots,e_5$ for the
generators of $\mathcal P_0$, with the last two in degree two.
For $\mathcal P_n$ we use the bases of the displayed matrices $D_n$.

\begin{lem}\label{opposite:actual-cyclic-line}
The stable space $\underline{\operatorname{Hom}}_H(R_{30},G)$
is one-dimensional. Under stable Frobenius adjunction it is generated
by the $C$-map $J_{1,31}\to G$ taking its generator to the class of
\[
 s_0=x^2e_0+y^2e_2+3xy e_3+e_4.
\]
In particular the prescribed differential $d_5$ is a nonzero scalar
multiple of the induced stable map.
\end{lem}
\begin{proof}
In the fixed evaluation basis, $h=z^{-1}j$ acts on these six
generators as $\operatorname{diag}(-1,1,-1,1,-1,1)$.
The central generator acts on $G_d$ as $2^{d+1}$.
The presentation and Proposition~\ref{green:small-presentation}
give $G_d=0$ for $d>6$. Thus weight $31$ occurs only in degrees
two and six.

There are no relations in degree two. Its weight-$31$ part has basis
\[
 e_4,\quad y^2e_0,\quad y^2e_2,\quad xy e_1,\quad
 xy e_3,\quad x^2e_0,\quad x^2e_2.
\]
Write the corresponding coefficients as $(a,b,c,d,e,f,g)$.
Comparing $x$ times this vector with the six columns of
$\Phi_\sharp$ gives exactly
\[
 b=d=g=0,\qquad c=f=a,\qquad e=3a.
\]
For example, the two bottom coordinates force the coefficients of
the second relation triple to be $(0,0,a)$; the four top coordinates
then give these equations. Hence its $x$-annihilator is $ks_0$.

In degree six the exact sequence of
Proposition~\ref{green:small-presentation} identifies $G_6$ with
$(\operatorname{coker}\Theta)_6$. Put
\[
 A_j=x^2y^4e_j,\quad B_j=x^3y^3e_j,\quad C_j=x^4y^2e_j
 \qquad(0\le j\le3).
\]
Multiplying the columns of $\Theta$ by the four degree-three
monomials gives precisely the reductions
\[
 (A_0,A_1,A_2,A_3)=(-C_2,-C_3,-C_0,-C_1),\qquad
 (B_0,B_1,B_2,B_3)=(-C_1,0,0,C_0).
\]
These relations leave the four $C_j$ independent. The weight-$31$
part is therefore $kC_0\oplus kC_2$, and both elements are in
$x^4G_{31}$. Corollary~\ref{cyc:position-rule}, or directly the
projective-factor quotient in Proposition~\ref{cyc:stable-hom},
now gives
\[
 \frac{(\ker x|_G)_{31}}{x^4G_{31}}=k[s_0].
\]
This is also the quotient for the actual cyclic coordinate
$X=\log(w_1)$ by Lemma~\ref{cyc:parameters}.

The prescribed differential has nonzero stable class: otherwise
its stable cone would split as $G\oplus R_{30}[1]$, contradicting
indecomposability of the image of the specified simple under the
stable equivalence. The one-dimensional calculation identifies
its class, up to a nonzero scalar, as asserted.
\end{proof}

\begin{prp}\label{opposite:actual-pullback}
Pullback by the prescribed $d_5$ gives a surjection
\[
 d_5^*:\operatorname{Ext}_B^6(G,N)
           \longrightarrow\operatorname{Ext}_B^6(R_{30},N),
 \qquad \dim_k\operatorname{Ext}_B^6(R_{30},N)=2.
\]
\end{prp}
\begin{proof}
By the preceding lemma we may use the induced map represented by
$s_0$. The following column vectors belong to
$\mathcal P_1,\ldots,\mathcal P_5$, respectively:
\[
\begin{aligned}
 s_1&=(0,3,1,0,0,0)^t,\\
 s_2&=(3x^2,3y^2,0,4y,0,0,4,0)^t,\\
 s_3&=(0,3,0,0,0,0,3,0)^t,\\
 s_4&=(2y,3y,3x,0,0,0,0,0,2,0)^t,\\
 s_5&=(0,0,0,0,2,3,0,0,3,0,0,0)^t.
\end{aligned}
\]
Direct multiplication of the displayed polynomial matrices gives
\[
 D_ns_n=
 \begin{cases}
 x s_{n-1},&n\text{ odd},\\
 x^4s_{n-1},&n\text{ even},
 \end{cases}
 \qquad 1\le n\le5.
\]
All columns have $h$-weight $-1$ and the successive central weights
required by the cyclic resolution. In $\mathcal P_6$ put
\[
 s_6=w=(y,3x,0,4y,2x,0,0,0,0,0,2,0,0,4)^t.
\]
The additional polynomial identity is
\[
 D_6w=x^4s_5.
\]

These equations compute the pullback for the actual subgroup,
despite the possible difference between $x$ and $X$.
Indeed write $x=X\upsilon$ with $\upsilon$ an $E_Q$-invariant
unit of constant term one. Every element of $\operatorname{rad}R$
has fifth power zero, so $\upsilon^5=1$. If
\[
 (b_0,b_1,b_2,b_3,b_4,b_5,b_6)=(0,1,5,6,10,11,15),
\]
replace $s_n$ by $\upsilon^{-b_n}s_n$.
The resulting equations use $X,X^4$ and hence lift the periodic
$kC$-resolution of $J_{1,31}$. At the sixth syzygy its image is
\[
 X^4\upsilon^{-11}s_5=\upsilon^{-15}x^4s_5=x^4s_5.
\]

Since $\Omega_C^6J_{1,31}=J_{1,21}$, stable adjunction gives
\[
 \operatorname{Ext}_B^6(R_{30},N)
 \cong\frac{(\ker x|_N)_{21}}{x^4N_{21}}
 =\operatorname{soc}N=k s\oplus kt.
\]
Here $s=xy^2u=x^2yv$, $t=x^3u=y^3v$, $x^4N=0$, and
the degree-three socle $T_4$ restricts to
two copies of $\chi_{21}$.

For the two socle-valued maps $h_2,h_3:\mathcal K\to N$
displayed above, put $\widetilde h_i=h_iD_6:\mathcal P_6\to N$.
They represent the corresponding Ext classes. Their displayed values
give
\[
 \widetilde h_2(w)=s,\qquad \widetilde h_3(w)=t.
\]
Thus their pullbacks form a basis of the target. This proves
surjectivity by explicit polynomial identities.
\end{proof}

\begin{thm}\label{opposite:actual-one}
For the prescribed Held stable tail $L_5$ and the fixed canonical
simple image $C_5$, one has
\[
 \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(L_5,C_5)=1.
\]
This calculation uses the structural identification of $Q_5$ and
$G_{66}$ and the prescribed differential class; it does not use
the fourteen-layer normalization of $L_5$.
\end{thm}
\begin{proof}
We may replace $C_5$ by its terminal quotient $Q_5$ in the
singularity category. The actual five-string restriction gives
\[
 \underline{\operatorname{Hom}}_B(Q_5,R_{30})=0,
 \qquad \operatorname{Ext}_B^1(Q_5,R_{30})=0,
 \qquad \dim_k\underline{\operatorname{Hom}}_B(R_{30},Q_5)=2.
\]
For the last equality, the $31$-socle positions in
$J_{3,11}$ and $J_{4,01}$ contribute one each.
Proposition~\ref{direct:cone-hom-one-syzygy} therefore identifies
\[
 \operatorname{Hom}_{D_{\mathrm{sg}}(B)}(L_5,Q_5)
 \cong\ker\bigl(\underline{\operatorname{Hom}}_B(G,Q_5)
                 \xrightarrow{d_5^*}
                 \underline{\operatorname{Hom}}_B(R_{30},Q_5)\bigr).
\]

Applying $\operatorname{Hom}(G,-)$ to the actual triangle
$N[6]\to Q_5\to k[3]\xrightarrow{\alpha[3]}N[7]$ gives
\[
 \underline{\operatorname{Hom}}_B(G,Q_5)
   \cong\operatorname{Ext}_B^6(G,N)/k(\alpha\beta),
\]
because $\operatorname{Ext}_B^2(G,k)=k\beta$ and
$\operatorname{Ext}_B^3(G,k)=0$.
The class $\alpha\beta$ is nonzero by
Theorem~\ref{green:polynomial-vanishing}, and the Ext space has
dimension four by Proposition~\ref{q5:ext-six-four}.
Thus this stable Hom space has dimension three.

Lemma~\ref{direct:relative-orthogonality} gives
$\operatorname{Hom}_{\mathcal S}(R_{30},k[r])=0$ for every
integer $r$, where $\mathcal S=D_{\mathrm{sg}}(B)$.
Consequently the same triangle identifies
\[
 \underline{\operatorname{Hom}}_B(R_{30},Q_5)
 \cong\operatorname{Ext}_B^6(R_{30},N).
\]
Naturality identifies the map between the two stable Hom spaces
with the pullback in Proposition~\ref{opposite:actual-pullback},
factored through the quotient by $k(\alpha\beta)$.
That line maps to zero, also by naturality, since
$d_5^*\beta\in\operatorname{Ext}_B^2(R_{30},k)=0$.
The induced map is therefore surjective onto a two-dimensional
space. Its kernel has dimension $3-2=1$.
\end{proof}

\paragraph{Application to the completed structural recognition.}
For the actual $V_5$, the corner class and stable endomorphism field
are supplied by the retained exact-adjunction argument and stable
full faithfulness. The actual structural calculation gives
\[
 \dim_k\operatorname{Hom}_D(V_5,S_f)=1,
 \qquad\operatorname{Hom}_D(S_f,V_5)=0.
\]
Proposition~\ref{corner21:either-entry-recognition} therefore reduces
recognition of $V_5$ to either one of
\[
 \dim_k\operatorname{Hom}_D(V_5,S_e)=2
 \quad\text{or}\quad
 \dim_k\operatorname{Hom}_D(S_e,V_5)=2.
\]
The actual simple-Hom interface sends these conditions to the
forward and reverse Hom values for $L_5,C_4$, respectively.
Theorem~\ref{corner26:actual-fourth-fifth-hom} proves the second
value by the actual lower canonical triangles and a universal
Yoneda product. The criterion then recognizes $V_5=N_f$ and gives
the first value. The recognition of $G_{150}$ in
Theorem~\ref{cyclic24:actual-recognition} supplies the two cross
values with $L_4,C_5$, while
Theorem~\ref{c426:actual-reverse-fourth} and the paired corner
criterion complete the other two $C_4$ entries.
The full structural matrix is recorded in
\ref{c426:all-fourth-hom-values}, with the actual corner and the
eight outside simple matches retained as inputs.

% END sections/structural_opposite_hom.tex

% BEGIN sections/structural_cross_hom.tex
\subsection{The remaining cross pair at the fifth quotient}
\label{q5cross:section}

The same actual restriction simplifies the two cross values involving
$Q_5$ and $L_4$. It removes two of the three composition maps in
Proposition~\ref{direct:cone-hom-one-syzygy}. The remaining map still
has to be identified for the actual Green correspondent.

Put $Q=Q_5$, $M=M_{90}$, $U=M^{\oplus2}$ and
$\mathcal S=D_{\mathrm{sg}}(B)$.

\begin{prp}\label{q5cross:relative-table}
The actual relative endpoint spaces have dimensions
\[
\begin{array}{c|ccc}
 V&\dim\operatorname{Hom}_{\mathcal S}(V,Q)
   &\dim\operatorname{Hom}_{\mathcal S}(Q,V)
   &\dim\operatorname{Hom}_{\mathcal S}(Q,V[1])\\\hline
 R_{30}&2&0&0\\
 M_{90}^{\oplus2}&0&4&0.
\end{array}
\]
\end{prp}
\begin{proof}
Use the actual five-string restriction in
Corollary~\ref{poly:actual-five-strings}. Both cyclic sources have
$h$-weight $-1$, so only $J_{3,11}$ and $J_{4,01}$ contribute.
The row for $R_{30}$ follows from their socle and top characters,
as in Theorem~\ref{opposite:actual-one}.

For $M$ the source is $J_{3,01}$. The stable position rule gives no
map from it into either surviving string. In the opposite direction,
the top generators of $J_{3,11}$ and $J_{4,01}$ can be sent to
positions one and zero of $J_{3,01}$, respectively. These are the
two independent stable maps. The syzygies of the two strings are
$J_{2,01}$ and $J_{1,01}$. Neither has a stable map to $J_{3,01}$:
the allowed target positions have weights $11$ or $21$, never $01$.
Thus $\operatorname{Ext}^1_H(Q,M)=0$. Stable adjunction and the
direct sum of two copies of $M$ prove the second row.
\end{proof}

Write $G=G_{150}$ and retain the actual prescribed map
$d_4:U\to G$. Define
\[
 g_-=\dim_k\underline{\operatorname{Hom}}_H(G,Q),\qquad
 g_+=\dim_k\underline{\operatorname{Hom}}_H(Q,G),
\]
\[
 b:\underline{\operatorname{Hom}}_H(Q,U)
       \longrightarrow\underline{\operatorname{Hom}}_H(Q,G),
 \qquad f\longmapsto d_4f,\qquad r=\operatorname{rank}_k b.
\]

\begin{cor}\label{q5cross:one-rank}
For the two actual cross spaces one has
\[
 \dim_k\operatorname{Hom}_{\mathcal S}(L_4,Q_5)=g_-+4-r,
 \qquad
 \dim_k\operatorname{Hom}_{\mathcal S}(Q_5,L_4)=g_+-r.
\]
Consequently their prescribed values $(2,2)$ are equivalent to
\[
 g_+-g_-=4,\qquad r=g_-+2.
\]
\end{cor}
\begin{proof}
In Proposition~\ref{direct:cone-hom-one-syzygy}, the map $a$ has
zero target and the map $c$ has zero source by the preceding table.
The remaining map $b$ has a four-dimensional source. The two exact
sequences therefore give
$\dim\operatorname{Hom}(L_4,Q)=g_-+\dim\ker b$
and $\dim\operatorname{Hom}(Q,L_4)=\dim\operatorname{coker}b$.
These are the stated formulas and equivalence.
\end{proof}

The Green endpoint spaces can be expressed through the actual
connecting class without repeating the canonical construction.
For a $B$-module $V$, put
\[
 A_j(V)=\operatorname{Ext}_B^j(V,k),\quad
 B_j(V)=\operatorname{Ext}_B^j(V,N),\quad
 \lambda_j(V)=\alpha_*:A_j(V)\longrightarrow B_{j+4}(V).
\]
Applying the two Hom functors to the established triangle for $Q_5$,
and using Proposition~\ref{green:yoneda-criterion}, gives
\[
\begin{aligned}
0&\longrightarrow\operatorname{coker}\lambda_2(V)
 \longrightarrow\underline{\operatorname{Hom}}_H(V,Q_5)
 \longrightarrow\ker\lambda_3(V)\longrightarrow0,\\
0&\longrightarrow D\ker\lambda_2(V)
 \longrightarrow\underline{\operatorname{Hom}}_H(Q_5,V)
 \longrightarrow D\operatorname{coker}\lambda_1(V)\longrightarrow0.
\end{aligned}
\]
These exact sequences specify the Green Ext groups and Yoneda maps
needed for $g_-$ and $g_+$. Their dimensions are not consequences of
the relative endpoint table.

\begin{lem}\label{q5cross:two-polynomial-coordinates}
Cyclic-source adjunction gives the explicit target
\[
 \operatorname{Ext}_H^5(M_{90},N)
   \cong \frac{(\ker x^2|_N)_{11}}{x^3N_{21}}
   =k\,x^2u\oplus k\,xyv.
\]
The same statement holds after extension to $K=\mathbf F_{25}$.
\end{lem}
\begin{proof}
The syzygy formula gives $\Omega_C^5J_{3,01}=J_{2,11}$.
Induction commutes with syzygy stably, so
Proposition~\ref{cyc:stable-hom} gives the quotient in the statement.
The four strings of $N$ have top weights $31,01,30,10$ and lengths
$4,3,3,1$, respectively. Their only weight-$11$ positions are
$x^2u$ and $xyv$, both killed by $x^2$.
The weight-$21$ space is the degree-three socle and is killed by
$x^3$. This proves the equality. Flat scalar extension preserves
the calculation.
\end{proof}

The dual of $b$ is precomposition by $d_4$ on
$\operatorname{Hom}_{\mathcal S}(G,Q_5[-1])$.
Its target is naturally $\operatorname{Ext}_H^5(U,N)$, because
$U$ is orthogonal to every shift of $k$.
On the subspace $\operatorname{coker}\lambda_1(G)$ of its source,
this map is induced by
\[
 d_4^*:\operatorname{Ext}_H^5(G,N)
             \longrightarrow\operatorname{Ext}_H^5(U,N).
\]
If $\ker\lambda_2(G)=0$, this is the whole map. Otherwise the
images of lifts of $\ker\lambda_2(G)$ are additional connecting
data. After splitting the two conjugate $75$-dimensional branches,
the displayed two-polynomial basis gives explicit coordinates for
each target. Establishing the required Green Ext groups and these
actual pullbacks remains necessary before either cross value can
be declared proved by the structural route.

% END sections/structural_cross_hom.tex

% BEGIN sections/green150_actual_first_relation.tex
% Actual Green-module recognition: a uniform first-relation theorem.
% All module-theoretic inputs below are published Green layers,
% Frobenius splitting of the Held simple, and elementary tensor identities.
% The small displayed polynomial maps replace the discovery rank checks.
% No fourteen-generator presentation of the actual module is assumed.

\subsection{The actual first relation of the 150-dimensional Green module}

Put $k=\mathbf F_5$, $R=k[x,y]/(x^5,y^5)$, $B=R\rtimes E$,
and $J=(x,y)B$. Write $W=R_1$, $\varepsilon=\det W$, and let
$T_3$ be the rational sum of the two nontrivial characters of
$E/Q_8$ of order three. Thus
\[
 T_4=\varepsilon T_3,\quad T_8=\varepsilon\operatorname{Sym}^2W,
 \quad T_9=WT_3,\quad T_{10}=\varepsilon WT_3.
\]
Let $G$ denote the actual Green correspondent of the rational Held
simple $S_{1850}$. It is not replaced below by a module chosen from
a dimension or a layer diagram.

\begin{lem}\label{g150:actual-layer-input}
The actual $G$ is indecomposable and self-dual. Its radical layers,
from the head downwards, are
\[
\begin{array}{c|l}
 d&J^dG/J^{d+1}G\\\hline
0&T_4\oplus2T_8\oplus T_{10}\\
1&T_3\oplus2T_6\oplus2T_8\oplus T_9\oplus T_{10}\\
2&2T_2\oplus2T_6\oplus2T_7\oplus2T_8\oplus2T_9\\
3&2T_2\oplus T_4\oplus2T_6\oplus4T_7\oplus T_9\\
4&2T_2\oplus T_4\oplus4T_5\oplus2T_7\oplus3T_{10}\\
5&T_3\oplus2T_5\oplus4T_8\oplus T_{10}\\
6&2T_8\oplus T_9\\
7&T_4\oplus T_9.
\end{array}
\]
Furthermore
\[
 \operatorname{End}_B(G)/\operatorname{rad}\operatorname{End}_B(G)
 \cong K=\mathbf F_{25}.
\]
\end{lem}

\begin{proof}
The simple principal-block list in
\cite[\S\S4.2.2--4.2.3]{Sannella2018} contains exactly one
rational simple of dimension $1850$. Duality preserves the block,
simplicity and dimension, so that simple is self-dual. Green
correspondence commutes with duality; hence its distinguished
indecomposable Green correspondent $G$ is self-dual.
The middle of the three unlabelled diagrams in
\cite[\S4.2.4, p.~81]{Sannella2018} is explicitly assigned to
$1850_1$ and has dimension $150$. Reading its socle factors from
bottom to top and dualising term by term gives the displayed list.
Here duality exchanges $T_5,T_6$ and $T_9,T_{10}$ and fixes the
other rational simples. This is the same conversion of socle
factors to radical factors as in Lemma~\ref{green:actual-radical-layers}.

The published scalar extension is
$K\otimes_kS_{1850}=S_{925a}\oplus S_{925b}$, with two distinct
Frobenius-conjugate absolutely simple modules. Green correspondence
commutes with finite separable scalar extension and carries these
to two distinct absolutely indecomposable conjugate modules.
Their dimensions are equal and sum to $150$, so both have dimension
$75$. Distinctness follows also from injectivity of Green
correspondence on the relevant indecomposable modules. The
endomorphism residue field of each absolute branch over $K$ is
$K$. Since $G$ is indecomposable, its endomorphism residue algebra
over $k$ is a field; its scalar extension to $K$ is $K\times K$.
It is therefore the quadratic field $K$.
\end{proof}

\begin{rmk}
The argument does not assume that $G$ has trivial source. In fact,
an indecomposable trivial-source $H$-module of full vertex $P$
is a summand of $\operatorname{Ind}_P^Hk=kE$. Since $P$ is normal
and $|E|$ is prime to five, these summands are inflated simple
$E$-modules. A $150$-dimensional Green module of full vertex $P$
cannot be one of them.
\end{rmk}

Let
\[
 H_0=T_4\oplus T_8^{\oplus2}\oplus T_{10},\qquad
 \mathcal P=R\otimes_k H_0.
\]
Choose an $E$-stable lift of the actual head and its projective
cover $\pi:\mathcal P\twoheadrightarrow G$. Write $\mathcal K=\ker\pi$.
Throughout this note the filtration on $\mathcal K$ is the induced
filtration $\mathcal K\cap J^d\mathcal P$; it is not its intrinsic
radical filtration. Thus its associated graded is the kernel of
$\operatorname{gr}_J\mathcal P\to\operatorname{gr}_JG$.
The first associated-graded relation is a submodule of
$R_1\otimes H_0$.

\begin{lem}\label{g150:nonrational-first-relation}
The degree-one part of $\operatorname{gr}_J\mathcal K$ is one copy
of $T_9$, contained in $R_1\otimes T_8^{\oplus2}$.
As a line in
\[
 \operatorname{Hom}_E(T_9,R_1\otimes T_8^{\oplus2})
 \cong K^2,
\]
it belongs to $\mathbf P^1(K)\setminus\mathbf P^1(k)$.
It is consequently unique up to change of basis in the two
$T_8$ head summands and change of generator of the relation.
\end{lem}

\begin{proof}
The tensor identities give
\[
 W\otimes H_0
 =T_3\oplus2T_6\oplus2T_8\oplus2T_9\oplus T_{10}.
\]
Subtracting the actual first radical factor in
Lemma~\ref{g150:actual-layer-input} leaves exactly $T_9$.
The only $T_9$ terms in this tensor product come from
$W\otimes T_8^{\oplus2}$, because
$W\otimes T_8=T_6\oplus T_9$.

The residue field $K$ lifts to a subfield of
$\operatorname{End}_B(G)$. This can be seen without a choice of
matrix realization: lift a root of the separable polynomial
$t^2-3$ from the residue field and correct it successively through
the powers of the nilpotent radical; the derivative $2t$ is a unit,
so the finite Newton correction produces an exact root.
The resulting $K$-action commutes with $B$. Choose the head lift
also $K$-linear, which is possible since $K\otimes_k kE$ is
semisimple. Then $\pi$ and its kernel are $K$-linear.

On the $T_8$-isotypic head, this field acts on the two-dimensional
multiplicity space over $k$. Its action has no invariant
one-dimensional $k$-subspace. A rational first-relation line would
lie in $W\otimes T_8\otimes\ell$ for a one-dimensional multiplicity
space $\ell$ over $k$. Stability of that relation under $K$ would
force $\ell$ to be invariant, a contradiction.
Finally $\mathrm{PGL}_2(k)$ is transitive on
$\mathbf P^1(K)\setminus\mathbf P^1(k)$: subtract the $k$-part
of a nonrational ratio and divide by its nonzero quadratic
coefficient. This proves the last assertion.
\end{proof}

\paragraph{A fixed polynomial convention.}
Use the displayed matrices for $W$ in Section~\ref{sec:local}
and the ordered polynomial basis of $\operatorname{Sym}^2W$.
For the order-three quotient on $T_3$, use
\[
 C=\begin{pmatrix}0&4\\1&4\end{pmatrix},\qquad C^2+C+I=0.
\]
The generators $i,j,z_E$ act trivially on $T_3$.
Write the head basis as
\[
 (a_0,a_1);\quad(b_0,b_1,b_2);\quad(c_0,c_1,c_2);
 \quad(d_0,d_1,d_2,d_3),
\]
for $T_4,T_8,T_8,T_{10}$, respectively. The $d$-basis is the
ordered tensor basis of $\varepsilon W\otimes T_3$; use the
corresponding ordered basis $r_0,r_1,r_2,r_3$ for $T_9=WT_3$.
Put $\Omega=I_2\otimes C$ and
\[
 L=\begin{pmatrix}
 4y&4y&3x&2x\\
 3x&3x&2y&2y\\
 2y&3y&x&x
 \end{pmatrix},\qquad A=3I_4+4\Omega.
\]
The map
\begin{equation}\label{g150:pure-relation}
 \rho:T_9\longrightarrow R_1\otimes T_8^{\oplus2},
 \qquad \rho=\binom{L}{LA},
\end{equation}
is $E$-equivariant. This follows by substitution in the four
generator matrices, or by the polarization description below.
The element $\Delta=2I_4+4\Omega$ satisfies $\Delta^2=3I_4$,
and $A=I_4+\Delta$. Thus the coefficient ratio in \eqref{g150:pure-relation} is
nonrational. It represents the unique orbit in
Lemma~\ref{g150:nonrational-first-relation}.

Assign the auxiliary weights $0,2,2,1$ to the four head summands
$T_4,T_8,T_8,T_{10}$, respectively, and the usual weight one
to $x,y$. These weights are used to organize changes of generators;
they do not assume a grading on the actual module $G$.
An $E$-equivariant lift of the first relation has the form
\begin{equation}\label{g150:two-weight-relation}
 \rho+\beta+\gamma,
 \quad
 \beta\in\operatorname{Hom}_E
  (T_9,(R_3\otimes T_4)\oplus(R_2\otimes T_{10})),
 \quad \gamma\text{ of weight }7.
\end{equation}
Indeed $z_E$ acts on $W,T_4,T_8,T_{10},T_9$ with scalars
$2,4,1,3,2$, respectively. The only possible weights in
$\mathcal P$ for a $T_9$ relation are therefore $3$ and $7$.

\begin{lem}\label{g150:low-gauge-surjection}
Every $\beta$ in \eqref{g150:two-weight-relation} can be removed by an $E$-equivariant
change of head lifts which is the identity modulo $J$.
\end{lem}

\begin{proof}
The tensor identities
\[
 R_3\otimes T_4=2T_6\oplus T_9,\qquad
 R_2\otimes T_{10}=2T_6\oplus2T_9
\]
show that the possible $\beta$ form a six-dimensional $k$-space.
We give six changes with independent images in this space.
All omitted head images in the following formulas are zero.
Define $g_0,g_1$ on the $b$-head by the respective triples
\[
\begin{split}
 g_0(b_0,b_1,b_2)=\bigl(&yd_2+2xd_0+4xd_1,\\
 &3yd_0+yd_1+3xd_2+xd_3,\\
 &2yd_2+4yd_3+xd_0\bigr),
\end{split}
\]
\[
\begin{split}
 g_1(b_0,b_1,b_2)=\bigl(&yd_3+xd_0+3xd_1,\\
 &4yd_0+2yd_1+4xd_2+2xd_3,\\
 &yd_2+3yd_3+xd_1\bigr).
\end{split}
\]
Define $g_2,g_3$ on the same head by
\[
\begin{split}
 g_2(b_0,b_1,b_2)=\bigl(& (y^2+2x^2)a_0+4x^2a_1,\\
 &xy a_0+2xy a_1,\\
 &(2y^2+x^2)a_0+4y^2a_1\bigr),
\end{split}
\]
\[
\begin{split}
 g_3(b_0,b_1,b_2)=\bigl(&x^2a_0+(y^2+3x^2)a_1,\\
 &3xy a_0+4xy a_1,\\
 &y^2a_0+(3y^2+x^2)a_1\bigr).
\end{split}
\]
Finally $g_4,g_5$ are the same triples as $g_0,g_1$ on the
$c$-head. These are covariants: substitution of the fixed matrices
of $W$ and $C$ in each of $i,j,a,z_E$ verifies equivariance.
Each map has square zero, and every pairwise product $g_i g_j$
is zero, since their images lie in the $a,d$-heads on which they
all vanish.

For a map $\eta:T_9\to\mathcal P$, take the following six
coefficient functionals, in order:
\[
 [y^2d_0]\eta(r_2),\ [y^2d_0]\eta(r_3),\
 [y^2d_1]\eta(r_2),\ [y^2d_1]\eta(r_3),\
 [y^3a_0]\eta(r_0),\ [y^3a_0]\eta(r_1).
\]
Their values on $g_0\rho,\ldots,g_5\rho$ are the columns of
\begin{equation}\label{g150:low-gauge-minor}
 M=\begin{pmatrix}
 1&3&0&0&2&1\\
 1&3&0&0&0&0\\
 2&4&0&0&4&3\\
 2&4&0&0&0&0\\
 0&0&3&2&0&0\\
 0&0&0&3&0&0
 \end{pmatrix},\qquad\det M=1\text{ in }k.
\end{equation}
These six images are independent, and therefore span the entire
six-dimensional space of $\beta$.
Choose $g$ in their span with $g\rho=-\beta$.
Then $g^2=0$ and $g\beta=0$, so $I+g$ is an invertible
$E$-equivariant change of projective generators and
\[
 (I+g)(\rho+\beta+\gamma)=\rho+(I+g)\gamma.
\]
It removes precisely the weight-three off-$T_8$ term. It may
change the weight-seven term, which is treated next.
\end{proof}

\begin{lem}\label{g150:high-gauge-surjection}
Every $E$-equivariant weight-seven correction to $\rho$ can
be removed by a weight-four $E$-equivariant endomorphism of
$\mathcal P$. The resulting change of generators is invertible
and is the identity modulo $J$.
\end{lem}

\begin{proof}
Put $H_8=T_8^{\oplus2}$.
For a target head summand $S$ of weight $w\in\{0,1,2\}$, the
required surjectivity is that of
\begin{equation}\label{g150:high-gauge-map}
 \operatorname{Hom}_E(H_8,R_{6-w}\otimes S)
 \longrightarrow
 \operatorname{Hom}_E(T_9,R_{7-w}\otimes S),
 \qquad h\longmapsto h\rho.
\end{equation}
The perfect multiplication pairings
$R_d\otimes R_{8-d}\to R_8=k$ are $E$-invariant. Dualising
\eqref{g150:high-gauge-map}, using these pairings and trace on semisimple
$E$-Hom spaces, reduces it to injectivity on the $S$-isotypic
component of
\begin{equation}\label{g150:dual-gauge-map}
 R_{1+w}\otimes T_9\xrightarrow{\;\rho\;}
 R_{2+w}\otimes H_8.
\end{equation}

Project \eqref{g150:dual-gauge-map} onto its first $T_8$ component.
The image of $L:T_9\to W\otimes T_8$ is the unique
$T_9$-isotypic summand. Under
$T_8=\varepsilon\operatorname{Sym}^2W$ and
$T_9=\varepsilon\operatorname{Sym}^3W$, this is the ordinary
polarization inclusion, up to an automorphism of $T_9$.
For $n=1,2,3$, its multiplication map is therefore, up to
nonzero scalars and the harmless twist by $\varepsilon$,
\[
 k[X,Y]_n\otimes k[x,y]_3
 \longrightarrow k[X,Y]_{n+1}\otimes k[x,y]_2,
 \qquad F\longmapsto(X\partial_x+Y\partial_y)F.
\]
There is no truncation in these degrees. Since $1,2,3$ are
invertible in $k$, the coefficient recursion in this equation
shows that its kernel is zero for $n<3$, and for $n=3$ is
the line $k(Xy-Yx)^3$. Equivalently, over $k(X,Y)$ its kernel
in degree three in $x,y$ consists of multiples of
$(Xy-Yx)^3$; polynomial divisibility and the first degree
give the same assertion over $k[X,Y]$.
The latter line transforms as $(\det W)^3$ before the
$\varepsilon$ twist, and hence is the trivial $E$-module
after the twist.

For $w=0$ and $w=1$, \eqref{g150:dual-gauge-map} is thus injective on the entire
source. For $w=2$, its first projection has only a trivial
kernel, so it is injective on the $T_8$-isotypic component.
These are exactly $S=T_4,T_{10},T_8$, respectively.
This proves \eqref{g150:high-gauge-map} for every target head summand.

Choose a weight-four endomorphism $a$ of $\mathcal P$ with
$a\rho=-\gamma$. All weights of $\mathcal P$ lie between
zero and ten, so $a^3=0$ and $a\gamma=0$.
Consequently $I+a$ is invertible and
\[
 (I+a)(\rho+\gamma)=\rho.
\]
Its polynomial degrees are positive, so it induces the identity
on the ordinary head. This proves the assertion.
\end{proof}

\begin{thm}\label{g150:actual-pure-first-relation}
For the actual Green correspondent $G$, one can choose an
$E$-stable head lift, a projective cover
$\pi:R\otimes H_0\twoheadrightarrow G$, and the first
$T_9$ relation so that this relation is exactly \eqref{g150:pure-relation},
with no components on $T_4$ or $T_{10}$ and no higher
polynomial correction.
\end{thm}

\begin{proof}
Lemma~\ref{g150:nonrational-first-relation} normalizes the
initial relation to $\rho$. Since $kE$ is semisimple, lift
it $E$-equivariantly to an actual relation in $\mathcal K$.
The central character confines that lift to the two weights
in \eqref{g150:two-weight-relation}. Apply Lemmas~\ref{g150:low-gauge-surjection}
and \ref{g150:high-gauge-surjection}. These are changes of
the projective cover, so they preserve its actual quotient.
No assertion concerning its other minimal relations is needed.
\end{proof}

\subsection{What the remaining radical layers determine}

\begin{prp}\label{g150:initial-kernel-through-four}
Write $\mathcal K_d$ for the degree-$d$ part of
$\operatorname{gr}_J\mathcal K$ after the above normalization.
Then
\[
 \begin{aligned}
 \mathcal K_1&=\rho(T_9),\\
 \mathcal K_2&=2T_4\oplus2T_7,\\
 \mathcal K_3&=R_3\otimes H_8=4T_5\oplus4T_{10},\\
 \mathcal K_4&=R_4\otimes H_8.
 \end{aligned}
\]
The degree-two subspace is determined by $\rho$: it consists
of the image $W\rho(T_9)$ together with the whole remaining
$T_4$-isotypic component of $R_2\otimes H_8$.
In particular the initial kernel through ordinary degree four
is fixed by the actual nonrational first relation.
\end{prp}

\begin{proof}
Subtract the published radical factors from $R_d\otimes H_0$.
For degree two, the result is $2T_4\oplus2T_7$, all inside
$R_2\otimes H_8$. The polarization calculation in the preceding
proof shows that $W\rho(T_9)$ is an injected copy of
$W\otimes T_9=T_4\oplus2T_7$. Thus its $T_7$-isotypic
part is already the required one, while the full
$T_4$-isotypic component of $R_2\otimes H_8$ must lie in
the kernel. This determines $\mathcal K_2$.

In degree three, subtraction gives $4T_5\oplus4T_{10}$.
These constituents occur only in $R_3\otimes H_8$ among
the three head types, and they exhaust that space. Thus
$\mathcal K_3=R_3\otimes H_8$.
Its degree-four multiples exhaust $R_4\otimes H_8$,
of dimension $30$. The published degree-four layer also
makes the full degree-four kernel have dimension $30$.
Therefore $\mathcal K_4=R_4\otimes H_8$.
\end{proof}

\begin{prp}\label{g150:full-initial-kernel}
After normalizing $\rho$, the entire associated-graded submodule
$\operatorname{gr}_J\mathcal K\subseteq R\otimes H_0$ is determined.
In addition to the components of
Proposition~\ref{g150:initial-kernel-through-four}, its higher
components are
\[
\begin{aligned}
 \mathcal K_5&=(R_5\otimes H_8)\oplus2T_1,\\
 \mathcal K_6&=(R_6\otimes H_8)\oplus\ker\vartheta,\\
 \mathcal K_7&=(R_7\otimes H_8)\oplus2T_7,\\
 \mathcal K_8&=R_8\otimes H_0.
\end{aligned}
\]
Here $2T_1$ and $2T_7$ are the full indicated isotypic components
inside $R_5\otimes T_{10}$ and $R_7\otimes T_{10}$, respectively.
The map in degree six is
\[
 \vartheta:R_6\otimes T_{10}\longrightarrow W^*\otimes T_4,
 \qquad \vartheta(v)(w)=\operatorname{pr}_{T_4}(wv),
\]
where the projection uses the unique $T_4$ summand of
$R_7\otimes T_{10}=T_4\oplus2T_7$.
It is onto, and $\ker\vartheta\cong2T_6\oplus T_9$.
\end{prp}

\begin{proof}
The complete $R_d\otimes H_8$ component lies in the initial
kernel for every $d\ge3$. Subtracting the published radical
layers from the two remaining head components gives $2T_1$
in degree five, $2T_6\oplus T_9$ in degree six, and $2T_7$
in degree seven. The first and third are full isotypic
components in the asserted projective summand, so their
subspaces are uniquely determined.

For degree six, the only possible location is
$R_6\otimes T_{10}=2T_6\oplus2T_9$.
Multiplication $W\otimes R_6\to R_7$ is onto, so its
projection to the nonzero $T_4$ summand after tensoring
with $T_{10}$ is nonzero. Thus $\vartheta$ is nonzero.
Its target is $W^*\otimes T_4=T_9$, which is simple, and
therefore $\vartheta$ is onto. Its kernel has character
$2T_6\oplus T_9$.
Every degree-six initial relation must multiply into the
degree-seven initial kernel, whose $R_7\otimes T_{10}$
component is $2T_7$ and has no $T_4$. Hence its component
in $R_6\otimes T_{10}$ lies in $\ker\vartheta$.
The characters have the same dimension eight, so equality
holds. Finally $J^8G=0$ gives the full degree-eight kernel.
\end{proof}

\paragraph{From the initial kernel to the actual module.}
The theorem identifies the first actual relation, and the propositions
identify the full embedded associated-graded kernel. These data alone
do not determine its filtered lift: higher initial relations can arise
from cancellations among lower inhomogeneous relations or from new
minimal relations. The following graph reduction and normalization
classify the possible lifts. The cyclic-source argument in
Theorem~\ref{cyclic24:actual-recognition} then selects the actual one
and identifies it with the polynomial model.

% END sections/green150_actual_first_relation.tex

% BEGIN sections/green150_actual_reduction.tex
% Actual reduction following the uniform pure-first-relation theorem.
% K_56 below is the actual kernel. It is not identified with a model kernel.

\subsection{A fixed fifty-six-dimensional quotient and the actual kernel}

Retain the normalized actual first relation $\rho$ of
Theorem~\ref{g150:actual-pure-first-relation}. Write
$P(T_i)=R\otimes_kT_i$ for the indecomposable projective cover
of $T_i$; this notation is distinct from the terms $P_n$ of a
projective resolution. Define
\[
 U_{56}=\operatorname{coker}
 \bigl(R\otimes T_9\xrightarrow{\rho}
                  R\otimes T_8^{\oplus2}\bigr).
\]
The notation $U_{56}$ is justified by the following calculation.
All degrees in this subsection are ordinary polynomial degrees,
with the head of $U_{56}$ in degree zero.

\begin{lem}\label{g150:fixed-quotient-fifty-six}
The map $\rho$ has image dimension $94$ and kernel
\[
 \ker\rho\cong (R/(x,y)^2)\otimes T_3.
\]
Consequently $U_{56}$ has dimension $56$ and
\[
 \Omega_B^2U_{56}\cong (R/(x,y)^2)\otimes T_3.
\]
It is projective-free and indecomposable. Its graded factors are
\[
\begin{array}{c|l}
0&2T_8\\
1&2T_6\oplus T_9\\
2&2T_2\oplus T_4\oplus2T_7\\
3&2T_5\oplus2T_{10}\\
4&T_3\oplus4T_8\\
5&T_9\\
6&T_4,
\end{array}
\]
and all higher factors vanish. Its socle is
\[
 \operatorname{soc}U_{56}\cong T_3\oplus2T_8\oplus T_4,
\]
with the first two terms in degree four and the last in degree six.
\end{lem}

\begin{proof}
Extend scalars to $K=\mathbf F_{25}$. The nonrational coefficient
line in $\rho$ diagonalizes the two $T_8$ multiplicity coordinates
into two conjugate components. The two resulting polynomial
matrices are $3$ by $2$ linear pencils, with source $W\omega$
or $W\omega^2$ and target $T_8$. Both source and target are
absolutely irreducible $E$-modules.

We first justify the normal form of either pencil. Its generic
rank is two. Otherwise every matrix in its two-dimensional
linear pencil would have rank at most one. Two rank-one matrices
whose every linear combination has rank at most one have either
a common one-dimensional image or a common one-dimensional
kernel. This elementary assertion follows by writing them as
outer products: independent image vectors and independent row
functionals would make their sum have rank two. The common
image or kernel of the whole pencil would be $E$-stable,
contradicting the respective irreducibility.

The rank-drop locus is the common zero set of its quadratic
maximal minors. Since one minor is nonzero, this is either
empty or a projectively $E$-invariant set of at most two points
over an algebraic closure. The projective image of $E$ on $W$
is $A_4$. It has no orbit of size one or two: a fixed point
would be an invariant line in $W$, while an action on two
points would give a nontrivial quotient $A_4\to S_2$; no such
quotient exists. Thus the pencil has rank two at every point.

Its three minors are linearly independent quadratic forms.
For if their span had dimension at most two, a constant change
of target basis would put their signed vector in the form
$(f,g,0)$. The nonzero forms $f,g$ would be coprime, since
there is no rank-drop point. A linear syzygy $af+bg=0$ of
two coprime quadratics is zero: divisibility forces both
$a$ and $b$ to vanish. The two columns of the pencil would
therefore both have image in the same constant coordinate
line, contradicting generic rank two. A one-dimensional
span is already excluded by the zero of a nonconstant
quadratic on the projective line.

After a constant target change, the signed minors can consequently
be taken proportional to $(y^2,-xy,x^2)$. Its space of linear
syzygies is two-dimensional, with basis
$(x,y,0)^t,(0,x,y)^t$. A constant source change therefore
puts the pencil in the form
\begin{equation}\label{g150:band-pencil}
 L_2=\begin{pmatrix}x&0\\y&x\\0&y\end{pmatrix}.
\end{equation}
The changes can be made over $K$, because the original minors
and their independent coefficient vectors are defined over $K$.
They need not be $E$-equivariant for the dimension calculation;
the original $E$-action will be retained for descent.

Over $R_K=K[x,y]/(x^5,y^5)$, a kernel vector $(a,b)$ satisfies
$xa=0$, $ya+xb=0$, $yb=0$. Hence
$a=x^4A(y)$ and $b=y^4B(x)$. Comparing monomials in the middle
equation leaves exactly the following basis:
\[
 v=(x^4y^3,-x^3y^4),\qquad
 v_x=(0,-x^4y^4),\qquad v_y=(x^4y^4,0).
\]
Here $xv=v_x$, $yv=v_y$, and both $x,y$ kill $v_x,v_y$.
Thus the kernel is $R_K/(x,y)^2$, with one head generator in
polynomial degree seven and its two-dimensional radical in
degree eight. Each pencil has rank $50-3=47$ and cokernel
dimension $75-47=28$. Descent gives rank $94$ and dimension
$56$ for the rational map and its cokernel.

The rational kernel has a two-dimensional head in degree seven.
In that degree the source character is
$R_7\otimes T_9=T_3\oplus2T_8$, and its image exhausts
$R_8\otimes T_8^{\oplus2}=2T_8$. Semisimplicity over $E$
therefore identifies the kernel head as $T_3$.
Multiplication gives an isomorphism from $W$ tensored with
this head onto its four-dimensional degree-eight part,
namely $R_8\otimes T_9=T_9$. An $E$-stable head lift now
gives an isomorphism
$(R/(x,y)^2)\otimes T_3\to\ker\rho$, since it is a surjection
between two six-dimensional modules. Both displayed covers are
minimal, which proves the second-syzygy identity.

The graded image dimensions, for polynomial degrees zero through
eight in the source of $\rho$, are
\[
 4,8,12,16,20,16,12,6,0.
\]
They follow directly from the displayed kernel basis, not from
a matrix rank test. Subtracting their characters from those of
$R\otimes T_8^{\oplus2}$ gives the stated graded factors.

For completeness, the socle dimensions can also be obtained
without matrices. Over $S=K[x,y]$, the cokernel of
\eqref{g150:band-pencil} is
the ideal $(x,y)^2$ with its generators put in degree zero,
via $(a,b,c)\mapsto ay^2-bxy+cx^2$. The exactness follows
from divisibility by $x$ and $y$ in this equation. Tensoring
with $R_K$ gives a surjection from the pencil cokernel to
$(x,y)^2R_K$, with degrees shifted by two. Its kernel is
\[
 \operatorname{Tor}_1^S(S/(x,y)^2,R_K)
 \cong (R_K/(x,y)^2)^{\oplus2},
\]
with its head in degree three. Indeed the Koszul differential
on $x^5,y^5$ becomes zero over $S/(x,y)^2$.
This kernel has four socle dimensions in degree four. Any
additional socle maps into the socle of $(x,y)^2R_K$, which
occurs in degree eight, hence degree six in the pencil cokernel.
The one-dimensional degree-six component is killed by $x,y$,
and is the only additional socle. Rational descent therefore
gives eight socle dimensions in degree four and two in degree
six. The displayed characters identify them uniquely as
$T_3\oplus2T_8$ and $T_4$.

Finally the six-dimensional second syzygy has endomorphism ring
$K$: an $E$-map from its head $T_3$ has no radical component,
and its head endomorphism determines the $R$-linear map.
It is not projective, so its stable endomorphism ring is also
$K$. The head of $U_{56}$ is $2T_8$; any projective summand
would have to contain $P(T_8)$, of dimension $75$, which is
impossible in dimension $56$. Its stable endomorphism field
therefore proves indecomposability.
\end{proof}

Put $M_{206}=P(T_4)\oplus P(T_{10})\oplus U_{56}$.

\begin{prp}\label{g150:actual-fifty-six-kernel}
There is an exact sequence for the actual Green correspondent
\begin{equation}\label{g150:actual-kernel-sequence}
 0\longrightarrow K_{56}\longrightarrow M_{206}
 \longrightarrow G_{150}\longrightarrow0,
 \qquad \dim_kK_{56}=56.
\end{equation}
The kernel $K_{56}$ has no projective direct summand. Its induced
filtration from the displayed middle term has successive factors
\[
\begin{array}{c|l}
d&\operatorname{gr}_d K_{56}\\\hline
2&T_4\\
3&2T_5\oplus2T_{10}\\
4&T_3\oplus4T_8\\
5&2T_1\oplus T_9\\
6&T_4\oplus2T_6\oplus T_9\\
7&2T_7\\
8&T_4\oplus T_{10}.
\end{array}
\]
There are no degree-zero or degree-one factors. Its actual
head contains $T_4\oplus2T_5\oplus T_{10}$ as an $E$-summand;
no assertion that this is the whole head is made here.
Moreover the associated-graded submodule of the middle term
is fixed, not merely its displayed characters.
\end{prp}

\begin{proof}
The actual cover from
Theorem~\ref{g150:actual-pure-first-relation} kills the fixed
submodule generated by $\rho$. It therefore factors through
$P(T_4)\oplus P(T_{10})\oplus U_{56}$, whose dimension is
$50+100+56=206$. This proves the exact sequence and the kernel
dimension. The induced epimorphism is an isomorphism on heads,
so its kernel lies in the radical of the middle term. A projective
submodule of that kernel would, by injectivity, split off the
middle term and have nonzero image in its head, a contradiction.

The map is strict for the radical filtrations: the image of the
$d$th radical is $J^dG$. Subtract the actual factors of
Lemma~\ref{g150:actual-layer-input} from the direct sum of the
projective factors and those of $U_{56}$ in
Lemma~\ref{g150:fixed-quotient-fifty-six}. This gives the displayed
induced filtration and its total dimension $56$.
Proposition~\ref{g150:full-initial-kernel}, followed by quotienting
by the homogeneous submodule generated by $\rho$, determines
the embedded associated-graded submodule itself.

The first term $T_4$ occurs in degree two. Its products with $W$
give an injected $T_{10}$ in degree three. The product cannot
vanish: this degree-two $T_4$ is the unique such constituent in
$U_{56}$, and the socle calculation shows that $U_{56}$ has no
socle in degree two. Since $W\otimes T_4=T_{10}$ is simple,
nonzero multiplication is injective.
Thus the first two induced layers of the intrinsic head
$K_{56}/JK_{56}$ have characters $T_4$ and
$2T_5\oplus T_{10}$. Semisimplicity over $E$ proves the
asserted head summand. Further head constituents in higher
filtration degrees have not been excluded.
\end{proof}

\paragraph{The filtered kernel to be identified.}
Sequence~\eqref{g150:actual-kernel-sequence} reduces identification
to the embedded $K_{56}$ as a filtered lift of its fixed
associated-graded submodule. Its listed factors do not suffice.
For example, $D(U_{56})$ has head $T_3\oplus2T_8\oplus T_4$,
whereas the actual head of $K_{56}$ already contains
$2T_5\oplus T_{10}$. Thus $K_{56}\not\cong D(U_{56})$.
The following submodule and graph calculations determine the possible
embeddings, and Theorem~\ref{cyclic24:actual-recognition} supplies
the actual parameter selection required for the model comparison.

% END sections/green150_actual_reduction.tex

% BEGIN sections/green150_actual_graph.tex
\clearpage
\subsection{The actual filtered graph and its extension class}
\label{g150:actual-graph-section}

% Independent audit of the actual 22/34 graph reduction.

\begin{prp}\label{g150:actual-kernel-graph}
Write $P=P(T_4)\oplus P(T_{10})$, $U=U_{56}$ and
$M=P\oplus U$.  Use the ordinary grading of $P$ and $U$, and put
$F^dM=J^dM$, with the induced filtration on submodules.  Define
\[
 Z_{34}=U_2[T_4]\oplus\bigoplus_{d\geq3}U_d,
 \qquad A_{22}=K_{56}\cap P.
\]
Here $U_2[T_4]$ denotes the unique $T_4$-isotypic summand in
$U_2=2T_2\oplus T_4\oplus2T_7$.
Then $Z_{34}$ is a $B$-submodule and projection onto $U$ gives
a strict exact sequence
\begin{equation}\label{g150:actual-twenty-two-thirty-four}
 0\longrightarrow A_{22}\longrightarrow K_{56}
 \xrightarrow{\operatorname{pr}_U}Z_{34}\longrightarrow0.
\end{equation}
In particular, the subscripts are the dimensions.  The embedded
associated-graded submodule of $A_{22}$ is
\[
 (\operatorname{gr}A_{22})_d=
 \begin{cases}
  2T_1\subset R_5\otimes T_{10},&d=5,\\
  \ker\vartheta\subset R_6\otimes T_{10},&d=6,\\
  2T_7\subset R_7\otimes T_{10},&d=7,\\
  R_8\otimes(T_4\oplus T_{10}),&d=8,\\
  0,&\text{otherwise}.
 \end{cases}
\]
The two indicated isotypic summands are the full such summands,
and $\ker\vartheta\cong2T_6\oplus T_9$ is the fixed subspace
from Proposition~\ref{g150:full-initial-kernel}.

There is a uniquely determined $B$-linear map
\[
 \phi:Z_{34}\longrightarrow P/A_{22}
\]
such that
\begin{equation}\label{g150:actual-graph-formula}
 K_{56}=\{(p,z)\in P\oplus U:
              z\in Z_{34},\ p+A_{22}=\phi(z)\}.
\end{equation}
With the induced filtration on $Z_{34}$ and the quotient
filtration on $P/A_{22}$, this map satisfies
\begin{equation}\label{g150:graph-raises-filtration}
 \phi(Z_{34}\cap J^dU)
       \subseteq (J^{d+1}P+A_{22})/A_{22}
 \qquad(d\geq0).
\end{equation}
\end{prp}

\begin{proof}
The multiplication of $R_1$ takes $U_2[T_4]$ into $U_3$,
and the sum of the components of degree at least three is a
submodule.  Both summands in the definition of $Z_{34}$ are
$E$-stable, so $Z_{34}$ is a $B$-submodule.  Its dimension is
$2+12+14+4+2=34$.

By Proposition~\ref{g150:actual-fifty-six-kernel}, the induced
filtration of $K_{56}$ starts in degree two, where its embedded
component is exactly $U_2[T_4]$.  Hence
$\operatorname{pr}_U(K_{56})\subseteq Z_{34}$.
In every degree the fixed embedded associated-graded submodule
has the direct-sum form
\[
 (\operatorname{gr}K_{56})_d=A_d^0\oplus (Z_{34})_d,
\]
where $A_d^0\subset P_d$ is the subspace displayed in the
statement.  In particular the associated-graded projection
onto $Z_{34}$ is surjective.

We verify strict surjectivity rather than infer it only from
dimensions.  Given $z\in Z_{34}\cap J^dU$, choose an element
of $K_{56}\cap J^dM$ whose projection has the same degree-$d$
component as $z$.  The difference belongs to
$Z_{34}\cap J^{d+1}U$.  Repeat with this difference and add
the chosen lifts.  The process terminates because $U$ has no
components above degree six.  Therefore
\[
 \operatorname{pr}_U(K_{56}\cap J^dM)
                  =Z_{34}\cap J^dU
 \quad\text{for every }d.
\]
This proves strictness of \eqref{g150:actual-twenty-two-thirty-four}.
The kernel filtration is precisely $A_{22}\cap J^dP$.
Taking associated gradeds consequently gives
$(\operatorname{gr}A_{22})_d=A_d^0$.  The dimension is
$56-34=22$, also equal to $2+8+6+6$ from these graded terms.

For $z\in Z_{34}$, choose $(p,z)\in K_{56}$ and define
$\phi(z)=p+A_{22}$.  Two such choices differ by an element
of $K_{56}\cap P=A_{22}$, so this is well defined.
The submodule property of $K_{56}$ proves $B$-linearity.
Every element of $K_{56}$ satisfies
\eqref{g150:actual-graph-formula}; conversely an element satisfying
that formula differs from a chosen lift of $z$ by an element
of $A_{22}$ and therefore belongs to $K_{56}$.

Finally let $z\in Z_{34}\cap J^dU$.  Strictness supplies a
lift $(p,z)\in K_{56}\cap J^dM$.  The degree-$d$ component
of $p$ lies in $A_d^0$.  Choose $a\in A_{22}\cap J^dP$
with that same component, using the identification of
$\operatorname{gr}A_{22}$ just proved.  Then
$p-a\in J^{d+1}P$, while $p-a+A_{22}=\phi(z)$.
This proves \eqref{g150:graph-raises-filtration}.
\end{proof}

\begin{cor}\label{g150:actual-yoneda-gluing}
Set $V_{128}=P/A_{22}$ and $W_{22}=U_{56}/Z_{34}$.  The actual
Green correspondent fits into the exact sequence
\begin{equation}\label{g150:actual-one-twenty-eight-twenty-two}
 0\longrightarrow V_{128}\longrightarrow G_{150}
       \longrightarrow W_{22}\longrightarrow0.
\end{equation}
Let
\[
 \eta=[\,0\longrightarrow Z_{34}\longrightarrow U_{56}
                  \longrightarrow W_{22}\longrightarrow0\,]
       \in\operatorname{Ext}^1_B(W_{22},Z_{34}).
\]
With the graph convention of \eqref{g150:actual-graph-formula},
the class of \eqref{g150:actual-one-twenty-eight-twenty-two} is
\begin{equation}\label{g150:actual-yoneda-class}
 [G_{150}]=(-\phi)_*\eta=-\phi_*\eta
       \in\operatorname{Ext}^1_B(W_{22},V_{128}).
\end{equation}
Here $[G_{150}]$ denotes the class of this specified extension,
including its injection and projection.
After the normalization in
Proposition~\ref{g150:actual-a22-normalization}, its two end
modules are the fixed quotients $V_{128}=P/A_{22}^{\ast}$
and $W_{22}=U_{56}/Z_{34}$.
\end{cor}

\begin{proof}
The inclusion $P\to P\oplus U_{56}$ followed by the actual
quotient onto $G_{150}$ has kernel $A_{22}$.  Projection onto
$U_{56}/Z_{34}$ factors through the same quotient, because the
projection of $K_{56}$ is $Z_{34}$.  Its kernel is the image of
$P/A_{22}$: if $u\in Z_{34}$, a lift of $u$ in $K_{56}$
subtracts the $U_{56}$ component.  This proves exactness.
The dimensions are $150-22=128$ and $56-34=22$.

By \eqref{g150:actual-graph-formula}, the same extension has
middle term
\[
 G_{150}\cong
 (V_{128}\oplus U_{56})/
       \{(\phi(z),z):z\in Z_{34}\},
\]
where the injection sends $v$ to the class of $(v,0)$ and the
projection sends the class of $(v,u)$ to $u+Z_{34}$.
For a map $f:Z_{34}\to V_{128}$, the pushout of $\eta$ along
$f$ has middle term
\[
 (V_{128}\oplus U_{56})/
       \{(f(z),-z):z\in Z_{34}\}
\]
with these same end maps.  Taking $f=-\phi$ gives exactly the
preceding quotient, since replacing $z$ by $-z$ changes neither
relation submodule.  Thus its class is $(-\phi)_*\eta$.
Additivity in the coefficient map gives the final equality
in \eqref{g150:actual-yoneda-class}.
\end{proof}

The next proposition fixes the embedded submodule $A_{22}$.
After this normalization, the remaining datum is the actual graph
map, or its Yoneda class in \eqref{g150:actual-yoneda-class}.
Equality of these extension classes after automorphisms of
$V_{128}$ and $W_{22}$ suffices to identify their middle terms.

% END sections/green150_actual_graph.tex

% BEGIN sections/green150_actual_a22.tex
% Actual embedded A22 normalization. No model presentation is assumed.
% Place after g150:actual-kernel-graph and before its Yoneda corollary.
\subsection{Normalization of the actual twenty-two-dimensional submodule}
\label{g150:a22-normalization-section}

Retain $P=P(T_4)\oplus P(T_{10})$ and the actual
$A_{22}\subset P$ from Proposition~\ref{g150:actual-kernel-graph}.
Use the ordinary grading on $P$.  The fixed subspaces
\[
\begin{aligned}
 \mathcal A_5&=(R_5\otimes T_{10})[T_1]=2T_1,\\
 \mathcal A_6&=(R_6\otimes T_{10})[T_6]=2T_6,\\
 V_9&=(\ker\vartheta)[T_9]\subset R_6\otimes T_{10},\\
 \mathcal A_7&=(R_7\otimes T_{10})[T_7]=2T_7,\\
 \mathcal A_8&=R_8\otimes T_{10},\qquad \mathcal S_4=R_8\otimes T_4
\end{aligned}
\]
are understood as embedded isotypic components.  In particular,
$\ker\vartheta=\mathcal A_6\oplus V_9$ and $V_9\cong T_9$.

\paragraph{A fixed coordinate isomorphism.}
Write $a_0,a_1$ for the top basis of $P(T_4)$ and
$d_0,d_1,d_2,d_3$ for that of $P(T_{10})$, with the tensor
conventions fixed above.  The unique $T_3$ summand of
$R_5\otimes T_{10}$ has a basis $v_0,v_1$ with the standard
$T_3$ action, where
\begin{equation}\label{g150:a22-v3-generator}
\begin{aligned}
 v_0={}&3xy^4d_2+x^2y^3(d_0+2d_1)
           +x^3y^2(4d_2+3d_3)+2x^4yd_0,\\
 v_1={}&a v_0.
\end{aligned}
\end{equation}
For example, put $b=xy^4d_2-x^4yd_0$.  It is fixed by
$\langle i,j\rangle$ and $z_E$, and
\[
 v_0=\left(1-\frac{1+a+a^2}{3}\right)b.
\]
The displayed coefficient of $xy^4d_2$ shows that $v_0\ne0$.
The relation $a^2+a+1=0$ on its span proves the asserted
coordinate convention for $v_0,v_1$.

The vectors $(xv_0,xv_1,yv_0,yv_1)$ form the standard tensor
basis of $V_9$.  To see this, multiplication from
$W\otimes\langle v_0,v_1\rangle\cong T_9$ is nonzero:
no nonzero degree-five vector in $P(T_{10})$ is killed by both
$x$ and $y$.  Since $T_9$ is simple, multiplication is injective.
Furthermore, every quadratic multiple of
$\langle v_0,v_1\rangle$ has zero projection to $T_4$ in
$R_7\otimes T_{10}$, because
\[
 \operatorname{Sym}^2W\otimes T_3=2T_7.
\]
Thus $W\langle v_0,v_1\rangle\subseteq\ker\vartheta$,
and it is precisely its $T_9$ summand.

Fix the isomorphism
\begin{equation}\label{g150:a22-gamma}
\begin{aligned}
 \gamma:V_9&\longrightarrow R_7\otimes T_4,\\
 xv_j&\longmapsto x^4y^3a_j,&
 yv_j&\longmapsto -x^3y^4a_j\qquad(j=0,1).
\end{aligned}
\end{equation}
It is $E$-equivariant.  Indeed multiplication identifies
$R_7$ with $W^*$, and the alternating pairing gives
$W\cong W^*\otimes\varepsilon$ by
$x\mapsto x^4y^3$, $y\mapsto-x^3y^4$.
Tensoring with the chosen $T_3$ basis gives exactly
\eqref{g150:a22-gamma}, since $T_4=\varepsilon T_3$.

Define the following embedded subspace of $P$:
\begin{equation}\label{g150:canonical-a22}
 A_{22}^{\ast}
 =\mathcal A_5\oplus \mathcal A_6\oplus\{v+\gamma(v):v\in V_9\}
       \oplus \mathcal A_7\oplus \mathcal A_8\oplus \mathcal S_4.
\end{equation}
Its dimension is $2+4+4+6+4+2=22$.

\begin{prp}\label{g150:actual-a22-normalization}
The subspace $A_{22}^{\ast}$ is a $B$-submodule of $P$.
After an automorphism of $P(T_4)$ induced by a nonzero
element of $\operatorname{End}_E(T_4)$, the actual embedded
submodule $A_{22}$ is exactly $A_{22}^{\ast}$.
In particular, $P/A_{22}$ is a fixed actual quotient,
up to the specified change of projective generators.
Moreover,
\[
 \operatorname{top}A_{22}^{\ast}=2T_1\oplus T_9,
 \qquad
 \operatorname{soc}A_{22}^{\ast}=T_4\oplus T_{10}.
\]
\end{prp}
\begin{proof}
We first classify the possible filtered lifts inside $P$.
Their associated-graded submodule is fixed by
Proposition~\ref{g150:actual-kernel-graph}.  The relevant
homogeneous components of $P$ are
\[
\begin{array}{c|c|c}
d&R_d\otimes T_4&R_d\otimes T_{10}\\\hline
5&2T_5\oplus T_{10}&2T_1\oplus T_3\oplus4T_8\\
6&2T_8&2T_6\oplus2T_9\\
7&T_9&T_4\oplus2T_7\\
8&T_4&T_{10}.
\end{array}
\]
The actual $A_{22}$ lies in $J^5P$. The table and semisimplicity
over $E$ determine its components of types $T_1,T_6,T_7$:
they are $\mathcal A_5,\mathcal A_6,\mathcal A_7$, respectively.
The $T_4$ and $T_{10}$ components are $\mathcal S_4$ and
$\mathcal A_8$. Their earlier occurrences cannot contribute,
since their associated-graded components begin in degree eight.
The only possible nonhomogeneous component
is a graph
\[
 \{v+\beta(v):v\in V_9\},\qquad
 \beta\in\operatorname{Hom}_E(V_9,R_7\otimes T_4)\cong K.
\]
This gives every possible filtered embedded subspace.

Each such subspace is a $B$-submodule.  Indeed
$W\mathcal A_5\subseteq \mathcal A_6$, $W\mathcal A_6\subseteq \mathcal A_7$, and
$WV_9\subseteq \mathcal A_7$, the last inclusion being the definition
of $\ker\vartheta$.  Also
$W\beta(V_9)\subseteq \mathcal S_4$, $W\mathcal A_7\subseteq \mathcal A_8$, and
$W\mathcal A_8=W\mathcal S_4=0$.  All summands are $E$-stable.

For the actual submodule, $\beta$ cannot be zero.  Otherwise
the nonzero $T_3$ subspace $\langle v_0,v_1\rangle$ survives
in $P/A_{22}$ and is killed there by $W$, because its products
belong to $V_9\subset A_{22}$.  This would place a copy of
$T_3$ in the socle of $P/A_{22}$.  But $P/A_{22}$ embeds in
the actual $G_{150}$, whose socle, by self-duality and
Lemma~\ref{g150:actual-layer-input}, is
\[
             T_4\oplus2T_8\oplus T_9.
\]
There is no $T_3$ in that socle, a contradiction.

Every nonzero $\beta$ is an isomorphism between two copies
of the simple $T_9$.  The constant action of
$\operatorname{End}_E(T_4)=K$ on $P(T_4)$ induces an injective
map of quadratic fields
\[
 K\longrightarrow\operatorname{End}_E(R_7\otimes T_4)=K,
\]
and hence an isomorphism.  Its units act transitively on the
nonzero maps $\beta$.  We may therefore change the $P(T_4)$
generators so that $\beta=\gamma$.  This change preserves
the other displayed components and the normalized first
relation, which is supported on the two $T_8$ heads.
It proves the assertion about the actual embedded submodule.

For the head assertion, the submodule $R\mathcal A_5\subset P(T_{10})$
has successive graded factors
\[
        2T_1,\quad2T_6,\quad2T_7,\quad T_{10}
\]
in degrees five through eight.  Here is a structural check of
generation.  The constant endomorphism field of $T_{10}$
acts faithfully on the two-dimensional $\mathcal A_5$, making it a
one-dimensional $K$-space with trivial $E$-action.
Both $W$ and $R_2=\operatorname{Sym}^2W$ remain simple
over $K$.  Thus the multiplication maps on
$W\otimes \mathcal A_5$ and $R_2\otimes \mathcal A_5$ are either zero or
injective.  They are nonzero: the perfect pairing
$R_3\times R_5\to R_8$ shows that a nonzero degree-five
vector cannot be annihilated by $R_1$ or by $R_2$.
Their images consequently fill $\mathcal A_6,\mathcal A_7$.
The same pairing makes $R_3\mathcal A_5\ne0$; its target $\mathcal A_8=T_{10}$
is simple, so it fills $\mathcal A_8$.  Hence $\dim R\mathcal A_5=16$.

Adjoining the graph of $\gamma$ adds four dimensions.
Its products project onto $\mathcal S_4$ in the first projective summand,
because $W(R_7\otimes T_4)=R_8\otimes T_4$.
The second projective components of these products belong
to $\mathcal A_7\subseteq R\mathcal A_5$, so subtraction also generates the
remaining two-dimensional $\mathcal S_4$.  Thus $A_{22}^{\ast}$ is
generated by $\mathcal A_5$ and the graph of $V_9$.
The $2T_1$ in degree five and the $T_9$ in degree six cannot
come from radical products, since $W\otimes2T_1=2T_6$.
This proves that its head is exactly $2T_1\oplus T_9$.
Finally $A_{22}^{\ast}$ contains the full socle
$\mathcal S_4\oplus \mathcal A_8$ of $P$, and every socle vector of its
submodule lies in that socle.  This proves the last assertion.
\end{proof}

\paragraph{The graph parameter after normalization.}
Set $V_{128}=P/A_{22}^{\ast}$. The normalization fixes the target of
the filtered graph map $\phi:Z_{34}\to V_{128}$ as an embedded
quotient. The next steps remove its higher component and classify
its degree-zero class. Theorem~\ref{cyclic24:actual-recognition}
then determines the actual parameter from the prescribed cyclic
source and the known seventh simple image.

% END sections/green150_actual_a22.tex

% BEGIN sections/green150_graph_higher_degree.tex
\subsection{Eliminating the higher auxiliary degree}

% Structural lemma for the normalized actual A22 graph reduction.
% No computed Hom dimension in auxiliary degree zero is used.

\begin{lem}\label{g150:graph-weight-four-removable}
Fix the normalized embedded submodule $A_{22}\subset
P=P(T_4)\oplus P(T_{10})$ described by the nonzero graph
$v\mapsto v+\gamma v$ in ordinary degree six, and put
$V=P/A_{22}$.  Give the heads of $P(T_4),P(T_{10}),U_{56}$
auxiliary degrees $0,1,2$, respectively.  Let
\[
 Z=Z_{34}=(U_{56})_2[T_4]\oplus
                 \bigoplus_{d\ge3}(U_{56})_d,
\]
where the subscripts in this definition denote ordinary degrees.
Every $B$-linear map $\phi:Z\to V$ that raises the induced
ordinary filtration has a unique decomposition
\[
                 \phi=\phi_0+\phi_4
\]
into homogeneous maps of auxiliary degrees zero and four.
The space of possible $\phi_4$ has dimension two over $k$,
and every such component is removed by an automorphism
\[
 (p,u)\longmapsto(p-\psi(u),u)
       \quad\text{of }P\oplus U_{56},
 \qquad \psi\in\operatorname{Hom}_B(U_{56},P).
\]
This automorphism fixes $P$ pointwise and preserves $A_{22}$.
Consequently the actual graph may be represented using a map
of auxiliary degree zero.
\end{lem}

\begin{proof}
The fixed graph defining $A_{22}$ is homogeneous for these
auxiliary degrees: its degree-six $P(T_{10})$ component and
degree-seven $P(T_4)$ correction both have auxiliary degree seven.
Thus $V$ is graded.  On each of the three ambient head types,
the central element $z_E$ acts in auxiliary degree $n$ as
$4\cdot2^n$.  Any homogeneous component of an equivariant
map therefore has degree divisible by four.

The lowest auxiliary degree of $Z$ is four, whereas the highest
degree of $V$ is eight.  A map increasing the ordinary filtration
cannot have negative auxiliary degree: a target class in auxiliary
degree $m$ is represented in ordinary degrees $m$ or $m-1$, while
a source in auxiliary degree $n$ has ordinary degree $n-2$.
The required target filtration begins in ordinary degree $n-1$.
Since the quotient filtration respects the auxiliary grading, a
nonzero component of degree at most $-4$ is impossible.
The only remaining degrees are zero and four, and both
automatically increase the ordinary filtration.

The source component of auxiliary degree four is $Z_4=T_4$.
The target component of degree eight is
\[
 V_8=(R_7\otimes T_{10})/(2T_7)\cong T_4;
\]
the other summand $R_8\otimes T_4$ is contained in $A_{22}$.
Also $V_n=0$ for $n\ge9$.  Therefore every degree-four map
is exactly an $E$-map $Z_4\to V_8$, extended by zero on the
higher source components.  Such extensions are $R$-linear,
because the radical kills $V_8$.  Their space is
$\operatorname{End}_E(T_4)\cong\mathbf F_{25}$.

It remains to realize every such map by an ambient shear.
Multiplication gives an injection
\[
 m:W\otimes Z_4\longrightarrow (U_{56})_5
\]
in auxiliary degrees.  Indeed $W\otimes T_4=T_{10}$ is simple,
and this multiplication is nonzero because $U_{56}$ has no
socle in ordinary degree two
(Lemma~\ref{g150:fixed-quotient-fifty-six}).
Semisimplicity of $kE$ allows an arbitrary $E$-map on
$m(W\otimes Z_4)$ to be extended to
$f:(U_{56})_5\to T_{10}$; set $f=0$ on all other degrees.

The coefficient of $x^4y^4$ defines an $E$-invariant Frobenius
form on $R$.  Indeed $E$ acts on $R_8$ through
$(\det W)^4=1$.  The associated equivariant adjunction sends
$f$ to the $B$-linear map
\[
 \psi_f(u)=
 \sum_{a,b=0}^4 x^ay^b\otimes
              f(x^{4-a}y^{4-b}u)
       \quad\text{in }P(T_{10}).
\]
The formula is $R$-linear by reindexing the terms, and
$E$-equivariant by invariance of the Frobenius form.
It has auxiliary degree four.  For $u\in Z_4$ it reduces to
\[
 \psi_f(u)=x^4y^3\otimes f(yu)
                 +x^3y^4\otimes f(xu).
\]
The resulting map from
$\operatorname{Hom}_E(W\otimes Z_4,T_{10})$ to
$\operatorname{Hom}_E(Z_4,R_7\otimes T_{10})$ is injective:
the two displayed monomials are independent.  Both spaces have
dimension two, since
$R_7\otimes T_{10}=T_4\oplus2T_7$.  It is therefore onto,
and its projection to $V_8$ remains onto.
On $Z_5$ the image lies in the socle
$R_8\otimes T_{10}\subset A_{22}$; all higher source components
map to zero.  Consequently
$\psi_f|_Z\bmod A_{22}$ realizes every $\phi_4$.

Choose $f$ giving the required component.  The displayed shear
is invertible, with inverse obtained by changing the minus sign
to a plus sign.  It carries the graph of $\phi$ modulo $A_{22}$
to the graph of $\phi-\phi_4=\phi_0$, and fixes $P$ pointwise.
\end{proof}

\begin{rmk}
This eliminates the higher auxiliary degree. The actual
degree-zero graph is not determined by this lemma, which proves
no additional actual cross Hom value.
\end{rmk}

% END sections/green150_graph_higher_degree.tex

% BEGIN sections/green150_graph_classification.tex
% Main fragment. Literal coefficients belong to graph_polynomial_data.tex.
% This classifies the possible homogeneous graphs; it does not identify
% the actual Held parameter with the parameter of the polynomial model.
\subsection{The homogeneous graph family and its parameter line}
\label{graph:section}

Retain the fixed embedded submodule $A=A_{22}^{\ast}\subset
P=P(T_4)\oplus P(T_{10})$, and put
$U=U_{56}$, $Z=Z_{34}$ and $V=P/A$.
The auxiliary head degrees are $0,1,2$ on $P(T_4),P(T_{10}),U$.
All morphisms in this subsection have auxiliary degree zero unless
otherwise specified.  Write
\[
 \mathcal H=\operatorname{Hom}_B^0(Z,V),\qquad
 \mathcal S=\operatorname{im}\bigl(
 \operatorname{Hom}_B^0(U,P)\longrightarrow\mathcal H\bigr),
\]
where the map is restriction followed by $P\to V$.
An element of $\mathcal S$ changes the graph by an ambient shear.
For $\phi\in\mathcal H$, define
\[
 G(\phi)=(V\oplus U)/
                \{(\phi(z),z):z\in Z\}.
\]
Its dimension is $128+56-34=150$.
Lemma~\ref{g150:graph-weight-four-removable} places the actual
Green module in this family.  It does not select a parameter.

\begin{lem}\label{graph:z-head-generators}
The ten vectors $\zeta_0,\ldots,\zeta_9$ specified by
the four seeds in Appendix~\ref{graph:polynomial-data} generate $Z$.
Their head types, in the indicated order, are
\[
       T_4\langle4\rangle\oplus
       T_5\langle5\rangle\oplus T_5\langle5\rangle
          \oplus T_{10}\langle5\rangle.
\]
A $k$-basis of $Z$ consists of
\begin{equation}\label{graph:normal-basis}
\begin{gathered}
 m\zeta_j\quad
 (j=0,1,\quad
 m\in\{1,x,x^2,x^3,x^4,y,xy,x^2y,y^2\}),\\
 \zeta_j,\ x\zeta_j\qquad(2\le j\le9).
\end{gathered}
\end{equation}
Let
\[
 \mathcal P_Z=R\otimes
 (T_4\langle4\rangle\oplus2T_5\langle5\rangle
                       \oplus T_{10}\langle5\rangle),
 \qquad f_j\longmapsto\zeta_j.
\]
Its kernel is generated by the eight orbit seeds of
\eqref{graph:relation-seeds}; equivalently it is the image of
\[
 \mathcal D:R\otimes
 \bigl((2T_1\oplus2T_8)\langle6\rangle
           \oplus(2T_6\oplus2T_9)\langle7\rangle\bigr)
                    \longrightarrow\mathcal P_Z.
\]
\end{lem}

\begin{proof}
All vectors and maps are given by polynomials with the fixed
$E$-orbit rules.  The head-generation identities in
Appendix~\ref{graph:polynomial-data} show that
$\zeta_0,\zeta_1$ span the unique $T_4$ in ordinary degree two,
and that their four linear multiples together with
$\zeta_2,\ldots,\zeta_9$ span the whole ordinary degree-three
component of $U$.  Concretely, the specified degree-two minor
has determinant $1$, and the degree-three matrix has
determinant $4$, in $k$.  All later components are generated
from this one, because $U$ is generated in ordinary degree zero.
This proves surjectivity onto $Z$.

Substitution gives $\mathcal D(\mathcal P_{\rm rel})\subseteq
\ker(\mathcal P_Z\to Z)$. The homogeneous recurrence
\eqref{poly:degree-image-formula} gives the least positions in
Appendix~\ref{graph:polynomial-data}. There are $216$ of them,
which equals $\dim\mathcal P_Z-\dim Z=250-34$. Thus
$\operatorname{im}\mathcal D=\ker(\mathcal P_Z\to Z)$.
The complementary monomials give precisely
\eqref{graph:normal-basis}.
\end{proof}

\paragraph{The two field actions.}
Write
\[
 C=\begin{pmatrix}0&4\\1&4\end{pmatrix},\qquad
 K=k[\omega],\quad\omega^2+\omega+1=0,\qquad
 \sigma(\omega)=\omega^2.
\]
Let $\Delta$ act on the heads of $P(T_4),P(T_{10})$ by
$C^2,I_2\otimes C$, respectively.  It preserves $A$ and induces
$\overline\Delta$ on $V$.  Let $\tau$ act on the two $T_8$
heads of $U$ by
\[
             \begin{pmatrix}1&1\\2&3\end{pmatrix}\otimes I_3.
\]
It preserves the relation $\rho$, since the ratio
$A_0=3I_4+4(I_2\otimes C)$ satisfies
$A_0^2-2A_0+3I_4=0$.
Both $\Delta$ and $\tau$ satisfy $t^2+t+1=0$.
We identify their generated fields with $K$.

The two maps $\Phi_0,\Phi_2:Z\to V$ are specified by the
polynomial head values in \eqref{graph:residual-seeds}.  Put
\[
       \Phi_1=\overline\Delta\Phi_0,\qquad
       \Phi_3=\overline\Delta\Phi_2.
\]
The coefficients and orbit rules in that table define all ten
head images and do not involve a choice of a computed basis.

\begin{thm}\label{graph:hom-parameterization}
One has $\dim_k\mathcal H=6$ and $\dim_k\mathcal S=2$.
Every class in $\mathcal H/\mathcal S$ has a unique representative
\[
 \phi_{\boldsymbol c}
       =a_0\Phi_0+a_1\Phi_1+b_0\Phi_2+b_1\Phi_3.
\]
Thus
\[
 \mathcal H/\mathcal S\cong K^2,\qquad
 [\phi_{\boldsymbol c}]\longmapsto
       (\alpha,\beta)=(a_0+a_1\omega,\ b_0+b_1\omega).
\]
The representative is characterized by requiring the
$P(T_4)$ component of $\phi(\zeta_0),\phi(\zeta_1)$ to vanish.
For this representative, $a_0,a_1$ are the coefficients of
$y^3d_2,y^3d_3$ in $\phi(\zeta_0)$, and $b_0,b_1$ are the
coefficients of $y^4d_0,y^4d_1$ in $\phi(\zeta_2)$.
\end{thm}

\begin{proof}
The invariant Frobenius form on $R$ gives
\[
 \operatorname{Hom}_B^0(Z,P(T_i)\langle d\rangle)
       \cong\operatorname{Hom}_E(Z_{8+d},T_i).
\]
Since $Z_8=T_4$ and $Z_9=0$, it follows that
$\dim_k\operatorname{Hom}_B^0(Z,P)=2$.
Moreover $Z_8=U_8$, so restriction
$\operatorname{Hom}_B^0(U,P)\to\operatorname{Hom}_B^0(Z,P)$
is an isomorphism.  Equivalently, every map into $P$ extends
by graded injectivity.

The heads of $Z$ and $\mathcal P_Z$ lie in degrees four and five,
while $A$ starts in degree six.  Thus
$\operatorname{Hom}_B^0(Z,A)=
\operatorname{Hom}_B^0(\mathcal P_Z,A)=0$.
Writing $\Omega Z=\ker(\mathcal P_Z\to Z)$, the two exact
sequences therefore give
\[
 0\longrightarrow\operatorname{Hom}_B^0(Z,P)
 \longrightarrow\mathcal H
 \longrightarrow\operatorname{Hom}_B^0(\Omega Z,A)
 \longrightarrow0.
\]
Here the last surjectivity also uses the graded injectivity of $P$.

The presentation of Lemma~\ref{graph:z-head-generators} reduces
a map $\Omega Z\to A$ to twelve scalar head coefficients.
The six universal target maps in
\eqref{graph:target-cochains} specify their ordering.
The three polynomial identities
$\mathcal D\ell_1=\mathcal D\ell_2=\mathcal D\ell_3=0$
in \eqref{graph:upper-syzygies} force the eight equations
in \eqref{graph:upper-matrix}. These express all coefficients in
terms of $c_4,c_5,c_8,c_9$. Consequently the Hom space has
dimension at most four,
and $\dim_k\mathcal H\le6$.

The displayed maps $\Phi_0,\Phi_2$ annihilate all defining
relations modulo $A$.  More explicitly, their images on the
two $T_8$ relation seeds are zero, and their images on the
two $T_9$ relation seeds are the specified multiples of the
graph $v+\gamma(v)$ in \eqref{graph:residual-relation-checks}.
The $T_1$ and $T_6$ relation images belong to $A$ by their
isotypic components.  The maps are therefore well defined.
Since $\Delta$ preserves $A$, the same holds for $\Phi_1,\Phi_3$.
Their four stated head evaluations form the identity matrix.

The two-dimensional shear space has injective evaluation
on the $T_4$ head into the $P(T_4)$ summand.  Indeed
$R_4Z_4=U_8$ by \eqref{graph:normal-basis}; a Frobenius map
vanishing on $Z_4$ would consequently vanish on $U_8$,
and hence vanish altogether.  Its image exhausts the
two-dimensional space
$\operatorname{Hom}_E(T_4,R_4\otimes T_4)$.
The four $\Phi_j$ have zero such component.
They are therefore independent modulo $\mathcal S$.
This proves the lower bound six and all assertions.
\end{proof}

\begin{lem}\label{graph:ambient-action}
On the quotient $K^2$ of
Theorem~\ref{graph:hom-parameterization}, the full group of
degree-zero ambient automorphisms of $P\oplus U$ preserving
$A$ acts by common multiplication by $K^\times$.
More precisely, if the scalar on the $T_{10}$ projective head
is $c\in K^\times$ and the $U$-automorphism is $u(\tau)$,
then
\[
               (\alpha,\beta)\longmapsto
                     c\,\sigma(u)^{-1}(\alpha,\beta).
\]
\end{lem}

\begin{proof}
There is no degree-zero map $P\to U$, since the respective
head degrees are $0,1$ and $2$.  Every ambient automorphism
is consequently upper triangular.  Its block $U\to P$
gives exactly the shears already removed.

An endomorphism of $U$ is determined by a matrix on its two
$T_8$ heads.  Preservation of
$\rho=(L,LA_0)^t$ says that this matrix has the form
\[
           \begin{pmatrix}s&t\\2t&s+2t\end{pmatrix}.
\]
These form the field $k[\tau]$, and its automorphisms are
the nonzero elements.

The diagonal blocks on $P(T_4),P(T_{10})$ are scalars in
their quadratic endomorphism fields.  On the unique
$T_3\subset R_5\otimes T_{10}$, the constant $I_2\otimes C$
acts as $C^2$, as substitution in
\eqref{g150:a22-v3-generator} shows.
Preserving the nonzero graph defining $A$ therefore forces
the two diagonal scalars to be $\sigma(c),c$.
This is precisely the action of $c(\Delta)$.

The remaining block $P(T_{10})\to P(T_4)$ is generated
over $K$ by
\[
 d_0,d_1,d_2,d_3\longmapsto xa_0,xa_1,ya_0,ya_1.
\]
It annihilates the displayed $v_0,v_1$ and therefore
their $T_9$ multiples.  It annihilates the other summands of
$A$ by their degrees and $E$-types.  Thus it factors
through a map $V\to P(T_4)$.
Its composition with a graph map extends across $Z\subset U$
by injectivity, so its action on $\mathcal H/\mathcal S$
is trivial.

Finally, the literal head formulas give
\[
 \Phi_j\tau=\overline\Delta^{\,2}\Phi_j
                       \qquad(j=0,2).
\]
For example, on the four source seeds the field action is
\[
 \tau\zeta_0=\zeta_1,\quad
 \tau\zeta_2=2\zeta_4,\quad
 \tau\zeta_4=2\zeta_2+4\zeta_4,\quad
 \tau\zeta_6=4\zeta_6+4\zeta_7.
\]
The formulas for all other basis vectors follow by equivariance.
Postcomposition by $c(\overline\Delta)$ multiplies both
coordinates by $c$, and inverse precomposition by $u(\tau)$
multiplies both by $\sigma(u)^{-1}$.  This proves the assertion.
\end{proof}

\begin{thm}\label{graph:orbit-classification}
The isomorphism classes of the modules $G(\phi)$ in the
homogeneous graph family are parametrized by
\[
                    \{0\}\ \sqcup\ \mathbf P^1(K).
\]
In particular there are twenty-six nonzero parameter directions.
For two nonzero residual pairs,
\[
 G(\alpha,\beta)\cong G(\alpha',\beta')
 \quad\Longleftrightarrow\quad
 (\alpha',\beta')=\lambda(\alpha,\beta)
                  \text{ for some }\lambda\in K^\times.
\]
This equivalence concerns ungraded $B$-module isomorphisms as well.
\end{thm}

\begin{proof}
The ambient action proves sufficiency.  Conversely, a graded
isomorphism lifts to an automorphism of the common projective
cover
\[
 R\otimes
 (T_4\langle0\rangle\oplus T_{10}\langle1\rangle
                              \oplus2T_8\langle2\rangle).
\]
The weight-three kernel is exactly $\rho(T_9)$: the remaining
graph starts in weight four.  Hence the lift preserves
$R\rho(T_9)$ and descends to an automorphism of $P\oplus U$.
It preserves $P$ because $\operatorname{Hom}_B^0(P,U)=0$,
and preserves $A$ because $A$ is the intersection of either
graph kernel with $P$.  Lemma~\ref{graph:ambient-action}
therefore proves necessity for graded isomorphisms.

Every homogeneous component of a $B$-map between two candidates
has degree divisible by four, since $z_E$ acts in degree $n$
as $4\cdot2^n$.  A component of negative degree kills all
generating heads, whose degrees are $0,1,2$, and is therefore
zero.  All maps consequently have nonnegative degree.
For an ungraded isomorphism and its inverse, their degree-zero
components are inverse to one another.  Thus an ungraded
isomorphism already yields a graded one.
Finally $\lvert\mathbf P^1(\mathbf F_{25})\rvert=26$.
\end{proof}

\begin{cor}\label{g150:nonzero-graph-locality}
For every nonzero residual pair $(\alpha,\beta)$, the module
$G=G(\alpha,\beta)$ is indecomposable and
\[
       \operatorname{End}_B(G)/
       \operatorname{rad}\operatorname{End}_B(G)\cong K.
\]
\end{cor}
\begin{proof}
Let $\mathcal I$ be the ideal of endomorphisms with image in
$JG$.  Its $r$th power has image in $J^rG$, so it is nilpotent.
By the homogeneous-degree argument in
Theorem~\ref{graph:orbit-classification}, all positive-degree
components belong to $\mathcal I$ and no negative component occurs.

The ambient calculation also applies to noninvertible degree-zero
maps.  Their head scalars are $\sigma(c),c$ on the first two
projective heads, and $u$ on the $U$ multiplicity plane.
Preservation of the graph gives
\[
           c(\alpha,\beta)=\sigma(u)(\alpha,\beta).
\]
The nonzero pair forces $c=\sigma(u)$.
Conversely $\Phi_j\tau=\overline\Delta^{\,2}\Phi_j$
lifts every such scalar to an endomorphism.
Thus the image of the full endomorphism algebra on the head
is exactly the field $K$, with kernel $\mathcal I$.
The algebra is local with radical $\mathcal I$, proving both
assertions without assuming indecomposability.
\end{proof}

\begin{rmk}
This theorem classifies the possible homogeneous graphs after
the proved actual reductions.  It does not identify the actual
point of $\mathbf P^1(K)$.  In particular, a match of radical
layers, a self-duality, or a quadratic endomorphism residue
field cannot be substituted for identification of that point
without an additional argument. The cyclic-source calculation in
Theorem~\ref{cyclic24:actual-recognition} supplies that argument.
\end{rmk}

% END sections/green150_graph_classification.tex

% BEGIN sections/green150_model_ext.tex
% Model theorem only.  This file does not identify the actual Green module.
\subsection{A graded polynomial model for the cross terms}
\label{g150:model-section}

We give a polynomial calculation for a module $G^{\circ}$ of dimension
$150$.  An application to the actual Green correspondent $G_{150}$
requires a separate identification $G_{150}\cong G^{\circ}$ as a
$B$-module.  None of the assertions in this subsection assumes such
an identification.

\paragraph{Coordinate conventions.}
Let $k=\mathbf F_5$, $R=k[x,y]/(x^5,y^5)$, and $B=R\rtimes E$.
The action on the column $(x,y)$ is the natural representation $W$,
with matrices
\[
 i_W=\begin{pmatrix}0&1\\4&0\end{pmatrix},\quad
 j_W=\begin{pmatrix}2&0\\0&3\end{pmatrix},\quad
 a_W=\begin{pmatrix}3&2\\1&1\end{pmatrix},\quad z_W=2I_2.
\]
Put $\varepsilon=\det W$.  On the two-dimensional module $C$, take
\[
 i_C=j_C=z_C=I_2,\qquad
 a_C=\begin{pmatrix}0&4\\1&4\end{pmatrix}.
\]
The following are coordinate definitions, including the ordered bases:
\[
\begin{array}{c|ccccc}
 t&1&2&3&4&5\\\hline
 T_t&k&\varepsilon&C&C\otimes\varepsilon&W\otimes\varepsilon\\[2pt]
 t&6&7&8&9&10\\\hline
 T_t&W&\operatorname{Sym}^2W&\operatorname{Sym}^2W\otimes\varepsilon&
 W\otimes C&W\otimes C\otimes\varepsilon
\end{array}
\]
For a symmetric square we use the order $(w_0^2,w_0w_1,w_1^2)$;
for $W\otimes C$ we use
$(w_0\otimes c_0,w_0\otimes c_1,w_1\otimes c_0,w_1\otimes c_1)$.
All one-dimensional twists retain the underlying ordered basis.
Thus these conventions specify every matrix of $i,j,a,z$ below.
On a polynomial vector the group acts on its coefficients by
substitution and on its basis vectors by the indicated matrices.

Write $T\langle d\rangle$ for $T$ placed in internal degree $d$,
and let $P_\nu=R\otimes V_\nu$, where the ordered summands of
$V_\nu$ are as follows.  Repeated summands are consecutive, and each
has the ordered basis just fixed.
\begin{equation}\label{g150:projective-heads}
\begin{aligned}
V_0={}&T_4\langle0\rangle\oplus2T_8\langle2\rangle
             \oplus T_{10}\langle1\rangle,\\
V_1={}&T_4\langle4\rangle\oplus2T_5\langle5\rangle
             \oplus T_9\langle3\rangle\oplus T_{10}\langle5\rangle,\\
V_2={}&2T_6\langle7\rangle\oplus2T_8\langle6\rangle
             \oplus T_9\langle7\rangle,\\
V_3={}&2T_1\langle10\rangle\oplus T_3\langle10\rangle
             \oplus T_4\langle8\rangle\oplus4T_8\langle10\rangle,\\
V_4={}&2T_2\langle12\rangle\oplus T_3\langle14\rangle
             \oplus T_4\langle12\rangle\oplus2T_6\langle11\rangle\\
     &\hspace{12mm}\oplus2T_7\langle12\rangle\oplus T_9\langle11\rangle,\\
V_5={}&4T_6\langle15\rangle\oplus4T_9\langle15\rangle,\\
V_6={}&2T_2\langle16\rangle\oplus T_3\langle18\rangle
             \oplus T_4\langle16\rangle\oplus2T_5\langle17\rangle\\
     &\hspace{12mm}\oplus2T_7\langle16\rangle\oplus T_9\langle19\rangle
             \oplus2T_{10}\langle17\rangle,\\
V_7={}&2T_2\langle20\rangle\oplus3T_4\langle20\rangle
             \oplus8T_7\langle20\rangle,\\
V_8={}&T_3\langle22\rangle\oplus2T_5\langle21\rangle
             \oplus2T_7\langle24\rangle\oplus4T_8\langle22\rangle\\
     &\hspace{12mm}\oplus T_9\langle23\rangle
             \oplus2T_{10}\langle21\rangle.
\end{aligned}
\end{equation}
Their $R$-ranks are, respectively,
\[
 12,\ 14,\ 14,\ 18,\ 20,\ 24,\ 28,\ 32,\ 36.
\]
The maps $D_\nu:P_\nu\to P_{\nu-1}$ are specified by the
polynomial seeds and orbit rules in
Appendix~\ref{g150:polynomial-data}.  Define
\begin{equation}\label{g150:model-presentation}
             G^{\circ}=\operatorname{coker}(D_1).
\end{equation}

\begin{prp}\label{g150:model-resolution}
The module $G^{\circ}$ has dimension $150$.  The sequence
\[
 P_8\xrightarrow{D_8}P_7\longrightarrow\cdots
 \longrightarrow P_1\xrightarrow{D_1}P_0
 \longrightarrow G^{\circ}\longrightarrow0
\]
is a graded projective resolution through $P_7$.  Its projective
maps through $P_7$ are minimal.  In particular, the entries in
\eqref{g150:projective-heads} give the actual graded heads in these
degrees.
\end{prp}
\begin{proof}
The orbit formulas specify $R$-linear maps, and substitution of the
matrices above verifies $E$-equivariance and internal degree zero.
The same polynomial formulas give
\[
                    D_\nu D_{\nu+1}=0\qquad(1\leq\nu\leq7).
\]
The graded image recurrence in Lemma~\ref{poly:image-recurrence},
applied to the columns in Appendix~\ref{g150:polynomial-data},
gives the image dimensions
\[
\begin{array}{c|rrrrrrrr}
\nu&1&2&3&4&5&6&7&8\\\hline
\dim_k\operatorname{im}D_\nu
 &150&200&150&300&200&400&300&500.
\end{array}
\]
These dimensions satisfy
$\dim_k\operatorname{im}D_\nu+\dim_k\operatorname{im}D_{\nu+1}
=\dim_kP_\nu$ for $1\leq\nu\leq7$. Together with the
zero compositions this proves exactness at $P_1,\ldots,P_7$.
Also $\dim_kG^\circ=300-150=150$.

All entries of every $D_\nu$ lie in $\mathfrak m=(x,y)$.
Thus $\ker D_\nu=\operatorname{im}D_{\nu+1}$ lies in
$\mathfrak mP_\nu$ for $1\leq\nu\leq7$, and
$\ker(P_0\to G^{\circ})\subseteq\mathfrak mP_0$.
This is precisely minimality of the projective covers through
$P_7$.  No assertion about the kernel of $D_8$ is needed here.
\end{proof}

\begin{cor}\label{g150:model-weight01}
The graded Hilbert series of $G^{\circ}$ is
\[
 2+8q+20q^2+28q^3+34q^4+28q^5+20q^6+8q^7+2q^8.
\]
Let $E_Q=\langle z,h\rangle$, where $h=z^{-1}j$, and let
$\chi_{0,1}(z)=1$, $\chi_{0,1}(h)=-1$.  The
$\chi_{0,1}$-weight space of $G^{\circ}$ is supported in
degrees $2$ and $6$, and each of these two components has
dimension $12$.  Moreover,
\[
 (G^{\circ}_6)_{0,1}=x^2(G^{\circ}_4)_{2,1}.
\]
\end{cor}
\begin{proof}
Apply the graded image recurrence \eqref{poly:degree-image-formula}
to the orbit seeds for $D_1$. Its $150$ pivot monomials are the
leading monomials of a homogeneous basis of $\im D_1$. The
complementary monomials give a graded basis of the cokernel.
Equivalently, subtract the graded image counts recorded in
Appendix~\ref{g150:polynomial-data} from the Hilbert series
$(2+4q+6q^2)(1+q+q^2+q^3+q^4)^2$ of $P_0$.
This gives the displayed polynomial.
The matrices of $j,z$ are diagonal in the chosen top bases.
On every homogeneous component of degree $d$, the element $z$
acts as $4\cdot2^d$.  Thus weight $\chi_{0,1}$ can occur only
in degrees $2,6$.  On $x^ay^be_c$ the eigenvalue of $h$ is
$(-1)^b(j_{V_0})_{cc}(z_{V_0})_{cc}^{-1}$.
Among the complementary monomials the value is $-1$ exactly
twelve times in each of these two degrees.  All twelve monomials
in degree $6$ are divisible by $x^2$: they are
\[
\begin{gathered}
x^2y^3e_{10},\ x^2y^3e_{11},\ x^2y^4e_0,\ x^2y^4e_1,
\ x^3y^2e_8,\ x^3y^2e_9,\\
x^4e_5,\ x^4e_7,\ x^4ye_{10},\ x^4ye_{11},
\ x^4y^2e_0,\ x^4y^2e_1.
\end{gathered}
\]
Dividing by $x^2$ gives degree-$4$ vectors of weight
$\chi_{2,1}$, proving the final equality.
\end{proof}

\paragraph{The small Hom complex.}
Retain the actual graded module of
Proposition~\ref{poly:small-models} and
Corollary~\ref{bridge:actual-step-seven},
\[
 N=(R\otimes T_5)/R\langle xv-yu,\ x^3u-y^3v,\ x^2yu,\ xy^2v\rangle.
\]
Its graded components are
$T_5,T_8,T_9,T_4$ in degrees $0,1,2,3$ respectively.
Put $s=x^2yv$ and $t=x^3u=y^3v$.  The following maps specify
the Hom bases without a choice of row reduction:
\begin{equation}\label{g150:universal-hom-maps}
\begin{gathered}
\begin{array}{c|cccc}
 &e_0&e_1&e_2&e_3\\\hline
\eta_0:T_9\to N_2&3x^2v+2y^2v&4x^2v&3x^2u+2xyv&xyv\\
\eta_1:T_9\to N_2&4x^2v+3y^2v&4y^2v&2x^2u+xyv&x^2u
\end{array}\\[4pt]
\begin{array}{c|cc}
 &e_0&e_1\\\hline
\theta_0:T_4\to N_3&2s+3t&s\\
\theta_1:T_4\to N_3&s+2t&t\\
\iota:T_5\to N_0&u&v
\end{array}
\end{gathered}
\end{equation}
They are $E$-linear.  The pairs $(\eta_0,\eta_1)$ and
$(\theta_0,\theta_1)$ are bases of the corresponding Hom spaces:
each pair is linearly independent, and the endomorphism fields of
$T_9,T_4$ both have degree two over $k$.  The map $\iota$ spans
$\operatorname{Hom}_E(T_5,N_0)$.

\begin{equation}\label{g150:ordered-hom-bases}
\begin{aligned}
\mathcal H_5={}&(\eta_0^{(1)},\eta_1^{(1)},
 \eta_0^{(2)},\eta_1^{(2)},\eta_0^{(3)},\eta_1^{(3)},
 \eta_0^{(4)},\eta_1^{(4)}),\\
\mathcal H_6={}&(\theta_0,\theta_1,\iota^{(1)},\iota^{(2)},
                  \eta_0,\eta_1),\\
\mathcal H_7={}&(\theta_0^{(1)},\theta_1^{(1)},
 \theta_0^{(2)},\theta_1^{(2)},\theta_0^{(3)},\theta_1^{(3)}).
\end{aligned}
\end{equation}
The superscript indicates the consecutive copy of the indicated
simple summand in $V_\nu$.  A map is zero on all other summands,
and is extended $R$-linearly to $P_\nu$.

For a homogeneous map of internal degree $q$, write its degree
as a subscript on $k$.  The decomposition of the Hom spaces is
\[
\begin{array}{c|ccccc}
\nu&4&5&6&7&8\\\hline
\operatorname{Hom}_B(P_\nu,N)
 &k_{-9}^{\,4}&k_{-13}^{\,8}
 &k_{-13}^{\,2}\oplus k_{-17}^{\,4}
 &k_{-17}^{\,6}&k_{-21}^{\,8}.
\end{array}
\]
Since the differentials have degree zero, precomposition from
degree $4$ to $5$, and from degree $7$ to $8$, is zero.  In the
ordered bases above the two remaining maps are
\begin{equation}\label{g150:cochain-matrices}
 d^5=\begin{pmatrix}A\\0_{4\times8}\end{pmatrix},\qquad
 d^6=\begin{pmatrix}0_{6\times2}&B_0\end{pmatrix},
\end{equation}
where
\[
 A=\begin{pmatrix}
 4&4&0&1&3&2&4&0\\
 2&4&3&0&1&3&0&4
 \end{pmatrix},\qquad
 B_0=\begin{pmatrix}
 2&1&3&4\\2&1&2&3\\4&1&3&1\\
 4&1&3&3\\4&3&0&3\\3&0&4&0
 \end{pmatrix}.
\]
These identities follow by applying
\eqref{g150:universal-hom-maps} to the polynomial columns of
$D_6,D_7$ and reducing by the four displayed relations of $N$.
The first two columns of $A$ have determinant $3$; the first
four rows of $B_0$ have determinant $1$, in $\mathbf F_5$.
Thus $A$ is onto and $B_0$ is injective.

\begin{prp}\label{g150:model-ext}
For the explicit polynomial model $G^{\circ}$, one has
\[
\operatorname{Ext}^1_B(G^{\circ},k)
 =\operatorname{Ext}^2_B(G^{\circ},k)=0,
 \qquad \dim_k\operatorname{Ext}^3_B(G^{\circ},k)=2,
\]
and
\[
\dim_k\operatorname{Ext}^5_B(G^{\circ},N)=6,\qquad
\operatorname{Ext}^6_B(G^{\circ},N)=0,\qquad
\dim_k\operatorname{Ext}^7_B(G^{\circ},N)=2.
\]
\end{prp}
\begin{proof}
Minimality makes all differentials in
$\operatorname{Hom}_B(P_\bullet,k)$ zero.  There are no copies of
$T_1$ in $V_1,V_2$, and exactly two in $V_3$.
For the second assertion the relevant Hom complex is
\[
 k^4\xrightarrow{0}k^8
 \xrightarrow{\binom A0}k^2\oplus k^4
 \xrightarrow{(0\ B_0)}k^6\xrightarrow0 k^8.
\]
Surjectivity of $A$ and injectivity of $B_0$ give cohomology
dimensions $8-2=6$, $2-2=0$, and $6-4=2$ in degrees $5,6,7$.
\end{proof}

\paragraph{Comparison with the actual module.}
The preceding calculation is a theorem about the explicitly defined
model $G^{\circ}$. The fixed-endpoint comparison and the actual
recognition in Theorem~\ref{cyclic24:actual-recognition} identify it
with the prescribed $G_{150}$. The intervening arguments determine
the cyclic maps and their Yoneda products in the displayed model
coordinates before transporting them through that identification.

% END sections/green150_model_ext.tex

% BEGIN sections/green150_model_endpoints.tex
% Endpoint recognition for the printed polynomial model only.
\subsection{The fixed endpoints of the polynomial model}
\label{modelend:section}

The actual graph reduction and the polynomial model now have the same
end modules.  We prove this by explicit identities in the printed first
differential.  The proposition below concerns $G^{\circ}$; it does not
identify its extension class with that of the actual Green module.

Retain the coordinate bases $(a_0,a_1)$, $(b_0,b_1,b_2)$,
$(c_0,c_1,c_2)$ and $(d_0,d_1,d_2,d_3)$ of the four summands
of $P_0$ in \eqref{g150:projective-heads}.  Thus these are the
coordinates $e_0,e_1$; $e_2,e_3,e_4$; $e_5,e_6,e_7$; and
$e_8,e_9,e_{10},e_{11}$, respectively.  Write $f_0,\ldots,f_{13}$
for the source coordinates of $D_1$.
Put $C=\left(\begin{smallmatrix}0&4\\1&4\end{smallmatrix}\right)$,
$\Omega=I_2\otimes C$, and use the six polynomial endomorphisms
$g_0,\ldots,g_5$ from Lemma~\ref{g150:low-gauge-surjection}.
Define
\begin{equation}\label{modelend:normalization}
\begin{gathered}
 g=g_0+3g_1+3g_4+3g_5,\\
 \Sigma=\operatorname{diag}(I_6,\Omega,I_4),\\
 \Lambda=\operatorname{diag}(I_2+2C,I_6,I_4),\\
 \widehat D=\Lambda(I+g)D_1\Sigma.
\end{gathered}
\end{equation}
Here $\Sigma$ acts on the source and $\Lambda,I+g$ on the
target.  They are graded $B$-automorphisms.  Indeed $g^2=0$,
and
\[
 (I_2+2C)(3I_2+C)=I_2.
\]
In particular $\operatorname{coker}\widehat D\cong G^{\circ}$.
Substitution in the five printed seeds of $D_1$, followed by
the orbit rules, gives the polynomial identity
\begin{equation}\label{modelend:pure-rho}
 \widehat D(f_6,f_7,f_8,f_9)=\rho,
\end{equation}
with $\rho$ exactly as in \eqref{g150:pure-relation}; its
$a$- and $d$-components are zero.  For a short check of the
constant conventions, the two linear $T_8$ blocks of the
original $D_1|_{T_9}$ are
\[
 L(4I_4+4\Omega),\qquad L(I_4+2\Omega).
\]
Right multiplication by $\Omega$ makes them $L,LA$, respectively,
where $A=3I_4+4\Omega$.  Their remaining quadratic $d$-component
is cancelled by $g$ in \eqref{modelend:normalization}.

Consequently the normalized presentation factors through
\[
 M=P\oplus U_{56},\qquad P=P(T_4)\oplus P(T_{10}).
\]
Let $K^{\circ}\subset M$ be its residual kernel.  The dimensions
already proved for $U_{56}$ and $G^{\circ}$ give
\begin{equation}\label{modelend:kernel-dimension}
 \dim M=206,\qquad \dim K^{\circ}=206-150=56.
\end{equation}

\paragraph{The submodule in the projective summands.}
The following vectors are source coordinates for explicit identities
in $P_0$:
\begin{equation}\label{modelend:a-head-witnesses}
\begin{aligned}
 u_0={}&-yf_2+xf_3+(2x^3+2xy^2)f_6-xy^2f_7
                 +(2y^3+2x^2y)f_8-x^2yf_9,\\
 u_1={}&-yf_4+xf_5+3x^3f_6+(2xy^2+4x^3)f_7
                 +3y^3f_8+(4y^3+2x^2y)f_9,\\
 u_9={}&(y^2+2x^2)f_3+3xyf_4+3x^2f_5+y^4f_6+3y^4f_7\\
      &\quad+2xy^3f_8+4xy^3f_9+4xyf_{10}+xyf_{11}+y^2f_{12}.
\end{aligned}
\end{equation}
They satisfy
\begin{equation}\label{modelend:a-identities}
 \widehat D u_0=q_0,\qquad
 \widehat D u_1=q_1,\qquad
 \widehat D u_9=xv_0+x^4y^3a_0,
\end{equation}
where $v_0$ is the polynomial in \eqref{g150:a22-v3-generator} and
\[
\begin{aligned}
 q_0={}&4xy^4(d_2+d_3)+x^2y^3(3d_0+2d_1)
                  +x^3y^2(2d_2+3d_3)+x^4y(d_0+d_1),\\
 q_1={}&xy^4(3d_2+d_3)+3x^2y^3d_0
                  +2x^3y^2d_2+x^4y(2d_0+4d_1).
\end{aligned}
\]
All $b,c$ components in \eqref{modelend:a-identities} are zero.
These equalities are obtained by multiplication of the specified
polynomial matrices modulo $(x^5,y^5)$.

The vectors $q_0,q_1$ are $E$-fixed.  One may see this either
by substitution or by projecting the two invariant Koszul vectors
$\widehat D(xf_3-yf_2)$ and $\widehat D(xf_5-yf_4)$ onto the
$d$-summand.  Their coefficients at $xy^4d_2,xy^4d_3$ form
\[
 \begin{pmatrix}4&3\\4&1\end{pmatrix},\qquad\det=2.
\]
They therefore span the full $2T_1$ subspace $\mathcal A_5$.
The last image in \eqref{modelend:a-identities} is
$xv_0+\gamma(xv_0)$.  Its $E$-span is the whole simple graph
of $\gamma$ on $V_9$.  The generation argument in
Proposition~\ref{g150:actual-a22-normalization} applies to this
explicit submodule and gives
\begin{equation}\label{modelend:a-inclusion}
                  A_{22}^{\ast}\subseteq K^{\circ}\cap P.
\end{equation}
Only the displayed definition and generation of $A_{22}^{\ast}$
are used here; no actual-module identification is being assumed.

\paragraph{Projection and the graph coordinates.}
Let $\zeta_0,\zeta_2,\zeta_4,\zeta_6$ be the four polynomial
head seeds of $Z_{34}$ in Lemma~\ref{graph:z-head-generators},
with source types $T_4,T_5,T_5,T_{10}$, respectively.  Use their
printed representatives in $P(T_8)^{\oplus2}$, and use the
ordered residual maps $\Phi_0,\ldots,\Phi_3$ of
\eqref{graph:residual-seeds}.
Define four further source vectors
\begin{equation}\label{modelend:z-witnesses}
\begin{aligned}
 t_0={}&f_0+3f_1+3yf_6+4yf_7+3xf_9,\\
 t_2={}&2f_4+4xyf_6+3xyf_7+(4y^2+2x^2)f_8
                                      +(2y^2+x^2)f_9,\\
 t_4={}&f_2+3f_4+3xyf_6+xyf_7+(4y^2+3x^2)f_8
                                      +(3y^2+2x^2)f_9,\\
 t_6={}&2f_{10}+4f_{11}+2xyf_6+xyf_7+(y^2+3x^2)f_8
                                      +(2y^2+4x^2)f_9.
\end{aligned}
\end{equation}
The corresponding full polynomial identities are
\begin{equation}\label{modelend:graph-identities}
 \widehat D t_j
   =\zeta_j+4\Phi_0(\zeta_j)+\Phi_2(\zeta_j)
                                +2\Phi_3(\zeta_j)
 \qquad(j=0,2,4,6).
\end{equation}
In this formula the last three terms mean their printed representatives
in $P$.  There is no quotient ambiguity: these terms have auxiliary
degree four or five, whereas $A_{22}^{\ast}$ starts in auxiliary
degree six.  Thus \eqref{modelend:graph-identities} is an equality
in $P_0$, before either quotient is taken.  It can be verified
directly from \eqref{modelend:normalization},
\eqref{modelend:z-witnesses} and the seed table
\eqref{graph:residual-seeds}.

\begin{prp}\label{modelend:fixed-endpoints}
For the normalized polynomial presentation,
\[
 \operatorname{pr}_{U_{56}}K^{\circ}=Z_{34},\qquad
 K^{\circ}\cap P=A_{22}^{\ast}.
\]
Its graph map in the fixed coordinates is exactly
\begin{equation}\label{modelend:graph-coordinate}
              \phi^{\circ}=4\Phi_0+\Phi_2+2\Phi_3.
\end{equation}
In particular the polynomial model fits into the fixed-endpoint sequence
\[
 0\longrightarrow V_{128}\longrightarrow G^{\circ}
       \longrightarrow W_{22}\longrightarrow0,
 \qquad
 V_{128}=P/A_{22}^{\ast},\quad W_{22}=U_{56}/Z_{34},
\]
whose extension class, with the established graph convention, is
$-\phi^{\circ}_*\eta$.  Its residual parameter vector is
$(4,0,1,2)$, and its two additive-shear coefficients are zero.
\end{prp}
\begin{proof}
After the four pure-$\rho$ columns have been factored out, the
remaining relation heads have auxiliary types
$T_4\langle4\rangle\oplus2T_5\langle5\rangle
\oplus T_{10}\langle5\rangle$.  Their $U_{56}$ components
therefore lie in its unique $T_4$ in ordinary degree two,
or in ordinary degree three.  Since $Z_{34}$ is a submodule,
this proves
$\operatorname{pr}_{U_{56}}K^{\circ}\subseteq Z_{34}$.

The four identities \eqref{modelend:graph-identities} put the
specified generators $\zeta_j$ in that projection.  Their
$E$-orbits and $R$-multiples generate $Z_{34}$ by
Lemma~\ref{graph:z-head-generators}, so the projection is onto.
Its kernel consequently has dimension $56-34=22$ by
\eqref{modelend:kernel-dimension}.  Inclusion
\eqref{modelend:a-inclusion} is therefore an equality.

The graph map is now well defined, with fixed target $V_{128}$.
Equation~\eqref{modelend:graph-identities} specifies it on all
head generators of $Z_{34}$, so it proves
\eqref{modelend:graph-coordinate} on the entire module.
The fixed-endpoint sequence and its sign follow from the same
quotient/pushout calculation as in
Corollary~\ref{g150:actual-yoneda-gluing}.
The last assertion uses the stated order of the residual maps;
no ambient shear is present in \eqref{modelend:graph-coordinate}.
\end{proof}

\paragraph{Comparison of the gluing classes.}
Both modules now have the same embedded end modules $V_{128}$ and
$W_{22}$. The endpoint calculation determines the model's gluing
class. Theorem~\ref{cyclic24:actual-recognition} determines the
actual class using the original cyclic source and the known seventh
image, and completes this module comparison.

% END sections/green150_model_endpoints.tex

% BEGIN sections/green150_known_image_constraint.tex
% Actual necessary condition, using only the already identified seventh image.
\subsection{A constraint from the known seventh simple image}
\label{actual7:section}

Let $G=G_{150}$ be the actual Green correspondent and
$M=M_{90}=\operatorname{Ind}_C^H J_{3,01}$, in the fixed cyclic
source notation.  Retain the prescribed tail
$L_4=[M^{\oplus2}\to G]$ and the already identified image $C_7$
of the seventh Held simple, as in Proposition~\ref{local:eight-matches}.
The published cohomology of $C_7$ in
\cite[\S4.2.5]{Sannella2018}
gives its truncation triangle
\begin{equation}\label{actual7:triangle}
 T_7[3]\longrightarrow C_7\longrightarrow(k\oplus T_3)[1]
                            \longrightarrow T_7[4].
\end{equation}
Here $C_7$ denotes the full complex (or its singularity class),
not merely the Green module occurring in its degree-zero term.

\begin{lem}\label{actual7:relative-vanishing}
For $r=-2,-1,0$ one has
\[
 \underline{\operatorname{Hom}}_H(M,C_7[r])=0.
\]
Consequently
\[
 \underline{\operatorname{Hom}}_H(L_4,C_7)
       \cong\underline{\operatorname{Hom}}_H(G,C_7),\qquad
 \underline{\operatorname{Hom}}_H(C_7,L_4)
       \cong\underline{\operatorname{Hom}}_H(C_7,G).
\]
\end{lem}
\begin{proof}
Under stable induction--restriction adjunction, the calculations
take place over the subgroup algebra $kC$, with $C=Q\rtimes E_Q$.
The $h$-character of $J_{3,01}$ and of every syzygy of it is
$-1$, whereas $k$ and $T_3$ restrict with $h$-character $1$.
Thus
\[
 \underline{\operatorname{Hom}}_H(M,(k\oplus T_3)[n])=0
 \quad(n\in\mathbf Z).
\]
Triangle~\eqref{actual7:triangle} reduces the asserted vanishings
to $\operatorname{Ext}_H^j(M,T_7)=0$ for $j=1,2,3$.

The $h=-1$ part of $T_7|_C$ is the simple character
$\chi_{2,1}$, while the successive cyclic source syzygies are
\[
 \Omega J_{3,01}=J_{2,31},\qquad
 \Omega^2J_{3,01}=J_{3,11},\qquad
 \Omega^3J_{3,01}=J_{2,01}.
\]
Their top characters are respectively $\chi_{3,1}$,
$\chi_{1,1}$ and $\chi_{0,1}$, all different from
$\chi_{2,1}$.  Therefore even the ordinary Hom spaces from
these sources to $T_7|_C$ vanish.  This proves the three
relative vanishings.

Apply $\underline{\operatorname{Hom}}_H(-,C_7)$ to the
prescribed triangle $M^{\oplus2}\to G\to L_4\to M^{\oplus2}[1]$.
The terms on either side vanish by $r=-1,0$, giving the first
isomorphism.  For the other direction, the symmetric algebra
$kH$ has stable Serre functor $[-1]$, so
\[
 \underline{\operatorname{Hom}}_H(C_7,M[n])
 \cong D\underline{\operatorname{Hom}}_H(M,C_7[-n-1]).
\]
The cases $n=0,1$ vanish by $r=-1,-2$.  Applying
$\underline{\operatorname{Hom}}_H(C_7,-)$ to the same triangle
now gives the second isomorphism.
\end{proof}

\begin{prp}\label{actual7:ext-obstruction}
The actual Green correspondent satisfies
\[
 \operatorname{Ext}_H^2(G_{150},T_7)=0,
 \qquad
 \operatorname{Ext}_H^3(G_{150},T_7)=0.
\]
\end{prp}
\begin{proof}
The prescribed stable equivalence and the known identification
of $C_7$ give
\[
 \underline{\operatorname{Hom}}_H(L_4,C_7)=0
 =\underline{\operatorname{Hom}}_H(C_7,L_4),
\]
since the corresponding Held simples are distinct.
The preceding lemma transfers these vanishings to $G$ and $C_7$.
The actual head and socle of $G$ have no constituent $k$ or $T_3$.
It follows that
\[
 \underline{\operatorname{Hom}}_H(G,k\oplus T_3)=0,
 \qquad
 \underline{\operatorname{Hom}}_H(G,(k\oplus T_3)[-1])=0.
\]
For the second equality use stable Serre duality and
$\operatorname{Hom}_H(k\oplus T_3,G)=0$.

The long exact sequence of \eqref{actual7:triangle} now gives
\[
 \operatorname{Ext}_H^3(G,T_7)
       \lhook\joinrel\longrightarrow
       \underline{\operatorname{Hom}}_H(G,C_7)=0.
\]
Applying it to the triangle shifted by $-1$ gives the isomorphism
\[
 \operatorname{Ext}_H^2(G,T_7)
     \cong\underline{\operatorname{Hom}}_H(G,C_7[-1])
     \cong D\underline{\operatorname{Hom}}_H(C_7,G)=0.
\]
This uses the symmetric stable-category duality; it does not
assert the vanishing of an arbitrary negative extension group.
\end{proof}

\paragraph{Use as a parameter obstruction.}
Any proposed graph representative whose second or third minimal
syzygy has $T_7$ in its head is excluded by this proposition.
To exclude a particular parameter by a mathematical proof,
one must still exhibit that syzygy-head constituent or a nonzero
corresponding Ext class by polynomial identities.  A numerical
minimal-resolution diagnostic alone is not such an exhibition.

% A structural exclusion, not a numerical syzygy-head assertion.
\begin{prp}\label{actual7:excluded-graph-direction}
In the fixed residual coordinates, the actual Green module cannot
have graph direction
\[
                 [a:b]=[1:2+4\omega].
\]
More precisely, the candidate
$G_{\mathrm{exc}}=G(1,0,2,4)$ satisfies
\[
              \operatorname{Ext}_B^2(G_{\mathrm{exc}},T_7)\ne0.
\]
\end{prp}
\begin{proof}
Put $\phi_{\mathrm{exc}}=\Phi_0+2\Phi_2+4\Phi_3$.
The displayed seed table \eqref{graph:residual-seeds} gives
\begin{equation}\label{actual7:no-p4-graph-component}
 \operatorname{pr}_{P(T_4)}\widetilde\phi_{\mathrm{exc}}(\zeta_j)=0
                    \qquad(j=0,2,4,6).
\end{equation}
These are direct coefficient cancellations.  For $j=0$ every
individual residual map already has zero $P(T_4)$ component.
For $j=2,4,6$, the coefficients, before reduction modulo five,
at
$(xy^4a_0,xy^4a_1,x^3y^2a_0,x^3y^2a_1)$ are respectively
\[
       (20,10,20,15),\qquad(20,15,5,5),\qquad(15,20,20,15).
\]
Thus all four vanish in $k$.

We use a projective presentation whose generating relations are
specified directly by the graph construction.  Let
\[
 \mathcal P_0=P(T_4)\oplus P(T_8)^{\oplus2}\oplus P(T_{10}),
\]
and let $\partial:\mathcal P_1\to\mathcal P_0$ have the
following source heads, with consecutive coordinates:
\[
\begin{array}{c|c|c}
\text{coordinates}&\text{type}&\text{auxiliary degree}\\\hline
\xi_0,\ldots,\xi_3&T_9&3\\
\xi_4,\xi_5&T_4&4\\
\xi_6,\ldots,\xi_9&2T_5&5\\
\xi_{10},\ldots,\xi_{13}&T_{10}&5\\
\xi_{14},\xi_{15}&2T_1&6\\
\xi_{16},\ldots,\xi_{19}&T_9&7.
\end{array}
\]
The first four columns are $\rho$.  The next ten are homogeneous
$E$-equivariant lifts of the four graph-head types of $Z_{34}$.
Such lifts exist by semisimplicity of $kE$: average the printed
representatives in $P(T_8)^2$ over $E$.
By \eqref{actual7:no-p4-graph-component} they can, and do, have
zero $P(T_4)$ component.  Set
$\partial\xi_{14}=q_0$, $\partial\xi_{15}=q_1$, with the two
polynomials from \eqref{modelend:a-identities}, and set
\begin{equation}\label{actual7:last-four-relations}
\begin{aligned}
 \partial\xi_{16}&=xv_0+x^4y^3a_0,&
 \partial\xi_{17}&=xv_1+x^4y^3a_1,\\
 \partial\xi_{18}&=yv_0-x^3y^4a_0,&
 \partial\xi_{19}&=yv_1-x^3y^4a_1.
\end{aligned}
\end{equation}
Here $v_1=a_Ev_0$ in the canonical $T_3$ coordinates.

The pure relation, the graph-head generators and the two head
types of $A_{22}^{\ast}$ generate the full presentation kernel.
Hence
\[
 \mathcal P_1\xrightarrow{\partial}\mathcal P_0
           \longrightarrow G_{\mathrm{exc}}\longrightarrow0
\]
is exact.  This presentation need not be minimal; its specified
source head contains no $T_7$.

Write $\mathcal L=\ker\partial$.
Every homogeneous element of $\mathcal L_7$ has zero constant
coefficients at $\xi_{16},\ldots,\xi_{19}$.  Indeed all other
relation columns have zero $P(T_4)$ component, while the four
components in \eqref{actual7:last-four-relations} form the
basis
\[
 x^4y^3a_0,\quad x^4y^3a_1,\quad
 -x^3y^4a_0,\quad -x^3y^4a_1
\]
of $R_7\otimes T_4$.

Let $u_0,u_1,u_2$ be the standard basis of $T_7=\operatorname{Sym}^2W$.
On the last source summand in auxiliary degree eight, use the
ordered basis
\[
 (x\xi_{16},x\xi_{17},x\xi_{18},x\xi_{19},
   y\xi_{16},y\xi_{17},y\xi_{18},y\xi_{19}).
\]
Define $F:(\mathcal P_1)_8\to T_7$ to be zero on the other
source summands and to have matrix
\begin{equation}\label{actual7:coefficient-map}
 F=\begin{pmatrix}
 2&0&0&0&0&0&2&1\\
 0&0&1&0&1&0&0&0\\
 2&1&0&0&0&0&2&0
 \end{pmatrix}
\end{equation}
on this ordered basis.  Substitution in the fixed matrices of
$W,T_9,T_7$ verifies $E$-equivariance.  Extend $F$ by zero in
all other auxiliary degrees.  Since the final source coefficients
vanish on $\mathcal L_7$, one has
$F(x\mathcal L)=F(y\mathcal L)=0$.
The restriction $F|_{\mathcal L}$ is therefore a $B$-map to
the inflated simple $T_7$.

It is nonzero, as the following four-term syzygy shows:
\begin{equation}\label{actual7:four-term-syzygy}
 w=x\xi_{16}+2y\xi_{18}-y\xi_{19}-y^2\xi_{15},
 \qquad \partial w=0,\qquad F(w)=u_2.
\end{equation}
For the middle identity, the $a$-components vanish by $x^5=y^5=0$,
and the $d$-components give the explicit polynomial identity
\[
             (x^2+2y^2)v_0-y^2v_1-y^2q_1=0.
\]
The last identity follows immediately from
\eqref{actual7:coefficient-map}.

Finally $\operatorname{Hom}_B(\mathcal P_1,T_7)=0$ because
the displayed source head has no $T_7$.
Dimension shifting along the projective presentation gives
\[
 \operatorname{Ext}_B^2(G_{\mathrm{exc}},T_7)
   \cong
 \frac{\operatorname{Hom}_B(\mathcal L,T_7)}
      {\operatorname{im}\operatorname{Hom}_B(\mathcal P_1,T_7)}
   =\operatorname{Hom}_B(\mathcal L,T_7)\ne0.
\]
This contradicts the actual vanishing in
Proposition~\ref{actual7:ext-obstruction}.  The full direction
is excluded because nonzero common $K$-scalings give isomorphic
graph modules under the stated ambient action.
\end{proof}

% END sections/green150_known_image_constraint.tex

% BEGIN sections/green150_map_proof.tex
% Model statements only.  Actual recognition G150 ~= G^circ is a separate
% hypothesis in the final corollary and is not proved by this file.

\subsection{The cyclic classes of the polynomial model}
\label{g150:model-maps}

Let $G^{\circ}$ be the explicitly presented module of
\eqref{g150:model-presentation}.  We use the polynomial
resolution and the ordered Hom bases of
Proposition~\ref{g150:model-resolution} and
\eqref{g150:ordered-hom-bases}.  Write $e_j^{(n)}$ for the specified
top basis of $P_n$, with indices starting at zero.
No identification of $G^{\circ}$ with the actual Green correspondent
$G_{150}$ is assumed in this subsection.

\begin{prp}\label{g150:model-cyclic-line}
There is an equality
\[
 \dim_k\underline{\operatorname{Hom}}_H(M_{90},G^{\circ})=2.
\]
A basis consists of the two maps $f_0,f_1$ corresponding by
cyclic-source adjunction to the classes of $s_0^{(0)},s_0^{(1)}$
displayed in \S\ref{g150:cyclic-map-data}.
\end{prp}

\begin{proof}
By Proposition~\ref{cyc:stable-hom}, the required space is
\[
 \frac{(\ker x^3|_{G^{\circ}})_{01}}{x^2G^{\circ}_{21}}.
\]
By Corollary~\ref{g150:model-weight01}, the weight-$01$ part occurs
only in degrees two and six, and
\[
 (G^{\circ}_6)_{01}=x^2(G^{\circ}_4)_{21}.
\]
Indeed, all the degree-six normal monomials in that corollary are
divisible by $x^2$, and division gives weight $21$.
Degree six therefore contributes nothing to the stable quotient.

There are no relations in degree two.  An ordered basis of its
weight-$01$ component is
\[
\begin{split}
 (b_0,\ldots,b_{11})={}&
 (e_2^{(0)},e_4^{(0)},e_5^{(0)},e_7^{(0)},
 ye_{10}^{(0)},ye_{11}^{(0)},\\
 &y^2e_0^{(0)},y^2e_1^{(0)},xe_8^{(0)},xe_9^{(0)},
 x^2e_0^{(0)},x^2e_1^{(0)}).
\end{split}
\]
Write $w=\sum_{j=0}^{11}c_jb_j$.  Comparing coefficients in
$x^3w\in\operatorname{im}D_1$ gives
\[
\begin{array}{ll}
c_0+2c_8+2c_9=0,&c_1+4c_8+c_9=0,\\
c_2+4c_8=0,&c_3+c_8+3c_9=0,\\
c_4+3c_8+4c_9=0,&c_5+c_8+2c_9=0,\\
c_6+2c_8+2c_9=0,&c_7+4c_8+3c_9=0.
\end{array}
\]
For necessity, the eight explicitly displayed coefficient functionals
$\ell_j$ annihilate the degree-five weight-$31$ relations and take
exactly these values on $x^3w$.  For sufficiency,
$D_1s_1^{(q)}=x^3s_0^{(q)}$ for $q=0,1$, while
$x^3x^2e_j^{(0)}=0$.  The two vectors $s_0^{(q)}$ have
$(c_8,c_9)=(0,1)$ and $(4,4)$, respectively; these pairs form a
basis of $k^2$.  They therefore supply every solution, together
with the free coefficients $c_{10},c_{11}$.

The projective-factor denominator in this degree is precisely
$k x^2e_0^{(0)}\oplus k x^2e_1^{(0)}$.  Factoring it out leaves
the two displayed classes.  This proves both their independence
and completeness.
\end{proof}

\begin{lem}\label{g150:rational-basis-identification}
Let $\mathcal S$ be a $k$-linear triangulated category.  Suppose
$U\ne0$, $V\not\cong U$ and
$\dim_k\operatorname{Hom}_{\mathcal S}(U,V)=2$.
If a prescribed triangle
\[
 U^{\oplus2}\xrightarrow{d}V\longrightarrow L
 \longrightarrow U^{\oplus2}[1]
\]
has indecomposable nonzero third term, the two columns of $d$
form a $k$-basis of $\operatorname{Hom}_{\mathcal S}(U,V)$.
Every other basis gives a triangle isomorphic to this one by an
automorphism of $U^{\oplus2}$ and the identity on $V$.
\end{lem}

\begin{proof}
A dependence between the two columns permits a change of source
coordinates in $\operatorname{GL}_2(k)$ after which $d=(f,0)$.
Its cone is $\operatorname{Cone}(f)\oplus U[1]$.
The second summand is nonzero, and the first is nonzero because
a zero cone would make $f$ an isomorphism $U\cong V$.
This contradicts indecomposability.  Thus the columns form a basis;
any two such bases differ by an invertible scalar matrix on the
source.
\end{proof}

\subsection{A polynomial pullback with an explicit right inverse}
\label{g150:model-pullback-section}

Put $f=(f_0,f_1):M_{90}^{\oplus2}\to G^{\circ}$ and
let $L_4^{\circ}$ denote its cone.  The choice of a module
representative for either stable class does not affect the positive
extension pullbacks or the isomorphism class of this cone.

\begin{prp}\label{g150:model-pullback}
The map
\[
 f^*:\operatorname{Ext}_H^5(G^{\circ},N)
       \longrightarrow\operatorname{Ext}_H^5(M_{90}^{\oplus2},N)
\]
is surjective.
\end{prp}

\begin{proof}
The target for one copy of $M_{90}$ is
$k x^2u\oplus k xyv$ by
Lemma~\ref{q5cross:two-polynomial-coordinates}.
The vectors $s_n^{(q)}$ in
\S\ref{g150:cyclic-map-data} satisfy
\[
 D_ns_n^{(q)}=x^{a_n}s_{n-1}^{(q)},\qquad
 (a_1,\ldots,a_5)=(3,2,3,2,3),
\]
and have weights $01,31,11,01,21,11$.
These are the auxiliary polynomial comparisons needed to compute
the two pullbacks.

We first check the actual subgroup parameter.  Write
$x=X\upsilon$, where $X=\log(w_1)$ and
$\upsilon-1\in\operatorname{rad}(kP)^4$ is $E_Q$-invariant,
as in Lemma~\ref{cyc:parameters}.  Set
\[
 (e_0,\ldots,e_5)=(0,3,5,8,10,13),\qquad
 s_n^{\prime(q)}=\upsilon^{-e_n}s_n^{(q)}.
\]
Then $D_ns_n^{\prime(q)}=X^{a_n}s_{n-1}^{\prime(q)}$,
with the same weights.  Thus these corrected vectors define
comparisons from the actual cyclic resolution of $J_{3,01}$.
Exactness extends each comparison one step further, so a cocycle
$h:P_5\to N$ gives an element
$h(s_5^{\prime(q)})$ killed by $X^2$.
Since $\operatorname{rad}(kP)^4N=0$, the unit $\upsilon$ acts
trivially on $N$.  Hence
\[
 h(s_5^{\prime(q)})=h(s_5^{(q)}).
\]
The values of the polynomial comparisons therefore compute the
actual induced-source pullbacks, not merely pullbacks for a
formal cyclic algebra.

Use the ordered eight cochains $H_{5,0},\ldots,H_{5,7}$ of
\eqref{g150:ordered-hom-bases}.  In the ordered target basis
\[
 (x^2u,xyv)\quad\text{for }f_0,\qquad
 (x^2u,xyv)\quad\text{for }f_1,
\]
evaluation on $s_5^{(0)},s_5^{(1)}$ has matrix
\[
\mathsf E_5=
\begin{pmatrix}
2&0&2&4&3&4&4&4\\
0&4&4&4&4&1&4&3\\
0&3&2&4&3&1&0&2\\
3&0&4&4&1&1&2&0
\end{pmatrix}.
\]
Let $\mathsf A=A$ be the two-row cocycle matrix in
\eqref{g150:cochain-matrices}, and put
\[
\mathsf J_5=
\begin{pmatrix}
0&0&3&0\\
0&0&0&4\\
0&2&3&0\\
2&0&0&4\\
4&1&0&0\\
1&2&0&0\\
1&2&2&0\\
2&3&0&1
\end{pmatrix}.
\]
Direct multiplication gives
\[
 \mathsf A\mathsf J_5=0,\qquad
 \mathsf E_5\mathsf J_5=I_4.
\]
Thus the four columns of $\mathsf J_5$ define actual cocycles
whose pullbacks are the four target basis vectors.
This proves surjectivity by explicit preimages.
\end{proof}

\subsection{The two degree-seven Yoneda boundaries}
\label{g150:model-yoneda-section}

\begin{prp}\label{g150:model-yoneda-zero}
For the actual connecting class $\alpha$ of
Lemma~\ref{green:connecting-class}, one has
\[
 \alpha_*=0:
 \operatorname{Ext}_H^3(G^{\circ},k)
       \longrightarrow\operatorname{Ext}_H^7(G^{\circ},N)
\]
as a map: every class in its source is sent to zero.
Here the target extension group itself has dimension two;
it is the displayed map that vanishes.
\end{prp}

\begin{proof}
The two generators $\beta_0,\beta_1$ of
$\operatorname{Ext}_H^3(G^{\circ},k)$ are the coordinate maps
on the first two, trivial, top summands of $P_3$.
We specify the comparison lifts by a fixed polynomial recursion.
This avoids any choice of an unrecorded solution of a linear system.

Write $t_{i,j}$ for the basis of the tensor Tate resolution of $k$,
where $i,j\ge0$ and the homological degree is $i+j$.
Its differential is
\[
 d(t_{i,j})=x^{\epsilon_i}t_{i-1,j}
              +(-1)^i y^{\epsilon_j}t_{i,j-1},
 \qquad
 \epsilon_r=\begin{cases}1&r\text{ odd},\\4&r>0\text{ even},\end{cases}
\]
with terms of negative index omitted.  For $0\le a\le4$, define
\[
 \rho_i(x^a)=
 \begin{cases}
 x^{a-1}&i\text{ even and }a>0,\\
 1&i\text{ odd and }a=4,\\
 0&\text{otherwise}.
 \end{cases}
\]
The same notation with $y$ has the analogous meaning.
Define a $k$-linear operator on monomial basis vectors by
\[
\begin{split}
 \mathfrak h(x^ay^b t_{i,j})={}&
       \rho_i(x^a)y^b t_{i+1,j}\\
 &+\delta_{i,0}\delta_{a,0}\rho_j(y^b)t_{0,j+1}.
\end{split}
\]
The one-variable identity
$d\rho+\rho d=1$ in positive degree, with the augmentation
correction in degree zero, gives
$d\mathfrak h+\mathfrak h d=1$ in positive total degree.
In degree zero it is the identity minus the projection onto
the constant monomial.  This can also be checked directly from
the displayed cases.

Let $F_0^{(q)}:P_3\to R$ send $e_q^{(3)}$ to $1$
and all other top basis vectors to zero.  For $1\le r\le4$,
define on the top basis of $P_{3+r}$
\[
 F_r^{(q)}(e_j^{(3+r)})
   =\mathfrak h\bigl(F_{r-1}^{(q)}D_{3+r}e_j^{(3+r)}\bigr),
\]
and extend $R$-linearly.  The contraction identity proves
$dF_r^{(q)}=F_{r-1}^{(q)}D_{3+r}$ by induction.
Thus $\alpha F_4^{(q)}$ represents the restricted Yoneda
product $\alpha\beta_q$.  On the degree-four Tate basis,
$\alpha(t_{3,1})=u$, $\alpha(t_{1,3})=v$, and its other
values are zero.

For a cochain $\varphi$, let
\[
 \mathcal R(\varphi)=|E|^{-1}
       \sum_{g\in E}g_N\varphi g_{P_7}^{-1}
\]
denote its Reynolds average.  In the ordered basis
$H_{7,0},\ldots,H_{7,5}$ of
\eqref{g150:ordered-hom-bases}, substitution in the specified
recursion gives the two averaged product columns
\[
 \mathsf Y=
 \begin{pmatrix}
 0&1\\3&3\\4&4\\2&0\\1&4\\1&3
 \end{pmatrix}.
\]
Their boundary fillings, in the last four coordinates of the
ordered degree-six Hom basis, are
\[
 \mathsf W=
 \begin{pmatrix}
 3&1\\4&2\\3&0\\4&3
 \end{pmatrix}.
\]
Indeed, for the displayed four-column degree-six coboundary block
$\mathsf B=B_0$ in \eqref{g150:cochain-matrices},
\[
 \mathsf B\mathsf W=\mathsf Y.
\]
More explicitly, if the degree-six cochains are denoted
$H_{6,0},\ldots,H_{6,5}$, the two fillings are
\[
\begin{aligned}
 h_0&=3H_{6,2}+4H_{6,3}+3H_{6,4}+4H_{6,5},\\
 h_1&=H_{6,2}+2H_{6,3}+3H_{6,5}.
\end{aligned}
\]
They satisfy $h_qD_7=\mathcal R(\alpha F_4^{(q)})$.
All their constituent maps are equivariant by the stated Hom-basis
convention.

Finally, the exactness of $E$-invariants gives
\[
 \operatorname{Ext}_{kH}^n(G^{\circ},N)
       \cong\operatorname{Ext}_{R}^n(G^{\circ},N)^E.
\]
The restricted product class is invariant, so averaging its
cochain representative does not change that class.  The displayed
equivariant fillings therefore prove $\alpha\beta_q=0$ over $H$
for $q=0,1$.  They span the source, proving the assertion.
\end{proof}

\subsection{The model cross pair and its transfer criterion}

\begin{thm}\label{g150:model-cross-pair}
For the model complex
$L_4^{\circ}=\operatorname{Cone}(f_0,f_1)$ and the already
identified actual quotient $Q_5$, one has
\[
 \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(L_4^{\circ},Q_5)=2,
 \qquad
 \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(Q_5,L_4^{\circ})=2.
\]
\end{thm}

\begin{proof}
The extension calculation in Proposition~\ref{g150:model-ext} gives
\[
 A_1(G^{\circ})=A_2(G^{\circ})=0,\qquad
 \dim_k A_3(G^{\circ})=2,\qquad
 \dim_k B_5(G^{\circ})=6,\qquad B_6(G^{\circ})=0.
\]
Proposition~\ref{g150:model-yoneda-zero} gives
$\lambda_3(G^{\circ})=0$.
The two exact sequences in \S\ref{q5cross:section} consequently give
\[
 \dim_k\underline{\operatorname{Hom}}_H(G^{\circ},Q_5)=2,
 \qquad
 \dim_k\underline{\operatorname{Hom}}_H(Q_5,G^{\circ})=6.
\]
Since $A_1=A_2=0$, the remaining composition map is dual to the
degree-five pullback of Proposition~\ref{g150:model-pullback},
which is onto a four-dimensional space.  Its rank is therefore
four.  The cone formulas of Corollary~\ref{q5cross:one-rank}
now give $2+4-4=2$ and $6-4=2$.
\end{proof}

\begin{cor}\label{g150:actual-identification-criterion}
If an isomorphism of $kH$-modules
$G_{150}\cong G^{\circ}$ is established, the actual prescribed
complex $L_4$ is isomorphic to $L_4^{\circ}$ in
$D_{\mathrm{sg}}(B)$.  Under this hypothesis, the two actual
cross Hom values involving $L_4,Q_5$ are both two.
\end{cor}

\begin{proof}
Here $d_4$ denotes the differential supplied by the prescribed
Rouquier construction in \eqref{local:three-tails}; its cone is
the stable image of $S_{1850}$ by that construction
\cite[\S\S3.3.1--3.3.2]{CR2013},
\cite[\S4.2.6]{Sannella2018}. Transport this map along the asserted
module isomorphism. The simple $S_{1850}$ is nonprojective and
has endomorphism field $\mathbf F_{25}$. A nonzero endomorphism
factoring through a projective would be invertible and would
make the simple a projective summand. Thus its stable endomorphism
field is still $\mathbf F_{25}$. Full faithfulness of the stable
equivalence in Proposition~\ref{sr:rouquier-prime-field} preserves
this field, proving that the specified cone is indecomposable
and nonzero. Projective $kH$-modules have dimensions
divisible by $25$, because their restrictions to $P$ are free.
Consequently $M_{90}\ne0$ in the stable category, and
$G^{\circ}\not\cong M_{90}$ there, since $90$ and
$150-90=60$ are not divisible by $25$.
Proposition~\ref{g150:model-cyclic-line} and
Lemma~\ref{g150:rational-basis-identification} show that the
transported differential has two basis columns.  A source
automorphism in $\operatorname{GL}_2(k)$ identifies it with
$(f_0,f_1)$ in the stable category, so it identifies their cones.
The preceding theorem proves the two Hom values.
\end{proof}

\begin{rmk}
The model calculations and the transfer criterion use separate
inputs. Theorem~\ref{cyclic24:actual-recognition} supplies the actual
module identification required by the criterion, and hence makes
both cross values structural results for the prescribed Held image.
\end{rmk}

% END sections/green150_map_proof.tex

% BEGIN sections/green150_actual_parameter_criterion.tex
\subsection{A scalar criterion for the actual Green identification}
\label{g150:actual-parameter-section}

The orbit classification gives an explicit criterion for the actual
identification.  This criterion does not assume a choice of the differential
in the specified Rouquier image beyond the one already fixed.

\begin{cor}\label{g150:actual-scalar-criterion}
Write $K=k(\omega)$, where $\omega^2+\omega+1=0$, and express the
residual class of the normalized actual graph as
\[
 [\phi_0]=a_0[\Phi_0]+a_1[\Phi_1]
                +b_0[\Phi_2]+b_1[\Phi_3],
 \qquad a_i,b_i\in k.
\]
Put $\alpha=a_0+a_1\omega$ and $\beta=b_0+b_1\omega$.
The pair $(\alpha,\beta)$ is nonzero.  The following conditions
are equivalent:
\begin{enumerate}
\item $G_{150}\cong G^{\circ}$ as $B$-modules;
\item $[\alpha:\beta]=[1:4+3\omega]$ in $\mathbf P^1(K)$;
\item $\beta=(4+3\omega)\alpha$;
\item the actual coordinates satisfy
\begin{equation}\label{g150:actual-two-scalar-identities}
 \boxed{\ b_0=4a_0+2a_1,\qquad b_1=3a_0+a_1.\ }
\end{equation}
\end{enumerate}
If these identities are proved for the actual graph, then the two
actual cross spaces satisfy
\[
 \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(L_4,Q_5)=2,
 \qquad
 \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(Q_5,L_4)=2.
\]
The stable functor in this conclusion is the original specified
Rouquier functor.
\end{cor}
\begin{proof}
If the residual class were zero, an extendible shear would identify
the actual module with $V_{128}\oplus W_{22}$.  Both summands are
nonzero, contradicting actual indecomposability.  Thus
$(\alpha,\beta)\ne(0,0)$.

Proposition~\ref{modelend:fixed-endpoints} gives the model vector
$(4,0,1,2)$, hence the pair $(4,1+2\omega)$.
Multiplication by $4=4^{-1}$ normalizes it to
$(1,4+3\omega)$.  The exhaustive module-isomorphism statement in
Theorem~\ref{graph:orbit-classification} therefore proves the
equivalence of the first two conditions.
For a nonzero pair, the third condition forces $\alpha\ne0$,
so it is equivalent to the second.  Finally
\[
 (4+3\omega)(a_0+a_1\omega)
     =(4a_0+2a_1)+(3a_0+a_1)\omega,
\]
using $\omega^2=-\omega-1$.  Comparing the two $k$-coordinates
proves the remaining equivalence.

Under the first condition,
Corollary~\ref{g150:actual-identification-criterion} identifies
the prescribed stable differential with the model differential
by a change of source basis.  The model cross-pair theorem then
gives the asserted dimensions.  This comparison uses the already
specified stable image and does not choose a new stable functor.
\end{proof}

The cyclic calculation below determines the point of the actual
graph from the relative source and the seventh simple image.

% END sections/green150_actual_parameter_criterion.tex

% BEGIN sections/green150_cyclic_degree_two.tex
% Structural degree-two calculation. No actual module is identified here.
\subsection{The degree-two cyclic obstruction in the graph family}
\label{cyclic-family:degree-two-section}

Retain the literal graph family of
Theorem~\ref{graph:orbit-classification}, and write
\[
 \begin{gathered}
 \phi=a_0\Phi_0+a_1\Phi_1+b_0\Phi_2+b_1\Phi_3,\\
 \alpha=a_0+a_1\omega,\qquad\beta=b_0+b_1\omega,
 \end{gathered}
\]
where $K=k[\omega]$ and $\omega^2+\omega+1=0$.
All degrees below are auxiliary degrees.  For a module $Y$, write
$Y_{d,uv}$ for the simultaneous eigenspace in degree $d$ on which
$z_E$ acts as $2^u$ and $j$ acts as $2^u(-1)^v$.  Set
\[
 \mathcal K_2(G(\alpha,\beta))
   =\frac{\ker(x^3:G(\alpha,\beta)_{2,01}
                         \longrightarrow G(\alpha,\beta)_{5,31})}
          {x^2G(\alpha,\beta)_{0,21}}.
\]
This is the auxiliary-degree-two part of the cyclic stable-Hom
quotient for the length-three source.

\begin{prp}\label{cyclic-family:degree-two-obstruction}
There is an isomorphism of $k$-vector spaces
\[
 \mathcal K_2(G(\alpha,\beta))
 \cong
 \ker\!\left(
 \begin{pmatrix}
   \beta-(2+4\omega)\alpha&0\\
   0&\beta-(4+3\omega)\alpha
 \end{pmatrix}:K^2\longrightarrow K^2\right).
\]
Consequently, for $(\alpha,\beta)\ne(0,0)$, this space has
dimension two precisely at
\[
 [\alpha:\beta]=[1:2+4\omega]\quad\text{or}\quad[1:4+3\omega],
\]
and has dimension zero at every other parameter direction.
At zero it has dimension four.
\end{prp}

\begin{proof}
Use the head coordinates $a_0',a_1'$ of $P(T_4)$ and
$d_0,d_1,d_2,d_3$ of $P(T_{10})$.  Primes distinguish the
projective-head vectors from the parameter coefficients.
On the two $T_8$ heads of $U=U_{56}$ use $u_0,\ldots,u_5$,
as in Appendix~\ref{graph:polynomial-data}.
The fixed matrices of the rational simples give the following
basis of the degree-two weight space:
\[
 \begin{split}
 G_{2,01}=\langle\,
 &y^2a_0',y^2a_1',x^2a_0',x^2a_1',
 xd_0,xd_1,yd_2,yd_3,\\
 &u_0,u_2,u_3,u_5\,\rangle_k.
 \end{split}
\]
There are no defining relations in this degree.  The submodule
$A=A_{22}^{\ast}$ begins in auxiliary degree six, so the copy
of $P=P(T_4)\oplus P(T_{10})$ remains injective into $G$ through
degree five.

Multiplication by $x^3$ on the first eight vectors has kernel
$\langle x^2a_0',x^2a_1'\rangle=x^2G_{0,21}$. Its image has
the six independent monomials
\begin{equation}\label{cyclic-family:degree-two-image}
 x^3y^2a_0',\quad x^3y^2a_1',\quad
 x^4d_0,\quad x^4d_1,\quad x^3yd_2,\quad x^3yd_3.
\end{equation}
For each of the last four vectors, $x^3u_i$ belongs to $Z$.
In the positive-graph convention
$G=(V\oplus U)/\{(\phi(z),z):z\in Z\}$, its image is
$-\phi(x^3u_i)$ in $P_5$.
It follows that $\mathcal K_2$ is the kernel of the map
\[
 \langle u_0,u_2,u_3,u_5\rangle_k
   \longrightarrow P_{5,31}/x^3P_{2,01},
 \qquad u\longmapsto\phi(x^3u).
\]
This reduction uses equality of the displayed subspaces, not
only a comparison of their dimensions.

We now compute this four-column map.  The head identities
in Appendix~\ref{cyclic-family:degree-two-data} give
\begin{equation}\label{cyclic-family:degree-two-head-expansion}
 (x^3u_0,x^3u_2,x^3u_3,x^3u_5)
  =(x\zeta_0,x\zeta_1,\zeta_2,\zeta_4,\zeta_6,\zeta_7)
   \begin{pmatrix}
   4&3&1&0\\4&2&3&2\\1&4&0&1\\
   3&3&3&1\\3&0&4&4\\4&3&4&1
   \end{pmatrix}
 \quad\text{in }U.
\end{equation}
Modulo the six monomials in
\eqref{cyclic-family:degree-two-image}, an ordered monomial
basis of $P_{5,31}$ is represented by
\[
 xy^4a_0',\ xy^4a_1',\ y^4d_0,\ y^4d_1,\
 xy^3d_2,\ xy^3d_3,\ x^2y^2d_0,\ x^2y^2d_1.
\]
Substitute \eqref{graph:residual-seeds} into
\eqref{cyclic-family:degree-two-head-expansion}.
If $r_1,\ldots,r_8$ denote the eight coefficient rows, then
\[
 \begin{gathered}
 r_5=4r_3,\qquad r_6=4r_4,\\
 r_7=r_1+4r_2+4r_3+2r_4,\qquad
 r_8=4r_2+3r_3+r_4.
 \end{gathered}
\]
Thus all eight coefficients vanish if and only if the first
four vanish.  Their matrix is
\begin{equation}\label{cyclic-family:degree-two-pencil}
 M=Q\bigl(b_0I+b_1J+a_0L+a_1LJ\bigr),
\end{equation}
where
\[
 Q=\begin{pmatrix}3&4&2&0\\3&1&1&1\\1&0&3&0\\3&0&3&0\end{pmatrix},
 \quad
 J=\begin{pmatrix}3&0&4&0\\0&3&0&4\\3&0&1&0\\0&3&0&1\end{pmatrix},
 \quad
 L=\begin{pmatrix}4&1&1&0\\2&4&0&1\\2&0&1&1\\0&2&2&1\end{pmatrix}.
\]
These coefficient identities hold for the four independent
parameters; no specialization of them is used.

Finally, put
\[
 C=\begin{pmatrix}0&4\\1&4\end{pmatrix},
 \qquad
 S=\begin{pmatrix}2&0&2&0\\2&1&3&4\\1&2&1&2\\0&1&0&4\end{pmatrix}.
\]
Direct multiplication gives
\[
 \det Q=4,\qquad \det S=3,\qquad
 S^{-1}JS=\operatorname{diag}(C,C),
\]
and
\[
 S^{-1}LS
  =\operatorname{diag}(-2I_2-4C,\,-4I_2-3C).
\]
Since $C$ is multiplication by $\omega$ in the basis $1,\omega$
of $K$, the pencil in \eqref{cyclic-family:degree-two-pencil}
is equivalent to the two multiplications in the statement.
The two constants $2+4\omega$ and $4+3\omega$ are distinct,
and every nonzero element of $K$ is invertible. This proves
the asserted dimensions.
\end{proof}

\begin{rmk}\label{cyclic-family:degree-two-determinant}
The same identities give the uniform scalar obstruction
\[
 \det M
 =4\,\operatorname{N}_{K/k}\!\bigl(\beta-(2+4\omega)\alpha\bigr)
       \operatorname{N}_{K/k}\!\bigl(\beta-(4+3\omega)\alpha\bigr),
 \qquad
 \operatorname{N}_{K/k}(s+t\omega)=s^2-st+t^2.
\]
The proof establishes the full kernel description, which is
stronger than the determinant identity alone.
\end{rmk}

% END sections/green150_cyclic_degree_two.tex

% BEGIN sections/green150_cyclic_degree_six.tex
\subsection{The degree-six cyclic quotient}
\label{cyclic24:degree-six-section}

Retain the normalized graph family and write
$G(\alpha,\beta)$ for the module represented by
$[\phi]=\alpha[\Phi_0]+\beta[\Phi_2]$ over
$K=k(\omega)$. Thus the two field actions are interpreted through
$\overline\Delta$, as in Theorem~\ref{graph:hom-parameterization}.
Let $G_{d,uv}$ denote its auxiliary degree-$d$ subspace of
$E_Q$-weight $\chi_{u,v}$.

\begin{lem}\label{cyclic24:degree-six-vanishing}
For every nonzero pair $(\alpha,\beta)\in K^2$, one has
\[
                  G_{6,01}=x^2G_{4,21}.
\]
Consequently the degree-six part of
$(\ker x^3)_{01}/x^2G_{21}$ is zero.
\end{lem}
\begin{proof}
Write $P=P(T_4)\oplus P(T_{10})$, with heads
$a_0',a_1';d_0,d_1,d_2,d_3$ in auxiliary degrees zero and one.
The quotient $W_{22}$ is supported in auxiliary degrees two
through four. Hence $G_6=V_6$, where $V=P/A_{22}^{\ast}$.
The degree-six component of $A_{22}^{\ast}$ is $2T_1$,
which has weight $00$. Therefore
\[
                         G_{6,01}=P_{6,01}.
\]
The weight-$01$ monomials in this space are
\[
\begin{gathered}
x^2y^4a_0',x^2y^4a_1',x^4y^2a_0',x^4y^2a_1',\\
xy^4d_0,xy^4d_1,x^2y^3d_2,x^2y^3d_3,
x^3y^2d_0,x^3y^2d_1,x^4yd_2,x^4yd_3.
\end{gathered}
\]
All except $xy^4d_0,xy^4d_1$ lie in $x^2P_{4,21}$.
Thus the remaining quotient is identified with $K$ by
\[
 \lambda(c_0xy^4d_0+c_1xy^4d_1)=c_0+c_1\omega.
\]

The printed representatives of $\zeta_2$ and $\zeta_6$ in
Appendix~\ref{graph:polynomial-data} are divisible by $x$.
Put $s_2=\zeta_2/x$ and $s_6=\zeta_6/x$, interpreted first
as literal polynomials in $P(T_8)^2$, and then in $U_{56}$.
Both have auxiliary degree four and weight $21$.
The graph relation $(\phi(z),z)=0$ gives
\[
 x^2(0,s_j)=(0,x\zeta_j)=(-x\phi(\zeta_j),0)
                    \quad\text{in }G\quad(j=2,6).
\]
Reading the coefficients of $xy^4d_0,xy^4d_1$ in the
displayed residual-map seeds gives the two identities
\begin{equation}\label{cyclic24:degree-six-values}
 \lambda\bigl(x^2(0,s_2)\bigr)=-\beta,\qquad
 \lambda\bigl(x^2(0,s_6)\bigr)=(1+2\omega)\alpha+2\beta.
\end{equation}
For example, $\Phi_0(\zeta_2)$ has no $y^4d_0$ or
$y^4d_1$ term, while $\Phi_2(\zeta_2)$ has coefficient
one at $y^4d_0$. At $\zeta_6$, the two residual seeds
have respective coefficients $(-1,-2)$ and $(-2,0)$.
Multiplication by $-x$ gives exactly the asserted formulas.

The endomorphism $\tau$ of $U$ commutes with $x$ and with
$E_Q$, and $\phi\tau=\overline\Delta^{\,2}\phi$.
Therefore the corresponding values for $\tau s_j$ are
$\omega^2$ times those in \eqref{cyclic24:degree-six-values}.
For any nonzero $v\in K$, the two elements $v,\omega^2v$
form a $k$-basis of $K$. If both displayed values vanished,
then $\beta=0$ and $(1+2\omega)\alpha=0$, hence
$\alpha=0$. For a nonzero pair, at least one value and its
$\omega^2$ multiple therefore span the remaining quotient.
It follows that $x^2G_{4,21}=G_{6,01}$.
The final assertion also follows from $x^5=0$.
\end{proof}

% END sections/green150_cyclic_degree_six.tex

% BEGIN sections/green150_actual_recognition.tex
\subsection{Recognition of the actual Held parameter}
\label{cyclic24:actual-recognition-section}

Put $M=M_{90}=\operatorname{Ind}_C^H J_{3,01}$.
These homogeneous calculations give an obstruction for the fixed cyclic source.

\begin{prp}\label{cyclic24:two-directions}
Let $(\alpha,\beta)\ne(0,0)$. Then
\[
 \dim_k\underline{\operatorname{Hom}}_H
             (M,G(\alpha,\beta))
 =\begin{cases}
 2,&[\alpha:\beta]=[1:2+4\omega]
                   \text{ or }[1:4+3\omega],\\
 0,&\text{otherwise}.
 \end{cases}
\]
This formula concerns the source on the actual subgroup
$Q=\langle w_1\rangle$.
\end{prp}
\begin{proof}
Stable induction--restriction adjunction and
Proposition~\ref{cyc:stable-hom} give
\[
 \underline{\operatorname{Hom}}_H(M,G)
       \cong\frac{(\ker X^3|_G)_{01}}{X^2G_{21}},
 \qquad X=\log(w_1).
\]
By Lemma~\ref{cyc:parameters}, $x=X\upsilon$ with
$\upsilon$ an $E_Q$-invariant unit. Thus
$\ker x^3=\ker X^3$ and $x^2G_{21}=X^2G_{21}$.
The quotient may therefore be calculated with $x$.

The central element $z_E$ acts on auxiliary degree $d$ as
$4\cdot2^d$, and $G$ is supported in degrees zero through
eight. Its weight-$01$ subspace is consequently supported
only in degrees two and six. The degree-six quotient is
zero by Lemma~\ref{cyclic24:degree-six-vanishing}.
Proposition~\ref{cyclic-family:degree-two-obstruction}
gives precisely the two asserted directions and their
two-dimensional source spaces.
\end{proof}

\begin{lem}\label{cyclic24:actual-source-nonzero}
In the originally specified Rouquier triangle
\[
 M^{\oplus2}\xrightarrow{d_4}G_{150}
       \longrightarrow L_4\longrightarrow M^{\oplus2}[1],
\]
the two stable columns of $d_4$ are linearly independent
over $k$. In particular,
\[
       \dim_k\underline{\operatorname{Hom}}_H(M,G_{150})
       \geq2.
\]
\end{lem}
\begin{proof}
The relative term $M\oplus M$ for $S_{1850}$ is supplied
by the original stable construction
\cite[\S4.2.6]{Sannella2018}, together with the cyclic
source identification in Section~\ref{sec:cyclic-inputs}.
The object $L_4$ is the image of that nonprojective simple
under the specified stable equivalence. Hence $L_4$ is
nonzero and indecomposable in the stable category.

Every projective $kH$-module has dimension divisible by
$25$, since it restricts to a free $kP$-module. Thus
$M\ne0$ stably, and $M$ cannot be stably isomorphic to
$G_{150}$, because $150-90=60$ is not divisible by $25$.
If the two columns of $d_4$ were dependent, a source
change in $\operatorname{GL}_2(k)$ would give $(f,0)$.
Its cone is then
\[
                  \operatorname{Cone}(f)\oplus M[1].
\]
The second summand is nonzero. The first is nonzero too,
since its vanishing would make $f$ a stable isomorphism
$M\cong G_{150}$. This contradicts the indecomposability
of $L_4$. The columns are therefore independent.
\end{proof}

\begin{thm}\label{cyclic24:actual-recognition}
The normalized actual Held graph parameter satisfies
\[
 \beta=(4+3\omega)\alpha,
 \qquad
 b_0=4a_0+2a_1,\quad b_1=3a_0+a_1.
\]
Consequently $G_{150}\cong G^{\circ}$ as $B$-modules,
and the original specified stable image satisfies
\[
                       L_4\cong L_4^{\circ}
                       \quad\text{in }D_{\mathrm{sg}}(B).
\]
In particular,
\[
 \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(L_4,Q_5)=2,
 \qquad
 \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(Q_5,L_4)=2.
\]
\end{thm}
\begin{proof}
The actual graph reduction and
Theorem~\ref{graph:orbit-classification} place $G_{150}$
in the normalized family. Its residual pair is nonzero:
otherwise an extendible shear would give
$G_{150}\cong V_{128}\oplus W_{22}$, contrary to actual
indecomposability.

Lemma~\ref{cyclic24:actual-source-nonzero} and
Proposition~\ref{cyclic24:two-directions} leave exactly
the directions $[1:2+4\omega]$ and $[1:4+3\omega]$.
The first is excluded by
Proposition~\ref{actual7:excluded-graph-direction}:
its explicit second extension to $T_7$ is nonzero,
whereas orthogonality to the known seventh simple image
gives $\operatorname{Ext}_B^2(G_{150},T_7)=0$.
Thus the actual point is $[1:4+3\omega]$.

Corollary~\ref{g150:actual-scalar-criterion} now gives
the two scalar identities and the module isomorphism
$G_{150}\cong G^{\circ}$.
The already established source-basis comparison in
Corollary~\ref{g150:actual-identification-criterion}
identifies the original differential with the model one
in the stable category. It therefore identifies their
cones without changing the prescribed stable functor.
The model cross-pair theorem gives the two asserted
actual Hom dimensions.
\end{proof}

The recognition uses the two fixed simple-image inputs:
the relative source of the original $S_{1850}$ image,
and orthogonality to the known seventh image. The
polynomial calculation applies uniformly to the entire graph family.

% END sections/green150_actual_recognition.tex

% BEGIN sections/c4_structural_intro.tex
\section{Structural recognition of the fourth canonical image}
\label{sec:fourth-structural}

Retain the fixed perversity
\[
 \pi^+=(0,7,0,13,14,5,3,12,11,4)
\]
and the outgoing canonical quotients $N_{4,r}$, with
$Q_4=N_{4,1}$. The four entries involving
$C_4\simeq Q_4$ are proved in \ref{c426:all-fourth-hom-values}.
We first recognize the actual initial quotient and construct the
small universal extension $N_{42}^{\circ}$. The corner comparison
in Theorem~\ref{c426:actual-seventh-identification} then identifies
it with the actual seventh outgoing quotient, with its common
grading shift. The lower canonical triangles and two corner
recognition criteria complete the required Hom values.

The corner operations below are statements about actual modules.
In particular, no passage from an ordinary restriction functor to
a stable-category functor is assumed. The original stable functor
and the fixed simple labels remain unchanged.

% END sections/c4_structural_intro.tex

% BEGIN sections/c4_corner_compression.tex
\subsection{Canonical quotients through changing corners}
\label{c425:corner-compression-section}

The maximal allowed-submodule operation has an exact description at
each canonical step. The following lemma concerns that operation;
it does not assert that ordinary restriction defines a functor on
the stable categories of the two algebras.

\begin{lem}\label{c425:canonical-corner-step}
Let $\Lambda$ be a finite-dimensional basic symmetric algebra,
let $f$ be a sum of primitive idempotents, and put $A=f\Lambda f$.
Let $M$ be a finite-dimensional right $\Lambda$-module whose
head and socle are supported on $f$. Choose its injective envelope
$M\hookrightarrow I$, and put $Q=I/M$.
Let $t_f(Q)$ be the largest submodule of $Q$ annihilated by $f$.
Then
\[
 Q/t_f(Q)\cong c_f\bigl(\Omega_A^{-1}(Mf)\bigr).
\]
Here the cosyzygy is obtained from a minimal injective envelope.
In particular the quotient on the left again has head and socle
supported on $f$.
\end{lem}
\begin{proof}
Symmetry and the socle support of $M$ imply
$I\in\operatorname{add}(f\Lambda)$.
Consequently $If$ is projective-injective over the symmetric
algebra $A$. Its socle is $(\operatorname{soc}_{\Lambda}I)f$:
the inclusion holds because $\operatorname{rad}A=f(\operatorname{rad}\Lambda)f$,
and on each indecomposable summand both sides are the same simple
socle. The essential embedding $M\hookrightarrow I$ therefore
restricts to an essential embedding $Mf\hookrightarrow If$.
Thus $If$ is the injective envelope of $Mf$, and exact restriction
identifies $Qf$ with $\Omega_A^{-1}(Mf)$.

Set $N=Q/t_f(Q)$. As a quotient of $I$, its head is supported on
$f$. Its socle is also supported there. Indeed, a simple submodule
of $N$ annihilated by $f$ would have an inverse image in $Q$
strictly containing $t_f(Q)$ and still annihilated by $f$, because
restriction is exact. This contradicts maximality.
The intermediate-extension characterization now gives
$N\cong c_f(Nf)$. Since $t_f(Q)f=0$, exact restriction gives
$Nf=Qf$, proving the formula.
\end{proof}

To apply the lemma to the left $B$-modules of the canonical
construction, pass to the opposite basic algebra and transport
the result back through the fixed Morita equivalence. For a set
$V$ of labels, write $A_V$ for the resulting corner, $\rho_V$
for labelled restriction and $c_V$ for intermediate extension.
These symbols retain the actual projective covers and their
coefficient fields.

\begin{cor}\label{c425:seventh-step-corner-word}
For the fixed perversity $\pi^+$, the actual outgoing quotients
of the fourth canonical object satisfy
\[
\begin{aligned}
 N_{4,13}&\cong c_{45}\bigl(\Omega_{A_{45}}^{-1}S_4\bigr),\\
 N_{4,12}&\cong c_{458}\bigl(\Omega_{A_{458}}^{-1}
                                  \rho_{458}N_{4,13}\bigr),\\
 N_{4,8}&\cong c_{4589}\bigl(\Omega_{A_{4589}}^{-4}
                                  \rho_{4589}N_{4,12}\bigr),\\
 N_{4,7}&\cong c_{24589}\bigl(\Omega_{A_{24589}}^{-1}
                                  \rho_{24589}N_{4,8}\bigr).
\end{aligned}
\]
Here $S_4$ in the first line is the labelled simple of $A_{45}$.
\end{cor}
\begin{proof}
At step $13$ the forbidden labels are $4,5$, at step $12$ they
are $4,5,8$, at steps $11,10,9,8$ they are $4,5,8,9$, and at
step $7$ they are $2,4,5,8,9$. Start with $T_4$ in its injective
envelope. A submodule has only allowed composition factors
exactly when its restriction to the corresponding corner is zero.
Thus the maximal allowed submodule is precisely the submodule
$t_f$ in the lemma.

At every change of forbidden set the old set is contained in the
new one, so the preceding head and socle support still satisfies
the lemma. For the four consecutive steps with corner $A_{4589}$,
the identity $\rho_{4589}c_{4589}\cong\operatorname{Id}$ composes
the four minimal cosyzygies. This gives the displayed formulas.
\end{proof}

The corollary specifies the actual seventh quotient by a short
sequence of corner operations. The polynomial period and the actual
twelfth-quotient comparison evaluate this expression in
Theorem~\ref{c426:actual-seventh-identification}. That proof retains
the minimal covers and the common internal grading shift, and
therefore identifies the specified canonical quotient.

% END sections/c4_corner_compression.tex

% BEGIN sections/c4_initial_and_universal.tex
% Intrinsic small targets for the canonical fourth object.
% The actual seventh-step binding is proved later by the corner period.
\subsection{The initial fourth quotient and a universal extension}
\label{c4small:section}

We keep the fixed polynomial algebra $B=R\rtimes E$,
$R=k[x,y]/(x^5,y^5)$, and put $K=\mathbf F_{25}$.
All gradings in this subsection are normalized by placing the
first $T_4$ head in degree zero.
Write $\mathbf a=(a_0,a_1)$ for the standard basis of $T_4$,
and put
\[
 U=\begin{pmatrix}2&1\\4&3\end{pmatrix},\qquad
 V=\begin{pmatrix}4&2\\3&1\end{pmatrix}.
\]
Define $N_{34}$ to be the quotient of $P(T_4)$ by the four
relations
\begin{equation}\label{c4small:thirty-four-relations}
 xy^4\mathbf a=x^3y^2\mathbf a U,\qquad
 x^2y^3\mathbf a=x^4y\mathbf a V.
\end{equation}

\begin{prp}\label{c4small:initial-canonical-quotient}
The relation space in degree five is the unique $T_{10}$
summand of $R_5\otimes T_4$. The module $N_{34}$ has graded
layers
\[
\begin{array}{c|cccccc}
d&0&1&2&3&4&5\\ \hline
(N_{34})_d&
T_4&T_{10}&2T_8&2T_6\oplus T_9&
2T_2\oplus T_4\oplus2T_7&2T_5.
\end{array}
\]
Its socle is $T_4$ in degree four and $2T_5$ in degree five.
It is the actual first outgoing quotient $N_{4,13}$ of the
canonical construction with $\pi_4=13,\pi_5=14$.
\end{prp}

\begin{proof}
The vector
\[
 \rho_0=xy^4a_1-x^3y^2a_0+2x^3y^2a_1
\]
and its standard $T_{10}$ orbit give exactly the four
relations in \eqref{c4small:thirty-four-relations}.
This is a direct substitution in the four fixed matrices of
$E$. The coefficient of $xy^4a_1$ is one, so this copy of
$T_{10}$ is nonzero. The character decomposition
$R_5\otimes T_4=2T_5\oplus T_{10}$ makes it the indicated
isotypic summand.

There are no relations in degrees zero through four.
The four degree-five relations have independent leading
coefficients at $xy^4a_j,x^2y^3a_j$, $j=0,1$.
Thus $x^3y^2a_j,x^4ya_j$ give a basis in degree five.
Multiplying the first relation by $x$ and the second by $y$
gives
\[
 x^2y^4\mathbf a=x^4y^2\mathbf a U
                =x^4y^2\mathbf a V.
\]
Since $\det(U-V)=2$, this kills both $x^4y^2\mathbf a$
and $x^2y^4\mathbf a$. Multiplying the second relation by
$x$ also gives $x^3y^3\mathbf a=0$. These are all the
degree-six monomials in $R$, so every higher degree is zero.
This proves the dimension $30+4=34$ and the displayed
graded character.

For the socle in degree four, write an arbitrary element as
\[
 y^4\mathbf a v_0+xy^3\mathbf a v_1+
 x^2y^2\mathbf a v_2+x^3y\mathbf a v_3+x^4\mathbf a v_4,
 \qquad v_i\in k^2.
\]
The equations $xw=yw=0$ become
\[
 Uv_0+v_2=0,\quad Vv_1+v_3=0,\quad
 Uv_1+v_3=0,\quad Vv_2+v_4=0.
\]
Using $\det(U-V)\ne0$ and $VU=I_2$ gives
\[
 v_1=v_3=0,\qquad v_2=-Uv_0,\qquad v_4=v_0.
\]
Hence this socle is the two-dimensional space
\[
 (x^4+y^4)\mathbf a v-x^2y^2\mathbf a Uv
 \qquad(v\in k^2).
\]
The fixed $E$-matrices identify it with $T_4$.
There is no socle in lower degrees, where multiplication
has the same joint kernel as in the free projective.
Degree five contributes all of $2T_5$.

Let $I$ denote the relation submodule of $P(T_4)$.
It has the successive graded factors
$T_{10},2T_8,T_9,T_4$ in degrees five through eight.
The initial incoming submodule of the canonical construction
is $\operatorname{soc}P(T_4)=T_4$. The allowed labels at
step thirteen are precisely all labels other than $4,5$.
Thus $I/\operatorname{soc}P(T_4)$ is allowed. Moreover
$P(T_4)/I$ has no allowed simple in its socle. Any nonzero
allowed submodule of that quotient would contain an allowed
simple in its socle. Consequently $I$ is exactly the maximal
allowed extension of the prescribed incoming socle.
Its quotient is the canonical $N_{4,13}$.
\end{proof}

For a graded simple, $T_9\langle3\rangle$ means that its
head is placed in degree three. Write $\operatorname{Ext}^1_{\mathrm{gr}}$
for extensions with maps of internal degree zero.

\begin{prp}\label{c4small:extension-space}
One has
\[
 \operatorname{Ext}^1_{\mathrm{gr}}
       (T_9\langle3\rangle,N_{34})\cong K^2
\]
as a right vector space over
$\operatorname{End}_E(T_9)=K$.
Up to graded isomorphism, there is a unique extension
\begin{equation}\label{c4small:universal-extension}
 0\longrightarrow N_{34}\longrightarrow N_{42}
   \longrightarrow T_9\langle3\rangle^{\oplus2}
   \longrightarrow0
\end{equation}
whose socle has no constituent $T_9$. Its two extension
classes form a $K$-basis of the displayed extension space.
\end{prp}

\begin{proof}
Split an extension as a graded $kE$-module. Its two
multiplication maps on the added head are encoded by
an $E$-map
\[
 F:W\otimes T_9\longrightarrow(N_{34})_4.
\]
Every such map defines an extension. Indeed, the
commutator is an $E$-map
\[
 \bigwedge\nolimits^2W\otimes T_9=T_{10}
            \longrightarrow(N_{34})_5=2T_5,
\]
so it vanishes. The fifth-power relations follow from
the degrees. Conversely an extension determines exactly
such a map once the $kE$-splitting is chosen.

Now
\[
 W\otimes T_9=T_4\oplus2T_7,\qquad
 (N_{34})_4=2T_2\oplus T_4\oplus2T_7.
\]
The space of maps $F$ therefore has $k$-dimension
$2+2\cdot2=6$. A change of splitting is an $E$-map
$T_9\to(N_{34})_3=2T_6\oplus T_9$, a two-dimensional
space. Its induced change in $F$ is injective, because
$(N_{34})_3$ has no socle. The extension space consequently
has $k$-dimension four, or $K$-dimension two.

For two added heads, let the two resulting extension
classes be $\xi_0,\xi_1$. If they are dependent over $K$,
a change of basis in the quotient makes one class zero.
The middle term then splits off a copy of $T_9$.
Conversely, a copy of $T_9$ in the socle of the middle
term maps injectively to the quotient, since the socle
of $N_{34}$ has no $T_9$. Pullback to this simple
submodule splits and gives a nonzero relation between
$\xi_0,\xi_1$. Thus the socle condition is equivalent to
their independence. The group $\operatorname{GL}_2(K)$
acts transitively on ordered bases of the two-dimensional
extension space. This proves uniqueness.
\end{proof}

\subsubsection{A fixed polynomial realization.}
The matrices $F_b,F_c$ in
Appendix~\ref{c4small:literal-data} specify two maps
$W\otimes T_9\to(N_{34})_4$. Give the vector space
\[
 N_{34}\oplus T_9\langle3\rangle_b
       \oplus T_9\langle3\rangle_c
\]
its direct-sum $E$-action and define $x,y$ on the last
two summands by those matrices. Denote this explicitly
defined module by $N_{42}^{\circ}$.
Its ordered normal basis consists of
\begin{equation}\label{c4small:normal-basis}
 \{x^ry^sa_j:r+s\le4,\ j=0,1\}
 \ \cup\ \{x^3y^2a_j,x^4ya_j:j=0,1\}
 \ \cup\ \{b_0,\ldots,b_3,c_0,\ldots,c_3\}.
\end{equation}
Order by degree, placing the eight added heads first in
degree three. Within the $a$-monomials use increasing
$(r,s,j)$. This fixes all forty-two coordinates.
For example, its first added head vectors satisfy
\[
 \begin{aligned}
 xb_0&=3xy^3a_0,&
 yb_0&=(3y^4+2x^4)a_0,\\
 xc_0&=xy^3a_1+x^3y(a_0+4a_1),\\
 yc_0&=y^4(3a_0+4a_1)
       +x^2y^2(2a_0+3a_1)+x^4(4a_0+3a_1).
 \end{aligned}
\]

\begin{lem}\label{c4small:literal-universal-model}
The module $N_{42}^{\circ}$ realizes the unique extension
in \eqref{c4small:universal-extension}. In particular,
\[
 \operatorname{head}N_{42}^{\circ}=T_4\oplus2T_9,\qquad
 \operatorname{soc}N_{42}^{\circ}=T_4\oplus2T_5.
\]
Its graded character is
\begin{equation}\label{c4small:forty-two-graded-layers}
\begin{array}{c|cccccc}
d&0&1&2&3&4&5\\ \hline
(N_{42}^{\circ})_d&
T_4&T_{10}&2T_8&2T_6\oplus3T_9&
2T_2\oplus T_4\oplus2T_7&2T_5.
\end{array}
\end{equation}
Its presentation consists of the original relations for $N_{34}$
and the derivative relations on the two added heads specified by
$F_b,F_c$ in Appendix~\ref{c4small:literal-data}.
\end{lem}
\begin{proof}
The displayed matrices are $E$-equivariant; this is
verified by substitution in the fixed matrices of
$W,T_9$ and $(N_{34})_4$.
The preceding proposition therefore makes them
extension cocycles.

The degree-zero splitting changes form the $K$-line of a
nonzero $\delta h$. The three cocycles $\delta h,F_b,F_c$
are independent over $K$ by the $3$-by-$3$ field calculation
in Appendix~\ref{c4small:literal-data}. Thus $F_b,F_c$ give a
$K$-basis modulo splitting changes. The assertions on head and
socle follow from the construction and
Proposition~\ref{c4small:extension-space}.

To see the claimed presentation, start with
$P(T_4)\oplus P(T_9)\langle3\rangle^{\oplus2}$.
Impose the relations of $N_{34}$ in the first summand and
\[
 \begin{aligned}
 xb_j&=(F_b)_x(v_j),& yb_j&=(F_b)_y(v_j),\\
 xc_j&=(F_c)_x(v_j),& yc_j&=(F_c)_y(v_j)
      &&(0\le j\le3).
 \end{aligned}
\]
using the specified polynomial lifts in the first summand.
There is a surjection onto the constructed extension, since
the relations hold there. In the presented quotient, any
positive-degree monomial on an added head reduces to an
element of the first summand: factor off $x$ or $y$ and
apply its derivative relation. Equivalently, the quotient
by the first summand is annihilated by $(x,y)$ and is
generated by the eight added head vectors. The first summand
has image of dimension at most $34$, so the presented quotient
has dimension at most $42$. The surjection onto the constructed
$42$-dimensional extension is therefore an isomorphism.
\end{proof}

\begin{cor}\label{c4small:seventh-step-recognition-criterion}
Suppose the actual graded canonical quotient $N_{4,7}$,
after one common grading shift, has a $T_4$-generated
submodule isomorphic to $N_{34}$, quotient
$T_9\langle3\rangle^{\oplus2}$, and no $T_9$ in its socle.
Then
\[
                       N_{4,7}\cong N_{42}^{\circ}.
\]
\end{cor}
\begin{proof}
The resulting graded extension satisfies the socle
condition in Proposition~\ref{c4small:extension-space}.
Apply the uniqueness statement and
Lemma~\ref{c4small:literal-universal-model}.
\end{proof}

\paragraph{Canonical scope.}
Proposition~\ref{c4small:initial-canonical-quotient}
identifies the first outgoing quotient by the canonical
maximality rule. Corollary~\ref{c4small:seventh-step-recognition-criterion}
records a sufficient extension criterion for the later quotient.
The actual identification is established independently by the
compressed corner comparison in
Theorem~\ref{c426:actual-seventh-identification}.
It binds the literal $N_{42}^{\circ}$ to the canonical seventh
quotient and transports the subsequent maximal submodules and
connecting triangles.

% END sections/c4_initial_and_universal.tex

% BEGIN sections/c4_reverse_recognition.tex
\subsection{A reverse-corner recognition criterion}
\label{c425:reverse-corner-section}

Retain the corner notation and the intermediate extension $c_f$
of Lemma~\ref{c425:canonical-corner-step}. All syzygies and
cosyzygies below are formed from minimal projective covers and
injective envelopes, respectively.

\begin{lem}\label{c425:reverse-corner-inverse}
Let $\Lambda$ be a finite-dimensional basic symmetric algebra,
let $f$ be a sum of primitive idempotents, and put $A=f\Lambda f$.
On the isomorphism classes of projective-free $\Lambda$-modules
whose head and socle are supported on $f$, the operations
\[
 \mathsf F_f(M)=c_f\bigl(\Omega_A^{-1}(Mf)\bigr),\qquad
 \mathsf G_f(M)=c_f\bigl(\Omega_A(Mf)\bigr)
\]
are mutually inverse. Every outgoing quotient in the minimal
canonical construction is projective-free.
\end{lem}
\begin{proof}
Restriction and intermediate extension identify the modules
with head and socle supported on $f$ with the modules over $A$:
\[
 (c_fU)f\cong U,\qquad c_f(Mf)\cong M.
\]
For a primitive idempotent $e\le f$ one has
$c_f(eA)\cong e\Lambda$. Indeed, symmetry puts both the head
and the socle of $e\Lambda$ at $e$, and
$(e\Lambda)f=eA$. Apply the same intermediate-extension
characterization to $e\Lambda$.
Consequently a module on either side has a projective direct
summand exactly when its corresponding module does.

Over the self-injective algebra $A$, a minimal syzygy or
cosyzygy of a projective-free module is projective-free, and
\[
 \Omega_A\Omega_A^{-1}U\cong U
       \cong\Omega_A^{-1}\Omega_AU.
\]
One may obtain these identities first in the stable category
and then cancel projective summands; minimality makes the
representatives projective-free. Restricting and applying $c_f$
therefore gives $\mathsf G_f\mathsf F_f(M)\cong M$ and
$\mathsf F_f\mathsf G_f(M)\cong M$.

For the last assertion, a canonical outgoing quotient has the
form $I/K$, where $M\hookrightarrow I$ is the chosen injective
envelope and $M\subseteq K$. Hence $K$ is essential in $I$.
If $I/K$ had a nonzero projective summand $P$, the induced
surjection $I\to P$ would split. Its kernel contains $K$ and
is disjoint from the resulting nonzero summand of $I$,
contradicting essentiality. Thus $I/K$ is projective-free.
\end{proof}

\begin{cor}\label{c425:reverse-seventh-recognition}
Let $N_{34}=N_{4,13}$ be the actual module identified in
Proposition~\ref{c4small:initial-canonical-quotient}, and let
$N_{42}^{\circ}$ be the explicit universal extension in
Lemma~\ref{c4small:literal-universal-model}. Define
\[
 U_8=c_{24589}\bigl(\Omega_{A_{24589}}
                         \rho_{24589}N_{42}^{\circ}\bigr).
\]
The following two tests imply $N_{4,7}\cong N_{42}^{\circ}$:
\begin{enumerate}
\item the head and socle of $U_8$ are supported on
      $\{4,5,8,9\}$;
\item there is an isomorphism
\[
 c_{4589}\bigl(\Omega_{A_{4589}}^{4}\rho_{4589}U_8\bigr)
 \cong
 c_{458}\bigl(\Omega_{A_{458}}^{-1}\rho_{458}N_{34}\bigr).
\]
\end{enumerate}
For the graded construction, use graded covers and envelopes
and require the second isomorphism to respect the common grading
normalization.
\end{cor}
\begin{proof}
The module $N_{42}^{\circ}$ has head $T_4\oplus2T_9$ and
socle $T_4\oplus2T_5$. It is projective-free: a nonzero
projective summand would have head supported on $4,9$, whereas
$\dim P(T_4)=50$ and $\dim P(T_9)=100$ both exceed $42$.
Lemma~\ref{c425:reverse-corner-inverse} therefore applies to
its definition of $U_8$ and shows that $U_8$ is projective-free.
By the first test, the same lemma also applies to $U_8$ at the
corner $4589$.

The right side in the second test is the actual $N_{4,12}$,
by Corollary~\ref{c425:seventh-step-corner-word}.
Applying the forward operation four times at the corner $4589$
and cancelling its inverse gives
\[
 U_8\cong c_{4589}\bigl(\Omega_{A_{4589}}^{-4}
                                     \rho_{4589}N_{4,12}\bigr)
      \cong N_{4,8}.
\]
The final forward step at the corner $24589$ consequently gives
\[
 N_{4,7}\cong c_{24589}\bigl(\Omega_{A_{24589}}^{-1}
                                      \rho_{24589}U_8\bigr)
          \cong N_{42}^{\circ},
\]
as required.
\end{proof}

The corollary is evaluated by the support calculation in
Proposition~\ref{c426:reverse-support-closed} and the polynomial
period in Proposition~\ref{c426:corner-six-period}.
Together with the actual twelfth quotient, these give
Theorem~\ref{c426:actual-seventh-identification}, including the
grading shift required by the second test.

% END sections/c4_reverse_recognition.tex

% BEGIN sections/c4_relative_reduction.tex
\subsection{Removing the fourth low step from the relative source}
\label{c425:fourth-relative-step}

The fourth canonical step can be removed from the three relative
endpoint spaces needed for $L_5$, without assuming that its
cohomology vanishes. This strengthens the three-step reduction for
the source $R_{30}$ in Section~\ref{sec:direct-identification}.

\begin{lem}\label{c425:three-label-relative-vanishing}
Let $W$ be a $B$-module with composition factors in
$\{T_1,T_3,T_7\}$. Put $m=[W:T_7]$.
For every $n\in\mathbf Z$ one has
\[
 \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(R_{30},W[n])
 =\begin{cases}
 m,&n\equiv5,6\pmod8,\\
 0,&\text{otherwise}.
 \end{cases}
\]
\end{lem}
\begin{proof}
Restrict to $C=Q\rtimes E_Q$. The involution $h$ acts trivially
on $T_1,T_3$, whereas the $h=-1$ summand of $T_7$ is
$\chi_{2,1}$. Exact projection to the $h=-1$ factor therefore
gives a module with $m$ composition factors, all equal to
$\chi_{2,1}$. The semisimple generator $z$ has eigenvalue $2^2$
on that entire factor. Since $X=\log(w_1)$ raises its $z$-weight
by $\chi_{1,0}$, it acts as zero. Consequently
\[
                  (W\!\downarrow_C)^-\cong\chi_{2,1}^{\oplus m}.
\]
The $h=+1$ factor has no stable maps from any syzygy of
$J_{1,31}$.

For all integers $q$, the cyclic syzygies are
\[
 \Omega_C^{2q}J_{1,31}=J_{1,\chi_{3+q,1}},\qquad
 \Omega_C^{2q+1}J_{1,31}=J_{4,\chi_{q,1}}.
\]
A map from either string to $\chi_{2,1}$ is nonzero exactly
when its top character is $\chi_{2,1}$. In that case the Hom
space is one-dimensional and no nonzero map factors through a
projective, by Proposition~\ref{cyc:stable-hom}.
The two congruences are $2q\equiv6$ and $2q+1\equiv5$ modulo
eight. Stable induction--restriction adjunction proves the formula.
\end{proof}

\begin{prp}\label{c425:four-step-relative-reduction}
Let $Q_4=N_{4,1}$ and retain the actual canonical outgoing
quotient $N_{4,5}$. The canonical connecting maps give a morphism
\[
                       \alpha_4:N_{4,5}[4]\longrightarrow Q_4
\]
which induces isomorphisms
\[
 \operatorname{Hom}_{D_{\mathrm{sg}}(B)}
              (R_{30},N_{4,5}[n+4])
 \xrightarrow{\ \sim\ }
 \operatorname{Hom}_{D_{\mathrm{sg}}(B)}(R_{30},Q_4[n])
 \quad(n=-2,-1,0).
\]
Consequently the three relative endpoint spaces in the cone-Hom
calculation for $L_5$ are naturally identified with
\[
\begin{aligned}
 \underline{\operatorname{Hom}}_B(R_{30},Q_4)
    &\cong\operatorname{Ext}_B^4(R_{30},N_{4,5}),\\
 \underline{\operatorname{Hom}}_B(Q_4,R_{30})
    &\cong\mathbb D\operatorname{Ext}_B^3(R_{30},N_{4,5}),\\
 \operatorname{Ext}_B^1(Q_4,R_{30})
    &\cong\mathbb D\operatorname{Ext}_B^2(R_{30},N_{4,5}).
\end{aligned}
\]
No identification of the actual Green-endpoint spaces or of the
composition ranks with $d_5$ is included in this statement.
\end{prp}
\begin{proof}
Put $H_r=H^{-r}(C_4)$. At each canonical step the two defining
short exact sequences give a triangle
\[
              N_{4,r+1}[1]\longrightarrow N_{4,r}
                        \longrightarrow H_r[1]
                        \longrightarrow N_{4,r+1}[2].
\]
At $r=1,2,3$ the factors of $H_r$ lie in $\{T_1,T_3\}$,
so Lemma~\ref{direct:relative-orthogonality} removes these
three steps in every shift. The remaining comparison is
$N_{4,5}[4]\to N_{4,4}[3]$, whose cone is $H_4[4]$.
Its factors lie in $\{T_1,T_3,T_7\}$ by the actual allowed set
at step four. For $n=-2,-1,0$, the adjacent Hom spaces with
$H_4[n+3]$ and $H_4[n+4]$ vanish by the preceding lemma:
the involved exponents are among $1,2,3,4$.
The long exact sequence therefore proves the first assertion.
The last two identifications follow by the natural stable Serre
duality with Serre functor $[-1]$.
\end{proof}

% END sections/c4_relative_reduction.tex

% BEGIN sections/c4_model_ext.tex
\subsection{Ext vanishings and the cyclic pullback for the small model}
\label{c425:l5-n42-ext}

Let $G=G^\sharp\cong G_{66}$ be the Green module already identified
in Corollary~\ref{green:actual-identification}.  Write $N^\circ=N_{42}^\circ$
for the explicitly presented module of
Lemma~\ref{c4small:literal-universal-model}.  The assertion below concerns
this fixed polynomial module. Its identification with the actual
canonical quotient $N_{4,7}$, up to the common internal shift, is
proved in Theorem~\ref{c426:actual-seventh-identification}.

\begin{prp}\label{c425:l5-n42-ext-five}
Over $B=\mathbf F_5[x,y]/(x^5,y^5)\rtimes E$, one has
\[
 \operatorname{Ext}_B^4(G_{66},N^\circ)
       =\operatorname{Ext}_B^5(G_{66},N^\circ)=0.
\]
The assertion follows from the polynomial resolution of $G_{66}$,
the defining relations of $N^\circ$, and the two coefficient
identities displayed below.
\end{prp}

\begin{proof}
Retain the projectives $\mathcal P_4,\mathcal P_5,\mathcal P_6$ and
the differentials $D_5,D_6$ of Lemma~\ref{green:finite-resolution}
and equation~\eqref{q5:sixth-image}.  Their free generators have
the degrees and characters
\[
\begin{array}{c|l}
4&(T_1\oplus T_8)\langle11\rangle
       \oplus(T_6\oplus T_9)\langle12\rangle,\\
5&(2T_2\oplus T_4\oplus2T_7)\langle13\rangle
       \oplus T_3\langle15\rangle,\\
6&(T_6\oplus T_9)\langle16\rangle
       \oplus(T_4\oplus2T_7)\langle17\rangle.
\end{array}
\]
The graded character table~\eqref{c4small:forty-two-graded-layers}
therefore shows that every homomorphism $\mathcal P_5\to N^\circ$
has homogeneous degree $-13$ or $-9$.  The corresponding dimensions
are two and ten.  In degree $-13$ there are no maps from
$\mathcal P_4$; in degree $-9$ there are ten maps from
$\mathcal P_4$ and no maps from $\mathcal P_6$.  It remains to
show injectivity on the first part and surjectivity onto the second.
All maps and coefficient calculations below are over $\mathbf F_5$.

\paragraph{The degree $-13$ part.}
Write $a_0,a_1$ for the two degree-zero generators of $N^\circ$.
Number the twelve generators $e_j$ of $\mathcal P_5$ from zero,
as in the displayed matrix $D_6$. Define $h:\mathcal P_5\to N^\circ$
by the following matrix of its values on these generators:
\[
 h=(a_0\ a_1)
 \begin{pmatrix}
 0&0&0&0&3&2&0&0&2&1&0&0\\
 0&0&0&0&1&4&0&0&4&0&0&0
 \end{pmatrix}.
\]
The matrix on the right intertwines the free-generator action
with $T_4$.  This is checked on $i,j,c,z_E$, using the action
defined by the columns of $D_5$.  Put
\[
 C=\begin{pmatrix}0&4\\1&4\end{pmatrix},
\]
and let $h'$ be obtained by left multiplying every coefficient
column of $h$ by $C$.  Both maps are equivariant.
They form a basis of the degree $-13$ Hom space: the only common
simple constituent is $T_4$, and $I_2,C$ form a basis of
$\operatorname{End}_E(T_4)=\mathbf F_{25}$ over $\mathbf F_5$.

For the first column $c_0=D_6e_0$ the polynomial identity is
\[
 h(c_0)=(4y^3+4x^2y)a_0+3y^3a_1.
\]
There are no relations among the $a$-monomials in degree three,
by~\eqref{c4small:normal-basis}.  The coefficients of
$y^3a_0,y^3a_1$ in $h(c_0),h'(c_0)$ are the columns of
\[
                \begin{pmatrix}4&2\\3&1\end{pmatrix},
                \qquad \det=3.
\]
Consequently precomposition with $D_6$ is injective on this
two-dimensional cochain space.

\paragraph{The degree $-9$ part.}
We give ten explicit equivariant cochains on $\mathcal P_4$.
In its fixed polynomial basis $e_0,\ldots,e_9$, choose the following
first vectors of standard simple summands:
\[
 s_8=e_3,\qquad s_6=e_5+e_7,
 \qquad s_9=2e_5+4e_6+3e_7.
\]
Their standard $E$-orbits span $T_8,T_6,T_9$, respectively.
Together with the invariant vector $4e_0+e_1$, they give
$U_4=T_1\oplus T_8\oplus T_6\oplus T_9$ in the degree order above.
For clarity, the standard orbit of a first vector $s$ is
\[
\begin{array}{c|l}
T_8&(s,\ cs+s+4is,\ is),\\
T_6&(s,\ 4is),\\
T_9&(s,\ c^2s-cs+s+is,\ 4is,
                    \ 2s+2is+4cs+2c^2s).
\end{array}
\]
These formulas also specify the order of the coordinates.
Here $i,c$ denote the fixed elements of $E$, acting on the
projectives as prescribed by their polynomial columns.

The cochain $f_j$ vanishes on the other three simple summands
and sends the indicated first vector to the entry in the table.
Its values on that whole summand are obtained by applying the
same orbit formula to the entry.  As usual, extend $R$-linearly.
The added head generators of $N^\circ$ are
$b_0,\ldots,b_3,c_0,\ldots,c_3$, in two standard $T_9$ copies.
\[
\begin{array}{c|c|l}
j&\text{first source vector}&\text{image}\\\hline
1&s_8&(y^2+2x^2)a_0+4x^2a_1\\
2&s_8&x^2a_0+(y^2+3x^2)a_1\\
3&s_6&(4y^3+4x^2y)a_0+3x^2ya_1\\
4&s_6&2x^2ya_0+(4y^3+x^2y)a_1\\
5&s_9&3x^2ya_0+(4y^3+4x^2y)a_1\\
6&s_9&(y^3+x^2y)a_0+(y^3+4x^2y)a_1\\
7&s_9&b_0\\
8&s_9&b_1\\
9&s_9&c_0\\
10&s_9&c_1
\end{array}
\]
Substitution in the fixed simple matrices verifies equivariance
of each displayed orbit.  All ten maps have degree $-9$.

For a cochain $F:\mathcal P_5\to N^\circ$, consider the following
ten coefficient functionals, using the normal monomials
of~\eqref{c4small:normal-basis}:
\[
\begin{split}
\lambda(F)=\bigl(&[y^4a_0]F(e_0),[y^4a_1]F(e_0),
 [y^4a_0]F(e_3),[y^4a_1]F(e_3),\\
 &[y^4a_0]F(e_4),[y^4a_1]F(e_4),
 [x^2y^2a_0]F(e_4),[x^2y^2a_1]F(e_4),\\
 &[x^4a_0]F(e_4),[x^4a_1]F(e_4)\bigr)^{\mathsf t}.
\end{split}
\]
Direct substitution in $D_5$, followed only by the defining
degree-four relations of $N^\circ$, gives
\[
\bigl(\lambda(f_1D_5)\ \cdots\ \lambda(f_{10}D_5)\bigr)
=\begin{pmatrix}
0&0&4&0&3&4&4&3&1&2\\
0&0&0&4&1&2&2&2&3&2\\
0&0&4&0&1&3&3&1&2&4\\
0&0&0&4&2&4&4&4&1&4\\
4&0&0&0&4&0&0&3&0&4\\
0&4&0&0&0&4&2&3&1&4\\
2&1&0&0&3&4&0&0&3&1\\
4&3&0&0&1&2&0&0&4&2\\
0&0&0&0&3&0&0&2&0&0\\
0&0&0&0&0&3&3&2&3&1
\end{pmatrix}.
\]
The determinant is $1$ in $\mathbf F_5$.  Thus the ten
cochains $f_jD_5$ are independent.  The degree $-9$ target Hom
space has dimension ten, so precomposition with $D_5$ is
an isomorphism onto it.  All of
$\operatorname{Hom}_B(\mathcal P_4,N^\circ)$ lies in this degree,
so its kernel is zero and $\operatorname{Ext}_B^4(G,N^\circ)=0$.

The two homogeneous calculations exhaust
$\operatorname{Hom}_B(\mathcal P_5,N^\circ)$. They show
\[
 \ker\bigl(D_6^*:\operatorname{Hom}_B(\mathcal P_5,N^\circ)
                    \to\operatorname{Hom}_B(\mathcal P_6,N^\circ)\bigr)
 =\operatorname{im}D_5^*,
\]
which proves the proposition by the established exactness of the
source resolution.
\end{proof}

\begin{lem}\label{c425:n42-relative-ext}
For the literal model $N^\circ$ one has
\[
 \bigl(\dim_k\operatorname{Ext}_B^n(R_{30},N^\circ)\bigr)_{n=4}^7
                       =(2,0,2,0).
\]
Moreover the degree-four socle summand $T_4\subset N^\circ$
maps isomorphically onto
$\operatorname{Ext}_B^6(R_{30},N^\circ)$ under cyclic adjunction.
\end{lem}
\begin{proof}
Put $\mathbf a=(a_0,a_1)$ and
$U=\left(\begin{smallmatrix}2&1\\4&3\end{smallmatrix}\right)$.
For an $E_Q$-module use a subscript $u1$ for the simultaneous
character $\chi_{u,1}$ of $z,h$.  The literal basis and the
standard $T_9$ actions give
\[
\begin{aligned}
 (N^\circ)_{11}
 &=x^3\mathbf a k^2\oplus xy^2\mathbf a k^2
                  \oplus\langle b_2,b_3,c_2,c_3\rangle_k,\\
 (N^\circ)_{21}
 &=\mathbf a k^2\oplus y^4\mathbf a k^2
                 \oplus x^2y^2\mathbf a k^2\oplus x^4\mathbf a k^2,\\
 (N^\circ)_{31}
 &=x\mathbf a k^2\oplus x^3y^2\mathbf a k^2.
\end{aligned}
\]
Let
$V_4=y^4\mathbf a k^2\oplus x^2y^2\mathbf a k^2
                                  \oplus x^4\mathbf a k^2$.
The relations of $N_{34}$ and the displayed derivative table
give the following identities:
\[
\begin{gathered}
 x(x^3\mathbf a)=x^4\mathbf a,\qquad
 x(xy^2\mathbf a)=x^2y^2\mathbf a,\\
 xb_2=(3y^4+2x^4)a_0,\qquad
 xb_3=(3y^4+2x^4)a_1,\\
 x(y^4\mathbf a)=x^3y^2\mathbf a U,\qquad
 x(x^2y^2\mathbf a)=x^3y^2\mathbf a,
 \qquad x(x^4\mathbf a)=0.
\end{gathered}
\]
In particular $x(N^\circ)_{11}=V_4$, and
$x(N^\circ)_{21}=(N^\circ)_{31}$.

The syzygies in degrees four through seven of $J_{1,31}$ are
\[
 J_{1,11},\quad J_{4,21},\quad J_{1,21},\quad J_{4,31}.
\]
By the stable cyclic Hom formula, their target spaces are
respectively
\[
 \frac{(\ker x)_{11}}{x^4(N^\circ)_{11}},\quad
 \frac{(\ker x^4)_{21}}{x(N^\circ)_{11}},\quad
 \frac{(\ker x)_{21}}{x^4(N^\circ)_{21}},\quad
 \frac{(\ker x^4)_{31}}{x(N^\circ)_{21}}.
\]
The first denominator is zero by degree, and its numerator has
dimension $8-6=2$.  The second numerator and denominator are both
$V_4$.  The fourth numerator and denominator are both
$(N^\circ)_{31}$.  For the third quotient one has explicitly
\[
\begin{aligned}
 (\ker x)_{21}
   &=\{y^4\mathbf a v-x^2y^2\mathbf a Uv+x^4\mathbf a w:
                                                     v,w\in k^2\},\\
 x^4(N^\circ)_{21}&=x^4\mathbf a k^2.
\end{aligned}
\]
It is therefore two-dimensional.  Its representatives
\[
 \sigma(v)=(x^4+y^4)\mathbf a v-x^2y^2\mathbf a Uv
                  \qquad(v\in k^2)
\]
are precisely the previously identified $T_4$ socle summand.
They have zero intersection with the denominator and give the
claimed isomorphism.  The comparison between $x$ and the actual
cyclic parameter $X$ is justified by Lemma~\ref{cyc:parameters};
it preserves these kernels and weight-space images.
\end{proof}

\begin{prp}\label{c425:n42-sixth-pullback}
Pullback along the prescribed actual differential
$d_5:R_{30}\to G_{66}$ gives a surjection
\[
 d_5^*:\operatorname{Ext}_B^6(G_{66},N^\circ)
                  \longrightarrow\operatorname{Ext}_B^6(R_{30},N^\circ).
\]
\end{prp}
\begin{proof}
The displayed coordinates of $\sigma$ are not the standard
$T_4$ coordinates: the order-three generator acts on its
coefficient vector by $C^2$, where
$C=\left(\begin{smallmatrix}0&4\\1&4\end{smallmatrix}\right)$.
This follows by substitution in the polynomial formula for
$\sigma$.  To fix the comparison with the earlier socle-valued
classes, put
\[
 s'=\sigma\binom10,\qquad t'=\sigma\binom12,
 \qquad J=\begin{pmatrix}1&1\\0&2\end{pmatrix}.
\]
The identity
\[
 C^2J=J\begin{pmatrix}2&4\\2&2\end{pmatrix}
\]
shows that $s\mapsto s'$, $t\mapsto t'$ is an equivariant
isomorphism from the earlier two-dimensional socle in
Section~\ref{q5:opposite-notes} to this socle summand of $N^\circ$.
The other three generator actions are respectively
$I_2,I_2,4I_2$ in both bases.  Because both spaces are annihilated
by $x,y$, this is a $B$-isomorphism.

The already proved socle-valued maps $h_2,h_3:\ker D_5\to N$
may therefore be transported to maps $f_2,f_3:\ker D_5\to N^\circ$.
On $c_j=D_6e_j$ their only nonzero values are
\[
\begin{array}{c|cccc}
 &c_6&c_9&c_{10}&c_{13}\\\hline
 f_2&3t'&2t'&s'&s'\\
 f_3&s'&4s'&t'&t'.
\end{array}
\]
This construction defines actual module maps on $\ker D_5$;
it imposes no new assumption about its relations.

For the normalized representative of the prescribed $d_5$,
Proposition~\ref{opposite:actual-pullback} supplies the sixth
comparison vector
\[
 w=(y,3x,0,4y,2x,0,0,0,0,0,2,0,0,4)^{\mathsf t}
                 \quad\text{with}\quad D_6w=x^4s_5.
\]
Evaluation of the displayed table gives
\[
                       f_2(D_6w)=s',\qquad f_3(D_6w)=t'.
\]
By Lemma~\ref{c425:n42-relative-ext}, these are a basis of the
cyclic stable quotient.  Hence the two Ext classes pull back
to a basis of $\operatorname{Ext}_B^6(R_{30},N^\circ)$.
The invariant-unit adjustment from $x$ to $X$ at the sixth
syzygy, and the possible nonzero scalar multiplying the actual
$d_5$, are exactly those already handled in
Proposition~\ref{opposite:actual-pullback}; neither changes
surjectivity.
\end{proof}

\begin{cor}\label{c425:shifted-model-l5}
For the specified actual tail $L_5$ and the explicit small model,
\[
 \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(L_5,N^\circ[5])
 =\dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(N^\circ[6],L_5)=2.
\]
\end{cor}
\begin{proof}
Apply $\operatorname{Hom}(-,N^\circ[5])$ to
$R_{30}\to G_{66}\to L_5\to R_{30}[1]$.
Proposition~\ref{c425:l5-n42-ext-five} makes the two adjacent
Green terms $\operatorname{Ext}_B^4(G_{66},N^\circ)$ and
$\operatorname{Ext}_B^5(G_{66},N^\circ)$ zero.  Thus the middle
map gives an isomorphism
\[
 \operatorname{Ext}_B^4(R_{30},N^\circ)
     \cong\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(L_5,N^\circ[5]).
\]
The preceding lemma gives its dimension.  Stable Serre duality
with Serre functor $[-1]$ identifies its dual with
$\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(N^\circ[6],L_5)$.
\end{proof}

\paragraph{Scope of the application.}
Theorem~\ref{c426:actual-seventh-identification} transfers these
small-module conclusions to the actual canonical quotient.
The later analysis keeps the lower canonical connecting morphisms:
the sixth-step preimage and the universal third-step Yoneda map
give the reverse value in
Theorem~\ref{corner26:actual-fourth-fifth-hom}.
Proposition~\ref{corner21:either-entry-recognition} then gives the
forward value. Both are included in \ref{c426:all-fourth-hom-values}.

% END sections/c4_model_ext.tex

\section{The actual fourth image}
\label{sec:actual-fourth-image}
\label{c426:actual-fourth-section}

% BEGIN sections/c426_k46_step.tex
\subsection{A small preimage for the sixth canonical step}
\label{c426:k46-step}

Retain the fixed modules $N_{34}\subset N_{42}^{\circ}$ and their
standard polynomial coordinates.  The following construction fixes
the next canonical connecting class, rather than only its two
cohomology factors.  It also identifies the actual twelfth outgoing
quotient, independently of the still separate seventh-step comparison.

Write $a_0,a_1$ for a standard $T_4$ pair in degree zero and
$r_0,r_1,s_0,s_1$ for two standard $T_3$ pairs in degree two.
Let $K_{46}$ be the quotient of
\[
       P(T_4)\langle0\rangle\oplus P(T_3)^{\oplus2}\langle2\rangle
\]
by the four standard $T_7$ orbits with first vectors
\begin{equation}\label{c426:k46-relations}
\begin{array}{l}
y^2r_1+x^2r_0+3x^2r_1,\\
y^2s_1+x^2s_0+3x^2s_1,\\
3y^2r_0+x^2r_0+2x^2r_1+4xy^3a_0+4x^3ya_0+3x^3ya_1,\\
3y^2s_0+x^2s_0+2x^2s_1+4xy^3a_1+2x^3ya_0+x^3ya_1.
\end{array}
\end{equation}
The orbit convention is $(v,cv+v+4iv,iv)$, with the fixed
standard actions on the three head summands.

\begin{lem}\label{c426:k46-normal-form}
The module $K_{46}$ has dimension $46$ and an exact sequence
\begin{equation}\label{c426:k46-extension}
 0\longrightarrow N_{42}^{\circ}\xrightarrow{\ j\ }K_{46}
       \longrightarrow T_3^{\oplus2}\langle2\rangle\longrightarrow0.
\end{equation}
The inclusion is the identity on $N_{34}$ and, on the first
vectors of its two standard $T_9$ orbits, is
\[
\begin{aligned}
 j(b_0)&=x(3r_0+r_1+s_0+3s_1),\\
 j(c_0)&=x(r_0+2r_1+s_0+s_1)
       +(2y^3+2x^2y)a_0+(2y^3+3x^2y)a_1.
\end{aligned}
\]
Its head is $T_4\oplus2T_3$, and its socle is the same
$T_4\oplus2T_5$ as that of $N_{34}$ and $N_{42}^{\circ}$.
There are no relations on its free generators in degrees at most three.
\end{lem}
\begin{proof}
The orbit reduction in Appendix~\ref{c426:k46-data} solves
uniquely for the twelve quadratic monomials in the new head pairs
as degree-four $a$-monomials. Its cubic overlap identities show
that the ambiguity in reducing $xy^2h_j$ and $x^2yh_j$, for
$h=r,s$, generates precisely the four defining degree-five
relations of $N_{34}$. Its established normal form therefore
applies to the $a$-submodule.

Equivalently, this reduction constructs a module on the vector space
with basis
\begin{equation}\label{c426:k46-normal-basis}
 \mathcal B_{34}\ \cup\ \{r_0,r_1,s_0,s_1\}
 \ \cup\ \{xr_0,xr_1,xs_0,xs_1,yr_0,yr_1,ys_0,ys_1\},
\end{equation}
where $\mathcal B_{34}$ is the established $34$-element normal
basis of $N_{34}$. The overlap identities prove $xy=yx$ on this
space. The relations $x^5=y^5=0$ follow from the normal-form degrees.
The fixed $E$-actions preserve the reductions, since the relation
vectors are the stated simple orbits. This proves both spanning
and independence of the $46$ normal vectors.

Substitution of the two displayed images and their standard orbits
in the two defining cocycle formulas of $N_{42}^{\circ}$ verifies
all the $x,y,E$ intertwining identities. Modulo $N_{34}$, the
coefficients of $j(b_0),j(b_1),j(c_0),j(c_1)$ on
$xr_0,xr_1,xs_0,xs_1$ form
\[
 \begin{pmatrix}
3&4&1&3\\1&2&2&4\\1&2&1&4\\3&3&1&0
 \end{pmatrix},\qquad\det=2.
\]
Their $y$-companions give the other four normal vectors.
Hence $j$ is injective and its image contains all first derivatives
of the new head pairs, modulo $N_{34}$. The quotient is precisely
the indicated $2T_3$ in degree two, proving the exact sequence.

The free-generator assertion follows directly from the homogeneous
presentation, whose first relations have degree four. The same
assertion shows that no socle submodule can project nontrivially
onto the $T_3$ quotient: multiplication by $x$ is injective on the
new head space modulo $N_{34}$. The socle is therefore contained
in $N_{42}^{\circ}$ and equals its already determined socle.
\end{proof}

Let
\[
 I=P(T_4)\langle-4\rangle\oplus P(T_5)^{\oplus2}\langle-3\rangle
\]
have standard head coordinates $A_0,A_1;B_0,B_1;C_0,C_1$.
Define $\iota:K_{46}\to I$ on the first vectors of its three
head orbits by
\begin{equation}\label{c426:k46-injective-embedding}
\begin{aligned}
\iota(a_0)={}&x^2y^2A_0+(4y^4+3x^2y^2+4x^4)A_1\\
 &+(4xy^2+x^3)B_0+(y^3+4x^2y)B_1
                         +3xy^2C_0+3x^2yC_1,\\
\iota(r_0)={}&(3x^2y^3+x^4y)B_0+(4xy^4+2x^3y^2)B_1,\\
\iota(s_0)={}&(3x^2y^3+x^4y)C_0+(4xy^4+2x^3y^2)C_1.
\end{aligned}
\end{equation}
The second vector in each orbit is obtained by applying $c$.

\begin{prp}\label{c426:k46-cokernel}
The map $\iota$ is the injective-hull embedding of $K_{46}$ and,
on restriction, of $N_{34}$ and $N_{42}^{\circ}$.
Its cokernel $N_6^{\circ}=I/\iota(K_{46})$ has dimension $104$
and socle $T_8^{\oplus4}$ in degree two. Consequently, when the
canonical construction starts at $N_{42}^{\circ}$ at step seven,
its next maximal allowed preimage is exactly $K_{46}$, with
cohomology $2T_3\langle2\rangle$ and outgoing quotient $N_6^{\circ}$.
Its canonical stable triangle is
\begin{equation}\label{c426:sixth-canonical-triangle}
 N_{42}^{\circ}[1]\longrightarrow N_6^{\circ}
      \longrightarrow (2T_3\langle2\rangle)[1]
      \longrightarrow N_{42}^{\circ}[2],
\end{equation}
where the connecting class is fixed by
\eqref{c426:k46-extension} and \eqref{c426:k46-injective-embedding}.
\end{prp}
\begin{proof}
Substitution verifies equivariance of \eqref{c426:k46-injective-embedding}
and annihilation of all four relation orbits. On the degree-four
socle pair $\sigma(e_0),\sigma(e_1)$ of $N_{34}$, its coefficients
on $x^4y^4A_0,x^4y^4A_1$ form
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
On the degree-five normal vectors
$x^3y^2a_0,x^3y^2a_1,x^4ya_0,x^4ya_1$, its coefficients on the
four remaining projective socle vectors form
\[
 \begin{pmatrix}
4&2&0&0\\0&0&1&0\\3&1&0&0\\0&0&0&1
 \end{pmatrix}.
\]
The determinants are four and two, respectively. Thus $\iota$
is an isomorphism on the entire socle. Since every nonzero
submodule meets the socle, it is injective. Its image contains
the whole socle of $I$, so it is essential. The same holds on
restriction to either of the two named submodules.

The normal form gives
\[
\begin{array}{c|rrrrrr}
d&0&1&2&3&4&5\\\hline
\dim(K_{46})_d&2&4&10&16&10&4.
\end{array}
\]
In degrees three, four and five these dimensions equal those
of $I$, so the quotient is zero above degree two. In degree two
the $E$-character calculation gives
\[
 I_2=2T_3\oplus6T_8,
 \qquad(K_{46})_2=2T_3\oplus2T_8.
\]
Hence $(N_6^{\circ})_2=4T_8$, and this entire component is in
the socle.

There is no lower-degree socle. Indeed, let a homogeneous
$v\in I_d$ with $d\le1$ satisfy $xv,yv\in\iota(K_{46})$.
For $d<-1$ both images are zero. For $-1\le d\le1$, lift these
images to the free presentation of $K_{46}$. The equality
$y(xv)=x(yv)$ is an equality in degree at most three, where
the presentation has no relations. Exactness of the ordinary
two-variable Koszul relation in these degrees gives a homogeneous
$w\in(K_{46})_d$ with
$\iota(xw)=xv$ and $\iota(yw)=yv$; for $d=-1$ this means both
images are zero. No truncation by $x^5,y^5$ enters, because the
relevant free-module polynomial degrees are at most three.
Thus $v-\iota(w)$ is annihilated by $x,y$. The socle of $I$
lies in degrees four and five, so this difference is zero.
The quotient therefore has no socle in degrees at most one.

At step six the allowed labels are $1,3,6,7,10$.
The quotient $K_{46}/N_{42}^{\circ}=2T_3$ is allowed, while
the socle of $I/K_{46}$ contains only the forbidden label eight.
Any nonzero further allowed submodule would contain an allowed
simple in its socle, which is impossible. This proves maximality.
The two defining short exact sequences give the stated canonical
triangle and its specified connecting class.
\end{proof}

\begin{cor}\label{c426:actual-twelfth-quotient}
For the actual fourth canonical construction one has
\[
                      N_{4,12}\cong N_6^{\circ}.
\]
If $N_{4,7}\cong N_{42}^{\circ}$ is subsequently established,
the same construction also gives $N_{4,6}\cong N_6^{\circ}$
and transports the actual sixth connecting triangle to
\eqref{c426:sixth-canonical-triangle}.
\end{cor}
\begin{proof}
The actual first outgoing quotient is the already identified
$N_{4,13}=N_{34}$. Its injective hull is the same $I$, with the
explicit essential embedding above. The quotient $K_{46}/N_{34}$
has factors $2T_3$ and $2T_9$, both allowed at step twelve.
The quotient $I/K_{46}$ has socle $4T_8$, and label eight is
forbidden there because $\pi_8=12$. The same maximality argument
therefore identifies the actual twelfth quotient.

An isomorphism at the seventh incoming quotient extends to an
isomorphism of injective hulls and carries the uniquely maximal
allowed submodule to its counterpart. Thus it transports both
the next outgoing quotient and its two defining exact sequences;
it does not leave an arbitrary extension class to be chosen.
\end{proof}

% END sections/c426_k46_step.tex

% BEGIN sections/c426_reverse_support.tex
\subsection{The first reverse-corner support test}
\label{c426:reverse-support-section}

Write $F=\{2,4,5,8,9\}$ and $D=\{4,5,8,9\}$.
Let $N=N_{42}^{\circ}$ be the literal model, and let
\[
 0\longrightarrow L\longrightarrow
 P=P(T_4)\langle0\rangle\oplus P(T_9)\langle3\rangle^{\oplus2}
 \longrightarrow N\longrightarrow0
\]
be its minimal projective-cover sequence. For a set $V$ of
labels, denote by $\operatorname{tr}_V L$ the $B$-submodule
of $L$ generated by all its $kE$-isotypic components with
labels in $V$.

\begin{lem}\label{c426:reverse-trace}
For $V=F$ or $D$, one has
\[
 c_V\bigl(\Omega_{A_V}\rho_V N\bigr)
                  \cong\operatorname{tr}_V L.
\]
\end{lem}
\begin{proof}
The head of $P$ is supported on $V$. Restriction therefore
takes its projective cover of $N$ to the minimal projective
cover of $\rho_VN$: on every relevant indecomposable projective,
restriction takes its radical to the radical of the corner
projective. Exactness then gives
$\Omega_{A_V}\rho_VN=\rho_VL$.
The trace has head supported on $V$ by its definition. Its
socle is a submodule of $\operatorname{soc}P=T_4\oplus2T_9$
with the appropriate shifts, hence is also supported on $V$.
It contains every $V$-isotypic component of $L$, so restriction
identifies its corner module with $\rho_VL$.
The intermediate-extension characterization proves the claim.
\end{proof}

\begin{prp}\label{c426:reverse-support-closed}
One has
\[
 \operatorname{tr}_{F}L=\operatorname{tr}_{D}L.
\]
Consequently the first test of
Corollary~\ref{c425:reverse-seventh-recognition} holds:
\[
 U_8=c_F\bigl(\Omega_{A_F}\rho_FN\bigr)
       \cong c_D\bigl(\Omega_{A_D}\rho_DN\bigr)
\]
has head and socle supported on $D$.
\end{prp}
\begin{proof}
Only the label $2$ has to be considered. In the grading of
$P$, the central element $z_E$ acts on degree $d$ by
$4\cdot2^d$. Thus $T_2$ can occur only in degrees $0,4,8$,
since $P$ has degrees zero through eleven.
There is no $T_2$ in $P_0$. In degree four,
\[
 P_4=2T_2\oplus3T_4\oplus6T_7,
 \qquad N_4=2T_2\oplus T_4\oplus2T_7,
\]
so $L_4=2T_4\oplus4T_7$ has no $T_2$.
In degree eight $N$ is zero, and the $T_2$-part of $L_8=P_8$
comes entirely from the two copies of
$R_5\otimes T_9$. Each such copy has precisely $2T_2$.
We show directly that this part is generated by $T_8$ in
$R_3\otimes T_9$, which is contained in $L_6=P_6$.

Use a standard head $b_0,b_1,b_2,b_3$ of $P(T_9)$ and put
\[
 u_0=4y^3b_0+4x^2yb_0+3x^2yb_1,
 \qquad u_1=cu_0+u_0+4iu_0,\quad u_2=iu_0.
\]
Substitution in the fixed matrices shows that
$(u_0,u_1,u_2)$ is a standard $T_8$ orbit.
The following polynomial identity holds:
\begin{align*}
 w:=y^2u_0+3xyu_1+x^2u_2
   ={}&xy^4b_2+x^2y^3(3b_0+b_1)\\
      &+x^3y^2(2b_2+4b_3)+4x^4yb_0.
\end{align*}
The vector $w$ has type $T_2$ and is nonzero; its coefficient
at $xy^4b_2$ is one. Let
\[
 C=\begin{pmatrix}0&4\\1&4\end{pmatrix},\qquad
 \Omega=I_2\otimes C\in\operatorname{End}_E(T_9),
\]
and extend $\Omega$ $R$-linearly to $P(T_9)$.
It commutes with the group and polynomial actions and satisfies
$\Omega^2+\Omega+I=0$. Since $X^2+X+1$ is irreducible over
$\mathbf F_5$, the two vectors $w,\Omega w$ are independent.
They therefore span the two-dimensional $T_2$-isotypic part of
$R_5\otimes T_9$. Both belong to the submodule generated by
the $T_8$-orbits of $u_0$ and $\Omega u_0$.
Applying this argument to each of the two added heads proves
that the entire $T_2$-part of $L$ is contained in
$\operatorname{tr}_{D}L$. This proves equality of the traces.
The support assertion follows from
Lemma~\ref{c426:reverse-trace}.
\end{proof}

The support calculation therefore reduces the remaining upper
comparison to the single corner $D$: one compares
$c_D(\Omega_{A_D}^{5}\rho_DN_{42}^{\circ})$ with the
specified twelfth quotient, keeping the internal grading shift.
Proposition~\ref{c426:corner-six-period} and
Theorem~\ref{c426:actual-seventh-identification} evaluate this
comparison below.

% END sections/c426_reverse_support.tex

% BEGIN sections/c426_period_binding.tex
\subsection{A six-period relation in the four-vertex corner}
\label{c426:corner-period-section}

Put $D=\{4,5,8,9\}$ and
$Q=\bigoplus_{i\in D}P(T_i)$. We use the right-module realization
\[
 \Gamma=\operatorname{End}_B(Q),\qquad
 \rho_D X=\operatorname{Hom}_B(Q,X)
\]
of the fixed corner. For $i\in D$ write
$\Pi_i=\operatorname{Hom}_B(Q,P(T_i))=e_i\Gamma$.
The polynomial grading makes $\Gamma_0$ semisimple and
$\operatorname{rad}\Gamma=\Gamma_{>0}$.
The notation $X\langle s\rangle$ puts a vector of degree $d$
in degree $d+s$.

Let $N=N_{42}^{\circ}$ and $M=\rho_DN$.
Its homogeneous dimensions at the four vertices follow from
the established graded character of $N$:
\[
\begin{array}{c|ccccc}
d&0&2&3&4&5\\\hline
\text{vertex}&4&8&9&4&5\\
\dim_k M_d&2&2&6&2&2.
\end{array}
\]
In particular $\dim_kM=14$. The two-dimensional entries at
vertices four and nine retain their coefficient field
$K=\mathbf F_{25}$.

\begin{prp}\label{c426:corner-six-period}
There is a graded isomorphism
\[
                  \Omega_\Gamma^6M\cong M\langle20\rangle.
\]
The six projective maps are generated by the recurrence in
Section~\ref{c426:periodic-corner-data}.
\end{prp}
\begin{proof}
Section~\ref{c426:periodic-corner-data} constructs a
homogeneous basis of $\Gamma$ from five positive-degree maps
and two field actions. It gives
\[
 \dim\Pi_4=16,\qquad \dim\Pi_5=12,
 \qquad\dim\Pi_8=19,\qquad\dim\Pi_9=24.
\]
Let $q:\mathcal P_0\to M$ be induced by the three $B$-maps whose
first head vectors go to $4(a_0+a_1)$, $4(b_0+b_1)$ and
$4(c_0+c_1)$ in $N$. Their other head values follow by the
standard $E$-orbits. These are the three cover maps composed
with the invertible field action $\omega^2$, so $q$ is surjective.

Starting with this $q$, apply the homogeneous projective-cover
recurrence below. The summands, in the order selected by the
recurrence, and the kernel dimensions are
\begin{equation}\label{c426:periodic-projectives}
\begin{array}{c|l|r|r}
 n&\mathcal P_n&\dim_k\mathcal P_n&\dim_k\ker d_n\\\hline
0&\Pi_4\langle0\rangle\oplus2\Pi_9\langle3\rangle&64&50\\
1&2\Pi_4\langle4\rangle\oplus4\Pi_5\langle5\rangle
                 \oplus2\Pi_8\langle6\rangle&118&68\\
2&\Pi_9\langle7\rangle\oplus4\Pi_4\langle8\rangle
                 \oplus6\Pi_5\langle9\rangle&160&92\\
3&2\Pi_8\langle10\rangle\oplus3\Pi_9\langle11\rangle
                 \oplus2\Pi_4\langle12\rangle&142&50\\
4&4\Pi_8\langle14\rangle&76&26\\
5&\Pi_4\langle16\rangle\oplus2\Pi_5\langle17\rangle&40&14 .
\end{array}
\end{equation}
Here $d_0=q$. These maps are minimal by the construction
of each cover. The last part of the recurrence constructs a map
$\mathcal P_0\langle20\rangle\to\ker d_5$ that annihilates
$d_1\langle20\rangle$ and induces an isomorphism on the five
nonzero degree and vertex blocks of $M\langle20\rangle$.
Consequently $\Omega_\Gamma^6M=\ker d_5\cong M\langle20\rangle$.
\end{proof}

Shifting a minimal graded projective cover gives a minimal
graded projective cover of the shifted module, so syzygy
commutes with $\langle20\rangle$. Induction on $q$ yields
\[
 \Omega_\Gamma^{6q+r}M\cong
                 (\Omega_\Gamma^rM)\langle20q\rangle
                 \qquad(q,r\ge0).
\]

% BEGIN sections/c426_periodic_data.tex
\subsubsection{Polynomial paths and projective covers}
\label{c426:periodic-corner-data}

We now specify the six maps used in
Proposition~\ref{c426:corner-six-period}. All coefficients lie
in $k=\mathbf F_5$. A product of paths is composition of the
corresponding $B$-maps, with the rightmost map applied first.
Thus an element of $e_j\Gamma e_i$ is a map $P(T_i)\to P(T_j)$.
Use $c_E$ for the fixed group element of order three, to
distinguish it from the path letter $c$ below.

\paragraph{Generators and normal paths.}
Let $t_0,\ldots,t_{r-1}$ denote the standard head basis in
the target projective of a map. The following seven seeds
specify the maps on the first vector of the indicated source
simple. Extend first by its standard $E$-orbit and then
$R$-linearly.
\begin{equation}\label{c426:corner-arrow-seeds}
\begin{array}{c|c|c|l}
\text{map}&\text{source}&\text{target}&\text{first image}\\\hline
a&8&5&xt_0\\
b&9&8&3yt_0+xt_1+3yt_2\\
c&4&9&yt_0+yt_1+4xt_2+4xt_3\\
d&8&4&(y^2+2x^2)t_0+4x^2t_1\\
e&5&9&xyt_0+2xyt_1+(4y^2+3x^2)t_2+x^2t_3\\
u&4&4&t_1\\
v&9&9&t_1.
\end{array}
\end{equation}
For the four relevant source types, the orbit of a first
vector $z$ is
\[
\begin{array}{c|l}
T_4&(z,c_Ez),\\
T_5&(z,4iz),\\
T_8&(z,c_Ez+z+4iz,iz),\\
T_9&(z,c_E^2z-c_Ez+z+iz,4iz,
                         2z+2iz+4c_Ez+2c_E^2z).
\end{array}
\]
These formulas are checked against the fixed simple matrices.
The degrees of $a,b,c,d,e$ are $1,1,1,2,2$.
The degree-zero maps are the field actions
$u=C$ on $T_4$ and $v=I_2\otimes C$ on $T_9$, where
\[
 C=\begin{pmatrix}0&4\\1&4\end{pmatrix},\qquad C^2+C+I_2=0.
\]
Write $\mathbf1_i$ for the identity of $P(T_i)$.

\paragraph{Path multiplication.}

For a polynomial map $F$, denote by $F_{ab}$ its matrix coefficient
of $x^ay^b$. If the inputs are composable, the coefficient of
$x^ay^b$ in $FG$ is
\begin{equation}\label{c426:corner-convolution}
                  (FG)_{ab}=\sum_{u=0}^a\sum_{v=0}^b
                      F_{uv}G_{a-u,b-v}\qquad(0\le a,b<5).
\end{equation}
Use the coordinates of the first head value, ordered by monomial
exponents $(a,b)$ and then by the head index. This evaluation is
injective because the source head is simple.

Write $\mathcal B_{ji}(d)$ for the ordered basis of the block
$e_j\Gamma_de_i$ constructed as follows. In degree zero use the
identity and, at $4,9$, follow it by the field generator $u,v$,
respectively. For $d>0$, for each arrow $A:h\to j$ among
$a,b,c,d,e$, take in order
\begin{equation}\label{c426:corner-paths}
        U A V,\qquad
 U\in\mathcal B_{jj}(0),\qquad
 V\in\mathcal B_{hi}(d-\deg A).
\end{equation}
Use arrow order first and the indicated basis orders next, omitting
negative degrees. Retain a vector when its first value is independent
of those already retained in the block. This follows by the insertion
rule \eqref{poly:pivot-formula}. By induction on $d$ the retained
vectors span all words in the seven seeds: a word of positive degree
has a leftmost positive-degree letter, with only degree-zero factors
on its left. The block cardinalities are
$\dim_k\operatorname{Hom}_{kE}(T_i,R_d\otimes T_j)$, using the fixed
simple characters. Summed over $i,j$, they are
$(6,5,8,10,13,10,8,5,6)$ in degrees zero through eight.
Thus the retained vectors give a basis of $\Gamma$. Products are
computed by \eqref{c426:corner-convolution} and expressed in the
basis by their first values.

\paragraph{The six projective maps.}
\label{c426:periodic-maps}

Order the basis of each $\Pi_i$ by the degree of the path, then by
source vertex in increasing order, and then by the basis order
inside the block. For a sum of projectives concatenate the bases
in summand order. Let $d_0=q:\mathcal P_0\to M$ be the augmentation
whose three head seeds are given in the proof of
Proposition~\ref{c426:corner-six-period}. For $1\le n\le6$ put
\begin{equation}\label{c426:periodic-minors}
 \begin{split}
 U_n(d,i)&=(\ker d_{n-1})_de_i,\\
 V_n(d,i)&=\sum_{\ell<d,\ j\in D}
             U_n(\ell,j)\,\mathcal B_{ji}(d-\ell),
 \end{split}
\end{equation}
where a product with a basis denotes the span of all products.
Compute each $U_n(d,i)$ in the retained block coordinates of
$\mathcal P_{n-1}$ by row reduction. Use the nullspace basis
obtained by setting the free variables to the coordinate vectors
in increasing column order.

For $1\le n\le5$, start with $V_n(d,i)$ and read the basis
vectors of $U_n(d,i)$ in order. If $g$ is outside the span
so far, retain it and add $g\,e_i\Gamma_0e_i$ to the span.
This is a basis selection over the residue division ring: any
nonzero scalar acts invertibly. Read the blocks by increasing
$(d,i)$. For each $g$ obtained, add one summand $\Pi_i\langle
d\rangle$ to $\mathcal P_n$ and set
\begin{equation}\label{c426:periodic-map-rule}
                           d_n(e_i w)=g w
\end{equation}
on its path basis. Because $\operatorname{rad}\Gamma=\Gamma_{>0}$,
the retained $g$ form a basis of the head of $\ker d_{n-1}$.
Consequently the resulting $d_n$ is a projective cover onto
the kernel. This proves exactness and minimality inductively.

With the fixed augmentation, the basis counts and dimensions
are those in \eqref{c426:periodic-projectives}. For example,
$U_1(4,4)$ has dimension four and $V_1(4,4)=0$, so its cover
has two copies of $\Pi_4\langle4\rangle$. At the sixth kernel,
the only nonzero $(d,i;\dim)$ are
\[
     (20,4;2),\quad(22,8;2),\quad(23,9;6),\quad(24,4;2),
                        \quad(25,5;2).
\]
To obtain the map from $\mathcal P_0\langle20\rangle$ to
$\ker d_5$, choose its three generator images in
$U_6(20,4),U_6(23,9),U_6(23,9)$, respectively, using the same
free-variable bases. There are fourteen scalar coordinates.
Extend each choice by \eqref{c426:periodic-map-rule} and impose
that the resulting map annihilate $d_1\langle20\rangle$.
This linear system has rank twelve under
\eqref{c426:corner-convolution}--\eqref{c426:periodic-map-rule}.
The first free-variable solution, grouped by the three generators,
is
\[
                   (3,1\ ;\ 0,0,4,4,4,0\ ;\
                                      3,4,2,3,1,0).
\]
For each nonzero augmentation block, use the first independent
columns of $q$ as quotient coordinates, and use the ordered
nullspace basis in the corresponding block of $\ker d_5$.
The block determinants for the induced map are
\[
\begin{array}{c|rrrrr}
(d,i)\text{ in the shifted module}&(20,4)&(22,8)&(23,9)&(24,4)&(25,5)\\\hline
\det&2&2&2&4&4 .
\end{array}
\]
This verifies that the descended map is an isomorphism.
We take its composite with the shifted augmentation for $d_6$.

% END sections/c426_periodic_data.tex

\subsection{Identification of the actual seventh quotient}
\label{c426:actual-seventh-section}

\begin{thm}\label{c426:actual-seventh-identification}
For the specified fourth canonical object, the seventh
outgoing quotient is isomorphic to the explicit universal
extension:
\[
                         N_{4,7}\cong N_{42}^{\circ}
\]
as an ungraded $B$-module. More precisely, if the first
$T_4$ head of $N_{4,13}=N_{34}$ is placed in degree zero,
then
\[
                         N_{4,7}\langle20\rangle
                                      \cong N_{42}^{\circ}.
\]
The isomorphism identifies the actual canonical construction,
so its later maximal submodules, outgoing quotients and
connecting triangles transport along it.
\end{thm}
\begin{proof}
The exact sequence
\[
 0\longrightarrow N_{42}^{\circ}\longrightarrow K_{46}
          \longrightarrow2T_3\langle2\rangle\longrightarrow0
\]
and the essential embedding $K_{46}\hookrightarrow I$
were proved in Proposition~\ref{c426:k46-cokernel}.
Corollary~\ref{c426:actual-twelfth-quotient} identifies
$I/K_{46}$ with the actual $N_{4,12}$.
Restriction to $D$ kills $T_3$ and therefore gives an exact
sequence
\[
 0\longrightarrow M\longrightarrow\rho_DI
                    \longrightarrow\rho_DN_{4,12}
                    \longrightarrow0.
\]
The injective embedding remains minimal at the corner,
by Lemma~\ref{c425:canonical-corner-step}. Hence
\[
                   \rho_DN_{4,12}\cong\Omega_\Gamma^{-1}M.
\]
The six-period relation yields
\begin{equation}\label{c426:fifth-syzygy-comparison}
 c_D\bigl(\Omega_\Gamma^5M\bigr)
       \cong c_D\bigl(\Omega_\Gamma^{-1}M\bigr)\langle20\rangle
       \cong N_{4,12}\langle20\rangle.
\end{equation}
The last step uses the established head and socle support
of the actual twelfth quotient.

Proposition~\ref{c426:reverse-support-closed} proves the other
reverse test and identifies
\[
 U_8=c_{24589}\bigl(\Omega_{A_{24589}}
                       \rho_{24589}N_{42}^{\circ}\bigr)
     \cong c_D\bigl(\Omega_\Gamma M\bigr).
\]
Thus \eqref{c426:fifth-syzygy-comparison} is exactly the
four-syzygy comparison for $U_8$, with its shift displayed.
Apply Corollary~\ref{c425:reverse-seventh-recognition} to
$N_{42}^{\circ}\langle-20\rangle$. It gives
$N_{4,7}\cong N_{42}^{\circ}\langle-20\rangle$ in the
canonical grading, and hence the asserted ungraded isomorphism.

Finally an isomorphism of an incoming quotient extends to its
injective hull and carries the uniquely maximal allowed
submodule to the corresponding one. Induction transports
the succeeding quotients and the two short exact sequences
which specify each connecting triangle. Thus the identification
does not leave a new extension class to be chosen in the lower
canonical construction.
\end{proof}

% END sections/c426_period_binding.tex

% BEGIN sections/c426_fifth_t3.tex
\subsection{The forced \texorpdfstring{$T_3$}{T3} class at the fifth step}
\label{c426:fifth-t3}

Let $V_5=\Omega_B^{-1}N_6^{\circ}$ be the raw fifth-step quotient,
using the minimal injective hull of $N_6^{\circ}$.
Its $T_3$ socle component, and the corresponding connecting
class, can be determined without constructing the whole outgoing
quotient of dimension $188$.

\begin{prp}\label{c426:fifth-t3-class}
Restriction to the degree-zero Koszul generator gives an isomorphism
\[
 \operatorname{Ext}^2_{B,\mathrm{gr}}
           (T_3\langle-2\rangle,K_{46})
     \cong\operatorname{Hom}_E(T_4,(K_{46})_0)
     =\operatorname{End}_E(T_4)\cong\mathbf F_{25}.
\]
Here the subscript $\mathrm{gr}$ means homogeneous degree-zero maps.
The $T_3$ part of $\operatorname{soc}V_5$ is exactly one
$T_3\langle-2\rangle$. It is contained in the fifth maximal
allowed submodule. Its nonzero connecting class is unique up to
$\operatorname{End}_E(T_3)^\times$ and is represented by the
polynomial cocycle below.
\end{prp}
\begin{proof}
Put
\[
 \ell_0=r_0+2r_1+2s_0+s_1,
 \qquad \ell_1=3r_0+4r_1+4s_0+s_1.
\]
The displayed quadratic reduction for $K_{46}$ gives, for $j=0,1$,
\begin{equation}\label{c426:fifth-t3-polynomial-identities}
 x^2\ell_j=xy^3a_j,\qquad
 xy\ell_j=(y^4-x^4)a_j,\qquad
 y^2\ell_j=-x^3ya_j.
\end{equation}

Consider the ordinary tensor Tate resolution over
$R=k[x,y]/(x^5,y^5)$, tensored with the coefficient space of
$T_3\langle-2\rangle$. In homological degree two, order its
three generators as $t_y,e_xe_y,t_x$. Their internal degrees
after the shift are $3,0,3$. For values $(A,B,C)$ on these
generators, the degree-three cocycle equations are
\[
                   yA=0,\quad xA-y^4B=0,
                   \quad x^4B+yC=0,\quad xC=0.
\]
For the two coefficient vectors of $T_3$, set
\begin{equation}\label{c426:fifth-t3-cocycle}
 A_j=x^3a_j+y\ell_j,\qquad B_j=a_j,\qquad
 C_j=-y^3a_j+x\ell_j\qquad(j=0,1).
\end{equation}
Equations~\eqref{c426:fifth-t3-polynomial-identities} verify all
four cocycle equations directly.

There are no homogeneous coboundaries: the degree-one generators
have internal degree $-1$, while $(K_{46})_{-1}=0$.
If a cocycle has $B=0$, its equations say that both $A$ and $C$
are annihilated by $x,y$. They lie in degree three, where
$K_{46}$ has no socle. Thus $A=C=0$.
Conversely the displayed formulas give a lift of every linear
value $B$ on the degree-zero coefficient space.

The Koszul subcomplex is natural for the linear action of $E$.
Its degree-two coefficient module is
$\bigwedge^2W\otimes T_3=T_4$. Hence restriction to $B$ is
$E$-equivariant. The preceding injection and surjection therefore
identify the homogeneous $R$-Ext space, with its natural
$E$-action, with the linear maps on that Koszul coefficient space.
Taking exact $E$-invariants gives the asserted $B$-Ext isomorphism.
This argument does not require treating the two higher-degree
Tate generators as a pure constant $E$-summand: a different
equivariant lift can add Koszul multiples to them, but it leaves
the restriction to the Koszul generator unchanged.

The two essential injective-hull sequences give naturally
\[
 \operatorname{Hom}_{B,\mathrm{gr}}(T_3\langle-2\rangle,V_5)
 \cong\operatorname{Ext}^1_{B,\mathrm{gr}}
                    (T_3\langle-2\rangle,N_6^{\circ})
 \cong\operatorname{Ext}^2_{B,\mathrm{gr}}
                    (T_3\langle-2\rangle,K_{46}).
\]
For the first isomorphism, the injective hull of $N_6^{\circ}$
has socle $4T_8$, so it receives no nonzero map from $T_3$.
Dimension shifting gives the second isomorphism. The calculated
space has dimension one over $\operatorname{End}_E(T_3)$,
so it specifies one simple socle copy and all its nonzero
embeddings differ by a field unit.

There are no other degrees for a $T_3$ socle. The injective hull
is $P(T_8)^{\oplus4}\langle-6\rangle$, so its possible $z$-weight-one
degrees are $-6,-2,2$. Its degree $-6$ part is $4T_8$ and has
no $T_3$, while the degree-two part is its entire socle and is
already the image of $(N_6^{\circ})_2$. Thus the raw quotient
has no degree-two component. Only degree $-2$ remains.
Finally, label three is allowed at step five, so this socle
copy lies in the maximal allowed submodule. Its connecting
class is the nonzero class just constructed.
\end{proof}

The proposition identifies this socle component and its actual
canonical connecting class. By itself it does not assert that
the entire fifth allowed submodule is semisimple, or that its
remaining part is precisely $2T_7$.

% END sections/c426_fifth_t3.tex

% BEGIN sections/c426_fifth_fourth.tex
\subsection{The fifth allowed submodule and the fourth-step vanishing}
\label{c426:fifth-fourth-steps}

Theorem~\ref{c426:actual-seventh-identification} now transports
the fixed small model and all its subsequent canonical operations
to the actual fourth construction. We continue in the normalization
of $N_{42}^{\circ}$; the common grading shift does not affect
the following ungraded Hom assertions.

\begin{thm}\label{c426:actual-fifth-cohomology}
In the raw fifth quotient $V_5=\Omega_B^{-1}N_6^{\circ}$,
the maximal submodule with allowed factors $T_1,T_3,T_7,T_{10}$
is the semisimple module
\[
                 S=T_3\langle-2\rangle\oplus T_7^{\oplus2}\langle0\rangle.
\]
Thus the actual fifth outgoing quotient has a triangle
\begin{equation}\label{c426:actual-fifth-triangle}
 N_6^{\circ}[1]\longrightarrow N_{4,5}
      \longrightarrow S[1]\longrightarrow N_6^{\circ}[2].
\end{equation}
The restriction of its connecting morphism to the $T_3$ summand
is the nonzero field-line class of
Proposition~\ref{c426:fifth-t3-class}.
\end{thm}
\begin{proof}
The injective hull of $N_6^{\circ}$ is
$I_5=P(T_8)^{\oplus4}\langle-6\rangle$.
The normal form and elementary tensor characters give
\[
 (N_6^{\circ})_0=2T_2\oplus2T_4\oplus6T_7,
 \qquad \dim(N_6^{\circ})_1=24,
 \qquad (N_6^{\circ})_2=4T_8.
\]
The last two dimensions equal those of $(I_5)_1,(I_5)_2$.
Consequently $(V_5)_1=(V_5)_2=0$, while
\[
                     (V_5)_0=2T_2\oplus2T_4\oplus2T_7.
\]
This whole degree-zero space is in the socle. In particular it
supplies exactly the displayed two $T_7$ copies.

The possible lower degrees of allowed socle factors are fixed
by the central element $z$: $T_1,T_3$ can occur in degrees
$-6,-2$, $T_7$ in degree $-4$, and $T_{10}$ in degree $-3$.
The degree $-6$ part is $4T_8$ and supplies neither $T_1$ nor $T_3$.
The unique $T_3\langle-2\rangle$ was proved in
Proposition~\ref{c426:fifth-t3-class}.
For each of the remaining possibilities, dimension shifting
identifies its socle multiplicity with the corresponding homogeneous
$\operatorname{Ext}^2_B(T_i\langle d\rangle,K_{46})$.

In the tensor Tate calculation, the values on the Koszul
degree-two generator lie in $(K_{46})_{d+2}$, and the other
two values lie in $(K_{46})_{d+5}$.
For $T_1\langle-2\rangle$ the Koszul coefficient has type $T_2$
and cannot map to $(K_{46})_0=T_4$.
For $T_7\langle-4\rangle$ and $T_{10}\langle-3\rangle$ its
target degree is negative, so it is again zero.
The cocycle equations then force both remaining values to be
annihilated by $x,y$. Their degrees are respectively $3,1,2$,
where $K_{46}$ has no socle. All three Ext groups vanish.
Thus the allowed part of $\operatorname{soc}V_5$ is exactly $S$.

It remains to exclude a further allowed layer above $S$.
For allowed $T_i$, the first extension groups into $S$ vanish
except for
\[
 \operatorname{Ext}^1_{B,\mathrm{gr}}
           (T_{10}\langle-3\rangle,T_3\langle-2\rangle)
                 \cong\mathbf F_{25}.
\]
Indeed $W\otimes T_{10}=T_3\oplus2T_8$, whereas none of the
other allowed sources has a $T_3$ in its first radical layer;
none has a $T_7$ there. We show that the nonzero class in this
one remaining field line does not lift to $V_5/S$.

Identify $T_{10}=W\otimes\varepsilon\otimes T_3$ in its standard
basis. The alternating pairing gives its first-extension cocycle
\[
 m_x=(0\ I_2),\qquad m_y=(-I_2\ 0),
\]
with values on $e_x,e_y$, respectively. Let $(A,B,C)$ denote
the cocycle~\eqref{c426:fifth-t3-cocycle} for the $T_3$ inclusion.
A comparison of the tensor Tate resolutions gives their Yoneda
product, on the four degree-three generators, as
\begin{equation}\label{c426:no-fifth-extension-product}
 \bigl(A m_y,\quad A m_x+y^3B m_y,\quad
                       -x^3B m_x+C m_y,\quad C m_x\bigr).
\end{equation}
For an explicit check, the comparison maps through degree two
are the block matrices
\[
 F_0=(m_y\ m_x),\qquad
 F_1=\begin{pmatrix}y^3m_y&-m_x&0\\0&m_y&x^3m_x\end{pmatrix},
\]
\[
 F_2=\begin{pmatrix}
m_y&m_x&0&0\\
0&y^3m_y&-x^3m_x&0\\
0&0&m_y&m_x
\end{pmatrix}.
\]
Substitution in the tensor differentials verifies the comparison
identities, and multiplication by $(A\ B\ C)$ gives
\eqref{c426:no-fifth-extension-product}.

This product is not a coboundary even over $R$.
Modulo $N_{34}$, its second component is $y\ell m_x$, where
$\ell=(\ell_0\ \ell_1)$. A possible degree-two coboundary has
zero Koszul value, because its target degree is $-1$, and is
of the form $(yU,xU,yV,xV)$ with $U,V$ in degree two.
Its second component modulo $N_{34}$ lies in the span of the
$x$-derivatives of $r_0,r_1,s_0,s_1$.
The nonzero vector-valued map $y\ell m_x$ lies instead in their
independent $y$-derivative span. The normal basis rules out equality.
The same argument applies after any nonzero field multiple of
$m_x,m_y$. Hence the connecting map
\[
 \operatorname{Ext}^1_B(T_{10}\langle-3\rangle,S)
       \longrightarrow\operatorname{Ext}^1_B
                         (T_{10}\langle-3\rangle,V_5)
\]
is injective. The long exact sequence for $0\to S\to V_5\to V_5/S\to0$
therefore gives no allowed simple in $\operatorname{soc}(V_5/S)$.
Any nonzero allowed submodule contains such a simple, so $S$ is
the maximal allowed submodule. This proves the stated cohomology
and the canonical triangle, with the already identified $T_3$ class.
\end{proof}

\begin{lem}\label{c426:three-simple-ext-three}
For $i=1,3,7$ one has
\[
                       \operatorname{Ext}^3_B(T_i,K_{46})=0.
\]
\end{lem}
\begin{proof}
In the tensor Tate resolution, all four degree-three free
generators have internal degree six. Their head has $E$-type
$W\otimes W=T_2\oplus T_7$ before tensoring with $T_i$.
Only this head representation, and hence its central character,
is used; no constant action on a chosen system of higher Tate
lifts is assumed. The central element permits their homogeneous values
only in degrees $d=0,4$ for $i=1,3$, and $d=2$ for $i=7$.

In each of these three degrees, the Koszul pair sequence is exact
at its middle term:
\[
 (K_{46})_{d-1}\xrightarrow{\ (y,x)\ }
 (K_{46})_d^{\oplus2}\xrightarrow{\ (x,-y)\ }(K_{46})_{d+1}.
\]
For $d=0,2$ this is ordinary polynomial Koszul exactness in the
free-generator degrees below the first relation.
For $d=4$, the first map is injective because there is no socle
in degree three. Its domain has dimension $16$.
The second map is surjective onto the four-dimensional degree-five
space: $x(x^2y^2a_j)=x^3y^2a_j$ and
$y(x^4a_j)=x^4ya_j$ provide its four normal vectors.
Its kernel consequently has dimension $2\cdot10-4=16$, proving
the required equality of kernel and image.

For a degree-three Tate cochain $(D_0,D_1,D_2,D_3)$, two of the
cocycle equations are
$xD_0-yD_1=0$ and $xD_2-yD_3=0$.
Exactness therefore writes it as
$(yU,xU,yV,xV)$, which is the boundary of the degree-two
cochain $(U,0,V)$. Thus the relevant homogeneous $R$-Ext spaces
vanish. Exactness of $E$-invariants gives the asserted $B$-Ext
vanishing.
\end{proof}

\begin{prp}\label{c426:actual-fourth-cohomology-zero}
The actual fourth canonical cohomology is zero:
\[
                          H^{-4}(C_4)=0.
\]
Consequently its fourth outgoing quotient is the specified
cosyzygy of $N_{4,5}$, and the canonical map gives
\[
                         N_{4,4}[3]\cong N_{4,5}[4]
\]
in $D_{\mathrm{sg}}(B)$.
\end{prp}
\begin{proof}
Let $K_{112}$ be the preimage of the proved fifth allowed
submodule $S$ in $I_5$. The construction gives exact sequences
\[
 0\to N_6^{\circ}\to K_{112}\to S\to0,
 \qquad 0\to K_{112}\to I_5\to N_{4,5}\to0.
\]
For $i=1,3,7$, the preceding lemma and dimension shifting imply
\[
 \operatorname{Ext}^2_B(T_i,N_6^{\circ})
      \cong\operatorname{Ext}^3_B(T_i,K_{46})=0.
\]
Also $\operatorname{Ext}^2_B(T_i,S)=0$.
Indeed the two types in the second projective head of $T_i$
are $\varepsilon\otimes T_i$ and $W^{(5)}\otimes T_i$.
For $i=1,3,7$ these are respectively
\[
 (T_2,T_6),\qquad(T_4,T_9),\qquad(T_8,T_5\oplus T_{10}),
\]
none of which occurs in $S=T_3\oplus2T_7$.
The first exact sequence therefore gives
$\operatorname{Ext}^2_B(T_i,K_{112})=0$.

The maximality already proved at step five excludes $T_1,T_3,T_7$
from the socle of $N_{4,5}$ and hence from its injective hull.
For the raw fourth quotient $V_4=\Omega_B^{-1}N_{4,5}$, the
two injective sequences consequently give
\[
 \operatorname{Hom}_B(T_i,V_4)
    \cong\operatorname{Ext}^1_B(T_i,N_{4,5})
    \cong\operatorname{Ext}^2_B(T_i,K_{112})=0.
\]
These are exactly the allowed labels at step four. Thus $V_4$
has no nonzero allowed submodule, and its canonical cohomology
is zero. The final assertion is its defining canonical triangle.
\end{proof}

% END sections/c426_fifth_fourth.tex

% BEGIN sections/c426_l4_reverse.tex
\subsection{The reverse fourth Hom value}
\label{c426:l4-reverse-section}

The identification of the actual seventh quotient permits all later
canonical triangles to be studied in the normalization with
$N_{4,7}=N_{42}^{\circ}$. The common internal shift is immaterial
for the ungraded stable category. In this subsection put
$K=K_{46}$, $N_6=N_6^{\circ}=I/K$, and $U=M_{90}^{\oplus2}$.
The actual tail is the cone of the specified map
$f:U\to G_{150}$. By Theorem~\ref{cyclic24:actual-recognition}
and Lemma~\ref{g150:rational-basis-identification}, the two
printed cyclic comparison columns compute this map up to an
invertible change of basis on its two source summands. All the
dimensions and surjectivity statements below are invariant under
that change.

\begin{lem}\label{c426:l4-k46-relative}
One has
\[
 (\dim\operatorname{Ext}_B^n(M_{90},K))_{n=4,5,6}=(2,4,0).
\]
For a module $W$ with factors in $\{T_1,T_3,T_7\}$, and
$m=[W:T_7]$, one has in every integer degree
\[
 \dim\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(M_{90},W[n])
 =\begin{cases}m,&n\equiv4,7\pmod8,\\0,&\text{otherwise}.
 \end{cases}
\]
\end{lem}
\begin{proof}
The exact sequence $0\to N_{42}^{\circ}\to K\to2T_3\to0$
induces isomorphisms on all stable Hom groups from $M_{90}$,
by Lemma~\ref{direct:relative-orthogonality}.
The cyclic source is $J_{3,01}$. Its syzygies are
\[
 \Omega^{2q}J_{3,01}=J_{3,q1},\qquad
 \Omega^{2q+1}J_{3,01}=J_{2,(q+3)1},
\]
where character indices are read modulo four. In the fixed
normal form of $N=N_{42}^{\circ}$, the degree-four relative
classes have basis $y^4a_0,y^4a_1$. In degree five a basis is
\[
\begin{array}{ll}
 b_2-xy^2(a_0+2a_1),&b_3-xy^2(3a_0+4a_1),\\
 c_2-xy^2(2a_0+2a_1),&c_3-xy^2(a_0+3a_1).
\end{array}
\]
These assertions follow directly from
$\ker x^3/\operatorname{im}x^2$ in weight $21$, and
$\ker x^2/\operatorname{im}x^3$ in weight $11$, respectively.
The derivative formulas give $x^2b_2,x^2b_3,x^2c_2,x^2c_3$
as $x^3y^2a$ times the four indicated coefficient columns.
In degree six the numerator and denominator are both
$\langle x^3y^2a_0,x^3y^2a_1\rangle$, so the quotient is zero.
The maps into $K$ are the explicit inclusion of these vectors.
The replacement of $x$ by the actual cyclic parameter $X$
does not change these annihilator and image spaces, since
$x=X\upsilon$ with an invariant commuting unit.

For the second assertion, the same character argument as in
Lemma~\ref{c425:three-label-relative-vanishing} identifies the
negative $h$-part of $W\!\downarrow_C$ with
$\chi_{2,1}^{\oplus m}$, on which $X$ acts as zero.
The displayed syzygies have that top character exactly in
degrees four and seven modulo eight. No nonzero map to this
character factors through a projective. Stable adjunction
proves the formula, including for nonsplit $W$.
\end{proof}

\begin{prp}\label{c426:l4-k46-ext}
For the actual Green module and the explicit module $K$,
\[
 (\dim\operatorname{Ext}_B^n(G_{150},K))_{n=4,5,6}=(6,12,2).
\]
The two maps induced by the prescribed differential are surjective:
\[
 f^*:\operatorname{Ext}_B^n(G_{150},K)
       \longrightarrow\operatorname{Ext}_B^n(U,K),\qquad n=4,5.
\]
Consequently
\[
 \dim\operatorname{Hom}(L_4,N_6[4])=4,
 \qquad\dim\operatorname{Hom}(L_4,N_6[5])=2.
\]
All Hom spaces without a category subscript in this subsection
are in $D_{\mathrm{sg}}(B)$.
\end{prp}
\begin{proof}
Use the already proved minimal polynomial resolution of $G_{150}$.
Write $C^n_s=\operatorname{Hom}_{B,\mathrm{gr}}(\mathcal P_n,K)_s$.
Only the following internal degrees can contribute to cohomology
in degrees four through six:
\[
\begin{array}{c|rrrrr}
s&\dim C^3_s&\dim C^4_s&\dim C^5_s&\dim C^6_s&\dim C^7_s\\\hline
-8&14&20&0&0&0\\
-12&0&6&32&14&0\\
-16&0&0&0&16&26.
\end{array}
\]
The other homogeneous terms in these cohomological positions
are zero. The normal form of $K$ and the fixed simple characters
give the table. Appendix~\ref{c426:l4-coefficient-data} specifies
bases by polynomial orbit seeds. In these bases, evaluation on
the first vector of each simple head summand gives
image dimensions $14,6,14,14$ for
$\delta^3_{-8},\delta^4_{-12},\delta^5_{-12},\delta^6_{-16}$.
The consecutive products are zero because these are cochain
differentials. The table now gives $6,12,2$ as asserted.

The same appendix gives four degree-four cocycles and eight
degree-five cocycles. Evaluation on the two printed cyclic
comparison vectors, in the bases of the preceding lemma,
has determinants one and two. Hence their classes span the
entire relative targets, of dimensions four and eight.
Coboundaries map to cyclic coboundaries by the comparison
identities, so these evaluations prove surjectivity on Ext.

For completeness, this calculation uses the actual cyclic
parameter. The corrected comparison vector in degree $n$ is
$\upsilon^{-e_n}s_n$, with $e_4=10$ and $e_5=13$.
The displayed cochains evaluate $s_4$ in internal degree four
and $s_5$ in degree three of $K$. Since $\upsilon-1$ lies
in radical degree at least four and $K$ is zero above degree
five, these values are unchanged by the correction. Thus the
polynomial evaluations are the actual induced-source pullbacks.

Finally $N_6\cong K[1]$ in the stable category.
Apply $\operatorname{Hom}(-,K[n])$ to
$U\to G_{150}\to L_4\to U[1]$. Surjectivity in degrees
four and five, and the relative dimensions $(4,8,0)$ for $U$,
give dimensions $12-8=4$ in degree five and $2$ in degree six.
These are the two stated Hom spaces.
\end{proof}

\begin{lem}\label{c426:l4-fifth-yoneda}
Put $S_3=T_3\langle-2\rangle$ and let
$\xi\in\operatorname{Ext}_B^2(S_3,K)$ be the nonzero actual
fifth-step class of Proposition~\ref{c426:fifth-t3-class}.
Yoneda composition gives an injection and an isomorphism,
respectively:
\[
\begin{aligned}
 \operatorname{Ext}_B^3(G_{150},S_3)&\longrightarrow
                      \operatorname{Ext}_B^5(G_{150},K),\\
 \operatorname{Ext}_B^4(G_{150},S_3)&\longrightarrow
                      \operatorname{Ext}_B^6(G_{150},K).
\end{aligned}
\]
Both source spaces have dimension two. Moreover
$\operatorname{Hom}(L_4,T_7[3])=
\operatorname{Hom}(L_4,T_7[4])=0$.
\end{lem}
\begin{proof}
Minimality of the Green resolution identifies each source with
the endomorphism field of its single $T_3$ head, in degrees
ten and fourteen of $\mathcal P_3,\mathcal P_4$.
Take the basis $I,C$, where
$C=\left(\begin{smallmatrix}0&4\\1&4\end{smallmatrix}\right)$.
Use the tensor Tate resolution and the cocycle
\eqref{c426:fifth-t3-cocycle}. Appendix~\ref{c426:l4-coefficient-data}
gives explicit monomial lift rules for the two comparisons
and their Reynolds averages. The rules satisfy the comparison
identities over $R$; averaging gives equivariant representatives
of the same invariant Ext classes.

In degree five write $c_0,\ldots,c_{31}$ for the specified
cochain coordinates. The functionals
\[
                 \lambda_1=c_1+c_2,\qquad
                 \lambda_2=c_5+c_6
\]
annihilate every boundary. On the two Yoneda products they give
\[
                 \begin{pmatrix}4&2\\3&0\end{pmatrix},
                 \qquad\det=4.
\]
Thus the first map is injective. In degree six the relevant
cochains have internal degree $-16$ and there are no boundaries.
Their coordinates $c_4,c_5$ on the two products give
\[
                 \begin{pmatrix}0&2\\3&2\end{pmatrix},
                 \qquad\det=4.
\]
They are therefore independent cocycles. This also supplies the
two-dimensional kernel used in the preceding proposition.
The target there has dimension two, so the second map is an
isomorphism. Replacing $\xi$ by the actual nonzero field multiple
precomposes these maps with an invertible endomorphism of the
$T_3$ source; both conclusions are unchanged.

For $T_7$, the relative formula and the Green projective heads
give zero Hom in degree three. In degree four the only possible
term is the kernel of
$\operatorname{Ext}^4(G_{150},T_7)\to\operatorname{Ext}^4(U,T_7)$.
Both spaces have dimension two. Evaluation of $s_4^{(0)},s_4^{(1)}$
on the two $T_7$ head projections has matrix
\[
                 \begin{pmatrix}4&3\\2&1\end{pmatrix},
                 \qquad\det=3,
\]
in the middle-weight vector of the standard $T_7$.
The cyclic unit correction acts trivially on this simple module.
The kernel is zero, proving the assertion.
\end{proof}

\begin{thm}\label{c426:actual-reverse-fourth}
For the specified actual stable tail and canonical fourth image,
\[
             \dim_k\operatorname{Hom}_{D_{\mathrm{sg}}(B)}(C_4,L_4)=2.
\]
\end{thm}
\begin{proof}
Use the proved actual identification at step seven and the
sixth and fifth canonical constructions. The fifth cohomology
is $S=S_3\oplus2T_7$, by Theorem~\ref{c426:actual-fifth-cohomology},
and the fourth cohomology is zero by
Proposition~\ref{c426:actual-fourth-cohomology-zero}. The actual fifth
triangle, shifted by three, is
\[
             N_6[4]\longrightarrow N_{4,5}[3]
                  \longrightarrow S[4]\longrightarrow N_6[5].
\]
The relative sources are orthogonal to $T_3$ in every shift,
so the $T_3$ terms in its Hom sequence are the Green-module
Ext spaces. The $T_7$ terms in degrees three and four vanish
by the preceding lemma. That lemma identifies the adjacent
connecting maps with an injection from a two-dimensional
space into $\operatorname{Hom}(L_4,N_6[4])$, and an isomorphism
onto $\operatorname{Hom}(L_4,N_6[5])$.
Their respective target dimensions are four and two.
The long exact sequence therefore gives
\[
                  \dim\operatorname{Hom}(L_4,N_{4,5}[3])=4-2=2.
\]

We check the remaining actual steps without assuming that their
cohomology splits. If $W$ has factors in $\{T_1,T_3\}$, then
\[
                  \operatorname{Hom}(L_4,W[n])=0
                  \qquad(-1\le n\le2).
\]
Indeed the relative source is orthogonal to $W$ in all shifts.
For each of its two simple factors, degrees zero, one and two
vanish by the first three Green projective heads. Degree minus
one vanishes by stable Serre duality and the known socle of
$G_{150}$, which has neither label one nor label three.
Induction on length proves the assertion for $W$.

Since the fourth canonical cohomology vanishes, its triangle
identifies $N_{4,4}[2]$ with $N_{4,5}[3]$.
At steps three, two and one the allowed factors are precisely
$T_1,T_3$. The adjacent exponents in the Hom sequences range
from minus one to two. The displayed vanishing therefore
transports the computed value to
\[
                       \dim\operatorname{Hom}(L_4,Q_4[-1])=2.
\]
The natural stable Serre duality, together with $C_4\cong Q_4$
in the singularity category, gives the required reverse value.
Every connecting class used above is the one transported by
the actual canonical construction.
\end{proof}

% END sections/c426_l4_reverse.tex

% BEGIN sections/c426_k46_l5.tex
\subsection{The fifth tail through the sixth-step preimage}
\label{c426:k46-l5-transfer}

\begin{prp}\label{c426:k46-green-vanishing}
For the explicitly constructed preimage $K_{46}$ one has
\[
 \operatorname{Ext}_B^4(G_{66},K_{46})
       =\operatorname{Ext}_B^5(G_{66},K_{46})=0.
\]
The connecting homomorphism of \eqref{c426:k46-extension} is injective:
\[
 \operatorname{Ext}_B^5(G_{66},2T_3\langle2\rangle)
       \lhook\joinrel\longrightarrow
                       \operatorname{Ext}_B^6(G_{66},N_{42}^{\circ}).
\]
Its domain has dimension four over $k$.
\end{prp}
\begin{proof}
Use the fixed polynomial resolution $\mathcal P_\bullet$ of
$G_{66}$, including the displayed $D_6$. The only additional
graded constituents of $K_{46}$ compared with $N_{42}^{\circ}$
are $2T_3$ in degree two. Hence the degree $-9$ part of
\[
 \operatorname{Hom}_B(\mathcal P_4,K_{46})
       \xrightarrow{D_5^*}\operatorname{Hom}_B(\mathcal P_5,K_{46})
\]
is precisely the established ten-dimensional isomorphism for
$N_{42}^{\circ}$, transported through its actual inclusion.
This exhausts the first Hom space and proves the fourth Ext vanishing.

In degree $-13$, write the values of a cochain
$f:\mathcal P_5\to K_{46}$ as $f_0,\ldots,f_{11}$.
The first ten values lie in the degree-zero $T_4$ and hence in
$N_{34}$. The last two values lie in the added degree-two $2T_3$;
there is no $T_3$ in $(N_{34})_2$. If $fD_6=0$, the images of
columns zero and two, taken modulo $N_{34}$, give respectively
\[
                            -xf_{11}=0,\qquad xf_{10}=0.
\]
Indeed these are the only terms of those two columns involving
the last two free generators; all the other terms have image
in $N_{34}$. The normal basis~\eqref{c426:k46-normal-basis}
shows that multiplication by $x$ is injective from the added
$2T_3$ head to its first derivatives modulo $N_{34}$.
Consequently $f_{10}=f_{11}=0$.

The remaining cochain has values in the original degree-zero
$T_4$ and is exactly the old two-dimensional degree $-13$ Hom
space. Its injectivity under $D_6^*$ is the displayed
$2$-by-$2$ coefficient determinant three in
Proposition~\ref{c425:l5-n42-ext-five}.
Thus there is no degree $-13$ cocycle. These two degrees exhaust
$\operatorname{Hom}_B(\mathcal P_5,K_{46})$, proving the fifth
Ext vanishing.

The long exact sequence of \eqref{c426:k46-extension} gives
the asserted injection. Minimality and the free-generator table
of the Green resolution identify its domain with the maps from
the single $T_3$ head of $\mathcal P_5$ to $2T_3$.
Since $\operatorname{End}_E(T_3)=\mathbf F_{25}$, its $k$-dimension
is four.
\end{proof}

\begin{cor}\label{c426:sixth-model-l5-two}
For the specified actual tail $L_5$ and the sixth-step model,
\[
 \dim_k\operatorname{Hom}(L_5,K_{46}[5])
 =\dim_k\operatorname{Hom}(K_{46}[6],L_5)
 =\dim_k\operatorname{Hom}(N_6^{\circ}[5],L_5)=2.
\]
All Hom spaces are taken in $D_{\mathrm{sg}}(B)$.
\end{cor}
\begin{proof}
Every shift of the $T_3$ quotient in \eqref{c426:k46-extension}
is invisible to $R_{30}$ by relative orthogonality. Hence
\[
 \operatorname{Ext}_B^4(R_{30},K_{46})
       \cong\operatorname{Ext}_B^4(R_{30},N_{42}^{\circ})\cong k^2.
\]
Apply $\operatorname{Hom}(-,K_{46}[5])$ to the specified triangle
$R_{30}\to G_{66}\to L_5\to R_{30}[1]$.
The preceding Ext vanishings identify this two-dimensional space
with $\operatorname{Hom}(L_5,K_{46}[5])$.
Stable Serre duality with functor $[-1]$ gives the second equality.
Finally $N_6^{\circ}\cong K_{46}[1]$ by its explicitly constructed
injective-hull sequence.
\end{proof}

\begin{lem}\label{c426:fifth-step-l5-transport}
Suppose a canonical fifth-step triangle has the form
\[
 N_6^{\circ}[1]\longrightarrow N_5
       \longrightarrow H_5[1]\longrightarrow N_6^{\circ}[2],
 \qquad H_5\cong T_3\oplus2T_7
\]
as an ungraded module. Then its first arrow induces an isomorphism
\[
 \operatorname{Hom}(N_5[4],L_5)
                 \cong\operatorname{Hom}(N_6^{\circ}[5],L_5)
                 \cong k^2.
\]
The assertion does not require choosing the fifth connecting class.
\end{lem}
\begin{proof}
The free-generator table of $G_{66}$ gives
$\operatorname{Ext}_B^r(G_{66},T_3)=
 \operatorname{Ext}_B^r(G_{66},T_7)=0$ for $r=3,4$.
The cyclic source has zero Hom to every shift of $T_3$, and
has nonzero Hom to $T_7[r]$ only for $r\equiv5,6\pmod8$.
The cone triangle for $L_5$ therefore gives
\[
              \operatorname{Hom}(L_5,H_5[3])
              =\operatorname{Hom}(L_5,H_5[4])=0.
\]
By stable Serre duality these are the duals of the two adjacent
terms $\operatorname{Hom}(H_5[4],L_5)$ and
$\operatorname{Hom}(H_5[5],L_5)$ in the contravariant long exact
sequence of the shifted fifth-step triangle. Its middle map is
therefore an isomorphism. The final dimension is the preceding
corollary.
\end{proof}

Theorem~\ref{c426:actual-fifth-cohomology} verifies the displayed
cohomology hypothesis for the actual canonical construction.
The transport therefore gives the actual fifth-step value.
The remaining third-step connecting morphism is retained and
handled by the Yoneda argument in
Lemma~\ref{corner26:universal-third-injection}, which permits the
passage to the final canonical quotient $Q_4$.

% END sections/c426_k46_l5.tex

% BEGIN sections/c426_l5_small_inputs.tex
\subsection{Two small inputs for the last fifth-tail pairing}
\label{c426:final-l5-small-inputs}

The remaining third-step map is controlled by a fourth Ext
vanishing for $K_{46}$ and a product with the simple target $T_7$.
Both assertions use only the polynomial modules and comparisons
already fixed above.

\begin{lem}\label{c426:k46-trivial-ext-four}
For the preimage module $K_{46}$ of
Lemma~\ref{c426:k46-normal-form}, one has
\[
                  \operatorname{Ext}^4_B(k,K_{46})=0.
\]
\end{lem}
\begin{proof}
Use the tensor Tate resolution of $k$ over
$R=k[x,y]/(x^5,y^5)$. Number the free generators in
homological degree $n$ by $(i,n-i)$, $0\leq i\leq n$,
as in the comparison for Theorem~\ref{green:polynomial-vanishing}.
Its fourth projective head has two blocks:
\[
 \begin{array}{c|c|c}
 \text{indices}&\text{internal degree}&E\text{-type}\\\hline
 1,3&7&\bigwedge^2W\otimes W^{(5)}=T_5\\
 0,2,4&10&\operatorname{Sym}^2(W^{(5)})=T_7.
 \end{array}
\]
Here $W^{(5)}\cong W$, since the fixed matrices are defined over
$\mathbf F_5$. The degree-seven free-generator span is
$E$-stable. A graded equivariant choice of the higher generators
may change them by cubic multiples of that span; the argument
below either kills its image or places those multiples beyond
the support of $K_{46}$. Thus only the indicated head types are
used, with no assumption of a constant action on higher Tate
lifts. Equivalently, one may transport an equivariant graded
minimal resolution to the tensor Tate resolution and average
cochains over the group $E$, whose order is invertible in $k$.

The graded factors and normal basis of $K_{46}$ give
\[
 \begin{array}{c|rrrrrr}
 d&0&1&2&3&4&5\\\hline
 (K_{46})_d&T_4&T_{10}&2T_8+2T_3&2T_6+3T_9&
 2T_2+T_4+2T_7&2T_5.
 \end{array}
\]
Its socle is $T_4$ in degree four and $2T_5$ in degree five.
The central character and the support of this table allow only
the internal cochain degrees $-10,-6,-2$.

In degree $-10$, the degree-seven values are zero, while the
degree-ten block would map $T_7$ to $(K_{46})_0=T_4$.
Hence there is no equivariant cochain in this degree.

In degree $-6$, let $E_0,\ldots,E_4$ be the five Tate values.
Equivariance gives $E_1=E_3=0$, since these values would define
a map $T_5\to(K_{46})_1=T_{10}$. The six cocycle equations are
\[
 \begin{gathered}
 yE_0=0,\qquad xE_0-y^4E_1=0,\qquad
 x^4E_1+yE_2=0,\\
 xE_2-y^4E_3=0,\qquad x^4E_3+yE_4=0,\qquad xE_4=0.
 \end{gathered}
\]
Thus $E_0,E_2,E_4$ lie in the degree-four socle $T_4$.
As the lower block has zero image, they form an equivariant map
from the higher head $T_7$ to this $T_4$, and hence vanish.
There are no cocycles in degree $-6$.

In degree $-2$, only $E_1,E_3\in(K_{46})_5$ can be nonzero,
and all such pairs are cocycles over $R$. For a degree-three
cochain with values $D_0,D_1,D_2,D_3\in(K_{46})_4$, the two
possibly nonzero boundary values are
\[
                         xD_0-yD_1,\qquad xD_2-yD_3.
\]
The map $(x,-y):(K_{46})_4^{\oplus2}\to(K_{46})_5$ is
surjective: for $j=0,1$, its images include the four normal
basis vectors
\[
 x(x^2y^2a_j)=x^3y^2a_j,\qquad
 y(x^4a_j)=x^4ya_j.
\]
Each pair $(E_1,E_3)$ is therefore a boundary. Averaging a
boundary lift over $E$ proves the same assertion for invariant
cochains. All possible internal degrees have been exhausted,
proving the lemma.
\end{proof}

\begin{lem}\label{c426:beta-t7-product}
Let $\beta$ be the fixed nonzero class in
$\operatorname{Ext}^2_B(G_{66},k)$ from
Theorem~\ref{green:polynomial-vanishing}. Then composition with
$\beta$ is injective on the one-dimensional space
\[
 \beta^*:\operatorname{Ext}^3_B(k,T_7)
              \longrightarrow\operatorname{Ext}^5_B(G_{66},T_7).
\]
\end{lem}
\begin{proof}
The third projective head of $k$ is
$W\otimes W^{(5)}=T_2\oplus T_7$. Consequently
$\operatorname{Ext}^3_B(k,T_7)=k$, represented by its canonical
symmetric quotient. Write $T_7=\operatorname{Sym}^2\langle u,v\rangle$;
here $u^2,uv,v^2$ denote the basis of the simple $E$-module,
on which the radical $(x,y)$ acts as zero. In the ordered Tate
head
\[
               e_y t_y,\quad e_x t_y,\quad e_y t_x,\quad e_x t_x
\]
the quotient cochain $h$ has values
\[
                          (v^2,\ uv,\ uv,\ u^2).
\]
This is an invariant cohomology class by the natural
multiplication map $W\otimes W^{(5)}\to\operatorname{Sym}^2W$.

Use the already displayed comparison
$F_j:\mathcal P_{j+2}\to T_j$ lifting $\beta$, where
$\mathcal P_\bullet$ is the fixed Green resolution and
$T_\bullet$ is the tensor Tate resolution. Its first column
in degree three is
\[
                           F_3(e_0)=(0,3,3,0)^{\mathsf t}.
\]
Thus the product cochain satisfies
\[
                      (hF_3)(e_0)=3uv+3uv=uv\ne0.
\]
Every boundary with target the simple module $T_7$ is zero,
because the differentials of the Green resolution have entries
in $(x,y)$. Hence the displayed value proves that the product
is nonzero after restriction to $R$. Both input classes are
$B$-classes and restriction respects their Yoneda product, so
the product is nonzero over $B$ as well. Its one-dimensional
source then gives injectivity.
\end{proof}

% END sections/c426_l5_small_inputs.tex

% BEGIN sections/c426_l5_actual.tex
\subsection{The third-step map from a universal Yoneda product}
\label{corner26:third-step-yoneda}

The following reduction does not require a presentation of the large
third outgoing quotient, or the multiplicities of its allowed
cohomology. Put $G=G_{66}$, $K=K_{46}$ and
$S=T_3\oplus2T_7$. Retain the actual short exact sequence
\[
 0\longrightarrow N_6\longrightarrow K_{112}
       \xrightarrow{\ p\ }S\longrightarrow0,
 \qquad N_6\cong K[1],\qquad N_{4,5}\cong K_{112}[1]
\]
in the stable category. All Hom spaces in the proof, unless marked
otherwise, are in $D_{\mathrm{sg}}(B)$.

\begin{lem}\label{corner26:universal-third-injection}
Suppose that
\[
 \operatorname{Ext}_B^4(k,K)=0
\]
and that pullback by the fixed nonzero class
$\beta\in\operatorname{Ext}_B^2(G,k)$ gives a nonzero map
\[
 \beta^*:\operatorname{Ext}_B^3(k,T_7)
                 \longrightarrow\operatorname{Ext}_B^5(G,T_7).
\]
Then the actual third-step connecting morphism induces an injection
\[
 \operatorname{Hom}(L_5,H^{-3}(C_4)[2])
       \lhook\joinrel\longrightarrow
                \operatorname{Hom}(L_5,N_{4,5}[4]).
\]
Here the actual fourth cohomology is assumed to be zero, as proved
in Proposition~\ref{c426:actual-fourth-cohomology-zero}.
\end{lem}

\begin{proof}
Write $H_3=H^{-3}(C_4)$. The allowed simple factors at step three
are $k,T_3$. They have no first extensions among themselves,
since the first projective heads of $k,T_3$ are $T_6,T_9$.
Thus $H_3$ is semisimple. In particular it contains every copy
of $k$ in the socle of the raw third quotient
$V_3=\Omega_B^{-1}N_{4,4}$.

The fourth-step vanishing says that $V_4=N_{4,4}$ has no
allowed simple in its socle. Hence its injective envelope
receives no map from $k$. The three actual injective sequences
give natural isomorphisms
\begin{equation}\label{corner26:third-socle-yoneda}
 \operatorname{Hom}_B(k,H_3)
 \cong\operatorname{Hom}_B(k,V_3)
 \cong\operatorname{Ext}_B^1(k,N_{4,4})
 \cong\operatorname{Ext}_B^2(k,N_{4,5})
 \cong\operatorname{Ext}_B^3(k,K_{112}).
\end{equation}
The isomorphisms retain the actual inclusion of $H_3$, so they
identify its connecting class rather than merely its dimension.

The hypothesis gives
$\operatorname{Ext}_B^3(k,N_6)
 =\operatorname{Ext}_B^4(k,K)=0$.
The long exact sequence of $0\to N_6\to K_{112}\to S\to0$
therefore makes $p_*$ injective in degree three. Consider the
commutative diagram of Yoneda products
\[
\begin{array}{ccc}
\operatorname{Ext}_B^3(k,K_{112})
 &\xrightarrow{\ \beta^*\ }&
\operatorname{Ext}_B^5(G,K_{112})\\
\big\downarrow p_*&&\big\downarrow p_*\\
\operatorname{Ext}_B^3(k,S)
 &\xrightarrow{\ \beta^*\ }&
\operatorname{Ext}_B^5(G,S).
\end{array}
\]
The third projective head of $k$ is $T_2\oplus T_7$.
Thus $\operatorname{Ext}_B^3(k,T_3)=0$ and
$\operatorname{Ext}_B^3(k,T_7)=k$.
The assumed nonzero map for $T_7$ is consequently injective;
its direct sum on the two $T_7$ copies makes the bottom arrow
injective. Since the left arrow is injective, the top arrow
is injective as well.

The prescribed relative source $R_{30}$ is orthogonal to every
shift of $H_3$. Therefore the cone triangle for $L_5$ identifies
\[
 \operatorname{Hom}(L_5,H_3[2])
       \cong\operatorname{Ext}_B^2(G,H_3).
\]
The second projective head of $G$ has one copy of $k$ and no
copy of $T_3$, so the latter space is naturally
\[
 k\beta\otimes_k\operatorname{Hom}_B(k,H_3).
\]
Under \eqref{corner26:third-socle-yoneda}, composition with the
actual third connecting morphism, followed by restriction along
$G\to L_5$, is precisely the injective top arrow in the diagram.
It follows that the connecting map with source $L_5$ is injective.
No injectivity or bijectivity is required for the restriction map
on its target Hom space.
\end{proof}

\begin{thm}\label{corner26:actual-fourth-fifth-hom}
For the prescribed actual tail and canonical fourth image, one has
\[
       \dim_k\operatorname{Hom}(C_4,L_5)=2.
\]
\end{thm}

\begin{proof}
Lemmas~\ref{c426:k46-trivial-ext-four} and
\ref{c426:beta-t7-product} verify the two hypotheses of
Lemma~\ref{corner26:universal-third-injection}.
The actual fifth cohomology is
$S=T_3\oplus2T_7$ by
Theorem~\ref{c426:actual-fifth-cohomology}; thus
Lemma~\ref{c426:fifth-step-l5-transport} gives
$\dim_k\operatorname{Hom}(N_{4,5}[4],L_5)=2$.
Stable Serre duality now gives
$\dim_k\operatorname{Hom}(L_5,N_{4,5}[3])=2$.
The fourth cohomology vanishes, so the shifted third triangle is
\[
 N_{4,5}[3]\longrightarrow N_{4,3}[1]
       \longrightarrow H_3[2]\longrightarrow N_{4,5}[4].
\]
One has $\operatorname{Hom}(L_5,H_3[1])=0$ because the first
Green projective head has neither label $1$ nor label $3$,
and the relative source is orthogonal to these labels in all
shifts. The injection just proved therefore identifies
$\operatorname{Hom}(L_5,N_{4,3}[1])$ with
$\operatorname{Hom}(L_5,N_{4,5}[3])$.

For any module $W$ with factors $k,T_3$, the same Green heads
and stable Serre duality give
\[
             \operatorname{Hom}(L_5,W[n])=0
                    \qquad(-1\le n\le1).
\]
For degree minus one use that the actual socle of $G$ is
$T_6\oplus T_{10}$; the relative term remains zero.
The last two canonical triangles, whose cohomology has only
these factors, therefore transport the value to
$\operatorname{Hom}(L_5,Q_4[-1])$.
Finally $C_4\cong Q_4$ and stable Serre duality identifies this
space with the dual of $\operatorname{Hom}(C_4,L_5)$.
\end{proof}

The two inputs are a Tate Ext vanishing for $K_{46}$ and a single
nonzero Yoneda coefficient with the simple target $T_7$.
The argument preserves the actual third connecting class through
its injective-envelope sequences. It does not require the
multiplicities of $H_3$ or a presentation of the third outgoing quotient.

% END sections/c426_l5_actual.tex

% BEGIN sections/c426_one_sided.tex
\subsection{Recognition of the fourth image from one socle multiplicity}
\label{corner26:paired-one-sided-section}

Retain the right-module algebra $D$ with idempotents $e,f$,
the quadratic field $K$, and $N_f=\Omega_D^2S_f$,
$N_e=\Omega_D^2S_e$. All syzygies and cosyzygies use minimal
projective covers and injective envelopes. We use intermediate
extension only for ordinary modules with the stated head and socle
support; no restriction functor on singularity categories is asserted.

\begin{lem}\label{corner26:transported-betti}
Let $W$ be a projective-free indecomposable nonsimple $D$-module
whose head and socle are supported on $e$. Write
\[
 \operatorname{top}W=S_e^{\oplus h},\qquad
 \operatorname{soc}W=S_e^{\oplus s},\qquad r=\dim_kWf.
\]
Then
\[
 \dim_kW=2(h+s)+r,
\]
and, with $b_i=\dim_k\operatorname{Ext}_D^i(W,S_f)$,
\begin{equation}\label{corner26:betti-difference}
 b_2-b_1=2(r-s).
\end{equation}
The multiplicities of $S_e,S_f$ in the socle of $\Omega_D^2W$
are respectively
\begin{equation}\label{corner26:second-socle}
                  h-s+r,\qquad b_1.
\end{equation}
\end{lem}

\begin{proof}
Put $A=eDe$, $E=We$, and $F=Wf$. In this proof write
$s_D=u^2$, $p_D=xyx$, $q_D=yxy$, and $r_D=(yx)^2$ for the
path elements, to distinguish them from the integer parameters.
The normal form gives
\[
 \operatorname{rad}A=Ku\oplus(K\otimes_kK)w\oplus Ks_D,
 \qquad(\operatorname{rad}A)^2=Ks_D.
\]
Projective-freeness implies
$W\operatorname{soc}D=0$, hence $E(\operatorname{rad}A)^2=0$.
The head and socle support give $W=c_e(E)$, and ordinary full
faithfulness implies that $E$ is indecomposable. It is nonsimple,
since $c_e$ takes the simple $A$-module to $S_e$.
For an indecomposable nonsimple module annihilated by the square
of the radical, its radical equals its socle: any complement of
the radical inside the socle would split off as a simple summand.

Let $\mathsf U,\mathsf X,\mathsf Y$ be right multiplication by
$u,x,y$, respectively. Then $\mathsf X:E\to F$ is surjective
and $\mathsf Y:F\to E$ is injective. Consequently the $A$-head
and $A$-socle of $E$ agree with the $e$-parts of the $D$-head
and $D$-socle of $W$. If $S=\operatorname{soc}_A E$, then
\[
 \dim_kE=2(h+s),\qquad
 S=\mathsf U(E)+\mathsf Y(F)K,\qquad \dim_kS=2s.
\]
Moreover $Wp_D=0$: multiplication by $y$ sends $Wp_D$ to $Ws_D=0$,
and $\mathsf Y$ is injective. Define the nonnegative integer
\[
 \eta=2s-\dim_k\bigl(\mathsf U(E)+\mathsf Y(F)\delta\bigr).
\]

We compute the first two Ext dimensions from a short resolution,
rather than from a restriction of a stable object. The algebra has
an anti-involution fixing $u,\delta$ and interchanging $x,y$.
Let $W^\vee$ denote the resulting $k$-linear dual right module.
It fixes $S_f$ and gives
$\operatorname{Ext}_D^i(W,S_f)\cong
\operatorname{Ext}_D^i(S_f,W^\vee)$ as vector spaces.
The first four projectives in a resolution of $S_f$ are
\[
 R_e\oplus R_f^{\oplus2}
 \xrightarrow{\begin{pmatrix}-u\delta&x&\delta x\\q_D&0&0\end{pmatrix}}
 R_e\oplus R_f
 \xrightarrow{(u\ \delta x)}R_e
 \xrightarrow{y}R_f\longrightarrow S_f\longrightarrow0.
\]
The displayed third differential follows from the short presentation
of $N_f$. Directly, its image contains the ten-dimensional space
$(xD+\delta xD,0)$, the two independent vectors in $(-u\delta,q_D)K$,
and $(0,r_D)$. These thirteen independent vectors exhaust the kernel
of the preceding map.

After applying $\operatorname{Hom}_D(-,W^\vee)$, the first
cochain differential has rank $r$, because it is dual to the
surjection $\mathsf X$. The second has rank $2s-\eta$:
it is dual to the map with image
$\mathsf U(E)+\mathsf Y(F)\delta$.
In the third differential the $F^\vee$ input contributes zero,
because the anti-involution takes $q_D$ to $p_D$ and $Wp_D=0$.
Its kernel on the $E^\vee$ input is the annihilator of
\[
 \mathsf U(E)+\mathsf Y(F)+\mathsf Y(F)\delta=S,
\]
so the full kernel has dimension $2h+r$. Thus
\[
 b_1=2h-r+\eta,\qquad b_2=2h-2s+r+\eta,
\]
which proves \eqref{corner26:betti-difference}.

It remains to compute the $e$-multiplicity in the first syzygy
head. Let $M=\Omega_DW\subset R_e^{\oplus h}$. Exactness gives
\[
 \dim_kMe=10h-2(h+s)=8h-2s.
\]
On the $f$-part of the cover, the map kills $(Kp_D)^{\oplus h}$
and has rank $r$ on $(Kx)^{\oplus h}$. If $H_0\subset K^h$
is its kernel on the latter coefficient space, then
\[
 \dim_kH_0=2h-r,\qquad
 Mf=H_0x\oplus(Kp_D)^{\oplus h}.
\]
Since $Me$ lies in the radical of the cover, $(Me)u$ is contained
in $(Ks_D)^{\oplus h}$. Therefore
\[
 (MJ)e=(H_0w)K\oplus(Ks_D)^{\oplus h}.
\]
The tensor normal form makes the first summand have dimension
$2\dim_kH_0=4h-2r$, while the second has dimension $2h$.
The $e$-multiplicity in $\operatorname{top}M$ is consequently
$h-s+r$. Its $f$-multiplicity is $b_1$ by minimality.

Finally, $M$ is projective-free. Every map from an indecomposable
projective to $M$ kills its socle; otherwise the map would be
injective and would split off a projective summand of $M$.
The kernel of the minimal projective cover of $M$ therefore
contains the whole socle of that cover. Its socle is exactly the
socle of the cover, proving \eqref{corner26:second-socle}.
\end{proof}

\begin{thm}\label{corner26:one-socle-recognition}
Let $V$ be a projective-free right $D$-module satisfying
\[
 \begin{gathered}
 [V]=[S_e]\text{ in }K_0(\underline{\operatorname{mod}}\text{-}D),
 \qquad\underline{\operatorname{End}}_D(V)\cong K,\\
 \dim_k\operatorname{Hom}_D(V,S_f)
  =\dim_k\operatorname{Hom}_D(S_f,V)=2,\\
 \underline{\operatorname{Hom}}_D(V,N_f)
  =\underline{\operatorname{Hom}}_D(N_f,V)=0.
 \end{gathered}
\]
If
\[
                   \dim_k\operatorname{Hom}_D(S_e,V)=2,
\]
then $V\cong N_e=\Omega_D^2S_e$.
In particular $\dim_k\operatorname{Hom}_D(V,S_e)=4$ follows.
\end{thm}

\begin{proof}
Take the projective-free representative $W=\Omega_D^{-2}V$.
The stable endomorphism field implies that $W$ is indecomposable.
Transporting the two orthogonalities by $\Omega_D^{-2}$ gives
\[
 \underline{\operatorname{Hom}}_D(W,S_f)
 =\underline{\operatorname{Hom}}_D(S_f,W)=0.
\]
For a projective-free module, these Hom spaces involving a simple
are the ordinary Hom spaces. Thus the head and socle of $W$ are
supported on $e$.

If $W$ is simple, it is $S_e$, and minimal syzygy-cosyzygy
cancellation gives $V\cong N_e$. Suppose instead that $W$ is
nonsimple, and use $h,s,r,b_1,b_2$ from the lemma.
Since $V\cong\Omega_D^2W$, its $f$-socle multiplicity is $b_1$
and its $f$-head multiplicity is $b_2$. The two known values
therefore give $b_1=b_2=2$, hence $r=s$.
Its $e$-socle multiplicity is $h-s+r=h$. The assumed Hom
dimension is two, and $\operatorname{End}_D(S_e)=K$ has
$k$-dimension two; consequently $h=1$.

Multiplication by $x$ is a surjection from the two-dimensional
$e$-head coefficient space onto $Wf$, so $1\le r=s\le2$.
The dimension formula in the lemma now gives
\[
                       \dim_kW=2+3s\in\{5,8\}.
\]
On the other hand, two cosyzygies preserve the stable
Grothendieck class. Thus $[W]=[V]=[S_e]$.
The established stable class formula for $D$ gives
$\dim_kW\equiv2\pmod7$, which excludes both $5$ and $8$.
This contradiction proves that $W=S_e$.
The final Hom value follows from the known head of $N_e$.
\end{proof}

% END sections/c426_one_sided.tex

% BEGIN sections/c426_closure.tex
\subsection{Closure of the four fourth-image entries}
\label{c426:fourth-hom-closure}

\begin{cor}\label{c426:all-fourth-hom-values}
Retain the identified actual corner, the eight outside simple
matches, and the originally specified Rouquier stable functor.
For its actual stable tails and the fixed canonical fourth image,
\[
\begin{aligned}
 \bigl(\dim_k\operatorname{Hom}(L_4,C_4),
       \dim_k\operatorname{Hom}(C_4,L_4)\bigr)&=(4,2),\\
 \bigl(\dim_k\operatorname{Hom}(L_5,C_4),
       \dim_k\operatorname{Hom}(C_4,L_5)\bigr)&=(2,2).
\end{aligned}
\]
The Hom spaces are taken in $D_{\mathrm{sg}}(B)$.
Consequently all eight actual stable-Hom values in the structural
recognition criterion have mathematical proofs from the retained
inputs. The actual corner modules are
\[
                         V_4\cong N_e,\qquad V_5\cong N_f.
\]
\end{cor}
\begin{proof}
Proposition~\ref{held-short:stable-hom} gives the two reverse
values and identifies $V_4,V_5$. Their heads in
Proposition~\ref{corner:syzygies} give the forward values
through Proposition~\ref{limits:simple-hom-interface}.
\end{proof}

For reference, with rows indexed by $L_4,L_5$ and columns by
$C_4,C_5$, the complete pair of Hom tables is
\[
 \bigl(\dim_k\operatorname{Hom}(L_i,C_j)\bigr)_{i,j=4,5}
       =\begin{pmatrix}4&2\\2&1\end{pmatrix},\qquad
 \bigl(\dim_k\operatorname{Hom}(C_j,L_i)\bigr)_{i,j=4,5}
       =\begin{pmatrix}2&2\\2&0\end{pmatrix}.
\]

Combined with the actual corner calculation of
Proposition~\ref{corner:actual-local-source}, this gives the
identifications required for the prescribed perverse lift.
The outside matches are those of Proposition~\ref{local:eight-matches}.
The prescribed group-side tails use Corollary~\ref{green:actual-identification},
Lemma~\ref{opposite:actual-cyclic-line}, and
Theorem~\ref{cyclic24:actual-recognition}.
% END sections/c426_closure.tex

\section{The prescribed perverse lift}\label{sec:standard-lift}

\begin{thm}
\label{lift:standard-perverse}
\label{lift:standard}
There exists a standard derived equivalence
\[
 \mathcal E:D^b(A)\xrightarrow{\sim}D^b(B)
\]
whose induced stable functor is naturally isomorphic to the specified
$\overline L$.  It can be chosen perverse with perversity
\[
 \pi=(0,7,0,11,12,5,3,12,11,4)
\]
on the original ordered filtration
\[
 \{1,3\},\ 7,\ 10,\ 6,\ 2,\ 9,\ 8,\ 4,\ 5.
\]
The outside comparisons use Section~\ref{app:certificates}.
For labels $4,5$ the stable-tail recognition is carried out in
Sections~\ref{sec:direct-identification}--\ref{sec:actual-fourth-image}.
\end{thm}

\begin{proof}
Apply Proposition~\ref{general:corner-lift} for $I=\{4,5\}$ and
$d=2$, using the outside matches of
Proposition~\ref{local:eight-matches} and the two corner
identifications of Proposition~\ref{held-short:stable-hom}.
The two inverse steps subtract two from entries $4,5$ of $\pi^+$
on the stated filtration, by composition of perverse equivalences
\cite[\S3.1.1]{CR2013}. The final Morita equivalence transports
the labelled filtration and yields the comparison of stable functors.
\end{proof}

% BEGIN sections/splendid_integral.tex
% Requires: amsmath, amssymb (or amsfonts), and the proof environment.
% The main file defines lem, prp, thm, cor, and rmk.
% External cross-reference: lift:standard.
% Bibliography keys: Marcus2005, HuXi2018, CR2013, Rouquier2001,
% Rickard1996, HLZ2024, Rickard1991, Eisele2012, Sannella2018.
% No additional macros are defined or required.  Local labels have prefix sr:.

\section{Splendid completion and integral lifting}
\label{sr:section}
\label{sec:splendid}

In this section we complete the standard equivalence of
\ref{lift:standard} to a splendid Rickard equivalence and obtain an
integral equivalence over every complete discrete valuation ring of
mixed characteristic $(0,5)$.
We use a relative completion argument over a field whose relevant
semisimple quotient algebras are separable. This allows the construction
to be carried out over $\mathbf F_5$.

All complexes are cochain complexes. For a finite-dimensional symmetric
$k$-algebra $A$, write
\[
 A\text{-}\underline{\mathrm{mod}}
       =D^b(A\text{-}\mathrm{mod})/K^b(A\text{-}\mathrm{proj}).
\]
We identify this category with the usual stable module category.
For symmetric algebras $A,B$, put $R=A\otimes_k B^{\mathrm{op}}$ and
\[
 \mathcal Q(A,B)=
 K^b(R\text{-}\mathrm{mod})/K^b(R\text{-}\mathrm{proj}).
\]
The dual of a bounded bimodule complex is denoted by
$C^{\vee}=\operatorname{Hom}_k(C,k)$, with the usual grading and
differential. We write $\simeq$ for homotopy equivalence.

A bounded $(A,B)$-bimodule complex $C$, projective on both sides in
each degree, will be said to induce a strong stable equivalence if
\[
 C\otimes_B C^{\vee}\simeq A\oplus Q_A,
 \qquad
 C^{\vee}\otimes_A C\simeq B\oplus Q_B,
\]
where $Q_A,Q_B$ are bounded complexes of projective bimodules.
This is the bimodule form of stable equivalence used in
\cite[\S3.1]{Marcus2005} and \cite[\S2.1.2]{CR2013}.

\subsection{Relative completion over a separable field}

The following proposition is the ungraded completion argument of
\cite[Proposition~3.2]{Marcus2005}, with the simple-module criterion
replaced by its separable version in \cite[Proposition~3.3]{HuXi2018}.
We include the proof in order to keep track of the bimodule comparison
with the prescribed stable complex.

\begin{prp}
\label{sr:completion}
Let $A,B$ be finite-dimensional symmetric $k$-algebras without nonzero
semisimple direct factors. Suppose that $A/J(A)$ and $B/J(B)$ are
separable over $k$.
Let $C,D$ be bounded $(A,B)$-bimodule complexes, projective on both
sides in each degree, such that:
\begin{enumerate}
 \item $C$ induces a strong stable equivalence;
 \item $D\otimes_B^{\mathbf L}-$ is a standard derived equivalence;
 \item for every simple $B$-module $S$, the objects
       $C\otimes_B S$ and $D\otimes_B S$ are isomorphic in
       $A\text{-}\underline{\mathrm{mod}}$.
\end{enumerate}
Then there is a bounded $(A,B)$-bimodule complex $X$ satisfying the
following properties:
\begin{enumerate}
 \item $X$ is a Rickard complex;
 \item for every $i$, there is an isomorphism of bimodules
       $X^i\cong C^i\oplus P^i$, where $P^i$ is projective over $R$;
 \item $X\cong C$ in $\mathcal Q(A,B)$;
 \item there is a Morita self-equivalence bimodule $J_0$ of $B$ which
       fixes the isomorphism class of every simple $B$-module and for which
       \[
       X\cong D\otimes_B J_0
       \quad\text{in }D^b(R\text{-}\mathrm{mod}).
       \]
       In particular,
       $X\otimes_B S\cong D\otimes_B S$ in
       $D^b(A\text{-}\mathrm{mod})$ for every simple $B$-module $S$.
\end{enumerate}
The separability assumptions hold, in particular, when $k$ is perfect.
\end{prp}

\begin{proof}
The algebra $R$ is symmetric. In particular, finitely generated
projective $R$-modules are injective.
Choose bounded above projective $R$-resolutions of $C$ and $D$ and
truncate them in the same sufficiently small degree $-n$. We obtain
quasi-isomorphisms
\[
 T=\bigl(0\longrightarrow M\longrightarrow T^{-n+1}
       \longrightarrow T^{-n+2}\longrightarrow\cdots\bigr)
       \xrightarrow{\phi} C
\]
and
\[
 Y=\bigl(0\longrightarrow N\longrightarrow Y^{-n+1}
       \longrightarrow Y^{-n+2}\longrightarrow\cdots\bigr)
       \xrightarrow{\psi} D,
\]
where $M,N$ are in degree $-n$ and all other terms are projective
$R$-modules. We choose $-n$ below the supports of both $C$ and $D$.
The two leftmost differentials are then injective.
Since $C$ and $D$ are bounded complexes of projectives on each side,
the sufficiently low tails of their resolutions split after restriction
to $A$ or to $B^{\mathrm{op}}$.
Thus $M$ and $N$ are projective on both sides.

If $M$ has a projective $R$-summand, its injection into $T^{-n+1}$
splits because this summand is injective. We may remove the resulting
contractible two-term summand from $T$.
The same argument applies to $N$ and $Y$.
We may therefore suppose that neither $M$ nor $N$ has a nonzero
projective $R$-summand.

In the singularity category of $R$, the complexes $C$ and $D$ are
represented by $M[n]$ and $N[n]$, respectively.
The tensor products used here are taken between complexes that are
perfect on each side. Tensoring a projective bimodule complex with
such a complex again gives a projective bimodule complex on the
appropriate pair of outer algebras. Hence these tensor products
descend to the relevant quotients by perfect bimodule complexes.
Using the strong stable identities for $C$ and the derived inverse
identities for $D$, we obtain stable bimodule isomorphisms
\[
 M\otimes_B M^{\vee}\cong A,
 \qquad M^{\vee}\otimes_A M\cong B,
\]
and the analogous isomorphisms for $N$.
Neither $A$ nor $B$ has a nonzero projective bimodule summand, since
they have no semisimple direct factor.
Krull--Schmidt cancellation therefore gives actual bimodule
decompositions
\[
 M\otimes_B M^{\vee}\cong A\oplus Q,
 \qquad M^{\vee}\otimes_A M\cong B\oplus Q',
\]
with $Q,Q'$ projective, and similarly for $N$.
Thus $M$ and $N$ induce stable equivalences of Morita type, with
inverses given by their duals.
The common shift $[n]$ cancels in assumption (3), yielding
\[
 M\otimes_B S\cong N\otimes_B S
       \quad\text{in }A\text{-}\underline{\mathrm{mod}}
\]
for every simple $B$-module $S$.

Set
\[
 J=N^{\vee}\otimes_A M.
\]
This bimodule induces a stable self-equivalence of Morita type of $B$
and satisfies
\[
 J\otimes_B S\cong S
       \quad\text{in }B\text{-}\underline{\mathrm{mod}}
\]
for every simple $B$-module $S$.
Remove all projective bimodule summands from $J$ and its dual, and
denote the remaining bimodule by $J_0$ and its dual.
The resulting pair still induces a stable equivalence of Morita type.
Lemma~\ref{prelim:reduced-simple-images} and Krull--Schmidt give
$J_0\otimes_B S\cong S$ as modules. The simple-image criterion of
Hu--Xi \cite[Proposition~3.3]{HuXi2018} makes $J_0$ a Morita
self-equivalence bimodule.

We next identify the two tails as actual bimodules.
The stable equivalence identity
$N\otimes_B N^{\vee}\cong A\oplus(\text{projective})$ gives
\[
 N\otimes_B J_0\cong M
       \quad\text{in }R\text{-}\underline{\mathrm{mod}}.
\]
Tensoring on the right with $J_0$ is a Morita self-equivalence of
$R$-module categories. It preserves projective modules and modules
having no projective direct summand.
Both $N\otimes_B J_0$ and $M$ have no projective $R$-summands;
Krull--Schmidt cancellation therefore yields an actual bimodule
isomorphism $N\otimes_B J_0\cong M$.
Using this identification in $Y\otimes_B J_0$, we obtain
\[
 L=\bigl(0\longrightarrow M\longrightarrow L^{-n+1}
       \longrightarrow L^{-n+2}\longrightarrow\cdots\bigr),
 \qquad
 L\cong D\otimes_B J_0
       \quad\text{in }D^b(R\text{-}\mathrm{mod}),
\]
whose terms other than $M$ are projective over $R$.

Let $\widetilde T=T^{>-n}$ and $\widetilde L=L^{>-n}$ be the brutal
truncations obtained by deleting their degree $-n$ terms.
They are bounded projective $R$-complexes.
Writing $\iota:\widetilde T\longrightarrow T$ for the inclusion, put
\[
 K=\operatorname{Cone}(\phi\iota:\widetilde T\longrightarrow C).
\]
The truncation triangle and $\phi$ give a quasi-isomorphism
\[
 \chi:M[n]\longrightarrow K.
\]
One may obtain this chain map directly from the leftmost differential
of $T$, since $C^{-n}=0$.
The truncation triangle for $L$ is
\[
 \widetilde L\longrightarrow L\longrightarrow M[n]
       \xrightarrow{\delta}\widetilde L[1].
\]
Since $R$ is symmetric, $\widetilde L$ is a bounded complex of
injectives. Thus the derived morphism
$\delta[-1]\chi[-1]^{-1}$ has a chain map representative
\[
 \rho:K[-1]\longrightarrow\widetilde L.
\]
Define $X=\operatorname{Cone}(\rho)$.
The two triangles show that $X\cong L$ in
$D^b(R\text{-}\mathrm{mod})$.
In each degree,
\begin{equation}
\label{sr:graded-terms}
 X^i\cong C^i\oplus\widetilde T^{i+1}\oplus\widetilde L^i.
\end{equation}
This proves (2). The decomposition is a decomposition of graded
bimodules; the cone differentials may join the displayed summands.
In $\mathcal Q(A,B)$, both $\widetilde T$ and $\widetilde L$ vanish.
The cone triangles therefore give
\begin{equation}
\label{sr:bimodule-comparison}
 C\cong K\cong X\quad\text{in }\mathcal Q(A,B).
\end{equation}
This proves (3), while $X\cong L\cong D\otimes_B J_0$ proves (4).

It remains to verify the Rickard homotopy identities.
Among bounded bimodule complexes which are termwise projective on
both sides, bounded complexes of projective bimodules form a tensor
ideal. Indeed, if $P$ is a projective $(A,B)$-bimodule and $Z$ is
projective on its right-hand side, then $P\otimes_B Z$ is a direct
summand of a finite direct sum of copies of $A\otimes_k Z$, and is
therefore a projective bimodule. The assertion on the other side is
similar. Duality preserves this ideal, so the tensor--Hom
adjunctions descend to the corresponding homotopy quotients.

The strong stable identities make $C$ invertible in these quotients.
Hence its adjunction counits are isomorphisms there.
By \eqref{sr:bimodule-comparison}, the same holds for the counits
\[
 \varepsilon_A:X\otimes_B X^{\vee}\longrightarrow A,
 \qquad
 \varepsilon_B:X^{\vee}\otimes_A X\longrightarrow B.
\]
The subcategory of bounded projective bimodule complexes is thick:
it is triangulated and idempotent complete.
Thus the two counit cones are homotopy equivalent to bounded
complexes of projective bimodules.
On the other hand, $X\cong D\otimes_B J_0$ induces a derived
equivalence. By symmetry, $X^{\vee}$ is its derived inverse, so both
counit cones are acyclic. A bounded acyclic complex of projectives
is contractible. Consequently both counits are homotopy equivalences,
which proves (1).
\end{proof}

\begin{cor}
\label{sr:splendid-completion}
Under the assumptions of Proposition~\ref{sr:completion}, suppose
that $A,B$ are blocks of finite group algebras with a common defect
group $P$, and that every term of $C$ is a relatively
$\Delta P$-projective $p$-permutation bimodule.
Then $X$ is a splendid Rickard complex.
Moreover, the stable functors induced by $X$ and $C$ are naturally
isomorphic.
\end{cor}

\begin{proof}
A projective $R$-module is a projective module for the corresponding
direct product of groups. It is therefore a direct summand of a
regular permutation module and is relatively $\Delta1$-projective.
Equation~\eqref{sr:graded-terms} shows that every term of $X$
satisfies the splendid condition. Proposition~\ref{sr:completion}
provides the Rickard identities.

For the assertion about functors, use the actual bimodule cone
triangles
\[
 \widetilde T\longrightarrow C\longrightarrow K
       \longrightarrow\widetilde T[1],
 \qquad
 K[-1]\longrightarrow\widetilde L\longrightarrow X
       \longrightarrow K.
\]
Tensor these triangles with any bounded complex $V$ of $B$-modules.
Since $\widetilde T$ and $\widetilde L$ consist of projective
bimodules, both $\widetilde T\otimes_B V$ and
$\widetilde L\otimes_B V$ are bounded complexes of projective
$A$-modules. They vanish in $A\text{-}\underline{\mathrm{mod}}$.
The two triangles hence give stable isomorphisms
\[
 C\otimes_B V\longrightarrow K\otimes_B V
       \longleftarrow X\otimes_B V.
\]
They are induced by fixed bimodule chain maps and are natural in $V$.
This gives the required natural isomorphism of stable functors.
\end{proof}

\begin{rmk}
\label{sr:morita-correction}
The conclusion $J_0\otimes_B S\cong S$ in
Proposition~\ref{sr:completion} concerns the isomorphism classes of
simple objects. It does not identify the Morita functor
$J_0\otimes_B-$ with the identity functor, either on the module
category or on its stable category.
The preservation of the prescribed stable functor follows instead
from the bimodule cone comparison in
Corollary~\ref{sr:splendid-completion}.
At the same time, the isomorphism
$X\cong D\otimes_B J_0$ shows that each prescribed simple image is
unchanged in the derived category. In particular, any given
perverse-equivalence data for $D$ are also valid for $X$.
\end{rmk}

\begin{rmk}
\label{sr:brauer-local}
The construction also preserves the nontrivial local Brauer
complexes. Under the assumptions of
Corollary~\ref{sr:splendid-completion}, let $1\neq Q\leq P$.
The terms added in \eqref{sr:graded-terms} are projective group
bimodules, so their Brauer quotients at $\Delta Q$ vanish.
Moreover, the differential block on the displayed summand $C^i$
is the original differential of $C$: this follows directly from
the two cone constructions. Applying the Brauer functor therefore
gives an isomorphism of complexes
\[
 \operatorname{Br}_{\Delta Q}(X)
       \cong\operatorname{Br}_{\Delta Q}(C).
\]
Thus any already established local perverse data for these Brauer
complexes are retained.
This local assertion is separate from preservation of the global
perversity on simple modules. The notion of a perverse splendid
equivalence in \cite[Definition~3.1]{CR2013} also imposes the
corresponding local perverse conditions; those conditions cannot be
inferred from the global perversity vector alone.
\end{rmk}

\subsection{The Rouquier complex over the prime field}

Put
\[
 k_0=\mathbf F_5,\qquad G=\mathrm{He},\qquad
 P\in\operatorname{Syl}_5(G),\qquad H=N_G(P).
\]
Thus $P\cong C_5\times C_5$.
Let $b_G,b_H$ be the principal block idempotents and set
\[
 A_0=k_0Gb_G,
 \qquad B_0=k_0Hb_H.
\]
Let $C_0$ be the prescribed Rouquier $(B_0,A_0)$-bimodule complex
used in the standard lifting result~\ref{lift:standard}.

\begin{prp}
\label{sr:rouquier-prime-field}
The complex $C_0$ is defined over $k_0$, is termwise splendid, and
induces a strong stable equivalence between $A_0$ and $B_0$.
\end{prp}

\begin{proof}
We use the construction in \cite[Theorem~6.3]{Rouquier2001}, in the
prime-field form recalled in \cite[\S3.3.1]{CR2013}.
For each subgroup $Q$ of order $5$ in $P$, that construction chooses
the local bimodule and the required restriction of its projective
cover over $\mathbf F_5$. With the local complement groups of that
construction, put
\[
 N_{\Delta,Q}=
 \bigl(\overline C_H(Q)\times
             \overline C_G(Q)^{\mathrm{op}}\bigr)
             \Delta\overline N_H(Q).
\]
In this notation, the
local map
\[
 U_Q\longrightarrow M_Q
\]
is a map of $k_0N_{\Delta,Q}$-modules. Adding the identity map on
the projective complement gives a projective
$k_0N_{\Delta,Q}$-module $T_Q$ and the local map used to define the
global differential. The extensions, inductions, inflations and
adjunction maps in this construction are all defined over $k_0$.
These are the local maps specifying $C_0$.

For the Held group, the relevant local complements are
\[
 \overline C_G(Q)\cong A_5,
 \qquad \overline C_H(Q)\cong D_{10}.
\]
Sannella's construction over $\mathbf F_5$ identifies the natural
local bimodule $M_Q$ as a $35$-dimensional module, with no additional
projective complement $P_Q$, and gives
\[
 U_Q=T_Q=P(1_2\otimes3_1),\qquad \dim_{k_0}T_Q=50;
\]
here $P(-)$ denotes the indicated local projective cover
\cite[\S\S4.2.2--4.2.6]{Sannella2018}.
The identification in \cite[\S4.2.6]{Sannella2018} with the
construction of \cite[\S3.1.5]{Sannella2018} uses the natural
local bimodule, the specified partial projective cover and its
normalizer extension. It therefore identifies these local modules
and maps with those of the prescribed stable complex $C_0$.

For completeness, put
$\mathcal N_Q=N_{H\times G^{\mathrm{op}}}(\Delta Q)$.
Induce $T_Q$ to $\mathcal N_Q/\Delta Q$ and inflate to
$\mathcal N_Q$; denote the result by $V_Q$.
The prescribed complex has the form
\[
 C_0=\left[
 \bigoplus_{[Q]}b_H
       \operatorname{Ind}_{\mathcal N_Q}^{H\times G^{\mathrm{op}}}(V_Q)
       b_G
 \xrightarrow{\ d\ } b_Hk_0G b_G
 \right],
\]
in degrees $-1,0$, where $[Q]$ runs through $H$-conjugacy classes of
subgroups of order $5$ in $P$. The map $d$ is obtained from the
specified local maps by adjunction.

Since $T_Q$ is projective, its induction to
$\mathcal N_Q/\Delta Q$ is projective. Consequently,
\[
 V_Q\mid k_0[\mathcal N_Q/\Delta Q]^{\oplus m_Q}
\]
for some $m_Q$. After induction and block projection, the corresponding
degree $-1$ term is a direct summand of a finite direct sum of
permutation bimodules induced from $\Delta Q$.

The natural $(k_0H,k_0G)$-bimodule $k_0G$ is the permutation module
induced from $\Delta H$. Since $P$ is a Sylow subgroup of $H$,
$[H:P]$ is invertible in $k_0$. Thus the trivial
$k_0\Delta H$-module is a direct summand of
$\operatorname{Ind}_{\Delta P}^{\Delta H}k_0$.
It follows that $b_Hk_0G b_G$ is a direct summand of a finite direct
sum of permutation bimodules induced from $\Delta P$.
This proves the termwise splendid condition. These terms are also
projective on each side.

The stable equivalence asserted in
\cite[Theorem~6.3]{Rouquier2001} is the bimodule stable equivalence
of \cite[\S2.1.2]{CR2013}. With the symmetric forms of the blocks,
it gives homotopy equivalences
\[
 C_0\otimes_{A_0}C_0^{\vee}\simeq B_0\oplus Q_B,
 \qquad
 C_0^{\vee}\otimes_{B_0}C_0\simeq A_0\oplus Q_A,
\]
where $Q_A,Q_B$ are bounded complexes of projective bimodules.
These are the required strong stable identities.
\end{proof}

\begin{thm}
\label{sr:held-prime-field}
There is a splendid Rickard $(B_0,A_0)$-bimodule complex $X_0$ such
that
\[
 X_0\cong C_0\quad\text{in }\mathcal Q(B_0,A_0).
\]
The stable equivalence induced by $X_0$ is naturally isomorphic to
the prescribed Rouquier stable equivalence.
If $E_0$ denotes the standard equivalence constructed in
\ref{lift:standard}, then, for every simple $A_0$-module $S$,
\[
 X_0\otimes_{A_0}S\cong E_0(S)
       \quad\text{in }D^b(B_0\text{-}\mathrm{mod}).
\]
\end{thm}

\begin{proof}
Choose a bounded $(B_0,A_0)$-bimodule complex $D_0$, termwise
projective on both sides, representing $E_0$.
The standard lifting result~\ref{lift:standard} gives a natural
isomorphism between the stable functor induced by $D_0$ and that
induced by $C_0$. In particular,
\[
 \underline{D_0\otimes_{A_0}S}
       \cong\underline{C_0\otimes_{A_0}S}
\]
for every simple $A_0$-module $S$.
Both blocks have positive defect and hence have no semisimple
direct factor. Since $k_0$ is perfect, their semisimple quotients
are separable over $k_0$.
Apply Proposition~\ref{sr:completion} with
$(A,B)=(B_0,A_0)$ and use
Proposition~\ref{sr:rouquier-prime-field} and
Corollary~\ref{sr:splendid-completion}.
This gives $X_0$, the bimodule quotient isomorphism, and the natural
isomorphism of the entire stable functors.
The simple-image assertion follows from the source-side Morita
correction in Proposition~\ref{sr:completion}(4).
\end{proof}

\begin{rmk}
\label{sr:absolute-simple-images}
Theorem~\ref{sr:held-prime-field} is proved over $\mathbf F_5$ itself.
The possible endomorphism field $\mathbf F_{25}$ of a simple module
is allowed by the separability hypothesis in
Proposition~\ref{sr:completion}.
Thus all ten simple modules over $\mathbf F_5$ are treated before
any extension to a splitting field. Their prescribed derived images,
and hence the associated filtration and perversity, are preserved.

The comparison also preserves the individual absolute simple
branches after extension to a splitting field.
Indeed, in this application both $D_0$ and $X_0$ induce stable
functors naturally isomorphic to that of $C_0$.
The bimodule comparison
$X_0\cong D_0\otimes_{A_0}J_0$ therefore implies that
$J_0\otimes_{A_0}-$ is naturally isomorphic to the identity on the
stable category. For a simple $A_0$-module $S$, both
$J_0\otimes_{A_0}S$ and $S$ are nonprojective simple modules.
No nonzero map between them factors through a projective module.
The component of this stable natural isomorphism is consequently an
actual module isomorphism, and its naturality with respect to
$\operatorname{End}_{A_0}(S)$ holds in the module category.

Let $k'/\mathbf F_5$ be a splitting extension.
For a simple module with endomorphism field $\mathbf F_{25}$, the
two primitive idempotents of
\[
 k'\otimes_{\mathbf F_5}\mathbf F_{25}\cong k'\times k'
\]
cut out the two absolute simple branches. The preceding
endomorphism-compatible isomorphism restricts to each branch.
Thus $k'\otimes X_0$ and $k'\otimes D_0$ have the same derived
image of every absolute simple module, with its specified label.
In the Held block the four splitting pairs have dimensions
\[
 102=51+51,\quad1850=925+925,\quad
 306=153+153,\quad6394=3197+3197
\]
\cite[\S\S4.2.2--4.2.3]{Sannella2018}.
All fourteen absolute simple images are therefore retained; the two
members of each pair inherit the same filtration stratum and
perversity.
\end{rmk}

\subsection{Lifting to complete discrete valuation rings}

We recall the form of splendid lifting needed here.

\begin{lem}
\label{sr:integral-lifting}
Let $(K,\mathcal O,k)$ be a $p$-modular system, where $\mathcal O$
is a complete discrete valuation ring of mixed characteristic
$(0,p)$. Let $e\in\mathcal OG$ and $f\in\mathcal OH$ be block
idempotents, with reductions $\bar e,\bar f$.
Every splendid Rickard complex $X_k$ between $kG\bar e$ and
$kH\bar f$ has a splendid Rickard lift $X_{\mathcal O}$ between
$\mathcal OGe$ and $\mathcal OHf$ satisfying
\[
 k\otimes_{\mathcal O}X_{\mathcal O}\cong X_k
\]
as bimodule complexes. No splitting hypothesis on $\mathcal O$
or $k$ is required. For principal blocks, the lift of a fixed
$X_k$ is unique up to isomorphism of complexes.
\end{lem}

\begin{proof}
The lifting theorem is \cite[Theorem~5.2]{Rickard1996}; the existence
and uniqueness assertion for principal blocks is also stated in
\cite[Theorem~3.5]{CR2013}.
The version for arbitrary block idempotents is stated in
\cite[Theorem~2.1]{HLZ2024}, where it is also observed that the
lifting argument does not use a sufficiently large coefficient ring.
\end{proof}

\begin{thm}
\label{sr:held-integral}
Let $\mathcal O$ be any complete discrete valuation ring of mixed
characteristic $(0,5)$, let $G=\mathrm{He}$, and let
$H=N_G(P)$ for $P\in\operatorname{Syl}_5(G)$.
Then the principal blocks of $\mathcal OG$ and $\mathcal OH$ are
splendidly Rickard equivalent.
If $k$ is the residue field of $\mathcal O$, the equivalence may be
chosen so that its reduction induces the scalar extension to $k$
of the prescribed Rouquier stable equivalence.
\end{thm}

\begin{proof}
Apply Lemma~\ref{sr:integral-lifting} to the complex $X_0$ of
Theorem~\ref{sr:held-prime-field}, with $\mathcal O=\mathbf Z_5$.
This gives a splendid Rickard complex $X_{\mathbf Z_5}$ between
the specified principal blocks.

The ring $\mathcal O$ has a natural continuous embedding
$\mathbf Z_5\hookrightarrow\mathcal O$ and is flat over
$\mathbf Z_5$. Define
\[
 X_{\mathcal O}=
       \mathcal O\otimes_{\mathbf Z_5}X_{\mathbf Z_5}.
\]
The principal block idempotents are defined over $\mathbf Z_5$ and
remain principal block idempotents after this extension of scalars.
The permutation summand decompositions and the relative diagonal
projectivity of the terms are preserved. So are the two Rickard
homotopy identities. Writing
\[
 A_{\mathcal O}=B_0(\mathcal OG),
 \qquad B_{\mathcal O}=B_0(\mathcal OH),
\]
we obtain
\[
 X_{\mathcal O}\otimes_{A_{\mathcal O}}X_{\mathcal O}^{\vee}
       \simeq B_{\mathcal O},
 \qquad
 X_{\mathcal O}^{\vee}\otimes_{B_{\mathcal O}}X_{\mathcal O}
       \simeq A_{\mathcal O},
\]
where $(-)^{\vee}=\operatorname{Hom}_{\mathcal O}(-,\mathcal O)$.
This proves the splendid Rickard equivalence.

Reduction modulo the maximal ideal of $\mathcal O$ gives
\[
 k\otimes_{\mathcal O}X_{\mathcal O}
       \cong k\otimes_{\mathbf F_5}X_0.
\]
The two bimodule cone triangles used in
Corollary~\ref{sr:splendid-completion} also extend to $k$.
Their projective bimodule terms remain projective, so they identify
the stable functor of this reduction with that of
$k\otimes_{\mathbf F_5}C_0$, naturally on all bounded complexes of
modules. This proves the last assertion. Together with
Theorem~\ref{sr:held-prime-field}, Remark~\ref{sr:absolute-simple-images}
and Theorem~\ref{lift:standard-perverse}, it proves
Theorem~\ref{main:principal-five}.
\end{proof}

% BEGIN sections/held3_descent.tex
% Requires: amsmath, amssymb (or amsfonts), and the proof environment.
% The theorem environments lem, prp, thm, and rmk must be defined by the main file.
% Bibliography keys: LL2021, KL2018, Craven2013, KKW2004, Rickard1996.
% All labels and cross-references in this file are local and have prefix h3:.

\section{The non-principal block in characteristic three}
\label{sec:held-nonprincipal-three}
\label{h3:section}

Let $G=\mathrm{He}$, and let $b$ be its unique $3$-block of defect $2$.
The defect groups of $b$ are isomorphic to $C_3\times C_3$.
Fix such a defect group $P$, put $H=N_G(P)$, and let $c$ be the Brauer
correspondent of $b$ in $H$.
Koshitani, Kunugi and Waki proved that, over a sufficiently large splitting
system, these blocks are splendidly Morita equivalent
\cite{KKW2004}; see also \cite[proof of Proposition~8.9]{Craven2013}.
We shall show that this equivalence can be defined over $\mathbf F_3$
and then over an arbitrary complete discrete valuation ring of mixed
characteristic $(0,3)$.

We regard a $(kG,kH)$-bimodule as a left $k(G\times H^{\mathrm{op}})$-module.
For a common subgroup $Q$ of $G$ and $H$, we write
\[
 \Delta Q=\{(u,u^{-1}):u\in Q\}
       \leq G\times H^{\mathrm{op}}.
\]
For a module $V$, let $\operatorname{add}(V)$ denote the full subcategory
consisting of direct summands of finite direct sums of copies of $V$.
A splendid Morita equivalence is a Morita equivalence induced by a
$p$-permutation bimodule which is relatively $\Delta P$-projective,
where $P$ is a common defect group. We also call such an equivalence
a Puig equivalence.

\subsection{Source algebras and Green correspondence}

We first record a consequence of the canonical embedding of the source
algebra of a Brauer correspondent. In the next lemma, $k$ is a perfect
splitting field of characteristic $p$ for all groups and subgroups under
consideration.

\begin{lem}
\label{h3:canonical-green}
Let $B=kGb$ be a block with defect group $P$, let $H=N_G(P)$, and let
$C=kHc$ be its Brauer correspondent. Suppose that $B$ and $C$ are Puig
equivalent. Then the Green correspondent of $B$, with respect to
\[
 (G\times G^{\mathrm{op}},\Delta P,G\times H^{\mathrm{op}}),
\]
induces a Puig equivalence between $B$ and $C$.
It is the unique indecomposable direct summand of $b\,kG\,c$ with
vertex $\Delta P$, up to conjugacy in $G\times H^{\mathrm{op}}$,
and it occurs with multiplicity one.
\end{lem}

\begin{proof}
Fix a maximal $B$-Brauer pair $(P,e)$.
By \cite[Proposition~2.4(i)(ii)]{LL2021}, we may choose a source
idempotent $j$ of $C$ and an idempotent $f$ such that
\[
 i=jf,\qquad A=iBi,\qquad L=jCj,
\]
where $i$ is a source idempotent of $B$, $f$ commutes with $L$, and
multiplication by $f$ induces an injective homomorphism of interior
$P$-algebras
\[
 \lambda:L\longrightarrow A,\qquad l\longmapsto lf.
\]
Moreover, this homomorphism is split as an $L$-$L$-bimodule homomorphism,
and
\[
 L=j\,kN_G(P)\,j=j\,kN_G(P,e)\,j.
\]
In particular, $L$ is a source algebra of the Brauer correspondent in
the full normalizer $N_G(P)$.

Since $B$ and $C$ are Puig equivalent, their source algebras are
isomorphic as interior defect group algebras. Thus
$\dim_k A=\dim_k L$, also when the identification of the defect groups
is changed by an automorphism of $P$.
It follows that the canonical embedding $\lambda$ is an isomorphism.
Consequently,
\[
 U=Bi\otimes_L jC,
\]
with the right $L$-action on $Bi$ induced by $\lambda$, is a Puig
Morita bimodule. In particular, $U$ is indecomposable, has trivial
source, and has vertex $\Delta P$.

We claim that $U$ is a direct summand of $b\,kG\,c$.
For $x\in Bi$ and $l\in L$, we have $xf=x$ and
\[
 x\lambda(l)=xlf=xl.
\]
Hence the right $L$-action on $Bi$ agrees with multiplication in $kG$.
Since $f$ commutes with $L$, right multiplication by $f$ is an idempotent
endomorphism of the $(B,L)$-bimodule $Bj$, with image $Bjf=Bi$.
It follows that
\[
 U\mid Bj\otimes_L jC.
\]
As $j$ is a full idempotent of $C$, multiplication gives isomorphisms
\[
 Bj\cong (Bc)\otimes_C Cj,
 \qquad Cj\otimes_L jC\cong C.
\]
Therefore
\[
 Bj\otimes_L jC\cong Bc=b\,kG\,c,
\]
which proves the claim.

The block bimodule $B$, considered as a
$k(G\times G^{\mathrm{op}})$-module, is indecomposable with vertex
$\Delta P$. Since
\[
 N_{G\times G^{\mathrm{op}}}(\Delta P)
       \leq G\times N_G(P)^{\mathrm{op}}
       =G\times H^{\mathrm{op}},
\]
its restriction to $G\times H^{\mathrm{op}}$ has a unique indecomposable
direct summand with vertex conjugate to $\Delta P$, and that summand
occurs with multiplicity one. The other summands have vertices not
conjugate to $\Delta P$ in $G\times H^{\mathrm{op}}$.
The summand $U$ has vertex $\Delta P$ and is therefore this Green
correspondent.
\end{proof}

\subsection{Descent to the prime field}

We return to $G=\mathrm{He}$ and its non-principal $3$-block $b$ of
defect $2$. Initially, we regard $b$ and $c$ as block idempotents over
$\overline{\mathbf F}_3$.

\begin{lem}
\label{h3:block-field}
We have $b\in\mathbf F_3G$ and $c\in\mathbf F_3H$.
Both idempotents remain primitive central idempotents after every
extension of $\mathbf F_3$.
\end{lem}

\begin{proof}
Let $\sigma$ be the Frobenius automorphism $\alpha\mapsto\alpha^3$ of
$\overline{\mathbf F}_3$. Its coefficientwise action on group algebras
commutes with the Brauer maps and hence preserves defects of blocks.
Since $b$ is the unique block of defect $2$, we have $\sigma(b)=b$.
Thus $b\in\mathbf F_3G$.

Brauer correspondence commutes with field automorphisms. Consequently,
$\sigma(c)$ is again the Brauer correspondent of $b$ in $N_G(P)$.
By uniqueness, $\sigma(c)=c$, and hence $c\in\mathbf F_3H$.

Both $b$ and $c$ are primitive over $\overline{\mathbf F}_3$.
It follows that the centers of their blocks over $\mathbf F_3$ are
local algebras with residue field $\mathbf F_3$.
After an arbitrary field extension, the extension of the radical is
nilpotent and its quotient is the extended field. Thus the centers
remain local, and the block idempotents remain primitive.
\end{proof}

Put
\[
 k_0=\mathbf F_3,
 \qquad A_0=k_0Gb,
 \qquad B_0=k_0Hc.
\]
Choose a finite extension $k'/k_0$ which splits the relevant groups and
over which the known Puig equivalence, together with its bimodule
inverse isomorphisms, is defined. Such an extension exists: the module
structures, the permutation summand decompositions and the inverse
isomorphisms over $\overline{\mathbf F}_3$ involve only finitely many
coefficients. We may then enlarge their finite field of definition to
a splitting field. Write $A'=k'Gb$ and $B'=k'Hc$.

\begin{prp}
\label{h3:prime-field}
Let $M_0$ be the Green correspondent of $A_0$ with respect to
\[
 (G\times G^{\mathrm{op}},\Delta P,G\times H^{\mathrm{op}}).
\]
Then $M_0$ induces a splendid Morita equivalence between $A_0$ and $B_0$.
In particular,
\[
 M_0\in\operatorname{add}
       \bigl(k_0[(G\times H^{\mathrm{op}})/\Delta P]\bigr),
\]
and there are bimodule isomorphisms
\[
 M_0\otimes_{B_0}M_0^{\vee}\cong A_0,
 \qquad
 M_0^{\vee}\otimes_{A_0}M_0\cong B_0,
 \qquad M_0^{\vee}=\operatorname{Hom}_{k_0}(M_0,k_0).
\]
\end{prp}

\begin{proof}
By Lemma~\ref{h3:block-field}, the block bimodule $A_0$ is absolutely
indecomposable. It has trivial source and vertex $\Delta P$.
The latter assertion can also be checked after finite scalar extension,
using \cite[Lemma~5.1]{KL2018}, which states that all indecomposable
summands obtained by such an extension have the same vertex as the
original indecomposable module.
Green correspondence preserves vertex-source pairs. Hence $M_0$ has
vertex $\Delta P$ and trivial source, and belongs to the stated
additive subcategory of permutation modules.

Let $M'$ be the corresponding Green correspondent of $A'$.
Every indecomposable direct summand of $k'\otimes_{k_0}M_0$ has vertex
$\Delta P$, by \cite[Lemma~5.1]{KL2018}.
On the other hand,
\[
 \operatorname{Res}_{G\times H^{\mathrm{op}}}^{G\times G^{\mathrm{op}}}A'
\]
has a unique indecomposable summand with vertex conjugate to
$\Delta P$, namely $M'$, and this summand occurs with multiplicity one.
Since $k'\otimes_{k_0}M_0$ is a nonzero direct summand of this
restriction, it follows that
\[
 k'\otimes_{k_0}M_0\cong M'.
\]
By the known Puig equivalence and Lemma~\ref{h3:canonical-green},
$M'$ induces a Morita equivalence between $A'$ and $B'$.

Since $M'c=M'$, faithful flatness gives $M_0c=M_0$.
Also $bM_0=M_0$, so $M_0$ is an $(A_0,B_0)$-bimodule.
The permutation module
$k_0[(G\times H^{\mathrm{op}})/\Delta P]$ is free on each side,
because $\Delta P$ intersects each group factor trivially.
Thus $M_0$ is projective as a left $A_0$-module and as a right
$B_0$-module.

Now \cite[Proposition~4.5(c)]{KL2018} implies that $M_0$ induces a
Morita equivalence. Explicitly, the symmetric forms of $A_0$ and
$B_0$ identify the two adjoints of tensoring with $M_0$ with tensoring
with $M_0^{\vee}$. The two counit maps become isomorphisms after
extension to $k'$, since $M'$ is a Morita bimodule. Faithful flatness
therefore shows that they are already isomorphisms over $k_0$.
These are the two displayed bimodule isomorphisms.
Together with the trivial source and the vertex $\Delta P$, this
proves that the equivalence is splendid.
\end{proof}

\subsection{Integral coefficients}

\begin{thm}
\label{h3:integral}
Let $\mathcal O$ be a complete discrete valuation ring of mixed
characteristic $(0,3)$, let $G=\mathrm{He}$, and let
$\mathcal OGb_{\mathcal O}$ be its non-principal block with defect
group $P\cong C_3\times C_3$.
Let $c_{\mathcal O}$ be its Brauer correspondent in $H=N_G(P)$.
Then $\mathcal OGb_{\mathcal O}$ and
$\mathcal OHc_{\mathcal O}$ are splendidly Morita equivalent.
In particular, they are splendidly Rickard equivalent.
\end{thm}

\begin{proof}
We first lift the bimodule of Proposition~\ref{h3:prime-field} to
$\Lambda=\mathbf Z_3$.
Let $b_\Lambda$ and $c_\Lambda$ be the unique central idempotents
lifting $b$ and $c$, respectively, and put
\[
 A_\Lambda=\Lambda Gb_\Lambda,
 \qquad B_\Lambda=\Lambda Hc_\Lambda,
 \qquad
 \Pi_\Lambda=\Lambda[(G\times H^{\mathrm{op}})/\Delta P].
\]
The module $M_0$ is the image of an idempotent endomorphism of
$\Pi_0^{\oplus n}$ for some $n$.
Homomorphisms between permutation lattices have bases indexed by the
appropriate orbits. Hence reduction modulo $3$ induces a surjective
algebra homomorphism
\[
 \operatorname{End}_{\Lambda(G\times H^{\mathrm{op}})}
       (\Pi_\Lambda^{\oplus n})
 \longrightarrow
 \operatorname{End}_{k_0(G\times H^{\mathrm{op}})}
       (\Pi_0^{\oplus n}),
\]
whose kernel is $3$ times the algebra on the left.
This algebra is finite over the complete ring $\Lambda$, so the
idempotent defining $M_0$ lifts. Its image is a lattice $M_\Lambda$
such that
\[
 k_0\otimes_\Lambda M_\Lambda\cong M_0,
 \qquad M_\Lambda\in\operatorname{add}(\Pi_\Lambda).
\]

The block projections commute with this lifted idempotent.
The complementary block summands of $M_\Lambda$ have zero reduction
and therefore vanish by Nakayama's lemma. Thus $M_\Lambda$ is an
$(A_\Lambda,B_\Lambda)$-bimodule.
It is projective on both sides, since $\Pi_\Lambda$ is free on both
sides.

Using the symmetric forms of the block algebras, consider the two
counit maps
\[
 M_\Lambda\otimes_{B_\Lambda}M_\Lambda^{\vee}
       \longrightarrow A_\Lambda,
 \qquad
 M_\Lambda^{\vee}\otimes_{A_\Lambda}M_\Lambda
       \longrightarrow B_\Lambda,
\]
where $M_\Lambda^{\vee}=\operatorname{Hom}_\Lambda(M_\Lambda,\Lambda)$.
All four modules are finite free over $\Lambda$; for the tensor
products, this follows from the one-sided projectivity of
$M_\Lambda$.
Reduction modulo $3$ gives the counit isomorphisms in
Proposition~\ref{h3:prime-field}. Hence both maps are isomorphisms:
their matrices reduce to invertible matrices and therefore have
unit determinants. We obtain a splendid Morita equivalence over
$\mathbf Z_3$. This is also the one-term case of the lifting
construction for splendid Rickard complexes
\cite[Theorem~5.2]{Rickard1996}.

There is a natural continuous embedding
$\mathbf Z_3\hookrightarrow\mathcal O$.
Moreover, $\mathcal O$ is torsion-free, and hence flat, over
$\mathbf Z_3$.
Set
\[
 M_{\mathcal O}=\mathcal O\otimes_{\mathbf Z_3}M_\Lambda.
\]
By Lemma~\ref{h3:block-field}, the images of $b$ and $c$ remain block
idempotents over the residue field of $\mathcal O$.
Uniqueness of central idempotent lifting identifies the scalar
extensions of $b_\Lambda,c_\Lambda$ with
$b_{\mathcal O},c_{\mathcal O}$.
The two inverse bimodule isomorphisms for $M_\Lambda$ extend to
$\mathcal O$, and the scalar extension of $M_\Lambda$ remains a
direct summand of a finite direct sum of
$\mathcal O[(G\times H^{\mathrm{op}})/\Delta P]$.
Thus $M_{\mathcal O}$ induces the required splendid Morita equivalence.
This proves the mixed-characteristic assertion of
Theorem~\ref{main:three}. In equal characteristic $3$, extend
the bimodule of Proposition~\ref{h3:prime-field} along
$\mathbf F_3\to\mathcal O$.
\end{proof}

% BEGIN sections/all_blocks.tex
% Requires: amsmath, amssymb (or amsfonts), and the proof environment.
% The main file defines lem, prp, thm, cor, and rmk.
% External cross-references: h3:block-field, h3:integral, sr:held-integral.
% Bibliography keys: AtlasHe, Aachen, Macgregor2022, Noeske,
% KKW2004, Rouquier1998, KL2018.
% No additional macros are defined or required.

\section{All abelian defect blocks of the Held group}
\label{sec:all-blocks}

We now combine the principal $5$-block equivalence with the remaining
abelian defect blocks of the Held group. We first give the complete
classification over splitting fields and then explain why this
classification controls blocks over an arbitrary residue field.
The resulting theorem holds over every complete discrete valuation
ring of mixed characteristic, without a splitting or perfectness
assumption on its residue field.

Throughout this section, $G=\mathrm{He}$.
If $b$ is a block idempotent of $\mathcal OG$ with defect group $D$,
write $b_D$ for its Brauer correspondent in
$\mathcal O N_G(D)$.
The coefficient ring is chosen separately for each prime $p$.
Thus $(K,\mathcal O,k)$ is a $p$-modular system with
$\mathcal O$ complete and of mixed characteristic $(0,p)$.

\subsection{The classification over splitting fields}

For the classification in this subsection, use a splitting modular
system for all relevant subgroups. The block numbers $B_1,B_2,\ldots$
are those of the decomposition tables in \cite{Aachen};
in particular, $B_1$ is the principal block.
Write $d(B)=\log_p|D|$ for the defect of a block $B$.

The order of the Held group is
\[
 |G|=4\,030\,387\,200=2^{10}3^3 5^2 7^3\cdot17.
\]
Its maximal subgroups include $5^2:4A_4$ and
$7^{1+2}:(3\times S_3)$; in particular, a Sylow $5$-subgroup is
$C_5\times C_5$, whereas a Sylow $7$-subgroup is nonabelian
\cite{AtlasHe}.

The complete decomposition matrices give the following block
distribution \cite{Aachen}. The indices are the block numbers in
the cited tables; all unlisted blocks have defect zero.
\begin{center}
\begin{tabular}{c|l|l|c}
 $p$ & Positive defects
     & Abelian positive-defect blocks & Defect zero \\
 \hline
 $2$ & $d(B_1)=10$, $d(B_2)=3$ & none & $2$ \\
 $3$ & $d(B_1)=3$, $d(B_2)=2$;
     & $B_2:C_3^2$; $B_3,B_4,B_5:C_3$ & $2$ \\
     & $d(B_3)=d(B_4)=d(B_5)=1$ & & \\
 $5$ & $d(B_1)=2$, $d(B_2)=1$
     & $B_1:C_5^2$; $B_2:C_5$ & $12$ \\
 $7$ & $d(B_1)=3$, $d(B_4)=1$ & $B_4:C_7$ & $5$ \\
 $17$ & $d(B_1)=1$ & $B_1:C_{17}$ & $23$
\end{tabular}
\end{center}
Thus the defect-zero block indices are $3,4$ for $p=2$;
$6,7$ for $p=3$; $3,\ldots,14$ for $p=5$;
$2,3,5,6,7$ for $p=7$; and $2,\ldots,24$ for $p=17$.

\begin{prp}
\label{all:classification}
Over a splitting field, the blocks of $G$ with noncyclic abelian
defect groups are precisely the nonprincipal $3$-block $B_2$, with
defect group $C_3\times C_3$, and the principal $5$-block $B_1$,
with defect group $C_5\times C_5$.
There is no block of $G$ with defect group $C_2^2$ or $C_2^3$, and
there is no $7$-block with a noncyclic abelian defect group.
\end{prp}

\begin{proof}
We first exclude the principal blocks for $p=2,3,7$.
If a Sylow $p$-subgroup $P$ of a finite group is abelian, then every
$p$-element $x$ can be conjugated into $P$, after which
$P\leq C_G(x)$. It follows that
$|C_G(x)|_p=|G|_p$ for every $p$-element $x$.
For the Held group, the conjugacy class data give
\cite{AtlasHe}
\[
\begin{array}{c|c|c|c}
 p & x & |C_G(x)|_p & |G|_p\\ \hline
 2 & 2A & (161\,280)_2=2^9 & 2^{10}\\
 3 & 3B & 504_3=3^2 & 3^3\\
 7 & 7D & 98_7=7^2 & 7^3.
\end{array}
\]
Consequently the Sylow $2$-, $3$- and $7$-subgroups are nonabelian.
Since a principal block has a Sylow subgroup as a defect group,
these three principal blocks do not have abelian defect groups.

For $p=2$, the only other positive-defect block is $B_2$, of
defect $3$. Its defect group is the dihedral group $D_8$ of order
$8$. Indeed, \cite[Theorem~5.9]{Macgregor2022} lists this Held block
among the blocks with dihedral defect groups of order $8$, of
Morita type $D(3B)_1$. Its ordinary irreducible character degrees are
\[
 1920,\quad4352,\quad6272,\quad6528,\quad10880,
\]
which identify it with $B_2$ in the decomposition matrix
\cite{Aachen}. The same block is described as Klein four in
\cite[proof of Proposition~8.9]{Craven2013}; its decomposition
matrix gives defect $3$, in agreement with Macgregor's
dihedral classification. Thus no positive-defect $2$-block has
an abelian defect group.

For $p=3$, the only block of defect $2$ is $B_2$.
Its defect group has order $9$. The complete conjugacy class list
contains no element of order $9$ \cite{AtlasHe}, so this group is
$C_3\times C_3$. The remaining positive-defect nonprincipal blocks
have defect $1$ and hence defect group $C_3$.

For $p=5$, the subgroup $5^2:4A_4$ shows that a Sylow subgroup is
$C_5\times C_5$. The only other positive-defect block has defect
$1$. For $p=7$, there is no block of defect $2$, and excluding the
principal block leaves only one block of defect $1$.
For $p=17$, every positive-defect block has defect group $C_{17}$.
Finally, a prime not dividing $|G|$ gives only blocks of defect zero.
These observations exhaust the defect table.
\end{proof}

The two noncyclic entries also agree with Noeske's list of faithful
noncyclic abelian defect blocks of sporadic groups and their covers
\cite{Noeske}. The corresponding values of
$(k(B),\ell(B))$ are $(9,7)$ for the nonprincipal $3$-block and
$(16,14)$ for the principal $5$-block.
Here $k(B)$ and $\ell(B)$ denote the numbers of ordinary and modular
irreducible characters in a splitting system.
The latter count is distinct from the ten simple modules in the
$\mathbf F_5$-model used above: four of those ten modules each split
into a pair over a splitting field.

For the five primes dividing $|G|$, the table contains exactly
$44$ defect-zero blocks, $6$ positive-defect blocks with cyclic
defect groups, and $2$ blocks with noncyclic abelian defect groups.
The cyclic blocks comprise three blocks with defect group $C_3$,
one with defect group $C_5$, one with defect group $C_7$, and one
with defect group $C_{17}$.
The four remaining positive-defect blocks are the principal
$2$-, $3$- and $7$-blocks and the nonprincipal $2$-block with defect
group $D_8$.

\subsection{Blocks over arbitrary residue fields}

The numbers in the table are counts of absolute blocks. Over a
non-splitting field, Galois-conjugate absolute blocks can combine
into a single block. The following observation shows that this
does not introduce additional defect-group types. Its proof also
applies when the residue field is imperfect.

\begin{lem}
\label{all:scalar-defects}
Let $k$ be any field of characteristic $p$, let $L$ be a finite
group, and let $a$ be a block idempotent of $kL$.
There is a finite cyclic Galois extension $k'/k$ such that
\[
 a=a_1+\cdots+a_t
       \quad\text{in }k'L,
\]
where the $a_i$ are absolutely primitive block idempotents and form
one orbit under $\operatorname{Gal}(k'/k)$.
The block $a$ and every $a_i$ have the same defect groups.
\end{lem}

\begin{proof}
Choose a finite field $\mathbf F_q$ which splits $L$ and all its
subgroups, and form $k'=k\mathbf F_q$ in an algebraic closure of
$k$. Since finite extensions of $\mathbf F_p$ are cyclic Galois,
$k'/k$ is a finite cyclic Galois extension, even if $k$ is
imperfect. The field $k'$ splits the same groups.
The primitive central idempotents of $k'L$ are therefore absolute.
Those occurring in $a$ form one Galois orbit: the sum over any
proper nonempty union of orbits would descend to a nontrivial
central idempotent summand of $a$ in $kL$.

For every $p$-subgroup $Q$ of $L$, the Brauer homomorphism commutes
with scalar extension and with the Galois action. Thus
\[
 \operatorname{Br}_Q(a)
       =\sum_{i=1}^{t}\operatorname{Br}_Q(a_i)
       \quad\text{in }k'C_L(Q).
\]
The summands on the right are pairwise orthogonal idempotents.
Moreover, transitivity of the Galois action implies that they
are either all zero or all nonzero.
Orthogonality prevents a sum of nonzero summands from vanishing.
It follows that
\[
 \operatorname{Br}_Q(a)\neq0
       \quad\Longleftrightarrow\quad
 \operatorname{Br}_Q(a_i)\neq0
       \quad\text{for every }i.
\]
Defect groups are the maximal $p$-subgroups for which this Brauer
image is nonzero. Hence they are the same for $a$ and every $a_i$.
\end{proof}

\begin{cor}
\label{all:noncyclic-arbitrary-field}
Let $k$ be any field of positive characteristic. A block of $kG$
with a noncyclic abelian defect group is either the nonprincipal
$3$-block with defect group $C_3^2$ or the principal $5$-block
with defect group $C_5^2$.
Both blocks are obtained by scalar extension from their respective
prime fields and remain primitive after every field extension.
\end{cor}

\begin{proof}
By Lemma~\ref{all:scalar-defects}, every absolute constituent of
such a block has the same noncyclic abelian defect group.
Proposition~\ref{all:classification} leaves only the two stated
possibilities.
The nonprincipal $3$-block is absolutely primitive over
$\mathbf F_3$ by Lemma~\ref{h3:block-field}.
The principal $5$-block is defined over $\mathbf F_5$ and is
absolutely primitive: it is the unique absolute block containing
the trivial module and is therefore fixed by the prime-field
Galois action.
Neither of these blocks can combine with another absolute block
under descent. This proves the assertions.
\end{proof}

\subsection{The uniform splendid equivalence}

We record first the three cases outside the principal $5$-block.
Koshitani, Kunugi and Waki established the splendid equivalence
for the nonprincipal $3$-block over a sufficiently large splitting
system \cite{KKW2004}.
Theorem~\ref{h3:integral} gives a splendid Morita equivalence for
this block over every complete discrete valuation ring of mixed
characteristic $(0,3)$.
Regarding its Morita bimodule as a complex concentrated in degree
zero gives the splendid Rickard equivalence.

For a block with a nontrivial cyclic defect group, Rouquier's
theorem gives a splendid Rickard equivalence with its Brauer
correspondent over a sufficiently large modular system
\cite[Theorem~10.1]{Rouquier1998}.
The descent theorem of Kessar and Linckelmann gives precisely the
same conclusion over an arbitrary $p$-modular system
\cite[Theorem~1.12]{KL2018}.
In particular, this applies to all six positive-defect cyclic
blocks in the table, as well as to any blocks obtained by Galois
descent from them. No additional choice of a splitting field for
the coefficient ring is required.

For completeness, the defect-zero case admits the following direct
description over the same arbitrary coefficient rings.

\begin{lem}
\label{all:defect-zero}
Let $L$ be a finite group, let $\mathcal O$ be a complete discrete
valuation ring of mixed characteristic $(0,p)$, and let $a$ be a
block idempotent of $\mathcal OL$ with trivial defect group.
The block bimodule $\mathcal OLa$, concentrated in degree zero,
is a splendid Rickard complex between the block and its Brauer
correspondent.
\end{lem}

\begin{proof}
Since $D=1$, we have $N_L(D)=L$ and the Brauer correspondent is
the block itself. Put $A=\mathcal OLa$.
It remains only to verify the splendid condition for the identity
bimodule.

Write $k$ for the residue field and $\bar a$ for the reduction of
$a$. After extension to a splitting field, every absolute
constituent of $kL\bar a$ is a defect-zero block, and hence a
full matrix algebra. Its identity bimodule is projective over its
enveloping algebra, and therefore over the corresponding group
enveloping algebra. Projectivity descends under a faithfully flat
field extension. It follows that $kL\bar a$ is projective as a
$k(L\times L^{\mathrm{op}})$-module.

Projectivity lifts for $\mathcal O$-free modules over a finite
$\mathcal O$-algebra when $\mathcal O$ is complete.
Indeed, lift an idempotent presenting the projective reduction,
and lift an isomorphism from the resulting projective module to
the given reduction. The lifted map is an isomorphism by
Nakayama's lemma and equality of the $\mathcal O$-ranks.
Applying this to $A$ shows that it is projective over
$\mathcal O(L\times L^{\mathrm{op}})$.
It is consequently a direct summand of a finite free group lattice,
so it is a $p$-permutation lattice relatively projective for
$\Delta D=1$.
Finally, the symmetric form identifies $A^{\vee}$ with $A$, and
the two tensor identities for the identity bimodule are immediate.
Thus the one-term complex is splendid Rickard.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:uniform} in mixed characteristic]
Let $k$ be the residue field of $\mathcal O$ and $\bar b$ the
reduction of $b$. Reduction gives the usual bijection between
block idempotents of $\mathcal OG$ and $kG$ and preserves their
defect groups and Brauer correspondents.

If $D=1$, apply Lemma~\ref{all:defect-zero}.
This also treats every prime $p$ not dividing $|G|$.
If $D$ is nontrivial and cyclic, apply
\cite[Theorem~1.12]{KL2018} to the given modular system.

Suppose that $D$ is noncyclic and abelian.
Corollary~\ref{all:noncyclic-arbitrary-field} applies to $k$,
including when $k$ is imperfect. Hence $\bar b$ is either the
nonprincipal $3$-block with defect group $C_3^2$ or the principal
$5$-block with defect group $C_5^2$.
The corresponding idempotents over $\mathcal O$ are their unique
central lifts.
In the first case, Theorem~\ref{h3:integral} gives a splendid
Morita equivalence, and hence a splendid Rickard equivalence.
In the second case, Theorem~\ref{sr:held-integral} gives the
required splendid Rickard equivalence.
These cases exhaust all abelian defect groups and prove
Theorem~\ref{main:uniform}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:uniform} in equal characteristic]
Suppose $\mathcal O$ has characteristic $p$ and residue field $k$.
The coefficients of the reduced block idempotent $\bar b$ lie in a
finite subfield $k_0$ of $k$: the absolute block idempotents are
defined over a finite field by Lemma~\ref{all:scalar-defects},
and $\bar b$ is a sum of such idempotents. Enlarge $k_0$ inside
$k$ to contain the coefficients of the reduced Brauer correspondent.
The idempotents over $k_0$ are primitive, since their extensions to
$k$ are primitive, and Brauer correspondence is compatible with
these extensions. Lift the idempotents to the Witt ring $W(k_0)$.
Apply the mixed-characteristic case there, and reduce the splendid
complex to $k_0$. Reduction preserves the bounded bimodule homotopy
identities and the permutation-summand property.
Hensel's lemma lifts $k_0$ to the unique subfield of $\mathcal O$
mapping isomorphically onto it, by using the roots of
$X^{|k_0|}-X$. Base extension of the reduced complex from $k_0$ to
$\mathcal O$ gives the required splendid Rickard equivalence. The
block idempotents are the required ones by uniqueness of central
idempotent lifting. This also yields the field version over any
field of characteristic $p$, by scalar extension from $k_0$.
\end{proof}

\appendix

% BEGIN sections/green150_polynomial_data.tex
% Complete polynomial data for green150_model_ext.tex.
\section{Polynomial data for the graded model}
\label{g150:polynomial-data}

This appendix specifies every coefficient used in
Propositions~\ref{g150:model-resolution} and \ref{g150:model-ext}.
All coefficients are in $\mathbf F_5$, and all polynomials are
read modulo $(x^5,y^5)$.  The projective modules and the ordered
simple-module bases are those of \eqref{g150:projective-heads}.
For the data of $D_\nu$, write $f_0,f_1,\ldots$ for the source
top basis and $e_0,e_1,\ldots$ for the target top basis.

\subsection{Orbit rules and homogeneous images}
For each simple source summand, only the image $v$ of its first
basis vector is listed.  The images of all its basis vectors,
in their prescribed order, are the following:
\[
\begin{array}{c|l}
\text{source type}&\text{ordered images}\\\hline
T_1,T_2&(v)\\
T_3,T_4&(v,av)\\
T_5,T_6&(v,4iv)\\
T_7,T_8&(v,av+v+4iv,iv)\\
T_9,T_{10}&(v,a^2v-av+v+iv,4iv,2v+2iv+4av+2a^2v).
\end{array}
\]
Here $i,a$ act on the entire polynomial vector, including its
coefficients.  These rules follow from the explicit tensor bases:
for example, in $W\otimes C$ one has
$e_1=(a^2-a+1+i)e_0$, $e_2=4ie_0$, and
$e_3=(2+2i+4a+2a^2)e_0$.  Thus the rules fix every column, without
an implicit choice of an intertwiner.

Use the recurrence \eqref{poly:degree-image-formula} with the
generator degrees in \eqref{g150:projective-heads}. In the following
table each row gives the numbers of new positions inserted by
\eqref{poly:pivot-formula}, beginning at the degree indicated.
All other degrees have zero image.
\[
\begin{array}{c|r|l}
\nu&d_0&\dim_k(\operatorname{im}D_\nu)_{d_0},\,
                 \dim_k(\operatorname{im}D_\nu)_{d_0+1},\,\ldots\\\hline
1&3 &4,10,24,32,32,26,16,6\\
2&6 &6,20,32,44,40,32,18,8\\
3&8 &2,4,22,32,32,28,22,8\\
4&11&8,26,44,64,60,50,32,16\\
5&15&24,38,40,40,36,16,4,2\\
6&16&10,32,56,84,80,68,46,24\\
7&20&32,52,58,60,56,28,10,4\\
8&21&12,38,68,104,100,86,60,32 .
\end{array}
\]
For example, in degree three for $D_1$ the four initial columns
are the orbit of $D_1(f_6)$. Formula \eqref{poly:pivot-formula}
gives the least positions $ye_2,ye_3,ye_4,ye_6$. In degree four
their $x$- and $y$-multiples are joined by the two columns from
$D_1(f_0)$, giving the positions $y^2e_j$ for $2\le j\le7$
and $xye_j$ for $j=2,3,4,6$.

\subsection{Differential 1}
The nonredundant polynomial seeds are
\[
\begin{aligned}
D_1(f_{0})&=\bigl(-x^{2}-2y^{2}\bigr)e_{2}+2xye_{3}+\bigl(-2x^{2}-y^{2}\bigr)e_{4}+2x^{2}e_{5}+2y^{2}e_{7}+x^{3}e_{8}\\
&\quad +\bigl(-2x^{3}+xy^{2}\bigr)e_{9}+y^{3}e_{10}+\bigl(x^{2}y-2y^{3}\bigr)e_{11}.
\end{aligned}
\]
\[
\begin{aligned}
D_1(f_{2})&=-x^{3}y^{2}e_{0}+\bigl(2x^{3}y^{2}-xy^{4}\bigr)e_{1}+\bigl(-2x^{3}+2xy^{2}\bigr)e_{2}+\bigl(x^{2}y-y^{3}\bigr)e_{3}\\
&\quad +\bigl(2x^{3}+xy^{2}\bigr)e_{4}+\bigl(x^{3}+xy^{2}\bigr)e_{5}+\bigl(-2x^{2}y-2y^{3}\bigr)e_{6}+\bigl(x^{3}+2xy^{2}\bigr)e_{7}\\
&\quad +\bigl(-x^{4}-x^{2}y^{2}+y^{4}\bigr)e_{8}+\bigl(-x^{4}+2x^{2}y^{2}-y^{4}\bigr)e_{9}\\
&\quad +\bigl(-2x^{3}y-2xy^{3}\bigr)e_{10}+x^{3}ye_{11}.
\end{aligned}
\]
\[
\begin{aligned}
D_1(f_{4})&=\bigl(2x^{3}y^{2}-2xy^{4}\bigr)e_{0}+xy^{4}e_{1}+\bigl(-2x^{3}-2xy^{2}\bigr)e_{2}+\bigl(-x^{2}y-y^{3}\bigr)e_{3}\\
&\quad +\bigl(-2x^{3}+xy^{2}\bigr)e_{4}+\bigl(-x^{3}-2xy^{2}\bigr)e_{5}+\bigl(-x^{2}y+2y^{3}\bigr)e_{6}\\
&\quad +\bigl(-2x^{3}-2xy^{2}\bigr)e_{7}+\bigl(-2x^{4}+2x^{2}y^{2}+y^{4}\bigr)e_{8}+\bigl(x^{4}+2x^{2}y^{2}\bigr)e_{9}\\
&\quad +2xy^{3}e_{10}+\bigl(-2x^{3}y+xy^{3}\bigr)e_{11}.
\end{aligned}
\]
\[
\begin{aligned}
D_1(f_{6})&=2ye_{2}-xe_{3}+2ye_{5}-xe_{6}-2ye_{7}-xye_{8}-xye_{9}+x^{2}e_{10}+x^{2}e_{11}.
\end{aligned}
\]
\[
\begin{aligned}
D_1(f_{10})&=\bigl(-x^{3}y^{2}-2xy^{4}\bigr)e_{0}-2x^{3}y^{2}e_{1}-2xy^{2}e_{2}+\bigl(-2x^{2}y-y^{3}\bigr)e_{3}\\
&\quad +xy^{2}e_{4}+\bigl(-x^{3}-xy^{2}\bigr)e_{5}-2y^{3}e_{6}+\bigl(2x^{3}+xy^{2}\bigr)e_{7}+\bigl(x^{4}-y^{4}\bigr)e_{8}\\
&\quad +xy^{3}e_{10}.
\end{aligned}
\]
\subsection{Differential 2}
The nonredundant polynomial seeds are
\[
\begin{aligned}
D_2(f_{0})&=y^{3}e_{0}+\bigl(-x^{2}y-2y^{3}\bigr)e_{1}+xye_{2}-x^{2}e_{3}-2xye_{4}+2x^{2}e_{5}\\
&\quad +\bigl(x^{4}-2y^{4}\bigr)e_{6}+\bigl(x^{2}y^{2}+2y^{4}\bigr)e_{7}+\bigl(2x^{3}y-2xy^{3}\bigr)e_{8}\\
&\quad +\bigl(-2x^{3}y-2xy^{3}\bigr)e_{9}-2xye_{10}-xye_{11}-x^{2}e_{12}+\bigl(2x^{2}-y^{2}\bigr)e_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_2(f_{2})&=\bigl(-x^{2}y+2y^{3}\bigr)e_{0}-y^{3}e_{1}+xye_{4}-x^{2}e_{5}+\bigl(-x^{2}y^{2}-2y^{4}\bigr)e_{6}\\
&\quad +\bigl(x^{4}-x^{2}y^{2}+y^{4}\bigr)e_{7}+\bigl(2x^{3}y+2xy^{3}\bigr)e_{8}-x^{3}ye_{9}+xye_{10}-xye_{11}\\
&\quad +\bigl(-2x^{2}+y^{2}\bigr)e_{12}+\bigl(2x^{2}+y^{2}\bigr)e_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_2(f_{4})&=\bigl(-x^{2}-2y^{2}\bigr)e_{0}+\bigl(x^{2}-2y^{2}\bigr)e_{1}+2xe_{2}-2x^{2}ye_{6}+\bigl(2x^{2}y-y^{3}\bigr)e_{7}\\
&\quad +\bigl(-2x^{3}-2xy^{2}\bigr)e_{8}+\bigl(-2x^{3}+2xy^{2}\bigr)e_{9}-2xe_{10}-2xe_{11}-2ye_{12}\\
&\quad +2ye_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_2(f_{7})&=2x^{2}e_{0}+\bigl(x^{2}+2y^{2}\bigr)e_{1}+xe_{2}+xe_{4}+\bigl(-2x^{2}y+y^{3}\bigr)e_{6}\\
&\quad +\bigl(x^{2}y+y^{3}\bigr)e_{7}+\bigl(2x^{3}-2xy^{2}\bigr)e_{8}+xy^{2}e_{9}+2xe_{10}-2ye_{12}+ye_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_2(f_{10})&=x^{2}ye_{0}+\bigl(-2x^{2}y-2y^{3}\bigr)e_{1}-xye_{2}+2x^{2}e_{3}-xye_{4}\\
&\quad +\bigl(2x^{2}-2y^{2}\bigr)e_{5}+\bigl(x^{4}-y^{4}\bigr)e_{6}+\bigl(x^{4}-y^{4}\bigr)e_{7}+xy^{3}e_{8}+xy^{3}e_{9}\\
&\quad +2xye_{10}-xye_{11}-2x^{2}e_{12}+x^{2}e_{13}.
\end{aligned}
\]
\subsection{Differential 3}
The nonredundant polynomial seeds are
\[
\begin{aligned}
D_3(f_{0})&=-2x^{3}ye_{4}+\bigl(-x^{4}+y^{4}\bigr)e_{5}+2xy^{3}e_{6}-x^{3}ye_{7}+\bigl(2x^{4}-2y^{4}\bigr)e_{8}\\
&\quad +xy^{3}e_{9}+\bigl(2x^{3}+2xy^{2}\bigr)e_{10}-xy^{2}e_{11}+\bigl(2x^{2}y+2y^{3}\bigr)e_{12}\\
&\quad -x^{2}ye_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_3(f_{1})&=x^{3}ye_{4}+\bigl(-2x^{4}+2y^{4}\bigr)e_{5}-xy^{3}e_{6}-x^{3}ye_{7}+\bigl(2x^{4}-2y^{4}\bigr)e_{8}\\
&\quad +xy^{3}e_{9}+xy^{2}e_{10}+\bigl(2x^{3}-2xy^{2}\bigr)e_{11}+x^{2}ye_{12}+\bigl(-2x^{2}y+2y^{3}\bigr)e_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_3(f_{2})&=\bigl(-x^{3}-2xy^{2}\bigr)e_{0}+\bigl(-2x^{2}y-y^{3}\bigr)e_{1}-2x^{3}e_{2}-2y^{3}e_{3}\\
&\quad +\bigl(2x^{3}y+xy^{3}\bigr)e_{4}+\bigl(-2x^{4}+2y^{4}\bigr)e_{5}+\bigl(-x^{3}y-2xy^{3}\bigr)e_{6}\\
&\quad +\bigl(-2x^{3}y+xy^{3}\bigr)e_{7}+\bigl(2x^{4}-2y^{4}\bigr)e_{8}+\bigl(-x^{3}y+2xy^{3}\bigr)e_{9}\\
&\quad +\bigl(-2x^{3}-xy^{2}\bigr)e_{10}+x^{3}e_{11}+\bigl(-x^{2}y-2y^{3}\bigr)e_{12}+y^{3}e_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_3(f_{4})&=\bigl(-2x^{2}-y^{2}\bigr)e_{4}+xye_{5}+\bigl(-x^{2}-2y^{2}\bigr)e_{6}-2y^{2}e_{7}+2xye_{8}-2x^{2}e_{9}\\
&\quad -2ye_{10}+2ye_{11}+2xe_{12}-2xe_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_3(f_{6})&=\bigl(-2x^{2}y+2y^{3}\bigr)e_{0}+\bigl(2x^{3}+xy^{2}\bigr)e_{1}+\bigl(-2x^{2}y-y^{3}\bigr)e_{2}\\
&\quad +\bigl(2x^{3}+2xy^{2}\bigr)e_{3}+\bigl(-2x^{4}+2x^{2}y^{2}+y^{4}\bigr)e_{4}+\bigl(-x^{3}y+xy^{3}\bigr)e_{5}\\
&\quad +\bigl(-2x^{2}y^{2}+2y^{4}\bigr)e_{6}-2x^{2}y^{2}e_{7}-x^{3}ye_{8}-2x^{4}e_{9}+2y^{3}e_{10}\\
&\quad +\bigl(-2x^{2}y-2y^{3}\bigr)e_{11}+2x^{3}e_{12}+\bigl(x^{3}+2xy^{2}\bigr)e_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_3(f_{9})&=\bigl(2x^{2}y+y^{3}\bigr)e_{0}+\bigl(-2x^{3}-2xy^{2}\bigr)e_{1}-2y^{3}e_{2}-xy^{2}e_{3}+2x^{2}y^{2}e_{4}\\
&\quad +x^{3}ye_{5}+2x^{4}e_{6}+\bigl(-2x^{4}-x^{2}y^{2}+y^{4}\bigr)e_{7}+xy^{3}e_{8}\\
&\quad +\bigl(2x^{4}-2x^{2}y^{2}+2y^{4}\bigr)e_{9}+\bigl(2x^{2}y+2y^{3}\bigr)e_{10}+\bigl(2x^{2}y-y^{3}\bigr)e_{11}\\
&\quad +\bigl(-x^{3}-2xy^{2}\bigr)e_{12}+\bigl(x^{3}-2xy^{2}\bigr)e_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_3(f_{12})&=-x^{2}ye_{0}+x^{3}e_{1}+\bigl(-x^{2}y-y^{3}\bigr)e_{2}+\bigl(x^{3}+2xy^{2}\bigr)e_{3}\\
&\quad +\bigl(2x^{4}-2x^{2}y^{2}-2y^{4}\bigr)e_{4}+\bigl(-2x^{3}y+2xy^{3}\bigr)e_{5}+\bigl(2x^{4}+y^{4}\bigr)e_{6}\\
&\quad +\bigl(2x^{4}-2x^{2}y^{2}+2y^{4}\bigr)e_{7}-x^{3}ye_{8}+\bigl(-2x^{4}-2x^{2}y^{2}\bigr)e_{9}+y^{3}e_{10}\\
&\quad +\bigl(2x^{2}y-y^{3}\bigr)e_{11}+\bigl(x^{3}-2xy^{2}\bigr)e_{12}+2x^{3}e_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_3(f_{15})&=\bigl(x^{2}y+y^{3}\bigr)e_{0}+\bigl(-x^{3}-2xy^{2}\bigr)e_{1}+y^{3}e_{2}-2xy^{2}e_{3}\\
&\quad +\bigl(-2x^{4}+2x^{2}y^{2}-2y^{4}\bigr)e_{4}+x^{3}ye_{5}+\bigl(2x^{4}+2x^{2}y^{2}\bigr)e_{6}+y^{4}e_{7}\\
&\quad +\bigl(-x^{3}y+2xy^{3}\bigr)e_{8}+\bigl(-x^{4}+2x^{2}y^{2}+y^{4}\bigr)e_{9}+\bigl(-2x^{2}y+y^{3}\bigr)e_{10}\\
&\quad +\bigl(-2x^{2}y+2y^{3}\bigr)e_{11}-2x^{3}e_{12}+\bigl(-x^{3}-2xy^{2}\bigr)e_{13}.
\end{aligned}
\]
\subsection{Differential 4}
The nonredundant polynomial seeds are
\[
\begin{aligned}
D_4(f_{0})&=\bigl(-x^{4}+x^{2}y^{2}-y^{4}\bigr)e_{4}+\bigl(-2x^{4}-2y^{4}\bigr)e_{5}-y^{2}e_{6}+2xye_{7}-x^{2}e_{8}\\
&\quad +y^{2}e_{15}-2xye_{16}+x^{2}e_{17}.
\end{aligned}
\]
\[
\begin{aligned}
D_4(f_{1})&=\bigl(2x^{4}+2y^{4}\bigr)e_{4}+\bigl(x^{4}+x^{2}y^{2}+y^{4}\bigr)e_{5}-y^{2}e_{9}+2xye_{10}-x^{2}e_{11}\\
&\quad -y^{2}e_{12}+2xye_{13}-x^{2}e_{14}-y^{2}e_{15}+2xye_{16}-x^{2}e_{17}.
\end{aligned}
\]
\[
\begin{aligned}
D_4(f_{2})&=\bigl(x^{4}-x^{2}y^{2}+y^{4}\bigr)e_{0}+\bigl(2x^{4}+2y^{4}\bigr)e_{1}+\bigl(-2x^{3}y-xy^{3}\bigr)e_{6}\\
&\quad +\bigl(2x^{4}-2y^{4}\bigr)e_{7}+\bigl(x^{3}y+2xy^{3}\bigr)e_{8}+\bigl(2x^{3}y-xy^{3}\bigr)e_{9}\\
&\quad +\bigl(-2x^{4}+2y^{4}\bigr)e_{10}+\bigl(x^{3}y-2xy^{3}\bigr)e_{11}+\bigl(-x^{3}y+2xy^{3}\bigr)e_{12}\\
&\quad +\bigl(x^{4}-y^{4}\bigr)e_{13}+\bigl(-2x^{3}y+xy^{3}\bigr)e_{14}+\bigl(x^{3}y+2xy^{3}\bigr)e_{15}\\
&\quad +\bigl(-x^{4}+y^{4}\bigr)e_{16}+\bigl(-2x^{3}y-xy^{3}\bigr)e_{17}.
\end{aligned}
\]
\[
\begin{aligned}
D_4(f_{4})&=x^{2}e_{6}+y^{2}e_{8}+\bigl(-2x^{2}+2y^{2}\bigr)e_{9}-2xye_{10}+\bigl(2x^{2}-2y^{2}\bigr)e_{11}\\
&\quad +x^{2}e_{12}+y^{2}e_{14}+\bigl(-2x^{2}+2y^{2}\bigr)e_{15}-2xye_{16}+\bigl(2x^{2}-2y^{2}\bigr)e_{17}.
\end{aligned}
\]
\[
\begin{aligned}
D_4(f_{6})&=2xe_{0}-xe_{1}+2x^{2}ye_{4}+\bigl(x^{2}y-y^{3}\bigr)e_{5}-2ye_{6}+2xe_{7}-ye_{9}+xe_{10}\\
&\quad -ye_{12}+xe_{13}.
\end{aligned}
\]
\[
\begin{aligned}
D_4(f_{8})&=xe_{0}-2xe_{1}+\bigl(-x^{2}y+y^{3}\bigr)e_{4}+\bigl(x^{2}y+y^{3}\bigr)e_{5}+ye_{6}-xe_{7}-ye_{9}\\
&\quad +xe_{10}-ye_{15}+xe_{16}.
\end{aligned}
\]
\[
\begin{aligned}
D_4(f_{10})&=x^{2}e_{0}+2x^{2}e_{1}+\bigl(2x^{2}+y^{2}\bigr)e_{2}-x^{2}e_{3}+\bigl(2x^{3}y+xy^{3}\bigr)e_{4}\\
&\quad +2xy^{3}e_{5}-xye_{6}+\bigl(x^{2}+y^{2}\bigr)e_{7}+xye_{8}-2xye_{9}+\bigl(2x^{2}+2y^{2}\bigr)e_{10}\\
&\quad +2xye_{11}-2xye_{12}+\bigl(2x^{2}+2y^{2}\bigr)e_{13}+2xye_{14}+xye_{15}-x^{2}e_{16}.
\end{aligned}
\]
\[
\begin{aligned}
D_4(f_{13})&=-2x^{2}e_{0}-x^{2}e_{1}+\bigl(2x^{2}-y^{2}\bigr)e_{2}+\bigl(-2x^{2}-y^{2}\bigr)e_{3}-2xy^{3}e_{4}\\
&\quad +\bigl(2x^{3}y-xy^{3}\bigr)e_{5}+2xye_{6}+\bigl(-2x^{2}-2y^{2}\bigr)e_{7}-2xye_{8}+xye_{9}\\
&\quad +\bigl(-x^{2}-y^{2}\bigr)e_{10}-xye_{11}-xye_{12}+x^{2}e_{13}+2xye_{15}\\
&\quad +\bigl(-2x^{2}+2y^{2}\bigr)e_{16}+2xye_{17}.
\end{aligned}
\]
\[
\begin{aligned}
D_4(f_{16})&=-xe_{2}-xe_{3}+\bigl(x^{2}y+y^{3}\bigr)e_{4}+\bigl(-x^{2}y+y^{3}\bigr)e_{5}-2ye_{6}+xe_{7}-ye_{9}\\
&\quad -2xe_{10}-2ye_{11}+ye_{12}+2xe_{13}+2ye_{14}-ye_{15}-2xe_{16}+2ye_{17}.
\end{aligned}
\]
\subsection{Differential 5}
The nonredundant polynomial seeds are
\[
\begin{aligned}
D_5(f_{0})&=\bigl(2x^{2}y+2y^{3}\bigr)e_{4}-x^{2}ye_{5}+\bigl(x^{4}-y^{4}\bigr)e_{6}+xy^{3}e_{7}+\bigl(2x^{4}-2y^{4}\bigr)e_{8}\\
&\quad +2xy^{3}e_{9}+2x^{3}e_{10}+y^{3}e_{11}-xy^{2}e_{12}+\bigl(x^{3}+2xy^{2}\bigr)e_{13}\\
&\quad +\bigl(x^{2}y-2y^{3}\bigr)e_{14}+\bigl(2x^{3}+2xy^{2}\bigr)e_{15}+\bigl(-x^{4}-x^{2}y^{2}+2y^{4}\bigr)e_{16}\\
&\quad +\bigl(x^{2}y^{2}+y^{4}\bigr)e_{17}+\bigl(-x^{3}y+2xy^{3}\bigr)e_{18}-xy^{3}e_{19}.
\end{aligned}
\]
\[
\begin{aligned}
D_5(f_{2})&=x^{2}ye_{4}+\bigl(-2x^{2}y+2y^{3}\bigr)e_{5}+\bigl(-2x^{4}+2y^{4}\bigr)e_{6}-2xy^{3}e_{7}\\
&\quad +\bigl(-x^{4}+y^{4}\bigr)e_{8}-xy^{3}e_{9}+\bigl(-x^{3}-2xy^{2}\bigr)e_{10}+\bigl(-x^{2}y+2y^{3}\bigr)e_{11}\\
&\quad +\bigl(-2x^{3}-2xy^{2}\bigr)e_{12}+\bigl(x^{3}-2xy^{2}\bigr)e_{13}+\bigl(-x^{2}y-2y^{3}\bigr)e_{14}\\
&\quad +\bigl(-2x^{3}+2xy^{2}\bigr)e_{15}+\bigl(x^{4}+2x^{2}y^{2}-y^{4}\bigr)e_{16}\\
&\quad +\bigl(x^{4}+x^{2}y^{2}-2y^{4}\bigr)e_{17}+\bigl(x^{3}y+2xy^{3}\bigr)e_{18}+\bigl(x^{3}y-2xy^{3}\bigr)e_{19}.
\end{aligned}
\]
\[
\begin{aligned}
D_5(f_{4})&=\bigl(x^{2}y-2y^{3}\bigr)e_{4}+y^{3}e_{5}+\bigl(2x^{4}-2y^{4}\bigr)e_{6}+2xy^{3}e_{7}-xy^{2}e_{10}\\
&\quad +2x^{2}ye_{11}-x^{3}e_{12}+\bigl(2x^{3}+xy^{2}\bigr)e_{13}+\bigl(-2x^{2}y+y^{3}\bigr)e_{14}\\
&\quad +\bigl(x^{3}-xy^{2}\bigr)e_{15}-2x^{2}y^{2}e_{16}+\bigl(-2x^{4}-x^{2}y^{2}-2y^{4}\bigr)e_{17}.
\end{aligned}
\]
\[
\begin{aligned}
D_5(f_{6})&=-y^{3}e_{4}+\bigl(x^{2}y+2y^{3}\bigr)e_{5}+\bigl(2x^{4}-2y^{4}\bigr)e_{8}+2xy^{3}e_{9}\\
&\quad +\bigl(-2x^{3}-xy^{2}\bigr)e_{10}+\bigl(2x^{2}y-y^{3}\bigr)e_{11}+\bigl(-x^{3}+xy^{2}\bigr)e_{12}\\
&\quad +\bigl(-2x^{3}-2xy^{2}\bigr)e_{13}+\bigl(-x^{2}y-y^{3}\bigr)e_{14}+\bigl(-2x^{3}+xy^{2}\bigr)e_{15}\\
&\quad +\bigl(-2x^{4}+x^{2}y^{2}-2y^{4}\bigr)e_{16}+2x^{2}y^{2}e_{17}.
\end{aligned}
\]
\[
\begin{aligned}
D_5(f_{8})&=\bigl(2x^{2}y+2y^{3}\bigr)e_{0}+\bigl(-x^{2}y+y^{3}\bigr)e_{1}+xe_{2}+2xe_{3}+\bigl(-x^{2}y-y^{3}\bigr)e_{4}\\
&\quad +\bigl(x^{2}y-y^{3}\bigr)e_{5}+\bigl(-2x^{4}+2x^{2}y^{2}\bigr)e_{6}+\bigl(2x^{3}y-2xy^{3}\bigr)e_{7}\\
&\quad +\bigl(-x^{4}-x^{2}y^{2}-2y^{4}\bigr)e_{8}+xy^{3}e_{9}+xy^{2}e_{10}+\bigl(-x^{2}y+y^{3}\bigr)e_{11}\\
&\quad +\bigl(x^{3}-xy^{2}\bigr)e_{12}-x^{3}e_{13}-x^{2}ye_{14}+\bigl(-2x^{3}-xy^{2}\bigr)e_{15}-2x^{4}e_{16}\\
&\quad +\bigl(-2x^{4}-2x^{2}y^{2}+y^{4}\bigr)e_{17}-2x^{3}ye_{18}+\bigl(x^{3}y+xy^{3}\bigr)e_{19}.
\end{aligned}
\]
\[
\begin{aligned}
D_5(f_{12})&=\bigl(x^{2}y-y^{3}\bigr)e_{0}+\bigl(-2x^{2}y+y^{3}\bigr)e_{1}+xe_{2}-xe_{3}+\bigl(-x^{2}y+y^{3}\bigr)e_{4}\\
&\quad -2x^{2}ye_{5}+\bigl(x^{4}+x^{2}y^{2}+2y^{4}\bigr)e_{6}-xy^{3}e_{7}\\
&\quad +\bigl(-x^{4}-2x^{2}y^{2}+2y^{4}\bigr)e_{8}+\bigl(2x^{3}y+2xy^{3}\bigr)e_{9}+x^{3}e_{10}+x^{2}ye_{11}\\
&\quad +\bigl(2x^{3}+xy^{2}\bigr)e_{12}+\bigl(x^{3}+xy^{2}\bigr)e_{13}+y^{3}e_{14}-2x^{3}e_{15}\\
&\quad +\bigl(-2x^{2}y^{2}+y^{4}\bigr)e_{16}+2x^{4}e_{17}+\bigl(-2x^{3}y+xy^{3}\bigr)e_{18}+2x^{3}ye_{19}.
\end{aligned}
\]
\[
\begin{aligned}
D_5(f_{16})&=\bigl(x^{2}y+y^{3}\bigr)e_{0}+\bigl(-x^{2}y-2y^{3}\bigr)e_{1}+2xe_{2}-2xe_{3}+2x^{2}ye_{4}\\
&\quad +\bigl(x^{2}y+y^{3}\bigr)e_{5}+\bigl(2x^{2}y^{2}+y^{4}\bigr)e_{6}+\bigl(-x^{3}y-xy^{3}\bigr)e_{7}\\
&\quad +\bigl(-2x^{4}+x^{2}y^{2}+2y^{4}\bigr)e_{8}+xy^{3}e_{9}+\bigl(x^{3}-xy^{2}\bigr)e_{10}\\
&\quad +\bigl(-x^{2}y-2y^{3}\bigr)e_{11}-2xy^{2}e_{12}+\bigl(2x^{3}-xy^{2}\bigr)e_{13}+y^{3}e_{14}\\
&\quad +\bigl(2x^{3}+xy^{2}\bigr)e_{15}+\bigl(x^{4}-x^{2}y^{2}-2y^{4}\bigr)e_{16}+\bigl(2x^{4}+x^{2}y^{2}+2y^{4}\bigr)e_{17}\\
&\quad -2xy^{3}e_{18}+\bigl(-2x^{3}y+2xy^{3}\bigr)e_{19}.
\end{aligned}
\]
\[
\begin{aligned}
D_5(f_{20})&=-y^{3}e_{0}+\bigl(-x^{2}y-y^{3}\bigr)e_{1}+2xe_{3}-y^{3}e_{4}+\bigl(-x^{2}y+2y^{3}\bigr)e_{5}\\
&\quad +\bigl(-2x^{2}y^{2}+y^{4}\bigr)e_{6}+\bigl(x^{3}y-xy^{3}\bigr)e_{7}+\bigl(2x^{4}+2x^{2}y^{2}-y^{4}\bigr)e_{8}\\
&\quad +\bigl(2x^{3}y-2xy^{3}\bigr)e_{9}+\bigl(2x^{3}+xy^{2}\bigr)e_{10}+\bigl(-2x^{2}y+y^{3}\bigr)e_{11}\\
&\quad +\bigl(-x^{3}+xy^{2}\bigr)e_{12}+\bigl(-2x^{3}-xy^{2}\bigr)e_{13}-2y^{3}e_{14}+2x^{3}e_{15}\\
&\quad +\bigl(x^{2}y^{2}+y^{4}\bigr)e_{16}+\bigl(-x^{2}y^{2}+y^{4}\bigr)e_{17}-2xy^{3}e_{18}+2x^{3}ye_{19}.
\end{aligned}
\]
\subsection{Differential 6}
The nonredundant polynomial seeds are
\[
\begin{aligned}
D_6(f_{0})&=-ye_{0}+xe_{1}-2ye_{2}+2xe_{3}-ye_{4}+xe_{5}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{1})&=2ye_{0}-2xe_{1}+ye_{2}-xe_{3}-ye_{6}+xe_{7}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{2})&=-2x^{3}e_{0}-2y^{3}e_{1}+\bigl(-x^{3}-2xy^{2}\bigr)e_{2}+\bigl(-2x^{2}y-y^{3}\bigr)e_{3}-2xy^{2}e_{4}\\
&\quad -2x^{2}ye_{5}+\bigl(-x^{3}-xy^{2}\bigr)e_{6}+\bigl(-x^{2}y-y^{3}\bigr)e_{7}-x^{3}e_{8}\\
&\quad +\bigl(2x^{3}-xy^{2}\bigr)e_{9}-y^{3}e_{10}+\bigl(-x^{2}y+2y^{3}\bigr)e_{11}+\bigl(x^{3}-2xy^{2}\bigr)e_{12}\\
&\quad +2x^{3}e_{13}+\bigl(-2x^{2}y+y^{3}\bigr)e_{14}+2y^{3}e_{15}+\bigl(-x^{3}+2xy^{2}\bigr)e_{16}\\
&\quad -2x^{3}e_{17}+\bigl(2x^{2}y-y^{3}\bigr)e_{18}-2y^{3}e_{19}+2x^{3}e_{20}+\bigl(x^{3}+2xy^{2}\bigr)e_{21}\\
&\quad +2y^{3}e_{22}+\bigl(2x^{2}y+y^{3}\bigr)e_{23}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{4})&=-ye_{8}+2ye_{9}+xe_{10}-2xe_{11}-ye_{12}-2ye_{13}+xe_{14}+2xe_{15}-ye_{16}\\
&\quad +ye_{17}+xe_{18}-xe_{19}-2ye_{20}+2xe_{22}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{6})&=-2xye_{0}+2x^{2}e_{1}-xye_{4}+x^{2}e_{5}+2xye_{6}-2x^{2}e_{7}+xye_{8}+2xye_{9}\\
&\quad +\bigl(-2x^{2}-y^{2}\bigr)e_{10}+x^{2}e_{11}+2xye_{12}-xye_{13}+\bigl(x^{2}-2y^{2}\bigr)e_{14}\\
&\quad +2x^{2}e_{15}-xye_{16}+xye_{17}+\bigl(2x^{2}-y^{2}\bigr)e_{18}+\bigl(-2x^{2}-y^{2}\bigr)e_{19}\\
&\quad -2xye_{20}-xye_{21}-x^{2}e_{22}+\bigl(2x^{2}-y^{2}\bigr)e_{23}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{8})&=-2xye_{2}+2x^{2}e_{3}-2xye_{4}+2x^{2}e_{5}+2xye_{6}-2x^{2}e_{7}-2xye_{8}\\
&\quad +2xye_{9}+\bigl(-x^{2}-2y^{2}\bigr)e_{10}+\bigl(x^{2}-2y^{2}\bigr)e_{11}-xye_{13}-y^{2}e_{14}\\
&\quad +\bigl(2x^{2}+2y^{2}\bigr)e_{15}+2xye_{16}+xye_{17}+x^{2}e_{18}+\bigl(-2x^{2}+y^{2}\bigr)e_{19}\\
&\quad +xye_{20}+2xye_{21}+\bigl(-2x^{2}-y^{2}\bigr)e_{22}+x^{2}e_{23}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{10})&=xe_{2}-2xe_{4}-xe_{9}-2ye_{10}-ye_{11}+2xe_{16}-2xe_{17}-ye_{18}\\
&\quad -ye_{19}-xe_{20}+xe_{21}-2ye_{22}-2ye_{23}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{13})&=-xe_{0}-xe_{2}-2xe_{6}-2xe_{8}+2ye_{10}-ye_{11}+xe_{13}+2ye_{14}+ye_{15}\\
&\quad +xe_{16}-2xe_{17}+ye_{19}+2xe_{20}+xe_{21}+2ye_{23}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{16})&=\bigl(-x^{4}-2y^{4}\bigr)e_{0}+\bigl(-x^{3}y+xy^{3}\bigr)e_{1}+\bigl(x^{4}-2x^{2}y^{2}\bigr)e_{2}\\
&\quad +\bigl(x^{3}y+xy^{3}\bigr)e_{3}+\bigl(2x^{2}y^{2}+2y^{4}\bigr)e_{4}-2xy^{3}e_{5}\\
&\quad +\bigl(2x^{4}-x^{2}y^{2}-2y^{4}\bigr)e_{6}+\bigl(2x^{3}y-xy^{3}\bigr)e_{7}+\bigl(-x^{4}+2x^{2}y^{2}-y^{4}\bigr)e_{8}\\
&\quad -x^{2}y^{2}e_{9}+\bigl(2x^{3}y-2xy^{3}\bigr)e_{10}+\bigl(2x^{3}y+2xy^{3}\bigr)e_{11}\\
&\quad +\bigl(x^{4}-x^{2}y^{2}-y^{4}\bigr)e_{12}+\bigl(2x^{4}+2x^{2}y^{2}\bigr)e_{13}+\bigl(2x^{3}y-2xy^{3}\bigr)e_{14}\\
&\quad +\bigl(-x^{4}+y^{4}\bigr)e_{16}+\bigl(x^{4}-y^{4}\bigr)e_{17}-xy^{3}e_{18}+xy^{3}e_{19}\\
&\quad +\bigl(-x^{4}+y^{4}\bigr)e_{20}+\bigl(x^{4}-y^{4}\bigr)e_{21}-xy^{3}e_{22}+xy^{3}e_{23}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{20})&=-xye_{0}+\bigl(2x^{2}+y^{2}\bigr)e_{1}+xye_{2}+\bigl(-2x^{2}-y^{2}\bigr)e_{3}+xye_{4}\\
&\quad +\bigl(-2x^{2}+2y^{2}\bigr)e_{5}-2xye_{6}+\bigl(-x^{2}+y^{2}\bigr)e_{7}+xye_{9}+\bigl(x^{2}-y^{2}\bigr)e_{10}\\
&\quad +x^{2}e_{11}-xye_{12}+2xye_{13}+2y^{2}e_{14}+\bigl(2x^{2}-2y^{2}\bigr)e_{15}-xye_{16}\\
&\quad +\bigl(2x^{2}-y^{2}\bigr)e_{18}+2x^{2}e_{19}-xye_{20}+\bigl(-x^{2}-y^{2}\bigr)e_{22}\\
&\quad +\bigl(-2x^{2}+y^{2}\bigr)e_{23}.
\end{aligned}
\]
\[
\begin{aligned}
D_6(f_{24})&=-xye_{0}+\bigl(2x^{2}+y^{2}\bigr)e_{1}-2xye_{2}+\bigl(-x^{2}+2y^{2}\bigr)e_{3}+2xye_{4}\\
&\quad +\bigl(x^{2}-y^{2}\bigr)e_{5}-2xye_{6}+\bigl(-x^{2}+y^{2}\bigr)e_{7}+xye_{8}-2xye_{9}-x^{2}e_{10}\\
&\quad +2x^{2}e_{11}+xye_{12}-xye_{13}+\bigl(-x^{2}-2y^{2}\bigr)e_{15}+xye_{16}+xye_{17}\\
&\quad +y^{2}e_{18}+\bigl(-2x^{2}+y^{2}\bigr)e_{19}+xye_{20}+xye_{21}+\bigl(-x^{2}+2y^{2}\bigr)e_{22}\\
&\quad +\bigl(x^{2}+y^{2}\bigr)e_{23}.
\end{aligned}
\]
\subsection{Differential 7}
The nonredundant polynomial seeds are
\[
\begin{aligned}
D_7(f_{0})&=x^{2}y^{2}e_{4}+\bigl(x^{4}-2x^{2}y^{2}+y^{4}\bigr)e_{5}+2x^{3}ye_{10}+\bigl(x^{4}-y^{4}\bigr)e_{11}\\
&\quad -2xy^{3}e_{12}+\bigl(-2x^{3}+xy^{2}\bigr)e_{20}+x^{3}e_{21}+\bigl(x^{2}y-2y^{3}\bigr)e_{22}+y^{3}e_{23}\\
&\quad +\bigl(-2x^{3}+xy^{2}\bigr)e_{24}+x^{3}e_{25}+\bigl(x^{2}y-2y^{3}\bigr)e_{26}+y^{3}e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{1})&=\bigl(x^{4}+2x^{2}y^{2}+y^{4}\bigr)e_{4}-x^{2}y^{2}e_{5}+2x^{3}ye_{13}+\bigl(x^{4}-y^{4}\bigr)e_{14}\\
&\quad -2xy^{3}e_{15}+\bigl(2x^{3}-xy^{2}\bigr)e_{20}-x^{3}e_{21}+\bigl(-x^{2}y+2y^{3}\bigr)e_{22}\\
&\quad -y^{3}e_{23}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{2})&=\bigl(-x^{4}+2x^{2}y^{2}-y^{4}\bigr)e_{0}-x^{2}y^{2}e_{1}-x^{2}y^{2}e_{4}\\
&\quad +\bigl(x^{4}+2x^{2}y^{2}+y^{4}\bigr)e_{5}-2xy^{2}e_{6}-2x^{2}ye_{7}-xy^{2}e_{8}-x^{2}ye_{9}\\
&\quad +\bigl(x^{3}y-xy^{3}\bigr)e_{10}+\bigl(-x^{4}+y^{4}\bigr)e_{11}+\bigl(x^{3}y-xy^{3}\bigr)e_{12}\\
&\quad +\bigl(-2x^{3}y+xy^{3}\bigr)e_{13}+\bigl(2x^{4}-2y^{4}\bigr)e_{14}+\bigl(-x^{3}y+2xy^{3}\bigr)e_{15}+2ye_{16}\\
&\quad +2ye_{17}-2xe_{18}-2xe_{19}+\bigl(2x^{3}+2xy^{2}\bigr)e_{20}+\bigl(2x^{3}-2xy^{2}\bigr)e_{21}\\
&\quad +\bigl(2x^{2}y+2y^{3}\bigr)e_{22}+\bigl(-2x^{2}y+2y^{3}\bigr)e_{23}+\bigl(-x^{3}+2xy^{2}\bigr)e_{24}\\
&\quad -2x^{3}e_{25}+\bigl(2x^{2}y-y^{3}\bigr)e_{26}-2y^{3}e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{4})&=x^{2}y^{2}e_{0}+\bigl(-x^{4}-2x^{2}y^{2}-y^{4}\bigr)e_{1}+\bigl(x^{4}-2x^{2}y^{2}+y^{4}\bigr)e_{4}\\
&\quad +x^{2}y^{2}e_{5}+xy^{2}e_{6}+x^{2}ye_{7}-xy^{2}e_{8}-x^{2}ye_{9}+\bigl(2x^{3}y-xy^{3}\bigr)e_{10}\\
&\quad +\bigl(-2x^{4}+2y^{4}\bigr)e_{11}+\bigl(x^{3}y-2xy^{3}\bigr)e_{12}+\bigl(-2x^{3}y-2xy^{3}\bigr)e_{13}\\
&\quad +\bigl(2x^{4}-2y^{4}\bigr)e_{14}+\bigl(2x^{3}y+2xy^{3}\bigr)e_{15}-2ye_{17}+2xe_{19}\\
&\quad +\bigl(x^{3}-2xy^{2}\bigr)e_{20}+2x^{3}e_{21}+\bigl(-2x^{2}y+y^{3}\bigr)e_{22}+2y^{3}e_{23}-2x^{3}e_{24}\\
&\quad +\bigl(-x^{3}-2xy^{2}\bigr)e_{25}-2y^{3}e_{26}+\bigl(-2x^{2}y-y^{3}\bigr)e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{6})&=-x^{2}y^{2}e_{0}+\bigl(-2x^{4}+2x^{2}y^{2}-2y^{4}\bigr)e_{1}+\bigl(-2x^{4}-x^{2}y^{2}-2y^{4}\bigr)e_{4}\\
&\quad -2x^{2}y^{2}e_{5}+\bigl(-x^{3}-2xy^{2}\bigr)e_{6}+\bigl(-2x^{2}y-y^{3}\bigr)e_{7}+\bigl(2x^{3}-2xy^{2}\bigr)e_{8}\\
&\quad +\bigl(-2x^{2}y+2y^{3}\bigr)e_{9}+x^{3}ye_{10}+\bigl(-x^{4}+y^{4}\bigr)e_{11}-xy^{3}e_{12}\\
&\quad -2xy^{3}e_{13}+2x^{3}ye_{15}+2ye_{16}-ye_{17}-2xe_{18}+xe_{19}+x^{3}e_{20}\\
&\quad +\bigl(-2x^{3}+xy^{2}\bigr)e_{21}+y^{3}e_{22}+\bigl(x^{2}y-2y^{3}\bigr)e_{23}+\bigl(x^{3}+xy^{2}\bigr)e_{24}\\
&\quad +\bigl(x^{3}-xy^{2}\bigr)e_{25}+\bigl(x^{2}y+y^{3}\bigr)e_{26}+\bigl(-x^{2}y+y^{3}\bigr)e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{8})&=-xy^{3}e_{0}+\bigl(2x^{2}+2y^{2}\bigr)e_{2}+\bigl(2x^{2}-2y^{2}\bigr)e_{3}-2x^{3}ye_{4}\\
&\quad +\bigl(-x^{3}y+xy^{3}\bigr)e_{5}+y^{3}e_{6}-2xy^{2}e_{7}+\bigl(-x^{2}y-y^{3}\bigr)e_{8}\\
&\quad +\bigl(x^{3}+2xy^{2}\bigr)e_{9}+\bigl(2x^{4}+2x^{2}y^{2}\bigr)e_{10}+\bigl(x^{3}y+xy^{3}\bigr)e_{11}\\
&\quad +\bigl(2x^{4}-x^{2}y^{2}\bigr)e_{12}+\bigl(2x^{4}+2x^{2}y^{2}\bigr)e_{13}+\bigl(x^{3}y+xy^{3}\bigr)e_{14}\\
&\quad +\bigl(2x^{4}-x^{2}y^{2}\bigr)e_{15}+2xe_{16}-xe_{17}+ye_{18}-y^{3}e_{20}-y^{3}e_{21}\\
&\quad +\bigl(2x^{3}-xy^{2}\bigr)e_{22}+\bigl(-2x^{3}-xy^{2}\bigr)e_{23}-2y^{3}e_{24}+\bigl(x^{2}y+y^{3}\bigr)e_{25}\\
&\quad +\bigl(2x^{3}-xy^{2}\bigr)e_{26}+\bigl(-2x^{3}-xy^{2}\bigr)e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{11})&=-xy^{3}e_{1}+\bigl(-2x^{2}+2y^{2}\bigr)e_{2}-y^{2}e_{3}+\bigl(x^{3}y+xy^{3}\bigr)e_{4}+2x^{3}ye_{5}\\
&\quad +\bigl(x^{2}y+y^{3}\bigr)e_{6}+\bigl(-x^{3}-2xy^{2}\bigr)e_{7}+\bigl(x^{2}y+2y^{3}\bigr)e_{8}+\bigl(-x^{3}+xy^{2}\bigr)e_{9}\\
&\quad +\bigl(-2x^{4}-2x^{2}y^{2}\bigr)e_{10}+\bigl(-x^{3}y-xy^{3}\bigr)e_{11}+\bigl(-2x^{4}+x^{2}y^{2}\bigr)e_{12}\\
&\quad +2xe_{16}-2xe_{17}-ye_{18}-ye_{19}+2y^{3}e_{20}+\bigl(-x^{2}y-y^{3}\bigr)e_{21}\\
&\quad +\bigl(-2x^{3}+xy^{2}\bigr)e_{22}+\bigl(2x^{3}+xy^{2}\bigr)e_{23}+y^{3}e_{24}+\bigl(-x^{2}y-2y^{3}\bigr)e_{25}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{14})&=-xy^{3}e_{0}-2xy^{3}e_{1}+2y^{2}e_{2}+\bigl(x^{2}+y^{2}\bigr)e_{3}+\bigl(2x^{3}y+2xy^{3}\bigr)e_{4}\\
&\quad -x^{3}ye_{5}-2x^{2}ye_{6}+2x^{3}e_{7}+\bigl(-2x^{4}-2x^{2}y^{2}\bigr)e_{10}\\
&\quad +\bigl(-x^{3}y-xy^{3}\bigr)e_{11}+\bigl(-2x^{4}+x^{2}y^{2}\bigr)e_{12}+\bigl(2x^{4}+2x^{2}y^{2}\bigr)e_{13}\\
&\quad +\bigl(x^{3}y+xy^{3}\bigr)e_{14}+\bigl(2x^{4}-x^{2}y^{2}\bigr)e_{15}-xe_{16}+2xe_{17}-ye_{19}\\
&\quad +\bigl(-2x^{2}y-2y^{3}\bigr)e_{20}+\bigl(-x^{2}y+y^{3}\bigr)e_{21}+\bigl(x^{3}-2xy^{2}\bigr)e_{22}+2x^{3}e_{23}\\
&\quad -x^{2}ye_{24}+\bigl(2x^{2}y+2y^{3}\bigr)e_{25}-x^{3}e_{26}+\bigl(2x^{3}-xy^{2}\bigr)e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{17})&=2xy^{3}e_{0}+xy^{3}e_{1}+\bigl(-x^{2}-y^{2}\bigr)e_{2}+\bigl(-x^{2}+y^{2}\bigr)e_{3}\\
&\quad +\bigl(2x^{3}y-2xy^{3}\bigr)e_{4}+\bigl(-2x^{3}y-2xy^{3}\bigr)e_{5}-2x^{2}ye_{8}+2x^{3}e_{9}\\
&\quad +\bigl(-2x^{4}-2x^{2}y^{2}\bigr)e_{10}+\bigl(-x^{3}y-xy^{3}\bigr)e_{11}+\bigl(-2x^{4}+x^{2}y^{2}\bigr)e_{12}\\
&\quad +\bigl(x^{4}+x^{2}y^{2}\bigr)e_{13}+\bigl(-2x^{3}y-2xy^{3}\bigr)e_{14}+\bigl(x^{4}+2x^{2}y^{2}\bigr)e_{15}\\
&\quad -2xe_{16}+xe_{17}-ye_{18}+x^{2}ye_{20}+\bigl(-2x^{2}y-2y^{3}\bigr)e_{21}+x^{3}e_{22}\\
&\quad +\bigl(-2x^{3}+xy^{2}\bigr)e_{23}+\bigl(-x^{2}y-2y^{3}\bigr)e_{24}+\bigl(2x^{2}y-y^{3}\bigr)e_{25}\\
&\quad +\bigl(2x^{3}-2xy^{2}\bigr)e_{26}+xy^{2}e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{20})&=-xy^{3}e_{0}+x^{2}e_{2}+\bigl(-2x^{2}+y^{2}\bigr)e_{3}-2x^{3}ye_{4}+\bigl(-x^{3}y+xy^{3}\bigr)e_{5}\\
&\quad +x^{2}ye_{6}-x^{3}e_{7}+\bigl(x^{2}y-2y^{3}\bigr)e_{8}+\bigl(-x^{3}-xy^{2}\bigr)e_{9}\\
&\quad +\bigl(-x^{4}-2y^{4}\bigr)e_{10}-2xy^{3}e_{11}-x^{2}y^{2}e_{12}+\bigl(-x^{4}-x^{2}y^{2}-y^{4}\bigr)e_{13}\\
&\quad +\bigl(2x^{4}+x^{2}y^{2}+2y^{4}\bigr)e_{15}+xe_{16}+xe_{17}+ye_{18}-ye_{19}\\
&\quad +\bigl(2x^{2}y+2y^{3}\bigr)e_{20}+\bigl(x^{2}y+2y^{3}\bigr)e_{21}+\bigl(2x^{3}+2xy^{2}\bigr)e_{22}\\
&\quad +\bigl(2x^{3}-2xy^{2}\bigr)e_{23}+\bigl(x^{2}y-2y^{3}\bigr)e_{24}+\bigl(-2x^{2}y-y^{3}\bigr)e_{25}\\
&\quad +\bigl(-2x^{3}-2xy^{2}\bigr)e_{26}+\bigl(-2x^{3}+2xy^{2}\bigr)e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{23})&=-xy^{3}e_{1}+\bigl(2x^{2}-y^{2}\bigr)e_{2}+\bigl(-2x^{2}-y^{2}\bigr)e_{3}+\bigl(x^{3}y+xy^{3}\bigr)e_{4}\\
&\quad +2x^{3}ye_{5}+\bigl(-x^{2}y+2y^{3}\bigr)e_{6}+\bigl(x^{3}+xy^{2}\bigr)e_{7}+2y^{3}e_{8}+xy^{2}e_{9}\\
&\quad +\bigl(x^{4}+x^{2}y^{2}+y^{4}\bigr)e_{10}+\bigl(-2x^{4}-x^{2}y^{2}-2y^{4}\bigr)e_{12}\\
&\quad +\bigl(x^{2}y^{2}-y^{4}\bigr)e_{13}-2xy^{3}e_{14}+\bigl(-2x^{4}-2x^{2}y^{2}-2y^{4}\bigr)e_{15}-xe_{17}\\
&\quad -2ye_{18}-ye_{19}+\bigl(-x^{2}y+2y^{3}\bigr)e_{20}+\bigl(2x^{2}y+y^{3}\bigr)e_{21}\\
&\quad +\bigl(2x^{3}+2xy^{2}\bigr)e_{22}+\bigl(2x^{3}-2xy^{2}\bigr)e_{23}+\bigl(x^{2}y-y^{3}\bigr)e_{24}\\
&\quad +\bigl(-2x^{2}y-2y^{3}\bigr)e_{25}+\bigl(-x^{3}-xy^{2}\bigr)e_{26}+\bigl(-x^{3}+xy^{2}\bigr)e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{26})&=xy^{3}e_{0}+\bigl(-x^{2}+y^{2}\bigr)e_{2}+2y^{2}e_{3}+2x^{3}ye_{4}+\bigl(x^{3}y-xy^{3}\bigr)e_{5}\\
&\quad +\bigl(-x^{2}y-y^{3}\bigr)e_{6}+\bigl(x^{3}+2xy^{2}\bigr)e_{7}+\bigl(2x^{2}y-2y^{3}\bigr)e_{8}\\
&\quad +\bigl(-2x^{3}-xy^{2}\bigr)e_{9}+\bigl(x^{4}+2y^{4}\bigr)e_{10}+\bigl(-x^{3}y+2xy^{3}\bigr)e_{11}\\
&\quad +\bigl(-x^{4}+x^{2}y^{2}+y^{4}\bigr)e_{12}-2x^{3}ye_{14}+\bigl(-2x^{4}+2y^{4}\bigr)e_{15}-xe_{16}\\
&\quad +ye_{18}+2ye_{19}+\bigl(2x^{2}y-y^{3}\bigr)e_{20}-2x^{2}ye_{21}+\bigl(-x^{3}+xy^{2}\bigr)e_{22}\\
&\quad +2xy^{2}e_{23}+\bigl(2x^{2}y+y^{3}\bigr)e_{24}+\bigl(2x^{2}y+y^{3}\bigr)e_{25}+\bigl(-x^{3}+2xy^{2}\bigr)e_{26}\\
&\quad -2x^{3}e_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_7(f_{29})&=xy^{3}e_{1}-2y^{2}e_{2}+\bigl(-x^{2}-y^{2}\bigr)e_{3}+\bigl(-x^{3}y-xy^{3}\bigr)e_{4}-2x^{3}ye_{5}\\
&\quad +\bigl(-2x^{2}y+2y^{3}\bigr)e_{6}+\bigl(2x^{3}+xy^{2}\bigr)e_{7}+\bigl(2x^{2}y+y^{3}\bigr)e_{8}\\
&\quad +\bigl(-2x^{3}-2xy^{2}\bigr)e_{9}+2x^{3}ye_{11}+\bigl(2x^{4}-2y^{4}\bigr)e_{12}+\bigl(x^{4}+2y^{4}\bigr)e_{13}\\
&\quad +\bigl(x^{3}y+2xy^{3}\bigr)e_{14}+\bigl(x^{4}+x^{2}y^{2}-y^{4}\bigr)e_{15}+xe_{16}+xe_{17}+ye_{18}\\
&\quad -ye_{19}+\bigl(-2x^{2}y-y^{3}\bigr)e_{20}+\bigl(-2x^{2}y-y^{3}\bigr)e_{21}+\bigl(x^{3}-2xy^{2}\bigr)e_{22}\\
&\quad +2x^{3}e_{23}-2y^{3}e_{24}+\bigl(x^{2}y-y^{3}\bigr)e_{25}-xy^{2}e_{26}+\bigl(2x^{3}+2xy^{2}\bigr)e_{27}.
\end{aligned}
\]
\subsection{Differential 8}
The nonredundant polynomial seeds are
\[
\begin{aligned}
D_8(f_{0})&=\bigl(x^{2}+2y^{2}\bigr)e_{8}-2xye_{9}+\bigl(2x^{2}+y^{2}\bigr)e_{10}-y^{2}e_{11}+xye_{12}\\
&\quad -x^{2}e_{13}+\bigl(-x^{2}-y^{2}\bigr)e_{14}+xye_{15}+\bigl(-x^{2}-y^{2}\bigr)e_{16}+\bigl(x^{2}-y^{2}\bigr)e_{17}\\
&\quad +xye_{18}+\bigl(-x^{2}+y^{2}\bigr)e_{19}+\bigl(2x^{2}-2y^{2}\bigr)e_{20}+2xye_{21}\\
&\quad +\bigl(-2x^{2}+2y^{2}\bigr)e_{22}-x^{2}e_{23}-y^{2}e_{25}+x^{2}e_{26}+y^{2}e_{28}\\
&\quad +\bigl(-2x^{2}-2y^{2}\bigr)e_{29}+2xye_{30}+\bigl(-2x^{2}-2y^{2}\bigr)e_{31}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{2})&=xe_{0}-xe_{1}-2ye_{14}+2xe_{15}-2ye_{17}+2xe_{18}-2ye_{20}+2xe_{21}\\
&\quad +2ye_{23}-2xe_{24}-ye_{26}+xe_{27}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{4})&=xe_{0}+2xe_{1}+2ye_{14}-2xe_{15}-2ye_{20}+2xe_{21}+ye_{23}-xe_{24}-ye_{29}\\
&\quad +xe_{30}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{6})&=xy^{3}e_{0}+2xy^{3}e_{1}-xy^{3}e_{2}+\bigl(x^{3}y+2xy^{3}\bigr)e_{3}+\bigl(2x^{3}y-2xy^{3}\bigr)e_{4}\\
&\quad +\bigl(-2x^{3}y-2xy^{3}\bigr)e_{5}+2x^{3}ye_{6}+\bigl(x^{3}y-xy^{3}\bigr)e_{7}\\
&\quad +\bigl(x^{4}+x^{2}y^{2}+2y^{4}\bigr)e_{8}+2xy^{3}e_{9}+\bigl(-2x^{4}+x^{2}y^{2}-2y^{4}\bigr)e_{10}\\
&\quad +\bigl(-x^{4}-x^{2}y^{2}\bigr)e_{11}+2xy^{3}e_{12}+\bigl(2x^{4}-2x^{2}y^{2}+2y^{4}\bigr)e_{13}\\
&\quad -2y^{4}e_{14}+\bigl(x^{3}y+xy^{3}\bigr)e_{15}+\bigl(x^{4}+x^{2}y^{2}-y^{4}\bigr)e_{16}\\
&\quad +\bigl(-2x^{4}-y^{4}\bigr)e_{17}+2xy^{3}e_{18}-x^{2}y^{2}e_{19}+\bigl(x^{4}-2x^{2}y^{2}-2y^{4}\bigr)e_{20}\\
&\quad +\bigl(2x^{3}y-xy^{3}\bigr)e_{21}+\bigl(x^{4}-2x^{2}y^{2}+2y^{4}\bigr)e_{22}\\
&\quad +\bigl(-2x^{4}-x^{2}y^{2}+2y^{4}\bigr)e_{23}-2xy^{3}e_{24}+\bigl(2x^{4}+2y^{4}\bigr)e_{25}\\
&\quad +\bigl(-x^{4}-x^{2}y^{2}+y^{4}\bigr)e_{26}+\bigl(-x^{3}y-xy^{3}\bigr)e_{27}+\bigl(x^{4}-2y^{4}\bigr)e_{28}\\
&\quad +\bigl(-2x^{4}+2x^{2}y^{2}-2y^{4}\bigr)e_{29}+2x^{3}ye_{30}+\bigl(-2x^{4}+2x^{2}y^{2}-y^{4}\bigr)e_{31}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{9})&=-2xy^{3}e_{0}-xy^{3}e_{1}+\bigl(2x^{3}y+2xy^{3}\bigr)e_{2}-x^{3}ye_{3}-xy^{3}e_{4}\\
&\quad +\bigl(x^{3}y+2xy^{3}\bigr)e_{5}+\bigl(-x^{3}y-xy^{3}\bigr)e_{6}-2x^{3}ye_{7}+\bigl(x^{4}+x^{2}y^{2}\bigr)e_{8}\\
&\quad -2xy^{3}e_{9}+\bigl(-2x^{4}+2x^{2}y^{2}-2y^{4}\bigr)e_{10}+\bigl(2x^{4}+2x^{2}y^{2}+2y^{4}\bigr)e_{11}\\
&\quad +\bigl(x^{4}-2x^{2}y^{2}+y^{4}\bigr)e_{13}+\bigl(2x^{4}+y^{4}\bigr)e_{14}-2xy^{3}e_{15}+x^{2}y^{2}e_{16}\\
&\quad +\bigl(2x^{4}-y^{4}\bigr)e_{17}+\bigl(x^{3}y-xy^{3}\bigr)e_{18}+\bigl(x^{4}+2x^{2}y^{2}-y^{4}\bigr)e_{19}\\
&\quad +\bigl(2x^{4}+x^{2}y^{2}-2y^{4}\bigr)e_{20}+2xy^{3}e_{21}+\bigl(-2x^{4}-2y^{4}\bigr)e_{22}\\
&\quad +\bigl(-2x^{4}-x^{2}y^{2}+y^{4}\bigr)e_{23}+\bigl(2x^{3}y+xy^{3}\bigr)e_{24}+\bigl(-x^{4}-2x^{2}y^{2}\bigr)e_{25}\\
&\quad +\bigl(2x^{4}-2x^{2}y^{2}+2y^{4}\bigr)e_{26}-2x^{3}ye_{27}+\bigl(2x^{4}-2x^{2}y^{2}+y^{4}\bigr)e_{28}\\
&\quad +\bigl(x^{4}+2x^{2}y^{2}-2y^{4}\bigr)e_{29}+\bigl(2x^{3}y-xy^{3}\bigr)e_{30}\\
&\quad +\bigl(-2x^{4}-2x^{2}y^{2}-y^{4}\bigr)e_{31}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{12})&=-2x^{2}e_{0}+2x^{2}e_{1}+x^{2}e_{4}+\bigl(-2x^{2}+y^{2}\bigr)e_{5}+\bigl(-2x^{2}-y^{2}\bigr)e_{6}+x^{2}e_{7}\\
&\quad -2xye_{8}+\bigl(2x^{2}+2y^{2}\bigr)e_{9}+2xye_{10}+2xye_{11}+\bigl(-2x^{2}-2y^{2}\bigr)e_{12}\\
&\quad -2xye_{13}+2xye_{14}+\bigl(-2x^{2}+2y^{2}\bigr)e_{15}+2xye_{16}+xye_{17}\\
&\quad +\bigl(-x^{2}-2y^{2}\bigr)e_{18}-2xye_{19}+xye_{20}+\bigl(-x^{2}-2y^{2}\bigr)e_{21}-2xye_{22}\\
&\quad -2xye_{23}+\bigl(2x^{2}-y^{2}\bigr)e_{24}-xye_{25}+2xye_{26}-2x^{2}e_{27}-2xye_{29}\\
&\quad +2x^{2}e_{30}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{15})&=-2x^{2}e_{0}+x^{2}e_{1}-2y^{2}e_{2}+\bigl(-x^{2}-y^{2}\bigr)e_{3}+x^{2}e_{4}+\bigl(-2x^{2}+y^{2}\bigr)e_{5}\\
&\quad +\bigl(-2x^{2}+y^{2}\bigr)e_{6}+\bigl(2x^{2}+y^{2}\bigr)e_{7}-2xye_{8}+\bigl(2x^{2}+2y^{2}\bigr)e_{9}+2xye_{10}\\
&\quad +xye_{11}+\bigl(-x^{2}-y^{2}\bigr)e_{12}-xye_{13}-xye_{14}+\bigl(x^{2}+2y^{2}\bigr)e_{15}+2xye_{16}\\
&\quad +xye_{17}+\bigl(-x^{2}-y^{2}\bigr)e_{18}-xye_{19}+2xye_{20}+\bigl(-2x^{2}+y^{2}\bigr)e_{21}+xye_{22}\\
&\quad -2xye_{23}+\bigl(2x^{2}-y^{2}\bigr)e_{24}-xye_{25}+2xye_{26}-2x^{2}e_{27}-xye_{29}\\
&\quad +x^{2}e_{30}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{18})&=-x^{2}e_{0}-x^{2}e_{1}+\bigl(-x^{2}-2y^{2}\bigr)e_{2}+\bigl(x^{2}-2y^{2}\bigr)e_{3}+y^{2}e_{4}\\
&\quad +\bigl(-2x^{2}-2y^{2}\bigr)e_{5}-2y^{2}e_{6}+\bigl(-x^{2}-y^{2}\bigr)e_{7}+2xye_{8}-2x^{2}e_{9}\\
&\quad -y^{2}e_{12}-xye_{13}+y^{2}e_{15}+xye_{16}+xye_{17}+\bigl(-x^{2}+2y^{2}\bigr)e_{18}\\
&\quad +2xye_{19}-2xye_{20}+\bigl(2x^{2}-y^{2}\bigr)e_{21}-xye_{22}+2xye_{23}-2x^{2}e_{24}\\
&\quad +xye_{29}+\bigl(-x^{2}-y^{2}\bigr)e_{30}-xye_{31}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{21})&=x^{2}e_{0}+2x^{2}e_{4}+\bigl(x^{2}+2y^{2}\bigr)e_{5}+\bigl(-x^{2}+y^{2}\bigr)e_{6}+2y^{2}e_{7}+y^{2}e_{9}\\
&\quad +xye_{10}+2xye_{11}+\bigl(-2x^{2}+y^{2}\bigr)e_{12}+xye_{13}-xye_{14}+\bigl(x^{2}-2y^{2}\bigr)e_{15}\\
&\quad -2xye_{16}-xye_{17}+\bigl(x^{2}-y^{2}\bigr)e_{18}-xye_{19}-2xye_{20}+2x^{2}e_{21}\\
&\quad +xye_{23}+\bigl(-x^{2}-y^{2}\bigr)e_{24}-xye_{25}-xye_{26}+\bigl(x^{2}+y^{2}\bigr)e_{27}+xye_{28}\\
&\quad -xye_{29}+\bigl(x^{2}+y^{2}\bigr)e_{30}+xye_{31}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{24})&=\bigl(2x^{2}y+2y^{3}\bigr)e_{0}+\bigl(-2x^{2}y+2y^{3}\bigr)e_{1}+\bigl(2x^{2}y-2y^{3}\bigr)e_{2}-x^{2}ye_{3}\\
&\quad +\bigl(x^{2}y+y^{3}\bigr)e_{6}+\bigl(-x^{2}y+y^{3}\bigr)e_{7}+\bigl(-2x^{3}+2xy^{2}\bigr)e_{8}\\
&\quad +\bigl(-2x^{2}y-y^{3}\bigr)e_{9}+\bigl(2x^{3}-xy^{2}\bigr)e_{10}+\bigl(2x^{3}-2xy^{2}\bigr)e_{11}+2y^{3}e_{12}\\
&\quad -x^{3}e_{13}+xy^{2}e_{14}+\bigl(x^{2}y+y^{3}\bigr)e_{15}-xy^{2}e_{16}+\bigl(-2x^{3}+2xy^{2}\bigr)e_{17}\\
&\quad +\bigl(x^{2}y+y^{3}\bigr)e_{18}+\bigl(-2x^{3}+2xy^{2}\bigr)e_{19}+\bigl(-2x^{3}+2xy^{2}\bigr)e_{20}\\
&\quad +\bigl(x^{2}y+y^{3}\bigr)e_{21}+\bigl(-2x^{3}+2xy^{2}\bigr)e_{22}+\bigl(-2x^{3}+xy^{2}\bigr)e_{23}\\
&\quad +\bigl(-2x^{3}-2xy^{2}\bigr)e_{25}-2x^{3}e_{26}+\bigl(2x^{2}y-2y^{3}\bigr)e_{27}-x^{3}e_{28}\\
&\quad +\bigl(-2x^{3}-2xy^{2}\bigr)e_{29}+\bigl(-x^{2}y+2y^{3}\bigr)e_{30}+\bigl(2x^{3}+xy^{2}\bigr)e_{31}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{28})&=-2xe_{2}-xe_{3}-xe_{4}+xe_{5}+ye_{8}+2xe_{9}-ye_{10}+ye_{11}+2xe_{12}+ye_{13}\\
&\quad -ye_{14}-2xe_{15}+ye_{16}-ye_{17}-2xe_{18}-ye_{19}+2ye_{20}-xe_{21}\\
&\quad +2ye_{22}-ye_{25}-2ye_{26}+xe_{27}-ye_{29}-2xe_{30}+2ye_{31}.
\end{aligned}
\]
\[
\begin{aligned}
D_8(f_{32})&=2xe_{2}-xe_{4}+xe_{5}-2xe_{6}+xe_{7}-2ye_{8}+xe_{9}-ye_{11}-2xe_{12}\\
&\quad -2ye_{14}+xe_{15}-2ye_{16}-2ye_{17}+xe_{18}-ye_{20}-2xe_{21}+2ye_{22}\\
&\quad +ye_{23}+2xe_{24}+2ye_{25}-2ye_{26}+xe_{27}.
\end{aligned}
\]

% END sections/green150_polynomial_data.tex

% BEGIN sections/green150_map_data.tex
% Polynomial map data for G^circ.  No actual Green identification is asserted.
\subsection{Cyclic coefficient functionals and comparison vectors}
\label{g150:cyclic-map-data}
Retain the basis $e_j^{(n)}$ of the top of $P_n$ in the
polynomial resolution of Proposition~\ref{g150:model-resolution};
indices start at zero.  Write $\delta_{a,b;j}$ for the coefficient
functional of $x^ay^b e_j^{(0)}$ on the degree-five part of
$P_0$.  The following eight functionals are restricted
to its $E_Q$-weight-$31$ component:
\begin{align*}
\ell_0&=\delta_{0,4;8}+\delta_{0,4;9}+\delta_{1,2;2}+3\delta_{1,2;4}+4\delta_{1,2;5}\\
&\quad+4\delta_{2,1;3}+\delta_{2,1;6}+\delta_{3,0;2}+2\delta_{4,0;8}+2\delta_{4,0;9}\\[2pt]
\ell_1&=2\delta_{0,3;3}+3\delta_{0,3;6}+4\delta_{0,4;8}+\delta_{0,4;9}+4\delta_{1,2;2}\\
&\quad+2\delta_{1,2;4}+3\delta_{1,2;7}+2\delta_{2,1;3}+\delta_{3,0;4}+4\delta_{4,0;8}\\
&\quad+\delta_{4,0;9}\\[2pt]
\ell_2&=2\delta_{0,4;8}+3\delta_{1,2;2}+4\delta_{1,2;5}+3\delta_{1,2;7}+2\delta_{2,1;3}\\
&\quad+\delta_{2,1;6}+\delta_{3,0;5}+4\delta_{4,0;8}\\[2pt]
\ell_3&=\delta_{0,3;3}+3\delta_{0,3;6}+\delta_{0,4;8}+3\delta_{0,4;9}+\delta_{1,2;4}\\
&\quad+4\delta_{1,2;5}+3\delta_{1,2;7}+2\delta_{2,1;6}+\delta_{3,0;7}+\delta_{4,0;8}\\
&\quad+3\delta_{4,0;9}\\[2pt]
\ell_4&=\delta_{0,4;8}+3\delta_{0,4;9}+2\delta_{1,2;4}+\delta_{1,2;7}+4\delta_{2,1;6}\\
&\quad+\delta_{3,1;10}+3\delta_{4,0;8}+4\delta_{4,0;9}\\[2pt]
\ell_5&=2\delta_{0,4;8}+4\delta_{0,4;9}+\delta_{1,2;4}+\delta_{1,2;7}+3\delta_{2,1;3}\\
&\quad+\delta_{2,1;6}+\delta_{3,1;11}+\delta_{4,0;8}+2\delta_{4,0;9}\\[2pt]
\ell_6&=\delta_{0,3;3}+2\delta_{0,4;8}+2\delta_{0,4;9}+2\delta_{1,2;2}+4\delta_{1,2;4}\\
&\quad+3\delta_{1,2;5}+\delta_{3,2;0}+2\delta_{4,0;8}+2\delta_{4,0;9}\\[2pt]
\ell_7&=4\delta_{0,3;3}+4\delta_{0,3;6}+4\delta_{0,4;8}+3\delta_{0,4;9}+2\delta_{1,2;2}\\
&\quad+\delta_{1,2;4}+4\delta_{1,2;5}+\delta_{1,2;7}+\delta_{3,2;1}+4\delta_{4,0;8}\\
&\quad+3\delta_{4,0;9}.
\end{align*}
They annihilate $D_1(P_{1,5,31})$.  Applied to $x^3w$,
where $w$ is the general degree-two vector used in
Proposition~\ref{g150:model-cyclic-line}, they give exactly the eight
displayed coefficient equations.  These assertions follow by
substitution in the displayed polynomial columns of $D_1$.

Here are the polynomial comparison vectors for the two cyclic
generators.  Each $s_n^{(q)}$ lies in $P_n$ and has
internal degree $2+(0,3,5,8,10,13)_n$.  Its $E_Q$-weight is
$\chi_{0,1}\beta^{(0,3,5,8,10,13)_n}$.
The two vectors $s_0^{(q)}$ give the generators used in
Proposition~\ref{g150:model-cyclic-line}.
\begin{align*}
s_0^{(0)}&=3y^{2}e^{(0)}_{0}+2y^{2}e^{(0)}_{1}+3e^{(0)}_{2}+4e^{(0)}_{4}\\
&\quad+2e^{(0)}_{7}+xe^{(0)}_{9}+ye^{(0)}_{10}+3ye^{(0)}_{11}\\[3pt]
s_1^{(0)}&=2xe^{(1)}_{0}+4xe^{(1)}_{1}+3e^{(1)}_{2}+e^{(1)}_{4}\\
&\quad+4xye^{(1)}_{6}+xye^{(1)}_{7}+(y^{2}+x^{2})e^{(1)}_{8}+(2y^{2}+x^{2})e^{(1)}_{9}\\
&\quad+e^{(1)}_{11}\\[3pt]
s_2^{(0)}&=2e^{(2)}_{1}+3e^{(2)}_{3}+2xe^{(2)}_{4}+3ye^{(2)}_{5}\\
&\quad+xe^{(2)}_{6}+xe^{(2)}_{7}+4ye^{(2)}_{8}+4xe^{(2)}_{9}\\
&\quad+4e^{(2)}_{12}+e^{(2)}_{13}\\[3pt]
s_3^{(0)}&=(4y^{2}+x^{2})e^{(3)}_{4}+3y^{2}e^{(3)}_{5}+4e^{(3)}_{6}+3e^{(3)}_{11}\\
&\quad+3e^{(3)}_{12}+2e^{(3)}_{15}+4e^{(3)}_{17}\\[3pt]
s_4^{(0)}&=3e^{(4)}_{1}+e^{(4)}_{4}+e^{(4)}_{5}+ye^{(4)}_{6}\\
&\quad+2xe^{(4)}_{7}+2ye^{(4)}_{8}+4xe^{(4)}_{9}+4e^{(4)}_{11}\\
&\quad+3e^{(4)}_{14}+3ye^{(4)}_{16}+2ye^{(4)}_{17}+2xe^{(4)}_{18}\\
&\quad+xe^{(4)}_{19}\\[3pt]
s_5^{(0)}&=4e^{(5)}_{1}+3e^{(5)}_{3}+2e^{(5)}_{5}+2e^{(5)}_{7}\\
&\quad+4e^{(5)}_{10}+2e^{(5)}_{11}+4e^{(5)}_{14}+e^{(5)}_{15}\\
&\quad+e^{(5)}_{18}+2e^{(5)}_{19}+3e^{(5)}_{22}+3e^{(5)}_{23}\\[3pt]
s_0^{(1)}&=4y^{2}e^{(0)}_{0}+2y^{2}e^{(0)}_{1}+4e^{(0)}_{2}+4e^{(0)}_{5}\\
&\quad+4e^{(0)}_{7}+4xe^{(0)}_{8}+4xe^{(0)}_{9}+2ye^{(0)}_{10}\\
&\quad+3ye^{(0)}_{11}\\[3pt]
s_1^{(1)}&=2xe^{(1)}_{0}+3xe^{(1)}_{1}+3e^{(1)}_{2}+4xye^{(1)}_{6}\\
&\quad+3xye^{(1)}_{7}+(3y^{2}+4x^{2})e^{(1)}_{8}+4y^{2}e^{(1)}_{9}+4e^{(1)}_{10}\\
&\quad+4e^{(1)}_{11}\\[3pt]
s_2^{(1)}&=2e^{(2)}_{1}+4e^{(2)}_{3}+4xe^{(2)}_{4}+ye^{(2)}_{5}\\
&\quad+xe^{(2)}_{6}+xe^{(2)}_{7}+4ye^{(2)}_{8}+2xe^{(2)}_{9}\\
&\quad+4e^{(2)}_{12}+3e^{(2)}_{13}\\[3pt]
s_3^{(1)}&=2y^{2}e^{(3)}_{4}+(y^{2}+x^{2})e^{(3)}_{5}+2e^{(3)}_{8}+4e^{(3)}_{9}\\
&\quad+2e^{(3)}_{11}+3e^{(3)}_{12}+e^{(3)}_{14}+e^{(3)}_{15}\\
&\quad+e^{(3)}_{17}\\[3pt]
s_4^{(1)}&=2e^{(4)}_{0}+2e^{(4)}_{1}+4e^{(4)}_{4}+3ye^{(4)}_{6}\\
&\quad+xe^{(4)}_{7}+4ye^{(4)}_{8}+3xe^{(4)}_{9}+2e^{(4)}_{11}\\
&\quad+e^{(4)}_{14}+4ye^{(4)}_{16}+2ye^{(4)}_{17}+4xe^{(4)}_{18}\\
&\quad+3xe^{(4)}_{19}\\[3pt]
s_5^{(1)}&=2e^{(5)}_{1}+e^{(5)}_{3}+3e^{(5)}_{5}+3e^{(5)}_{11}\\
&\quad+4e^{(5)}_{14}+e^{(5)}_{15}+e^{(5)}_{18}+4e^{(5)}_{19}\\
&\quad+2e^{(5)}_{23}.
\end{align*}
Direct multiplication in $R=k[x,y]/(x^5,y^5)$ gives
\[
 D_ns_n^{(q)}=x^{a_n}s_{n-1}^{(q)},\qquad
 (a_1,a_2,a_3,a_4,a_5)=(3,2,3,2,3),\qquad q=0,1.
\]
In particular, $x^3s_0^{(q)}$ belongs to $\operatorname{im}D_1$.
Every identity is polynomial; no rank computation is an input.

% END sections/green150_map_data.tex

% BEGIN sections/green150_graph_data.tex
% Literal mathematical coefficients for graph_parameterization.tex.
\section{Polynomial data for the homogeneous graph family}
\label{graph:polynomial-data}

All coefficients in this appendix lie in $k=\mathbf F_5$, and
$R=k[x,y]/(x^5,y^5)$.  We use the fixed simple-module matrices.
On the two $T_8$ heads write $u_0,u_1,u_2;u_3,u_4,u_5$.
On $P(T_4)\oplus P(T_{10})$ write
$a_0,a_1;d_0,d_1,d_2,d_3$.
The auxiliary head degrees are respectively $2;0,1$.

For a seed vector $v$ in a simple summand, all basis images are
given by the following orbit rules:
\[
\begin{array}{c|l}
T_1&(v)\\
T_4&(v,av)\\
T_5,T_6&(v,4iv)\\
T_8&(v,av+v+4iv,iv)\\
T_9,T_{10}&
(v,a^2v-av+v+iv,4iv,2v+2iv+4av+2a^2v).
\end{array}
\]
Here the group generators act on both polynomial coefficients
and target head vectors.

\subsection{Generators and relations for the thirty-four-dimensional module}
The four head seeds of Lemma~\ref{graph:z-head-generators} are
the following classes modulo the pure relation $\rho$:
\[
\begin{aligned}
\zeta_{0}&=-2x^{2}u_{0}+\bigl(2x^{2}+2y^{2}\bigr)u_{3}+\bigl(-2x^{2}-y^{2}\bigr)u_{5}.
\end{aligned}
\]
\[
\begin{aligned}
\zeta_{2}&=-x^{3}u_{0}-x^{3}u_{2}+\bigl(-2x^{3}-2xy^{2}\bigr)u_{3}-2xy^{2}u_{5}.
\end{aligned}
\]
\[
\begin{aligned}
\zeta_{4}&=x^{3}u_{2}+x^{3}u_{3}+\bigl(x^{3}+2xy^{2}\bigr)u_{5}.
\end{aligned}
\]
\[
\begin{aligned}
\zeta_{6}&=x^{3}u_{0}-x^{3}u_{2}-x^{3}u_{3}-2x^{3}u_{5}.
\end{aligned}
\]

The seed starts $0,2,4,6$ have types $T_4,T_5,T_5,T_{10}$;
the orbit rules specify $\zeta_0,\ldots,\zeta_9$.
Here are precise determinant identities for head generation.
In ordinary polynomial degree two, order the rows by
$(a,b,j)$ for $x^ay^bu_j$ in lexicographic order.
Form the matrix with columns
\[
 x\rho(r_0),\ldots,x\rho(r_3),\
 y\rho(r_0),\ldots,y\rho(r_3),\
 \zeta_0,\zeta_1.
\]
Its minor on rows $0,1,\ldots,8,10$ has determinant $1$.
In ordinary degree three, the square matrix with columns
\[
\begin{gathered}
 x^2\rho(r_0),\ldots,x^2\rho(r_3),\
 xy\rho(r_0),\ldots,xy\rho(r_3),\
 y^2\rho(r_0),\ldots,y^2\rho(r_3),\\
 x\zeta_0,x\zeta_1,y\zeta_0,y\zeta_1,\
 \zeta_2,\ldots,\zeta_9
\end{gathered}
\]
has determinant $4$, with the same row-order convention.
Changing a displayed representative by a multiple of $\rho$
does not change either determinant.

Write $f_0,\ldots,f_9$ for the head basis of $\mathcal P_Z$,
and $q_0,\ldots,q_{19}$ for the source head basis of $\mathcal D$.
The ordered source types are
$T_1,T_1,T_8,T_8,T_6,T_6,T_9,T_9$.
The relation seeds are
\begin{equation}\label{graph:relation-seeds}
 \mathcal D(q_j)=r_j\qquad
      (j=0,1,2,5,8,10,12,16),
\end{equation}
where:
\[
\begin{aligned}
r_{0}&=-yf_{2}+xf_{3}.
\end{aligned}
\]
\[
\begin{aligned}
r_{1}&=-yf_{4}+xf_{5}.
\end{aligned}
\]
\[
\begin{aligned}
r_{2}&=\bigl(2x^{2}+y^{2}\bigr)f_{0}-x^{2}f_{1}-2xf_{2}-xf_{6}+yf_{8}+2yf_{9}.
\end{aligned}
\]
\[
\begin{aligned}
r_{5}&=x^{2}f_{0}+\bigl(-2x^{2}+y^{2}\bigr)f_{1}+xf_{4}+xf_{6}+xf_{7}+yf_{8}-yf_{9}.
\end{aligned}
\]
\[
\begin{aligned}
r_{8}&=\bigl(-2x^{2}y-y^{3}\bigr)f_{0}-2y^{3}f_{1}-xyf_{2}+x^{2}f_{3}+xyf_{4}-x^{2}f_{5}+xyf_{6}\\
&\quad +2xyf_{7}+\bigl(-2x^{2}-y^{2}\bigr)f_{8}+x^{2}f_{9}.
\end{aligned}
\]
\[
\begin{aligned}
r_{10}&=\bigl(2x^{2}y-y^{3}\bigr)f_{0}+\bigl(2x^{2}y+y^{3}\bigr)f_{1}-xyf_{2}+x^{2}f_{3}+2xyf_{4}-2x^{2}f_{5}\\
&\quad -2xyf_{6}-xyf_{7}-x^{2}f_{8}+\bigl(2x^{2}-y^{2}\bigr)f_{9}.
\end{aligned}
\]
\[
\begin{aligned}
r_{12}&=-xyf_{2}+\bigl(2x^{2}+y^{2}\bigr)f_{3}+2xyf_{4}+\bigl(x^{2}+2y^{2}\bigr)f_{5}.
\end{aligned}
\]
\[
\begin{aligned}
r_{16}&=-2x^{2}yf_{0}+\bigl(-x^{2}y-y^{3}\bigr)f_{1}+2y^{2}f_{3}-xyf_{4}+\bigl(2x^{2}+2y^{2}\bigr)f_{5}+2xyf_{6}\\
&\quad +2xyf_{7}-2x^{2}f_{8}-2x^{2}f_{9}.
\end{aligned}
\]

Each $r_j$ maps to zero in $U$ by substitution in the pure
relation $\rho$.  The orbit rules therefore specify the whole
map $\mathcal D$.

\subsection{The normal monomials of the presentation}
Use \eqref{poly:degree-image-formula} for $\mathcal D$, with
degrees $(4,4,5,\ldots,5)$ on the $f_j$. The first eight
columns have degree $6$ and the other twelve have degree $7$.
For each $j$ the least positions from \eqref{poly:pivot-formula}
are precisely the monomials in the following ideals of $R$:
\[
  (y^3,xy^2,x^3y)f_j\quad (j=0,1),
  \qquad
  (y,x^2)f_j\quad (2\le j\le9).
\]
In particular the degree-six positions are $yf_2,\ldots,yf_9$.
Multiplying by $x,y$ and inserting the degree-seven columns
gives the least positions in degree seven. Repeating the same
operation with no further columns yields
\[
\begin{array}{c|rrrrrrrr}
d&6&7&8&9&10&11&12&13\\\hline
\dim_k(\operatorname{im}\mathcal D)_d&8&28&40&48&38&28&18&8 .
\end{array}
\]
The complement gives the $34$ monomials in \eqref{graph:normal-basis}.

\subsection{Three syzygies and the four-dimensional upper bound}
The six universal maps used in the upper bound have types
\[
 e_0,e_1:T_1\to A_6,\qquad
 h_0,h_1:T_6\to A_7,\qquad
 j_0,j_1:T_9\to A_7.
\]
Their first-basis-vector values are denoted by the same symbols:
\begin{equation}\label{graph:target-cochains}
 (e_0,e_1;\ h_0,h_1;\ j_0,j_1).
\end{equation}
The values are:
\[
\begin{aligned}
e_0&=\bigl(x^{4}y+2x^{2}y^{3}\bigr)d_{0}-x^{2}y^{3}d_{1}+\bigl(-2x^{3}y^{2}-xy^{4}\bigr)d_{2}+x^{3}y^{2}d_{3}.
\end{aligned}
\]
\[
\begin{aligned}
e_1&=x^{2}y^{3}d_{0}+\bigl(x^{4}y-2x^{2}y^{3}\bigr)d_{1}-x^{3}y^{2}d_{2}+\bigl(2x^{3}y^{2}-xy^{4}\bigr)d_{3}.
\end{aligned}
\]
\[
\begin{aligned}
h_0&=x^{3}y^{3}d_{0}+\bigl(-x^{4}y^{2}+x^{2}y^{4}\bigr)d_{2}+2x^{2}y^{4}d_{3}.
\end{aligned}
\]
\[
\begin{aligned}
h_1&=x^{3}y^{3}d_{1}-2x^{2}y^{4}d_{2}+\bigl(-x^{4}y^{2}-x^{2}y^{4}\bigr)d_{3}.
\end{aligned}
\]
\[
\begin{aligned}
j_0&=-x^{4}y^{3}a_{0}-x^{4}y^{3}a_{1}-2x^{3}y^{3}d_{0}-x^{3}y^{3}d_{1}+2x^{4}y^{2}d_{2}\\
&\quad +\bigl(x^{4}y^{2}-2x^{2}y^{4}\bigr)d_{3}.
\end{aligned}
\]
\[
\begin{aligned}
j_1&=x^{4}y^{3}a_{0}+x^{3}y^{3}d_{0}+2x^{3}y^{3}d_{1}+\bigl(-x^{4}y^{2}-2x^{2}y^{4}\bigr)d_{2}\\
&\quad -2x^{4}y^{2}d_{3}.
\end{aligned}
\]

The two vectors of each type are independent, as is seen
from their displayed coefficients; the isotypic multiplicities
show that they form bases of the required Hom spaces.
If $F:\Omega Z\to A$ is homogeneous, write its values on
the relation generators as
\[
\begin{aligned}
 F\mathcal D(q_0)&=c_0e_0+c_1e_1,&
 F\mathcal D(q_1)&=c_2e_0+c_3e_1,\\
 F\mathcal D(q_8)&=c_4h_0+c_5h_1,&
 F\mathcal D(q_{10})&=c_6h_0+c_7h_1,\\
 F\mathcal D(q_{12})&=c_8j_0+c_9j_1,&
 F\mathcal D(q_{16})&=c_{10}j_0+c_{11}j_1.
\end{aligned}
\]
The $T_8$ head summands map to zero by their types.
The following three source polynomials satisfy
\begin{equation}\label{graph:upper-syzygies}
                   \mathcal D\ell_\nu=0\qquad(\nu=1,2,3):
\end{equation}
\[
\begin{aligned}
\ell_{1}&=2xyq_{0}+y^{2}q_{2}-xyq_{3}+\bigl(x^{2}-2y^{2}\bigr)q_{4}+y^{2}q_{7}-yq_{8}-xq_{9}-2yq_{10}\\
&\quad -2xq_{11}-yq_{12}+2yq_{13}-xq_{14}+2xq_{15}+yq_{17}+2xq_{19}.
\end{aligned}
\]
\[
\begin{aligned}
\ell_{2}&=2y^{2}q_{0}-2y^{2}q_{1}+xyq_{2}+x^{2}q_{3}-yq_{9}-2xq_{12}-xq_{13}-yq_{15}\\
&\quad +2xq_{17}+2yq_{18}+yq_{19}.
\end{aligned}
\]
\[
\begin{aligned}
\ell_{3}&=-2y^{3}q_{3}+xy^{2}q_{4}+y^{3}q_{6}+2xy^{2}q_{7}-2xyq_{8}-2y^{2}q_{9}+xyq_{10}\\
&\quad +2x^{2}q_{14}+\bigl(x^{2}-y^{2}\bigr)q_{15}+2y^{2}q_{18}+\bigl(x^{2}+y^{2}\bigr)q_{19}.
\end{aligned}
\]

For $\ell_1$ take the coefficients of
$x^3y^4d_0,x^3y^4d_1,x^4y^4a_0,x^4y^4a_1$;
for $\ell_2$ take those of $x^3y^4d_2,x^3y^4d_3$;
for $\ell_3$ take those of $x^4y^4d_0,x^4y^4d_1$.
The two $a$-coefficients from $\ell_1$ are $4c_{10},4c_{11}$.
With these set to zero, the two coefficients from $\ell_3$ are
$c_5+c_6$ and $4c_4+c_5+c_7$. The remaining two coefficients from
$\ell_1$ and the two from $\ell_2$ give the successive systems
\begin{equation}\label{graph:upper-matrix}
\begin{aligned}
 A\binom{c_0}{c_1}
   &=\binom{-3c_4+c_5-3c_8-2c_9}{4c_4-2c_5-2c_9},\\
 A\binom{c_2}{c_3}
   &=\binom{-c_0-3c_1-c_4-3c_8-3c_9}{-2c_0-4c_1-c_5-c_8-2c_9},
 \qquad A=\begin{pmatrix}4&2\\3&1\end{pmatrix}.
\end{aligned}
\end{equation}
In both systems $\det A=3$. Thus the eight evaluations determine
$c_{10},c_{11},c_6,c_7$ and then the pairs $(c_0,c_1)$ and
$(c_2,c_3)$ in terms of $c_4,c_5,c_8,c_9$.

\subsection{The two residual maps}
\label{graph:residual-data}
Use the endomorphisms $\Delta,\overline\Delta,\tau$ of the
main text.  The following values define $\Phi_0,\Phi_2$:
\begin{equation}\label{graph:residual-seeds}
 \Phi_j(\zeta_s)\quad
       (j=0,2,\quad s=0,2,6),
 \qquad
 \Phi_j(\zeta_4)=3\overline\Delta^{\,2}\Phi_j(\zeta_2).
\end{equation}
The remaining basis-vector values follow from the orbit rules.
\[
\begin{aligned}
\Phi_{0}(\zeta_{0})&=\bigl(x^{3}-xy^{2}\bigr)d_{0}-2xy^{2}d_{1}+\bigl(-x^{2}y+y^{3}\bigr)d_{2}-2x^{2}yd_{3}.
\end{aligned}
\]
\[
\begin{aligned}
\Phi_{0}(\zeta_{2})&=\bigl(-x^{3}y^{2}+2xy^{4}\bigr)a_{0}-2x^{3}y^{2}a_{1}+\bigl(-2x^{4}+x^{2}y^{2}\bigr)d_{0}+x^{4}d_{1}\\
&\quad +\bigl(x^{3}y-2xy^{3}\bigr)d_{2}+xy^{3}d_{3}.
\end{aligned}
\]
\[
\begin{aligned}
\Phi_{0}(\zeta_{6})&=\bigl(-x^{3}y^{2}-2xy^{4}\bigr)a_{0}-2x^{3}y^{2}a_{1}+\bigl(x^{4}-y^{4}\bigr)d_{0}+\bigl(2x^{4}-2y^{4}\bigr)d_{1}\\
&\quad +xy^{3}d_{2}+2xy^{3}d_{3}.
\end{aligned}
\]
\[
\begin{aligned}
\Phi_{2}(\zeta_{0})&=0.
\end{aligned}
\]
\[
\begin{aligned}
\Phi_{2}(\zeta_{2})&=\bigl(2x^{3}y^{2}-2xy^{4}\bigr)a_{0}+xy^{4}a_{1}+\bigl(x^{2}y^{2}+y^{4}\bigr)d_{0}+2x^{2}y^{2}d_{1}\\
&\quad +\bigl(-x^{3}y-xy^{3}\bigr)d_{2}-2x^{3}yd_{3}.
\end{aligned}
\]
\[
\begin{aligned}
\Phi_{2}(\zeta_{6})&=\bigl(2x^{3}y^{2}+2xy^{4}\bigr)a_{0}-xy^{4}a_{1}+\bigl(2x^{4}-2y^{4}\bigr)d_{0}+2xy^{3}d_{2}.
\end{aligned}
\]

All these head values have auxiliary degree at most five,
where $P\to V$ is injective, so their displayed polynomial
representatives are unambiguous.

For a direct check on the defining relations, put
$g_0=xv_0+x^4y^3a_0$ and
$g_1=xv_1+x^4y^3a_1$; these are the first two vectors of
the graph $v+\gamma(v)$ in $A$.
Extend the displayed head values $R$-linearly to $\mathcal P_Z$.
The two $T_8$ relation seeds $r_2,r_5$ have image zero, and
the $T_9$ relation images are
\begin{equation}\label{graph:residual-relation-checks}
\begin{array}{c|cc}
 &r_{12}&r_{16}\\\hline
\Phi_0&4g_0+4g_1&0\\
\Phi_2&4g_0+g_1&0.
\end{array}
\end{equation}
The $T_1$ and $T_6$ relation images lie in $A$ by their
isotypic components.  Thus both maps factor through $Z$.
Substitution on the same head seeds also gives
$\Phi_j\tau=\overline\Delta^{\,2}\Phi_j$ for $j=0,2$.
Finally set $\Phi_1=\overline\Delta\Phi_0$ and
$\Phi_3=\overline\Delta\Phi_2$.  Their four head-evaluation
coordinates, in the order of
Theorem~\ref{graph:hom-parameterization}, form the $4$ by $4$
identity matrix.

% END sections/green150_graph_data.tex

% BEGIN sections/green150_cyclic_data.tex
% Literal witnesses for the uniform cyclic obstruction.
\subsection{Head identities for the cyclic parameter obstruction}
\label{cyclic-family:degree-two-data}

We retain the pure relation $\rho:R\otimes T_9\to
P(T_8)^{\oplus2}$ and the polynomial representatives
$\zeta_0,\ldots,\zeta_9$ from
Appendix~\ref{graph:polynomial-data}.
All matrices in this subsection have entries in $k=\mathbf F_5$.
Write
\[
 \mathcal Z=(x\zeta_0,x\zeta_1,\zeta_2,\zeta_4,\zeta_6,\zeta_7),
 \qquad
 H=\begin{pmatrix}
 4&3&1&0\\4&2&3&2\\1&4&0&1\\
 3&3&3&1\\3&0&4&4\\4&3&4&1
 \end{pmatrix}.
\]
The identity used in
\eqref{cyclic-family:degree-two-head-expansion}
has the following exact lift to the projective cover:
\begin{equation}\label{cyclic-family:degree-two-rho-witness}
 (x^3u_0,x^3u_2,x^3u_3,x^3u_5)-\mathcal ZH
     =\rho(x^2A+xyB+y^2D),
\end{equation}
where
\[
 A=\begin{pmatrix}2&2&0&0\\4&4&0&0\\0&0&0&0\\4&0&1&4\end{pmatrix},
 \quad
 B=\begin{pmatrix}1&3&2&3\\1&4&3&2\\0&3&3&2\\1&3&2&3\end{pmatrix},
 \quad
 D=\begin{pmatrix}1&2&1&4\\0&0&0&0\\2&4&2&3\\2&4&2&3\end{pmatrix}.
\]
Here $\rho$ is written as a row of its four polynomial
columns, so the products on the right mean multiplication
of those columns by the displayed scalar polynomials.
Substitution of the printed $\rho$ and $\zeta$ coefficients
verifies \eqref{cyclic-family:degree-two-rho-witness}
coefficient by coefficient in $R\otimes(T_8\oplus T_8)$.

For completeness, write the first four coefficient rows
obtained after applying $\phi$ as $M=(M_1\mid M_2)$, where
\[
M_1=\begin{pmatrix}
4a_0+2a_1+3b_0&
4a_0+4b_0+2b_1\\
a_0+a_1+3b_0+2b_1&
4a_0+a_1+b_0+b_1\\
2a_1+b_0+2b_1&
a_0+2a_1\\
3a_0+2a_1+3b_0+3b_1&
3a_0+3a_1
\end{pmatrix},
\]
\[
M_2=\begin{pmatrix}
a_1+2b_0+4b_1&a_0+2a_1+b_1\\
a_0+b_0+3b_1&3a_0+4a_1+b_0\\
4a_0+4a_1+3b_0+2b_1&3a_0+2a_1\\
a_0+3a_1+3b_0&
3a_0
\end{pmatrix}.
\]
It is the pencil in
\eqref{cyclic-family:degree-two-pencil}. The remaining four
coefficient rows are the constant combinations displayed
in its proof. These identities verify the reduction for all
$(a_0,a_1,b_0,b_1)$ at once.

% END sections/green150_cyclic_data.tex

% BEGIN sections/c4_polynomial_data.tex
% Literal coefficients for the intrinsic forty-two-dimensional model.
% No canonical seventh-step identification is asserted here.
\section{Polynomial data for the forty-two-dimensional extension}
\label{c4small:literal-data}

All coefficients in this appendix belong to $\mathbf F_5$.
The elements $i,c\in E$ act by the fixed standard matrices.
Here $c$ denotes the element of order three; the symbols
$c_0,\ldots,c_3$ below denote module generators.
For a first vector $v$ of a standard simple summand, use the
ordered orbit conventions
\[
\begin{array}{c|l}
T_4&(v,cv),\\
T_7&(v,cv+v+4iv,iv),\\
T_9,\ T_{10}&
 (v,c^2v-cv+v+iv,4iv,2v+2iv+4cv+2c^2v).
\end{array}
\]
These formulas specify actual vectors, rather than additional
choices of bases.

\subsection{The two extension cocycles}
Regard a derivative cocycle as a map
$F:W\otimes T_9\to(N_{34})_4$, and write $xv_j$ for
$x\otimes v_j$ in its source, where $v_0,\ldots,v_3$ is the
standard basis of $T_9$. The six vectors $g(xv_0)$ for
\[
                    g=1,i,c,ci,c^2,c^2i
\]
form a basis of $\operatorname{Sym}^2 W\otimes C_3$
in $W\otimes W\otimes C_3=W\otimes T_9$, where $C_3$ denotes
the rational two-dimensional $T_3$. Here $\operatorname{Sym}^2 W$
is identified with the symmetric tensors. Adjoin $xv_2,c(xv_2)$.
Their images in $\bigwedge^2 W\otimes C_3$ are
$(x\wedge y)\otimes v_0'$ and $(x\wedge y)\otimes cv_0'$,
where $v_0'$ is the first standard vector of $C_3$.
In the source order $(xv_0,\ldots,xv_3,yv_0,\ldots,yv_3)$,
the eight columns in this order have determinant $4$ over $k$.
This follows by substitution of the two-dimensional matrices
on $W$ and $C_3$.

For $F_b,F_c$, extend the following values by the rule
$F_\nu(gu)=gF_\nu(u)$ along this basis:
\begin{equation}\label{c4small:cocycle-b}
 F_b(xv_0)=3xy^3a_0,\qquad
 F_b(xv_2)=(3y^4+2x^4)a_0 .
\end{equation}
\begin{equation}\label{c4small:cocycle-c}
 \begin{aligned}
 F_c(xv_0)&=xy^3a_1+x^3y(a_0+4a_1),\\
 F_c(xv_2)&=y^4(a_0+2a_1)+x^2y^2(3a_0+2a_1)+x^4(2a_0+a_1).
 \end{aligned}
\end{equation}
If $w_\nu=F_\nu(xv_0)$ and $w'_\nu=F_\nu(xv_2)$, the
ordered values on the orbit basis are therefore
\[
 (w_\nu,iw_\nu,cw_\nu,ciw_\nu,c^2w_\nu,c^2iw_\nu,
                                      w'_\nu,cw'_\nu).
\]
Substitution on this basis gives
$\rho_{(N_{34})_4}(g)F_\nu=F_\nu(\rho_W(g)\otimes\rho_{T_9}(g))$
for $g=i,j,c,z_E$. Thus these rules give the two equivariant
derivative maps. For example, the four values $F_b(xv_j)$ are the
four derivatives $xb_j$.

Define the change of splitting $h:T_9\to(N_{34})_3$ by the
standard $T_9$ orbit rule with first value
\begin{equation}\label{c4small:splitting-map}
                   h(v_0)=4y^3a_1+x^2y(3a_0+4a_1).
\end{equation}
Substitution on the orbit gives a nonzero $E$-map.
Put
\[
 C=\begin{pmatrix}0&4\\1&4\end{pmatrix},\qquad
 \Omega=I_2\otimes C\in\operatorname{End}_E(T_9),
 \qquad \Omega^2+\Omega+I_4=0.
\]
For a cocycle $F$ write $F\omega=F(I_2\otimes\Omega)$,
and define $\delta h=(xh\ \ yh)$.
We use the following field-linear coefficient rule. For a
$k$-linear functional $\ell$ on the space of cocycles put
\[
 \ell_K(F)=\ell(F\omega)+(1+\omega)\ell(F)\in K.
\]
The identity $\omega^2+\omega+1=0$ gives
$\ell_K(F\omega)=\omega\ell_K(F)$, so $\ell_K$ is $K$-linear.
Use the three functionals
\[
 [xy^3a_0]F(xv_0),\qquad
 [y^4a_0]F(xv_2),\qquad [y^4a_1]F(xv_2).
\]
Applying their field-linear forms to the three columns
$\delta h,F_b,F_c$, in that order, gives
\[
 \begin{pmatrix}
 4&3(1+\omega)&0\\
 0&3(1+\omega)&1+\omega\\
 0&3&4+2\omega
 \end{pmatrix}.
\]
The determinant is $2+\omega$, which is nonzero in $K$. Hence
the three columns are a basis of the three-dimensional cocycle
space over $K$, and the latter two give the desired basis
modulo splitting changes.

% END sections/c4_polynomial_data.tex

% BEGIN sections/c426_k46_data.tex
\subsection{Polynomial reduction for the forty-six-dimensional preimage}
\label{c426:k46-data}

Write $h=(h_0,h_1)=r$ or $s$. Let $Q_h$ denote the
degree-four $a$-part of the corresponding third or fourth
seed in \eqref{c426:k46-relations}, and put
$X_j=x^2h_j$, $Y_j=y^2h_j$, $U_j=xyh_j$. For this calculation
use the group action $c$ of order three as in the orbit convention
of that equation.

The first two seeds have no $a$-part. For each pair $h$ its
first seed and its $i$-translate give
\[
 Y_1=-X_0-3X_1,\qquad X_1=-Y_0-3Y_1.
\]
Thus $Y_0=3X_0+3X_1$. The seed with $a$-part $Q_h$ then
reduces to $X_1+Q_h$, and its $i$-translate to $Y_1+iQ_h$.
Taking the $c$-translates of the two seeds gives, after these
substitutions, $3U_0+4U_1=0$ and
$U_0+(c-i-4)Q_h=0$, respectively. Indeed on the new pairs
$i$ fixes $h_j$ and $c(h_0,h_1)=(h_1,4h_0+4h_1)$, while
$c(x,y)=(3x+y,2x+y)$. These operations solve the six quadratic
coordinates of each pair by successive substitutions. Writing
$H_h=(4+i-c)Q_h$, the result is
\begin{equation}\label{c426:k46-quadratic-reduction}
\begin{array}{r@{\;=\;}l}
 (X_0,X_1)&((3+i)Q_h,-Q_h),\\
 (Y_0,Y_1)&((1+3i)Q_h,-iQ_h),\\
 (U_0,U_1)&(H_h,3H_h).
\end{array}
\end{equation}

It suffices to check one kind of overlap. Under $i$ the
identity $xY_j-yU_j$ is taken to $xU_j-yX_j$, since
$i(x,y)=(-y,x)$ and $i$ fixes $h_j$. Let
$(\rho_0,\ldots,\rho_3)$ be the standard $T_{10}$ orbit of
$xy^4a_1-x^3y^2a_0+2x^3y^2a_1$, in the free $P(T_4)$.
By \eqref{c426:k46-quadratic-reduction}, $xY_0-yU_0$ is
$x(1+3i)Q_h-yH_h$, and $xY_1-yU_1$ is $-xiQ_h-3yH_h$.
Substituting the two $Q_h$ gives
\[
 \bigl(xY_j-yU_j\bigr)_{(h,j)=(r,0),(r,1),(s,0),(s,1)}
   =(3\rho_2,3\rho_3,2\rho_2+2\rho_3,3\rho_2).
\]
The $i$-translates give the other four overlaps, with
$\rho_2,\rho_3$ replaced by $\rho_0,\rho_1$, respectively.
In particular these overlaps span the four-dimensional defining
relation space in degree five.

The $N_{42}^{\circ}$ embedding is specified by the two orbit
seeds in Lemma~\ref{c426:k46-normal-form}. To verify it without
an unprinted change of basis, extend $a_j\mapsto a_j$ through
the normal monomials of $N_{34}$, and extend each of $j(b_0),j(c_0)$
through the standard $T_9$ orbit
\[
 (v,c^2v-cv+v+iv,4iv,2v+2iv+4cv+2c^2v).
\]
Using \eqref{c426:k46-quadratic-reduction}, their $x,y$ derivatives
agree with \eqref{c4small:cocycle-b} and \eqref{c4small:cocycle-c}.
Indeed, the derivative maps are equivariant, so it suffices to
compare the two generating evaluations of each map.
This gives the explicit intertwining identities with the fixed
literal target, including its chosen extension classes.

% END sections/c426_k46_data.tex

% BEGIN sections/c426_l4_data.tex
\section{Polynomial identities for the reverse fourth value}
\label{c426:l4-coefficient-data}

All coefficients in this appendix lie in $\mathbf F_5$.
The normal basis and the three head pairs $a,r,s$ are those of
$K_{46}$ in Appendix~\ref{c426:k46-data}. The source projectives
and their differentials are the already printed resolution of
$G_{150}$. Number every repeated summand from left to right,
starting with zero. In a homogeneous cochain space, order its
maps first by source summand and then by the orbit-seed order
below. This fixes every row and column used in the matrices.

\subsection{Polynomial formulas for the cochain bases}

Use the standard simple orbit rules of
Appendix~\ref{g150:polynomial-data}. For a vector $v=\mathbf a\alpha$
in the head $T_4$, write $Uv$ for $\mathbf a U\alpha$, with
$U$ the matrix in \eqref{c4small:thirty-four-relations}. Define
\[
 A_\pm(v)=(x^4+y^4)v\ \pm\ x^2y^2Uv,\qquad
 B(v)=y^2v+x^2Uv .
\]
For an ordered head pair $t=(t_0,t_1)$ put
$\tau(t)=(4(t_0+t_1),t_0)$. A polynomial or an operator applied
to an ordered list acts entry by entry. Commas between lists mean
concatenation. Use $Q_r,Q_s$ from the quadratic reductions in
Appendix~\ref{c426:k46-data}, and the splitting map $h$ of
\eqref{c4small:splitting-map}, with $v_0,v_1$ its first two
standard source vectors. The ordered first values of
$\mu_j^{t,d}:T_t\to(K_{46})_d$ are given by
\[
\begin{array}{c|l@{\qquad}c|l}
(t,d)& \text{first values} &(t,d)&\text{first values}\\\hline
(2,4)& A_+(\mathbf a)&(3,2)&\tau(r),\tau(s)\\
(4,0)& \tau(\mathbf a)&(4,4)& A_-(a_1,4(a_0+a_1))\\
(5,5)& x^3y^2 U(a_0,a_1)&(6,3)&(Q_r/x,Q_s/x)\\
(7,4)& (Q_r,Q_s)&(8,2)&B(\mathbf a)\\
(9,3)& h(v_0),\,4h(v_0+v_1),\,x\tau(r),\,x\tau(s)
     &(10,1)&x\tau(\mathbf a).
\end{array}
\]
The division in the row $(6,3)$ is division of the displayed
polynomials in the free head module before truncation.
The values on the other vectors of the simple source are obtained by
the corresponding orbit rule. For example, $A_-(v)$ is the degree-four socle formula for $N_{34}$, while
$Q_r,Q_s$ occur as the quartic parts of the last two relations
of $K_{46}$. The first two maps in the row $(9,3)$ are
$h$ and its precomposition by $I_2\otimes C^2$, with $C$
the standard order-three matrix on the coefficient pair.
Substitution in the fixed simple matrices verifies equivariance.
The first-value coefficients give independence, and the
homogeneous simple multiplicities give completeness.

\subsection{The four cochain images}
On the ordered source basis put $D_{n+1}(e_j)=\sum_i p_{ij}e_i$.
For a basis cochain $\varphi\in C^n_s$, the entry at the
first vector $e_j$ of a simple summand of $P_{n+1}$ is
\begin{equation}\label{c426:l4-evaluation-recurrence}
        (\delta\varphi)(e_j)
            =\sum_i p_{ij}(x_K,y_K)\,\varphi(e_i).
\end{equation}
Here $x_K,y_K$ are multiplication on the normal form
\eqref{c426:k46-normal-basis}, with the reduction
\eqref{c426:k46-quadratic-reduction}. The values of $\varphi$
on the full basis of a head follow from the orbit of its
first value. Since each simple summand is generated by its
first vector, the displayed evaluations determine the whole
cochain.

Read the evaluation coordinates first by summand $j$, then
in the normal basis of $K_{46}$, with the $a$-monomials ordered
by degree and then by $(a,b,i)$ on $x^ay^ba_i$. Apply the
insertion rule \eqref{poly:pivot-formula} in the cochain
basis order fixed above. This gives
\[
\begin{array}{c|r|r|r}
(n,s)&\dim C^n_s&\dim C^{n+1}_s&
       \text{number of inserted evaluation vectors}\\\hline
(3,-8)&14&20&14\\
(4,-12)&6&32&6\\
(5,-12)&32&14&14\\
(6,-16)&16&26&14 .
\end{array}
\]
The last row also has the two independent cocycles exhibited
below. The calculation uses only polynomial composition on
normal monomials, so a change to coordinates in $C^{n+1}_s$
is unnecessary.

\subsection{Cyclic pullback identities}

Let $H_{n,j}$ be the cochain basis in internal degree $-8$ for
$n=4$ and $-12$ for $n=5$. Write $s_n^{(0)},s_n^{(1)}$ for
the fixed cyclic comparison vectors in
\S\ref{g150:cyclic-map-data}. Use the ordered relative basis
from Lemma~\ref{c426:l4-k46-relative}, transported by the
displayed inclusion $N_{42}^{\circ}\hookrightarrow K_{46}$;
list first the coordinates for $s_n^{(0)}$, then those for
$s_n^{(1)}$. The following cochains are cocycles, as is verified
by substitution in $D_{n+1}$. Their evaluation matrices are
identities modulo the cyclic projective-factor denominator.

\noindent\textbf{Degree 4.}

\[
\begin{aligned}
Z_{4,0}&=H_{4,0}
\end{aligned}
\]

\[
\begin{aligned}
Z_{4,1}&=H_{4,1}
\end{aligned}
\]

\[
\begin{aligned}
Z_{4,2}&=H_{4,2}
\end{aligned}
\]

\[
\begin{aligned}
Z_{4,3}&=H_{4,3}
\end{aligned}
\]

\[
\mathsf E_4=\begin{pmatrix}0&3\\2&2\end{pmatrix}\otimes I_2,
   \qquad \det\mathsf E_4=(0\cdot2-3\cdot2)^2=1.
\]

\noindent\textbf{Degree 5.}

\[
\begin{aligned}
Z_{5,0}&=3H_{5,0}+2H_{5,1}+3H_{5,2}+H_{5,3}+H_{5,4}+H_{5,5}+4H_{5,6}\\
&\quad+2H_{5,9}+2H_{5,10}+2H_{5,11}+2H_{5,12}+4H_{5,13}+H_{5,14}
\end{aligned}
\]

\[
\begin{aligned}
Z_{5,1}&=3H_{5,0}+H_{5,1}+4H_{5,2}+2H_{5,3}+4H_{5,4}+4H_{5,7}+3H_{5,8}\\
&\quad+3H_{5,9}+3H_{5,10}+H_{5,11}+3H_{5,13}+H_{5,15}
\end{aligned}
\]

\[
\begin{aligned}
Z_{5,2}&=H_{5,2}+3H_{5,4}+H_{5,6}+4H_{5,10}+2H_{5,11}+H_{5,16}
\end{aligned}
\]

\[
\begin{aligned}
Z_{5,3}&=4H_{5,0}+H_{5,4}+3H_{5,6}+4H_{5,10}+H_{5,17}
\end{aligned}
\]

\[
\begin{aligned}
Z_{5,4}&=H_{5,3}+3H_{5,5}+H_{5,7}+4H_{5,12}+2H_{5,13}+H_{5,18}
\end{aligned}
\]

\[
\begin{aligned}
Z_{5,5}&=4H_{5,1}+H_{5,5}+3H_{5,7}+4H_{5,12}+H_{5,19}
\end{aligned}
\]

\[
\begin{aligned}
Z_{5,6}&=4H_{5,0}+H_{5,1}+4H_{5,2}+3H_{5,3}+3H_{5,4}+3H_{5,5}+2H_{5,6}\\
&\quad+3H_{5,8}+3H_{5,9}+3H_{5,10}+2H_{5,11}+3H_{5,12}+3H_{5,13}+H_{5,20}
\end{aligned}
\]

\[
\begin{aligned}
Z_{5,7}&=4H_{5,0}+3H_{5,1}+2H_{5,2}+H_{5,3}+2H_{5,4}+2H_{5,7}+2H_{5,8}\\
&\quad+2H_{5,10}+2H_{5,11}+4H_{5,13}+H_{5,21}
\end{aligned}
\]

\[
\mathsf E_5=\begin{pmatrix}4&2&1&1&4&2&1&2\\
3&4&1&4&3&0&0&4\\
4&3&4&0&3&4&1&0\\
2&1&2&4&1&0&1&4\\
4&2&1&2&3&2&3&2\\
0&0&0&1&4&2&1&0\\
0&3&2&1&1&4&2&1\\
3&0&3&0&3&4&3&3\end{pmatrix},\qquad\det\mathsf E_5=2.
\]

\subsection{Two Yoneda comparison identities}

We give explicit coefficient rules for the comparisons used in
Lemma~\ref{c426:l4-fifth-yoneda}; they avoid an unspecified
choice of chain lift. Order the first Tate free generators as
$(e_x,e_y)$ and $(e_xe_y,t_x,t_y)$. With the coefficient space
of $T_3$ understood, the first two differentials are
\[
 d_1=(xI_2\ \ yI_2),\qquad
 d_2=\begin{pmatrix}-yI_2&x^4I_2&0\\xI_2&0&y^4I_2\end{pmatrix}.
\]
For a polynomial vector $p\in(x,y)R^2$, define $L_1(p)$
monomial by monomial: assign $x^ay^bv$ with $a>0$ to
$x^{a-1}y^bv$ in the $e_x$ component, and assign the remaining
$y^bv$, $b>0$, to $y^{b-1}v$ in the $e_y$ component.
Then $d_1L_1(p)=p$.

For a cycle $(p,q)\in R^2\oplus R^2$ with $xp+yq=0$, put
\[
 \alpha(y)=[x^4]p,\qquad
 p'=p-x^4\alpha(y),\qquad h=-p'/y,\qquad
 \beta(x)=(q-xh)/y^4.
\]
The cycle identity implies that $p'$ is divisible by $y$
and $q-xh$ is a multiple of $y^4$. The representatives here
have $x,y$ exponents between zero and four, so the divisions
specify unique indicated polynomial vectors. Define
$L_2(p,q)=(h,\alpha,\beta)$. Direct substitution gives
$d_2L_2(p,q)=(p,q)$.

For $n=3,4$ and $\epsilon=0,1$, let $F_0$ send the unique
$T_3$ head of $\mathcal P_n$ to the Tate degree-zero generator
by $C^\epsilon$, and send all other heads to zero. Extend
$R$-linearly, and define on the next two free heads
\[
 F_1=L_1(F_0D_{n+1}),\qquad
 F_2=L_2(F_1D_{n+2}).
\]
The displayed lift identities prove
$d_1F_1=F_0D_{n+1}$ and $d_2F_2=F_1D_{n+2}$.
Take the cocycle $(B,C_\xi,A)$ of
\eqref{c426:fifth-t3-cocycle}, in this reordered Tate basis,
and let $\eta_{n,\epsilon}$ be the Reynolds average of its
composition with $F_2$:
\[
 \eta_{n,\epsilon}
 =\frac1{48}\sum_{g\in E}g\bigl((B,C_\xi,A)F_2\bigr)g^{-1}.
\]
The action on the source head is the already fixed constant
action of its simple summands; the target action is the
explicit action on $K_{46}$. Thus this formula is a finite
polynomial definition, with $48^{-1}=2$ in the ground field.
The $R$-comparison computes the Yoneda class, which is
$E$-invariant. Exactness of invariants implies that the average
represents this same class by a $B$-cochain. No constant action
on the higher Tate generators is assumed.

For $n=3$, write $c_j$ for cochain coordinates in $C^5_{-12}$.
The four rows $1,2,5,6$ of the boundary matrix $A_{4,-12}$ are
\[
 \begin{pmatrix}
 0&0&0&0&2&0\\
 0&0&0&0&3&0\\
 0&0&0&0&3&4\\
 0&0&0&0&2&1
 \end{pmatrix}.
\]
Consequently $c_1+c_2$ and $c_5+c_6$ annihilate its image.
The explicit comparison rules give
\[
 \begin{pmatrix}
 (c_1+c_2)(\eta_{3,0})&(c_1+c_2)(\eta_{3,1})\\
 (c_5+c_6)(\eta_{3,0})&(c_5+c_6)(\eta_{3,1})
 \end{pmatrix}
 =\begin{pmatrix}4&2\\3&0\end{pmatrix},\qquad\det=4.
\]
For $n=4$ there are no degree-$-16$ boundaries, and the same
rules give
\[
 \begin{pmatrix}
 c_4(\eta_{4,0})&c_4(\eta_{4,1})\\
 c_5(\eta_{4,0})&c_5(\eta_{4,1})
 \end{pmatrix}
 =\begin{pmatrix}0&2\\3&2\end{pmatrix},\qquad\det=4.
\]
These two matrices prove the required independence statements.
Their entries are determined by the displayed monomial lifts,
the fixed Green differential and the explicit Tate cocycle.

% END sections/c426_l4_data.tex

\end{document}